\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[margin=24mm,top=22mm,bottom=24mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[unicode,hidelinks,hypertexnames=false]{hyperref}
\newtheoremstyle{statement}{9pt plus 2pt minus 2pt}{7pt plus 2pt minus 2pt}
  {\normalfont}{}{\bfseries}{.}{.55em}{}
\theoremstyle{statement}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\allowdisplaybreaks[1]
\hypersetup{
  pdftitle={Diffusive Spectral Gaps, Sharp Mixing Order, and All-Temperature One-Dimensional Cutoff for Charge-Conserving KMS Open XXZ Models},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Mathematical physics, manuscript dated 2027-01-02},
  pdfkeywords={open XXZ model, KMS symmetry, spectral gap, quantum mixing, diffusion},
  bookmarksnumbered=true}
\title{Diffusive Spectral Gaps, Sharp Mixing Order, and All-Temperature One-Dimensional Cutoff for Charge-Conserving KMS Open XXZ Models}
\author{Qian Peng\thanks{Corresponding author. Email: \href{mailto:qianpeng@student.unimelb.edu.au}{\texttt{qianpeng@student.unimelb.edu.au}}}
\and Peiwei Wu}
\date{2027-01-02}
\begin{document}
\maketitle

\begin{abstract}
We prove leading-time cutoff in worst-case trace distance for the
charge-conserving XXZ model with the untruncated Gaussian KMS sampler.
On a periodic ring or an unmodified reflecting path, at fixed interior
density and every fixed $0<\beta<\infty$, the mixing time satisfies,
for each fixed $0<\epsilon<1$,
\[
 \frac{t_{\rm mix}(\epsilon)}{L^2\log L}\longrightarrow
 \frac{1}{2\lambda},\qquad \lambda=\mu_1 q/\chi .
\]
The first positive Laplace eigenvalue $\mu_1$ is $4\pi^2$ on the ring
and $\pi^2$ on the path. The same variational cell energy $q$ and
susceptibility $\chi$ govern persistence of a selected density tilt
and relaxation from arbitrary initial states, including entangled ones.
The gap is of order $L^{-2}$ at fixed interior density. Uniformly over
nontrivial sectors it is at least $c(\beta,\Delta)L^{-2}$ and mixing
takes at most $O_\epsilon(L^2\log^2 L)$ time. Mixtures with sharp
block charges fail even at equilibrium; sandwiching the projections
between Gibbs square roots retains the required coherences.

At sufficiently high temperature in every fixed dimension and at fixed
interior density, $L^2g_L\to\mu_1D_{\rm var}$ on tori and reflecting
cubes. The diffusivity has a Green--Kubo formula and equals $q/\chi$
in one dimension. The low spectrum converges with multiplicities to the
Ornstein--Uhlenbeck spectrum. Mixing takes order $L^2\log V$, $V=L^d$,
in a smaller explicit range. Fixed first-mode tilts have an error
function profile. The sharp worst-case profile on the $L^2$ time scale
and low-temperature mixing in higher dimensions remain open.
\end{abstract}

\section{Results and normalization}\label{sec:1}
How quickly can a thermal sampler redistribute a fixed number of particles?
At infinite temperature the swaps move occupations by symmetric exclusion.
At positive inverse temperature the energy filter couples occupation
probabilities to coherences. Even the equilibrium matrix has off-diagonal
entries. On the chain we determine the leading worst-case mixing time
of the entire matrix at every fixed positive temperature and fixed
interior density (Theorem~\ref{th:cutoff}). In every fixed dimension
we identify the limiting diffusive gap at sufficiently high temperature
(Theorem~\ref{th:gap}).

\subsection*{Geometry and clock}
For $d\ge1$ and $L\ge4$ the geometry is either the nearest-neighbor torus
$(\mathbb Z/L\mathbb Z)^d$ or the reflecting cube $\{1,\ldots,L\}^d$.
On the cube we keep exactly the native interior XXZ edges and the swaps on
those edges. \emph{There are no artificial boundary magnetic fields.}
The one-dimensional cube is the path. On $(\mathbb C^2)^{\otimes V}$ put
$V=L^d$, $q=2d$, $n=(1+Z)/2$ and $Q=\sum_x n_x$. Here $q$ is the bulk
coordination number, not the cell energy of the abstract. The Hamiltonian is
\[
 H=\sum_{\{x,y\}} h_{xy},\qquad
 h_{xy}=2(\sigma_x^+\sigma_y^-+\sigma_x^-\sigma_y^+)+\Delta Z_xZ_y,
 \qquad J=2+|\Delta|.
\]
Here $Z$ is a Pauli matrix, $\sigma^\pm=(X\pm iY)/2$, and $\Delta$ is a fixed
real number. Thus $\|h_{xy}\|\le J$. We use one seed $Z_x$ per site and
one spin interchange $S_{xy}$ per edge. The latter is the flip-flop plus the
projection onto equal occupations. These Hermitian unitaries include both a
measurement and a transport mechanism. Commuting with $Q$ alone would not
guarantee ergodicity. We use a size-independent clock for each seed,
with unit dissipative rate at $\beta=0$. Changing the rate changes the
diffusion coefficient.

Let $G$ act on observables and $\mathcal L=G^*$ on states, with the exact
Gaussian prescription in Section~\ref{sec:2}. Write $\sigma=\rho_{\beta,K}$ for the
normalized Gibbs state on $Q=K$, $g_L$ for the smallest positive eigenvalue
of $-G$ there, and
\[
 d_L(t)=\sup_{\rho\ge0,\ \operatorname{Tr}\rho=1}
       \tfrac12\|e^{t\mathcal L}\rho-\sigma\|_1,\qquad
 t_{\rm mix}(\epsilon)=\inf\{t:d_L(t)\le\epsilon\}.
\]
The supremum is over the entire sector. Unless a sector is specified otherwise,
$K=\lfloor p_0 V\rfloor$, $0<p_0<1$. Constants can depend on the fixed
parameters. We take $\operatorname{Tr}$ over this sector unless otherwise stated.
Gap statements concern sectors of dimension greater than one, as holds
for all sufficiently large $L$ at fixed interior density. In a singleton
sector $d_L(t)=t_{\rm mix}(\epsilon)=0$ and there is no positive eigenvalue.
Logarithms are natural unless a base is indicated.

\subsection*{Gap, mixing and equilibrium shifts}
Write $b_0=(512d)^2$. Our two principal high-temperature thresholds are
\begin{equation}\label{eq:smallness}
 0<\beta J<c_d,\qquad c_d=10^{-60}(1+2d)^{-10}b_0^{-3}
\end{equation}
for the spectral limit and the mixing upper bound, and
\[
 0<\beta J<c'_d,\qquad c'_d=10^{-10^8(d+1)^5}
\]
for the mixing lower bound. Equivalently, $\log_{10}(1/c'_d)=10^8(d+1)^5$.
Both choices are conservative and independent of $p_0$. They are
sufficient for the estimates below. We make no claim of optimality.

\begin{theorem}[Diffusive spectral limit]\label{th:gap}
Under \eqref{eq:smallness}, on either geometry,
\begin{equation}\label{eq:limit}
  \lim_{L\to\infty} L^2g_L=\mu_1D_{\rm var}(\beta,p_0)=:\lambda,\qquad
  \mu_1=\begin{cases}4\pi^2 &\text{on the torus},\\
                      \pi^2 &\text{on the reflecting cube}.\end{cases}
\end{equation}
The positive finite bulk diffusivity is the same for both geometries.
For every normalized sequence of centered Hermitian eigenobservables
with bounded rescaled eigenvalues, the limiting energy along each
convergent subsequence dominates the Gaussian gradient energy with
this diffusivity.
\end{theorem}

We suppress the dependence of $D_{\rm var}$ on $d$, $\Delta$ and
the fixed clock. Its variational definition is \eqref{eq:variational} and its
integrated current formula is \eqref{eq:green-kubo}. In particular the current
correction involves the infinite-volume semigroup of this sampler.

\begin{theorem}[Uniform relaxation]\label{th:upper}
Assume \eqref{eq:smallness}. For every density matrix in the sector on either
geometry, including an arbitrary entangled state, put
$\rho_t=e^{t\mathcal L}\rho_0$. Then for $t\ge0$ and $0<\epsilon<1$,
\begin{align*}
  \log\operatorname{Tr}(\rho_t^2\sigma^{-1})&\le C+C V e^{-ct/L^2},\\
  t_{\rm mix}(\epsilon)&\le C L^2\big(\log(2V)+\log(1/\epsilon)\big).
\end{align*}
\end{theorem}

At $0<\beta J<c'_d$, Theorem~\ref{th:lower} and
Corollary~\ref{th:cube} give a sequence of initial states whose trace
distance tends to one at time $cL^2\log V$ for some $c>0$. Hence, for
every fixed $0<\epsilon<1$,
\begin{equation}\label{eq:order}
  t_{\rm mix}(\epsilon)=\Theta_\epsilon(L^2\log V).
\end{equation}
Only the upper bound is uniform in the initial state. Indeed, starting
from $\sigma$ gives distance zero at every time.

\paragraph{Which profile is determined?}
Let $\mu_j$ be the positive continuum Laplace eigenvalues on the unit
domain, counted with multiplicity, with periodic or Neumann boundary conditions.
Under \eqref{eq:smallness} the eigenvalues of $L^2(-G)$ converge at each fixed
index, with multiplicities, to the ordered sums
$\sum_j k_j\mu_j D_{\rm var}$ over finitely supported nonnegative
integer sequences. Section~\ref{sec:9K} identifies the corresponding
Ornstein--Uhlenbeck evolution. If $W_{L,{\rm first}}$ is the vector
of standardized first density modes, the Gibbs-sandwiched tilt
$\rho_{L,b}\propto\sigma^{1/2}\exp(b\cdot W_{L,{\rm first}})\sigma^{1/2}$
with fixed bounded $b$ satisfies
\begin{equation}\label{eq:tilt}
 \lim_{L\to\infty}\tfrac12\|e^{tL^2\mathcal L}\rho_{L,b}-\sigma\|_1
 =\operatorname{erf}\!\left(\frac{|b|e^{-\lambda t}}{2\sqrt2}\right),
 \qquad t\ge0 .
\end{equation}
The unrestricted worst-case cutoff profile remains open. So does the
quantitative Green--Kubo tail control needed by the current-corrector
approach to the estimate $L^2 g_L-\lambda=o(1/\log L)$. Section~\ref{sec:11}
separates the centering problem from the problem of identifying the
extremal initial states.

\subsection*{One dimension without a temperature threshold}
For both the path and the ring we write $N$ for the charge $K$ and
$g_{L,N}$ for the sector gap.
Theorem~\ref{th:chain} gives $g_{L,N}\ge c(\beta,\Delta)L^{-2}$
simultaneously in all nontrivial sectors, at every fixed $0<\beta<\infty$.
Together with Theorem~\ref{th:balance} this determines the order of the
gap at fixed interior density. In the same density regime the worst-case
upper bound $O_{\beta,\Delta,p_0,\epsilon}(L^2\log L)$ holds throughout
this temperature range. The extra logarithm in \eqref{eq:chain-allmix}
comes from dilute sectors. At fixed interior density,
Theorem~\ref{th:cutoff} goes beyond the order in \eqref{eq:order}:
it gives leading-time cutoff at $L^2\log L/(2\lambda)$ for every fixed
$0<\beta<\infty$. The two bounds agree because the cell problem
\eqref{eq:cell-infimum} gives the same rate \eqref{eq:cutoff-rate} for
a persistent initial tilt and for relaxation from arbitrary states.
This does not assert the spectral limit \eqref{eq:limit} outside its
stated regime or determine a window of order $L^2$.

\subsection*{Comparison with other dynamics}
We use the Gaussian prescription of Chen, Kastoryano and
Gily\'en (CKG)~\cite[Theorem I.1 and Lemma II.1]{ckg}. See also Ding, Li and
Lin~\cite{dll} for the structure of Kubo--Martin--Schwinger (KMS) detailed
balance. Section~\ref{sec:2} proves the identities for our normalization.

Complete single-site proposals can change $Q$. For unit site weights
and a normalized onsite basis (for qubits, the Pauli matrices divided
by two), modules 001 and 004 of~\cite{ggw} report mixing in $O(\log V)$
time for Gaussian CKG dynamics: on paths and cycles at fixed positive
temperature, and on higher-dimensional boxes at high temperature,
respectively. The unfrustrated planar Heisenberg example in~\cite{omp}
has the same order at fixed positive temperature, with shifted Metropolis
acceptance and unit rate for each of the three Pauli proposals per site.
Our sampler instead preserves each $Q$-sector. Charge must travel across
the sample: at fixed interior density we find $g_L\asymp L^{-2}$ under
\eqref{eq:smallness} and $t_{\rm mix}=\Theta_\epsilon(L^2\log V)$ in the
smaller range.
Conditioning a grand-canonical stationary law does not restrict a
charge-changing semigroup to a sector.

The distinction between strict support and exponential locality is
essential here. For uniform periodic XXZ chains of even length at least
48 with positive hopping, Gladden~\cite[Theorem~1]{gladden} proves
scalarity of individual jumps supported on four consecutive sites under
exact full KMS symmetry at positive inverse temperature. Our jumps have
tails. We draw no conclusion from that obstruction for odd rings or
compressed representations. Artymowicz, Ragone and Scalet~\cite[Theorems~2.5 and 2.8, Examples 2.10 and 2.14]{ars} relate slow mixing to phase
coexistence, including XXZ examples. A full-ensemble bottleneck need
not survive conditioning on $Q$. These comparisons provide context only.
We derive balance, locality and the mixing estimates below without using
any of these works as a proof input.

Classical precedents are the Kawasaki gap estimate under canonical
mixing hypotheses of Lu and Yau~\cite{ly}, the nongradient method of
Varadhan and Yau~\cite{vy} and Lacoin's total variation profile for
exclusion on the circle~\cite{lacoin}.
We prove the estimates for the measured law in
Sections~\ref{sec:5}--\ref{sec:6} and its closed-field result in
Section~\ref{sec:9B}. At $\beta=0$ our diagonal dynamics is symmetric
exclusion. The infinite-temperature dephasing models
in~\cite{chain,planar,three,all} use a Hamiltonian commutator and
bulk dephasing. The last two entries are successive versions of the
same work. These models motivate the corrected density trials and the
profile question. None of their asymptotic results is used here.

\subsection*{Preliminary estimates}
On the path and the tori, the preliminary gap and relaxation estimates
hold in a wider range than either of the two principal results:
\begin{equation}\label{eq:preliminary}
 \begin{cases}
 b=5,\quad 0<\beta J<10^{-3}, &d=1,\\
 b=(512d)^2,\quad 0<\beta J < (2000 b^2 q^2)^{-1}, &d\ge2.
 \end{cases}
\end{equation}

\begin{theorem}[Exact balance and primitivity]\label{th:balance}
For every finite $\beta>0$ the jumps and the coherent
correction preserve charge, are exponentially localized about their respective
seeds, and give exact KMS symmetry. Every sector is primitive with equilibrium
$\sigma$ and has a positive gap when its dimension exceeds one. In one dimension,
for every such $\beta$, $g_L\le C L^{-2}$.
\end{theorem}

\begin{theorem}[Preliminary gap and mixing bounds]\label{th:preliminary}
In \eqref{eq:preliminary}, on both the path and the tori,
\begin{equation}\label{eq:preliminary-bounds}
 \begin{gathered}
 c L^{-2}\le g_L\le C L^{-2},\qquad
 \tfrac12 e^{-g_Lt}\le d_L(t),\\
 t_{\rm mix}(\epsilon)\le C\{V+L^2(\log(2V)+\log(1/\epsilon))\},
 \qquad 0<\epsilon<1/2.
 \end{gathered}
\end{equation}
\end{theorem}
In particular the worst-case upper bound on the chain and the square torus is
$O(L^2\log(L/\epsilon))$. The proof uses a differential inequality for a
weighted second moment of the whole state. No diagonal initial condition or
assumption on the entanglement is needed.

\begin{theorem}[Static fluctuations and the variational upper bound]\label{th:static}
In \eqref{eq:preliminary} the canonical long-wave equilibrium fluctuations have a
Gaussian limit with a strictly positive susceptibility $\chi$. There is a
positive finite bulk variational coefficient $D_{\rm var}$ with equal primal,
dual and integrated current formulas, for which
\begin{equation}\label{eq:gap-upper}
 0<c\le\liminf L^2g_L\le\limsup L^2g_L\le\mu_1D_{\rm var},\qquad
 \mu_1=\pi^2\ \text{on the path},\quad 4\pi^2\ \text{on tori}.
\end{equation}
\end{theorem}

\subsection*{Organization of the proof}
The real part of the equilibrium dissipation controls the unfiltered
seed commutators. In Sections~\ref{sec:3}--\ref{sec:7} we project the
observable onto occupation functions and compare exchanges on the
measured Gibbs law with nearest-neighbor exchanges. This yields the
preliminary estimates. Sections~\ref{sec:8} and~\ref{sec:9} pass to
the canonical fluctuation field and minimize the energy of corrected
density waves.

To reverse the variational inequality we must rule out slow modes
invisible to those trials. Sections~\ref{sec:9A}--\ref{sec:9D} prove
compactness, identify the stationary exchange differences and transfer
the resulting slope bound to the quantum form.

Small commutators control an observable near equilibrium. For worst-case
mixing we must also control the full state without assuming that the
occupations evolve autonomously. Section~\ref{sec:9E} removes the additive
$V$ in \eqref{eq:preliminary-bounds}. The thermally dressed Hamming
filter $R=T e^{-C^*}$ resolves the rows of $\rho\sigma^{-1/2}$ by
distance from the reference configuration while retaining the
coherences already present at equilibrium.

Sections~\ref{sec:9F}--\ref{sec:9I} use a Petz--R\'enyi moment and
a Blaschke factor on a Fourier strip to control a finite list of modes.
A one-interval deviation bound can then be iterated for a small
multiple of $\log V$ diffusive time units. Sections~\ref{sec:9J}--\ref{sec:9L}
separate the first spectral group, prove \eqref{eq:tilt} and give
conditional criteria for a worst-case profile.
Section~\ref{sec:9M} extends the arguments to reflecting cubes by
centering at the actual boundary-dependent occupation means.
Section~\ref{sec:10} gives the finite certificates and their error bounds.
Section~\ref{sec:11} identifies the missing estimates at the cutoff window.

Sections~\ref{sec:chain}--\ref{sec:chain-entropy} give a second proof route
for the chain, independent of the smallness conditions: a pinned-string
estimate, a uniform canonical comparison and an entropy argument.
Section~\ref{sec:hidden} tests the profile criteria against an explicit
reversible chain with an additional coordinate.

The chain comparisons give the fixed-density $O_\epsilon(L^2\log L)$
upper bound \eqref{eq:chain-mixing} and the uniform sector upper bound
\eqref{eq:chain-allmix}, without a matching lower bound or sharp leading
constant. Sections~\ref{sec:cutoff}--\ref{sec:leading-time} supply the
matching logarithmic lower bound in Section~\ref{sec:chain-lower} and
recover the sharp leading coefficient $1/(2\lambda)$ in
Section~\ref{sec:leading-time} by testing the energy of the full matrix
and iterating two weighted estimates at the same rate. Sections~\ref{sec:block-coherence}--%
\ref{sec:amplitude} distinguish leading-time cutoff from convergence
of a worst-case profile. Section~\ref{sec:cutoff-checks} describes the
remaining finite certificates.

\section{The exact sampler}\label{sec:2}

Write $A$ for any seed and $A_\nu=\sum_{E_i-E_j=\nu}P_i A P_j$, using
spectral projections of $H$. Put $u=\beta\omega$ and
\[
 \begin{gathered}
 J_A(u)=\sum_\nu e^{-(u-\beta\nu)^2/4}A_\nu
   =\frac1{\sqrt\pi}\int_{\mathbb R}e^{-t^2-iut}\tau_{\beta t}(A)\,dt,\\
 \tau_s(X)=e^{isH}Xe^{-isH},
 \qquad w(u)=\frac{e^{1/4}}{\sqrt\pi}e^{-(u+1)^2/2}.
 \end{gathered}
\]
Thus a jump density with respect to $d\omega$ is
$L_A(\omega)=\sqrt{\beta w(\beta\omega)}\,J_A(\beta\omega)$.
Define, separately for each seed,
\begin{equation}\label{eq:generator}
 \begin{aligned}
 T_A(X)&=\int w J_A^* X J_A\,du,\qquad R_A=T_A(I),\\
 (B_A)_{ij}&=\tfrac i2\tanh(\beta(E_i-E_j)/4)(R_A)_{ij},\\
 G_A(X)&=T_A(X)-\tfrac12\{R_A,X\}+i[B_A,X],\\
 G&=\sum_A G_A,\qquad B_\beta=\sum_A B_A .
 \end{aligned}
\end{equation}
In particular there is no additional physical Hamiltonian commutator in $G$.
This is the Gaussian CKG choice $\sigma_E=\sigma_\gamma=\omega_\gamma=1/\beta$
with a common rate multiplier $\sqrt2 e^{1/4}$ relative to the unit-$L^2$
filter and with no division by the number of seeds. For two dimensionless
frequencies $x,y$, completing the square gives the exact Gram kernel
\begin{equation}\label{eq:gram}
 C(x,y)=\int w(u)e^{-(u-x)^2/4-(u-y)^2/4}du
   =e^{-(x+y)/4}F(x,y),\qquad
 F(x,y)=e^{-(x-y)^2/8-(x+y)^2/16}.
\end{equation}
In particular $C(0,0)=1$. The weights are strictly positive. Each $B_A$ is
Hermitian. The integrals are ordinary finite-dimensional integrals of completely
positive gains. To see positivity of the evolution directly, split the generator
into the gain and $X\mapsto D^*X+XD$, $D=-\sum R_A/2-iB_\beta$. The exponential
of the latter is conjugation and the series of the gain exponential is completely
positive. Products of their exponentials with step $t/m$ converge by Taylor
expansion to $e^{tG}$, which fixes $I$. The same argument works seed by seed.

Every edge term commutes with $Q$. So do $\tau_s(A)$, its transform and $R_A$.
The spectral formula in \eqref{eq:generator} uses only multiplication by spectral projections
commuting with $Q$. Hence $[L_A(\omega),Q]=[B_A,Q]=0$, including at energy
degeneracies. Restriction agrees with constructing \eqref{eq:generator} inside the sector.
There one has
\[
 \sigma=\frac{P_K e^{-\beta H}P_K}{\operatorname{Tr}(P_K e^{-\beta H})},
 \qquad (X,Y)_s=\operatorname{Tr}(\sigma^{1/2}X^*\sigma^{1/2}Y).
\]
All inverses below are within the sector.

Conjugate $G$ by $X\mapsto\sigma^{1/4}X\sigma^{1/4}$, an isometry to ordinary
Hilbert--Schmidt space. In the matrix-unit basis the transformed gain has entry
\[
 \overline{A_{ki}}A_{lj}F(x,y),\qquad
 (ij,kl),\quad x=\beta(E_k-E_i),\quad y=\beta(E_l-E_j).
\]
This is Hermitian since $F(-x,-y)=F(x,y)$. The transformed losses including
the coherent term are $-M_A X-X M_A$ with
\begin{equation}\label{eq:loss}
 (M_A)_{ik}=\frac{(R_A)_{ik}}{2\cosh(\beta(E_i-E_k)/4)}.
\end{equation}
Indeed $e^{-v}(1+\tanh v)=1/\cosh v$. This verifies the sign and factor of
the correction. Thus $G_A$ is KMS self-adjoint, and $G_A I=0$ implies
$\operatorname{Tr}\sigma G_A X=0$. A positive unital semigroup is contractive
on Hermitian matrices in operator norm by the order bounds $\pm X\le\|X\| I$.
Since real eigenvalues have Hermitian eigenvectors after taking Hermitian or
skew-Hermitian parts, $-G_A$ is positive in the KMS space. In particular
$\mathcal E_A(X,Y)=-(X,G_A Y)_s$ and $\mathcal E=\sum_A\mathcal E_A$ are
positive forms.

There is a second useful geometry. Put $\Omega=\sigma^{1/2}$ and
$(X,Y)_r=\operatorname{Tr}\sigma X^*Y$. Expanding $G(X^*X)-G(X^*)X-X^*G(X)$
and taking its stationary expectation gives
\begin{equation}\label{eq:dissipation}
 -2\operatorname{Re}(X,GX)_r=
 \mathcal J(X):=\sum_A\int w(u)\|[J_A(u),X]\|_r^2du.
\end{equation}
This is a real-part identity, with no claim of right-weighted self-adjointness.
If $GX=0$, faithfulness and continuity force every commutator in \eqref{eq:dissipation} to vanish.
The functions $e^{-(u-x)^2/4}$ for distinct real $x$ are independent. Multiply
by $e^{u^2/4}$ and eliminate the largest exponent successively at $+\infty$.
Consequently $X$ commutes with every seed. The joint $Z$ signatures separate
the configurations, so $X$ is diagonal. Adjacent swaps connect the slice
by successive moves along graph paths. Thus $X$ is scalar. Self-adjointness
and finite dimension now give the kernel and uniqueness, with a strictly
positive gap in each nontrivial sector as in Theorem~\ref{th:balance}.
The extreme sectors have no nonconstant observables.

The same independence shows actual spreading in this representation.
On the one-particle space $Z_x=2|x\rangle\langle x|-I$. If $y$ is at distance
$r>0$ from $x$, the $(y,x)$ entry of $\operatorname{ad}_H^r Z_x$ equals
twice the sum of the positive hopping products along shortest paths. All terms
having fewer than $r$ hops on the left vanish. Therefore that entry of $J_{Z_x}$
cannot be identically zero in $u$. An operator supported in a ball excluding
$y$ would have zero such entry. There is no uniform finite range here.

\section{Localization and an upper bound without clustering}\label{sec:3}

We record the estimates behind truncation. For $X$ supported on $D$, and
$Y$ supported on $E$, real-time propagation satisfies
\begin{equation}\label{eq:propagation}
 \|[\tau_t X,Y]\|\le C |D|\|X\|\|Y\| e^{v|t|-\operatorname{dist}(D,E)}.
\end{equation}
Here is one derivation. For fixed $Y$ take the commutator norm supremum over
unit operators on $D$, denoted $C_D(t)$. Differentiate using just the bonds
meeting $D$ in $[H,X]$. Jacobi gives a commutator of the evolving sum of these
bonds with $[\tau_t X,Y]$, removed by a unitary, and source bounded by
$2\sum_{e\cap D\ne\varnothing}J C_e(t)$. Iterate the resulting integral
inequality. The initial term is at most $2\|Y\|1_{D\cap E\ne\varnothing}$.
Paths of $m\ge1$ bonds have at most $|D|q(2q)^{m-1}$ choices, must have
$m\ge\operatorname{dist}(D,E)$ to contribute, and have simplex factor
$|t|^m/m!$. Multiplying the series by $e^{m-\operatorname{dist}(D,E)}$
proves \eqref{eq:propagation}. Remainders vanish by the same factorial estimate. Duhamel's
formula comparing to evolution inside a ball uses only crossing bonds in the
commutator with the restricted evolution. Their polynomial count can be
absorbed by weakening the exponent. The Gaussian time integral therefore
allows replacement of $J_A$ by its ball approximation with norm error $C e^{-cR}$
at radius $R$, uniformly in $u$. This also holds for $R_A$ and for the gain
in operator norm, even with an identity ancilla.

For completeness the multiplier defining $B_A$ can be written
\begin{equation}\label{eq:coherent}
 B_A=\frac1\beta\int_0^\infty
 \frac{\tau_t R_A-\tau_{-t}R_A}{\sinh(2\pi t/\beta)}\,dt.
\end{equation}
Indeed $\int_0^\infty\sin(at)/\sinh(bt)\,dt=(\pi/2b)\tanh(\pi a/2b)$.
Expand $1/\sinh$ into odd exponentials to get
$2\sum_{k\ge0}a/(a^2+(2k+1)^2 b^2)$. To evaluate the sum, the Fourier
coefficients of $\cosh(z(\pi-|s|))$ on $[-\pi,\pi]$ are
$z\sinh(\pi z)/(\pi(z^2+n^2))$ by integration. At zero the absolutely
convergent series gives the full sum, and subtraction of the even terms
gives the formula. The zero-frequency case is immediate.

Write $R_A$ as telescoping ball differences of norm $C e^{-cr}$, including
the innermost term. Their single and double commutators with $H$ cost at most
polynomials in $r$. At $t=0$ the numerator of \eqref{eq:coherent} is $O(t)$ by the first
commutator. For truncation sum the shells $r>R/2$ with this bound at small
time and the norm bound at large time. For $r\le R/2$, use \eqref{eq:propagation} and the
crossing-bond integral up to time $\delta R$ for small fixed $\delta$, retaining
the factor $|t|$ at zero. The remaining times use exponential decay in \eqref{eq:coherent}.
This proves the exponential bound also for $B_A$, and for the error in using
\eqref{eq:generator} entirely inside the ball. All local approximants preserve the charge on
their support. The full generator error is $O(V e^{-cR})$. Telescoping the
semigroups by Duhamel costs an additional factor of time in trace norm on
states (use positivity and trace preservation). A sufficiently large multiple
of $\log L$ suffices on any prescribed polynomial time interval. Exact
stationarity and detailed balance in this paper refer to the untruncated sum.

For a seed centered at $a$ set $K_A(x,y)=\mathcal E_A(n_x,n_y)$. Since
$G_A Q=0$, row and column sums vanish. The above bounds give
$\|G_A n_y\|\le Ce^{-c\,\mathrm{dist}(a,y)}$. KMS symmetry then gives
\[
 |K_A(x,y)|\le C e^{-c\max(\mathrm{dist}(a,x),\mathrm{dist}(a,y))}.
\]
For a real field $h$ with nearest-neighbor differences at most $C/L$ put
$N_h=\sum_x h_x n_x$. Subtract $h_a$ in both slots of each kernel to get
$\mathcal E(N_h,N_h)\le CV/L^2$. This argument uses both cancellations.

We need a lower bound on the KMS variance. For Hermitian $X$ the difference
between ordinary and KMS variance is
\begin{equation}\label{eq:variance}
 \tfrac12\sum_{ij}(\sqrt{\sigma_i}-\sqrt{\sigma_j})^2|X_{ij}|^2
 \le \tfrac{\beta}{8}\operatorname{Tr}\sigma[X,[H,X]],
\end{equation}
by $4(\sqrt a-\sqrt b)^2\le(a-b)\log(a/b)$, obtained by integrating $1/t$
or differentiating in $\sqrt{a/b}$. For $N_h$ only hopping contributes to the
double commutator, giving $O(V/L^2)$.

Here is an all-temperature one-dimensional variance estimate. We give details
because a lower bound based on a product equilibrium would be inappropriate.
For every fixed real $s$ the imaginary-time conjugate $e^{sH}Ye^{-sH}$ of a
two-site operator, even on two distant sites, has bounded norm and exponentially
small tails about those sites. In the commutator series track the union of at
most two growing intervals. With $m$ steps growing the union there are at most
$4$ choices per growth, and at most $2+m$ choices per internal step. Summing
over $k$ internal steps bounds the series divided by $\|Y\|$ by
\[
 \sum_{m\ge0}\frac{(8J|s|)^m}{m!}e^{2J|s|(2+m)} .
\]
This works on a ring as well. Terms reaching beyond distance $R$ have $m>R$
or at least $R$ if a crossing bond is counted. This proves the assertion.
In any dimension for $q\,2J|s|<1$ the simpler bound for an initial support of
size $m$ is
\begin{equation}\label{eq:imaginary}
 \sum_{k\ge0}\binom{m+k-1}{k}(2qJ|s|)^k=(1-2qJ|s|)^{-m},
\end{equation}
since each touching bond adds at most one site.

Let $S_{ij}$ now interchange arbitrary sites, $\partial_{ij}=[S_{ij},\cdot]$,
and take $h_x=\cos(2\pi x_1/L)$ on the torus or $\cos(\pi(x-1/2)/L)$ on
the path. Write $D_{ij}=\partial_{ij}N_h$. It is supported on the pair with
bounded norm. For any occupation configuration in the slice,
\[
 \sum_{i<j}(D_{ij}^*D_{ij})(\eta)
 =\sum_{i:\eta_i=1,\ j:\eta_j=0}(h_i-h_j)^2
 \ge \min(K,V-K)\sum_i h_i^2 .
\]
Indeed the cross term is twice the square of the occupied sum. In the
right-weighted inner product the adjoint image of $D_{ij}$ is
$Y_{ij}=S_{ij}D_{ij}-D_{ij}\sigma S_{ij}\sigma^{-1}$. The conjugation can
be performed before sector restriction. The preceding estimates give uniform
localization of $Y_{ij}$ about the pair. Hence
\[
 \big\|\sum_{i<j}Y_{ij}\big\|_r^2
 =\sum_{i<j,k<l}(D_{ij},\partial_{ij}Y_{kl})_r \le CV^3 .
\]
For each fixed $kl$, summing the exponential in the minimum pair distance
over $ij$ costs $O(V)$. Pairing with the centered $N_h$ and using Cauchy--Schwarz
gives ordinary variance at least $cV$. Equation~\eqref{eq:variance} and the kernel estimate
prove the upper bounds in Theorems~\ref{th:balance} and \ref{th:preliminary}. Finally a Hermitian gap eigenvector
of operator norm one has stationary mean zero. Its extreme eigenstate and
trace duality give $d_L(t)\ge e^{-g_Lt}/2$.

\section{Seed gradients and projection onto the measured law}\label{sec:4}

Put
\[
 E_0(X)=\sum_x\|[Z_x,X]\|_r^2+\sum_e\|[S_e,X]\|_r^2 .
\]
We first show $E_0(X)\le C\mathcal J(X)$ in \eqref{eq:preliminary}, and also for every fixed
$\beta$ in one dimension. In particular the comparison does not require
an inverse Gaussian multiplier on the whole many-body spectrum.

Left multiplication on the right-weighted space costs the ordinary operator
norm. Right multiplication by $Y$ costs $\|\Omega^{-1}Y\Omega\|$ since
$\|X\|_r=\|X\Omega\|_{\rm HS}$. This is bounded uniformly for every
$\tau_t A$ by \eqref{eq:imaginary} or the preceding interval count, since real and imaginary
time commute. Write $h_{xy}=2S_{xy}+(\Delta-1)Z_xZ_y-I$. Jacobi or direct
differentiation gives
\[
 \frac{d}{dt}[X,\tau_t A]=i[X,\tau_t[H,A]] .
\]
Only touching bonds occur. Expanding the commutator of each product of at
most three seeds puts one commutator $[X,\tau_t A']$ in it. The other factors
have the multiplication bounds just proved. Each row and column of this
list has bounded multiplicity by the degree bound. Thus the vector
$v(t)=([X,\tau_t A])_A$ in the direct sum of the right-weighted spaces
satisfies $\|v'(t)\|\le C\|v(t)\|$ and
$\|v(t)-v(0)\|\le(e^{C|t|}-1)\|v(0)\|$ by integration.

Take a probability density $k(t)\propto e^{-a t^2}$ with $a>1$ so large
that $\int k(t)(e^{C\beta|t|}-1)dt<1/4$. The Fourier integral of a Gaussian
writes $\sqrt\pi k(t)e^{t^2}=\int f(u)e^{-iut}du$ with $f$ integrable and
Gaussian. Truncate it at a fixed large $M$. The error after integrating
against $e^{-t^2}v(\beta t)/\sqrt\pi$ is at most
$\|v(0)\|\int_{|u|>M}|f|\int e^{-t^2+C\beta|t|}dt/\sqrt\pi<\|v(0)\|/4$.
Hence the vector $\int_{-M}^M f(u)([X,J_A(u)])_Adu$ has norm at least
$\|v(0)\|/2$. Cauchy--Schwarz costs only $(\int_{-M}^M|f|^2/w)^{1/2}$.
This proves the comparison.

\subsubsection*{A projection with a uniform error estimate}

We assume \eqref{eq:preliminary} from here through the corrected density
trials in Section~\ref{sec:9}. Our reference law on the slice is the
measured Gibbs law $\pi_\eta=\sigma_{\eta\eta}$. The orthogonal projection of $X$
onto diagonal matrices in the right-weighted space has values
\[
 f_\eta=(X\sigma)_{\eta\eta}/\pi_\eta,\qquad
 \psi_\eta=\Omega X^*|\eta\rangle,\quad e_\eta=\Omega|\eta\rangle,\quad
 \xi_\eta=\psi_\eta-\overline{f_\eta}e_\eta\perp e_\eta .
\]
In particular $\sum_\eta\|\xi_\eta\|^2=\|X-f\|_r^2$. We will prove
\begin{equation}\label{eq:projection}
 \|X-f\|_r^2+\sum_{e}\pi\big|f(\eta^e)-f(\eta)\big|^2
        \le C E_0(X).
\end{equation}
Here $\pi$ applied to a function denotes expectation and $\eta^e$ exchanges
the endpoint bits. A global projection error per edge would lose a factor
of volume. We use a covariance estimate for a whole family of projected
errors to avoid that loss.

Fix $\eta$ and put $D_i=\Omega(n_i-\eta_i I)\Omega^{-1}$ and
$P=\sum_i D_i^*D_i$. The $D_i$ commute, $D_i^2=\pm D_i$, and their joint
kernel is the line of $e_\eta$. With $a=q\beta J$, \eqref{eq:imaginary} for a single-site
start gives terms of norm $\le a^k$ supported within distance $k$. Thus
for $i\ne j$ the scalar bound
\[
 \|[D_i,D_j^*]\|\le 2\sum_{k+l\ge\mathrm{dist}(i,j)} a^{k+l}
\]
has row and column sums at most $2\sum_{m\ge1}(m+1)(2qa)^m<1/2$,
by counting vertices in balls. For any $\psi$,
$\|D_i^*D_i\psi\|\ge\|D_i\psi\|$ by pairing with $D_i\psi$. In the cross
terms of $\|P\psi\|^2$ commute $D_i$ past $D_j^*$ to get
$\|D_iD_j\psi\|^2+\langle D_i\psi,[D_i,D_j^*]D_j\psi\rangle$.
The error is bounded in total by $\tfrac12\sum_i\|D_i\psi\|^2$
using $2rs\le r^2+s^2$. Hence $P^2\ge P/2$ and
\[
 \|\xi_\eta\|^2\le 2\sum_i\|D_i\psi_\eta\|^2 .
\]
Summing gives the first part of \eqref{eq:projection}, since
$D_i\psi_\eta=\Omega[n_i,X^*]|\eta\rangle$.

Set $U_e=\Omega S_e\Omega^{-1}$, $C_e=U_e^*U_e$,
$c_e=\pi_{\eta^e}/\pi_\eta$. Both $U_e$ and its inverse are uniformly
bounded, so $c_e$ is bounded above and away from zero. We have
$U_e e_\eta=e_{\eta^e}$ and
$\psi_{\eta^e}=U_e\psi_\eta+\Omega[X^*,S_e]|\eta\rangle$.
Pairing with $e_{\eta^e}$ and dividing by $\sqrt{\pi_{\eta^e}}$ gives
\[
 \sqrt{\pi_{\eta^e}}\,|f_{\eta^e}-f_\eta|
 \le \|\Omega[X^*,S_e]|\eta\rangle\|
   +c_e^{-1/2}|\langle (C_e-c_e)e_\eta/\sqrt{\pi_\eta},\xi_\eta\rangle|.
\]
For arbitrary scalars $z_e$ the sum $\sum_e z_e(C_e-c_e)e_\eta/\sqrt{\pi_\eta}$
is orthogonal to $e_\eta$. Its norm squared is at most
$2\sum_i(\sum_e |z_e|\|[D_i,C_e]\|)^2\le C\sum_e|z_e|^2$ by the gap of $P$.
Indeed \eqref{eq:imaginary} bounds the commutator matrix by an exponential of the negative
site-edge distance, with bounded row and column sums. The last operator
bound follows by weighted Cauchy--Schwarz and summing. By duality the sum of
squares of the displayed pairings is at most $C\|\xi_\eta\|^2$. Sum over
$\eta$ to finish \eqref{eq:projection}.

\section{Weak interactions of the measured Gibbs weights}\label{sec:5}

We supply the expansion and quantitative bounds needed below. In particular
we do not postulate uniform exponential clustering of the canonical law.

On the full configuration space write
\begin{equation}\label{eq:clusters}
 W(\eta)=\langle\eta|e^{-\beta H}|\eta\rangle,\qquad
 \log W(\eta)=\sum_S\phi_S(\eta_S),\qquad
 \sup_i\sum_{S\ni i} b^{|S|}\|\phi_S\|_\infty\le 0.1.
\end{equation}
The sets $S$ are connected, with at least two sites. The weights before
conditioning are translation invariant on the torus in the sense of
covariance of all terms. On an induced subgraph the coefficients of terms
lying inside it are unchanged.

To prove \eqref{eq:clusters}, expand the exponential in ordered edge words. Group the
distinct used bonds into connected components. Operators on disjoint
components commute and product functionals factor. The multinomial
interleaving cancels the factorials between components. Each connected
nonempty bond set $P$ is a polymer, with sites $s(P)$, activity $z_P$ equal
to the sum over words using precisely its bonds and
\[
 |z_P|\le(e^{\beta J}-1)^{|P|}.
\]
Indeed summing first over positive multiplicities gives the product of
exponential series without constant terms. $W$ is the sum over families
of site-disjoint polymers of the product of their activities, with the empty
product included. The same expansion holds for any product functional
normalized on identities and of norm at most 2 per site if the activity
bound is multiplied by $2^{|s(P)|}$.

Here are details of the logarithm estimate. For labeled lists of $n$ polymers
put an incompatibility edge between labels whose site sets intersect, including
repetitions. Expanding the product of $1-1_{\rm incompatible}$ over label
pairs and separating connected components of the resulting graph gives, in
the logarithm, just connected spanning subgraphs with signs $(-1)^{\#edges}$
and factor $1/n!$. This follows by regrouping the formal exponential by
partitions of the label set. The absolute signed sum is bounded by the number
of spanning trees. Order the edges and assign each connected subgraph its
greedy increasing spanning tree. Given a tree, optional edges are exactly
those later than all edges on their tree path, since only these are skipped
by the greedy algorithm. Summing signs over this interval gives zero or a
single sign.

Write $w_P=(cb)^{|s(P)|}(e^{\beta J}-1)^{|P|}$ where $c$ bounds the
one-site functional norm. We use $c=1.04$ in one dimension and $c=2$
otherwise. These bounds cover the occupation states and all complex
fields used in Section~\ref{sec:8} since $1/\cos(1/4)<1.04$. For $d\ge2$ there
are at most $q^{2m}$ connected $m$-bond sets through a fixed site, by
traversing the doubled graph from it and recording the walk (a closed
tour exists by splicing closed walks until the even-degree graph is
exhausted). Since $|s(P)|\le 2m$,
\[
 \sup_i\sum_{P\ni i} w_P e^{|s(P)|}
 \le\sum_{m\ge1}\big[q^2(2be)^2\,2\beta J\big]^m <0.1 .
\]
Here $P\ni i$ means $i\in s(P)$. In one dimension there are at most
$m+1$ such sets, each with at most $m+1$ vertices, including the full ring.
Putting $A=5\cdot1.04 e^{1/4}<6.68$ gives
\[
 \sup_i\sum_{P\ni i}w_P e^{|s(P)|/4}
 \le \sum_{m\ge1}(m+1)A^{m+1}(e^{0.001}-1)^m <0.1 .
\]
The last series is $A((1-A(e^{0.001}-1))^{-2}-1)$.
Root a tree at a polymer containing $i$,
overcounting if necessary. The sum of rooted trees of depth at most $k$
with root $P$ and product weights is bounded by $T_k(P)$, starting at
$T_0=w_P$ and iterating $T_{k+1}(P)=w_P\exp(\sum_{P'\sim P}T_k(P'))$,
where $\sim$ is incompatibility. The exponential counts unordered children
with the factorials obtained by distributing the remaining labels.
With $\kappa=1/4$ in dimension one and 1 otherwise, inductively
$T_k(P)\le w_P e^{\kappa|s(P)|}$ by the preceding site sum since $0.1<\kappa$. This proves
absolute convergence with the factor $b^{|\cup s(P)|}$, and justifies the
formal identity by scaling all activities from zero. Grouping by the union
proves \eqref{eq:clusters}, as well as its assertions on restriction and covariance.

\subsubsection*{Conditional exchanges on a complete graph}

Let $\nu$ be $\pi$ conditioned on any fixed bits, leaving $m$ sites $R$ with
$k$ ones. Write $\eta^{ij}$ for an exchange and $\nabla_{ij}f=f(\eta^{ij})-f$.
For $0<k<m$ use rates $c_{ij}(\eta)/m$, where
$c_{ij}=\min(1,W(\eta^{ij})/W(\eta))$. The generator $M$ is reversible
by inspection and irreducible. From \eqref{eq:clusters} $1-\delta\le c_{ij}\le1$ with
$\delta=1/20$. For disjoint pairs $ab,ij$,
\[
 |c_{ij}(\eta^{ab})-c_{ij}(\eta)|\le
 \sum_{x\in\{a,b\},\,y\in\{i,j\}}H_{xy},\qquad
 H_{xy}=4\sum_{S\ni x,y}\|\phi_S\|_\infty .
\]
The minimum of 1 and the exponential is 1-Lipschitz as a function of the
log ratio. Only interactions seeing both pairs matter. The symmetric
nonnegative matrix $H_{xy}$ here (unrelated to the Hamiltonian) has row
sums $\le\delta$, since $4\cdot0.1\sup_{r\ge2}r/b^r\le0.032$. The same constants work after all pinnings.

We need a localized bound on the solution of $-M u_i=\eta_i-\nu\eta_i$.
It exists by diagonalizing the finite reversible matrix and is unique modulo
constants. There is a nonnegative matrix $B$ with bounded row and column
sums, independently of all pinnings, such that
\begin{equation}\label{eq:poisson}
 \|\nabla_{ab}u_i\|_\infty\le B_{ia}+B_{ib}.
\end{equation}
For the proof compare configurations differing by moving a particle from
$a$ to $b$. Couple jumps on common sites by the smaller rate, leaving
unmatched excesses. For each common site $j$ with a hole, couple the moves
from $a$ and $b$ into $j$ at their common rate. For a common particle
couple its moves into the two discrepant holes. Each such matched jump
coalesces the configurations. For $ab$ let either chain move alone,
also coalescing. Total coalescence rate is at least $1-\delta$, and matched
jumps away from $ab$ leave the same discrepant pair. At a maximizing oriented
pair for $D_{ab}=\|\nabla_{ab}u_i\|_\infty$ these latter jumps cannot increase
the difference. The Poisson equation therefore gives
\begin{equation}\label{eq:coupling}
 (1-\delta)D_{ab}\le 1_{i\in\{a,b\}}
 +\frac{\delta}{m}\sum_{j\ne a,b}(D_{aj}+D_{bj})
 +\frac1m\sum_{\substack{j<l\\j,l\notin\{a,b\}}}
   (H_{aj}+H_{bj}+H_{al}+H_{bl})D_{jl}.
\end{equation}
The last sum uses both indices outside the pair. The excess rates on the
incident moves differ by at most $\delta/m$. One can equivalently derive
\eqref{eq:coupling} by applying the coupled generator to the signed difference of $u_i$
at that pair. Its right-hand linear part divided by $1-\delta$ has
supremum norm at most $4\delta/(1-\delta)$. On arrays $D_{ab}\le v_a+v_b$,
$v\ge0$, the two error sums are bounded by $(Tv)_a+(Tv)_b$ with
$T=\delta I+H+2\delta\,\mathbf1\mathbf1^t/m$. This follows by summing first
over the other index at each $j$. Iteration now gives \eqref{eq:poisson} with the rows of
$B=((1-\delta)I-T)^{-1}$, by its nonnegative geometric series.

For real $f$, $F=f^2$ and $U=\nu F$, reversibility and \eqref{eq:poisson} imply
\begin{equation}\label{eq:covariance}
 |\operatorname{Cov}_\nu(F,\eta_i)|^2
 \le C U \frac1m\sum_{a<b}(B_{ia}+B_{ib})\nu|\nabla_{ab}f|^2.
\end{equation}
Indeed write the covariance as the exchange form of $F,u_i$, factor
$\nabla F$, and apply Cauchy--Schwarz with the indicated weights.
Reversibility bounds the integral of $(f+f^{ab})^2$ with the rate by
$4U/m$ per pair. The total weight divided by $m$ is bounded. The analogous
estimate for $F=f$ omits $U$ and follows directly. Furthermore
$\nu(\eta_i=1)\nu(\eta_i=0)\ge c(k/m)(1-k/m)$, by comparing the probabilities
of $\{\eta_i=1,\eta_j=0\}$ and its swap and summing over $j$ for each of the
two bits.

For a nonnegative random variable write
$\operatorname{Ent}_\nu F=\nu(F\log F)-U\log U$, with $0\log0=0$.
The entropy of the conditional mean given bit $i$ is bounded by its variance
divided by $U$ by $\log x\le x-1$, with the zero case trivial. The variance
is $\operatorname{Cov}_\nu(F,\eta_i)^2/\operatorname{Var}_\nu(\eta_i)$.
Average over a uniformly chosen next bit in $R$ and use the column sums in
\eqref{eq:covariance}. The entropy increment is at most
\begin{equation}\label{eq:increment}
 \frac{C}{k(m-k)}\sum_{a<b\in R}\nu|\nabla_{ab} f|^2 .
\end{equation}
The same bound holds for the variance increment of $f$. At $k=0,m$ the
increment is zero.

Reveal all sites in a uniformly random order, independent of the configuration.
The chain rule, here just telescoping the expectations of $U\log U$ or the
squared conditional means, sums \eqref{eq:increment}. For a fixed configuration and an unlike
pair, the probability of its inclusion among $m$ remaining sites is
$m(m-1)/(V(V-1))$. Given inclusion, $k=1+X$ with $X$ the number of successes
in a sample of $m-2$ from $V-2$ with $K-1$ successes. Then
$\mathbb E(1/k)\le(V-1)/(K(m-1))$ by replacing
$\binom{K-1}{x}/(1+x)$ by $\binom K{x+1}/K$ and summing. The complementary
bound holds for $m-k$. Use $1/(k(m-k))=(1/k+1/(m-k))/m$ and sum in $m$.
Like pairs have zero gradient. This proves, at the stated interior density,
\begin{equation}\label{eq:complete-graph}
 \operatorname{Ent}_\pi(f^2)+\operatorname{Var}_\pi f
 \le \frac{C}{V}\sum_{i<j}\pi|\nabla_{ij}f|^2.
\end{equation}
The variance estimate also holds for complex $f$ by real and imaginary parts.

\section{Comparison of arbitrary transpositions with edge swaps}\label{sec:6}

In one dimension, use an interval from $i$ to $j$ (cut the ring at a fixed
edge). Swap forward along it and then back, omitting the last swap on
the return. This implements the transposition in at most $2L$ moves.
Every prefix permutes the sites by translating a bounded number of intervals,
with singletons allowed. Indeed the forward part cyclically shifts the
traversed interval, and the return is a second cyclic shift of a subinterval.
For every prefix permutation $U$, $U^* H U-H$ is a sum of a bounded number
of signed two-site terms. Interior translated bonds cancel, regardless of the
locations of the cuts. Hence $\|\Omega U\Omega^{-1}\|$ and the inverse norm
are bounded uniformly, even for fixed arbitrary $\beta$ in one dimension.
For the norm differentiate $e^{-sU^*HU}e^{sH}$ from $s=0$ to $\beta/2$.
The logarithmic right factor is $e^{-sH}(H-U^*HU)e^{sH}$, bounded by the
interval count of Section~\ref{sec:3}. Integrating the norm inequality gives the
claim in both directions. Thus $\pi(U\eta)/\pi(\eta)$ is uniformly bounded.
Telescope $f$ along the swaps, apply Cauchy--Schwarz, change variables by
each prefix, and count at most $V^2$ pairs through an edge, each using it
at most twice.

Here is a separate proof for $d\ge2$. It avoids paying for all the
transverse interactions of a shifted row. In \eqref{eq:clusters} use the positive expansion
\[
 e^{\phi_S}=e^{\min\phi_S}\{1+(e^{\phi_S-\min\phi_S}-1)\}.
\]
Mark the sets on which the second summand is chosen. Given $\eta$, marks
are independent with probabilities $\le2\|\phi_S\|_\infty$. Call sites
in marked sets bad and all others free. Conditional on the marks and all
bad-site occupations, the law on free sites is uniform at the remaining
particle number. Uniformly in $\eta$, any prescribed $m$ sites are all
bad with probability at most $b^{-m}$. Indeed take one prescribed site,
sum over a marked set containing it and remove the covered sites. The
remaining sites must be covered by other sets, so induction with that set
excluded costs at most
$b^{-m}\sup_i\sum_{S\ni i}2\|\phi_S\|_\infty b^{|S|}\le b^{-m}$.
This proof also applies if some sets have been forbidden.

For each ordered pair choose the deterministic coordinate-by-coordinate
route, using shortest horizontal segments with a fixed tie rule. In each
nonempty segment use the next coordinate cyclically as the vertical direction.
In the strip of columns $0,\ldots,m$ along that segment and vertical offsets
$0,\ldots,L-1$ from the base line, we seek integers $h_j\ge0$ with
\[
 h_0=h_m=0,\quad |h_{j+1}-h_j|\le1,\quad h_j\le L-2,\qquad
 (j,h_j),(j,h_j+1)\ \text{both free}.
\]
These conditions give a free path of length at most $2m$ by taking the
horizontal step at the maximum of the two heights and the vertical step
where needed.

The following reachability construction proves uniform success and height
tails. Start at every $(j,0)$ and allow upward steps from $(j,r)$,
$0\le r\le L-2$, if its required pair at $r,r+1$ has a bad site. Allow
downward steps to either neighboring column at height $r-1\ge0$. Let $h_j$
be the largest reachable height there. If no height $L-1$ is reached and
both end heights are zero, these heights work by maximality and the downward
steps. In particular the route depends only on the marks. For $h_j\ge r>0$
there is a simple directed path to some $(j,s)$, $s\ge r$, with $u\ge s$
upward steps and $u-s$ downward steps. For fixed $u$ the number of such paths
over all $s$ is at most $3^{2u+1}$ by tracing the steps backwards (the length
determines $s$). The upward starts are distinct. Choose a bad witness from
each required pair in at most $2^u$ ways. Each site can witness at most two
starts. The conditional probability of the path is thus at most
$2^u b^{-u/2}$. Consequently
\[
 \Pr(h_j\ge r\mid\eta)\le 3\alpha^r/(1-\alpha),\qquad
 \alpha=18/\sqrt b.
\]
For $L\ge4$, each segment fails with probability at most
$3(2\alpha+(L+1)\alpha^{L-1})/(1-\alpha)<1/(2d)$ by the choice of $b$.
The whole connection succeeds with probability at least $1/2$ for every
$\eta$. On success erase loops and use forward and return swaps as in one
dimension. Their number is $O_d(L)$.

For a fixed edge, the sum over ordered pairs of its conditional expected
number of uses is at most $C_d VL$. To see this for a segment direction,
the base coordinates other than its longitudinal and vertical ones must
match the edge. For a fixed vertical base too, this specifies $d-1$ of the
$2d$ initial and final coordinates. At most $L^{d+1}$ pairs remain. For
a vertical offset $r$ to occur, one of at most a constant number of
neighboring columns must reach height at least $r-1$, using offsets modulo
$L$ and the forward orientation for a vertical edge. The height estimate
sums to a constant over all choices of vertical base. Each column and edge
is used boundedly often per segment, and summing over directions preserves
the bound. Loop erasure cannot increase it.

Multiply the long-exchange square by the success indicator, losing at most a
factor two in expectation. Telescope on success and use Cauchy--Schwarz.
Conditional on the marks and bad bits, all prefixes are permutations of the
free sites, so each squared edge difference has unchanged conditional mean.
After changing variables, condition back on $\eta$ to apply the congestion
estimate. Together with the one-dimensional argument this gives
\begin{equation}\label{eq:routes}
 \frac1V\sum_{i<j}\pi|\nabla_{ij}f|^2
 \le C L^2\sum_{e}\pi|\nabla_e f|^2.
\end{equation}
The success probability and the congestion estimate were both conditional
on \emph{every} configuration. Merely typical connectivity would not justify
\eqref{eq:routes} for arbitrary test functions.

\section{Diffusive gap and relaxation of arbitrary states}\label{sec:7}

Combining \eqref{eq:dissipation}, \eqref{eq:projection}, \eqref{eq:complete-graph} and \eqref{eq:routes} gives
\begin{equation}\label{eq:seed-bounds}
 \|X-\operatorname{Tr}(\sigma X)I\|_r^2\le C L^2\mathcal J(X),\qquad
 \operatorname{Ent}_\pi(|f|^2)\le C L^2\mathcal J(X),
\end{equation}
using $|\nabla |f||\le|\nabla f|$. Applying the first inequality to a gap
eigenvector proves the lower bound in \eqref{eq:preliminary-bounds}. This use of \eqref{eq:dissipation} on an eigenvector
avoids comparing two noncommuting quadratic forms by a volume-dependent
condition number.

For a trace-one state $\rho_t$ the right likelihood $X_t=\rho_t\sigma^{-1}$
need not be Hermitian. Its squared norm is
$Y=\|X_t\|_r^2=\operatorname{Tr}(\rho_t^2\sigma^{-1})$. Then
$(X_t,A)_r=\operatorname{Tr}\rho_t A$, so $X_t$ evolves by the adjoint of
$G$ in this space. The real part in \eqref{eq:dissipation} is unchanged by this adjoint.
Consequently
\begin{equation}\label{eq:state-moment}
 Y'=-\mathcal J(X_t),\qquad
 \|\rho_t-\sigma\|_1\le\sqrt{Y-1},\qquad
 D(\rho_t\|\sigma)\le\log Y.
\end{equation}
For the trace bound use Hilbert--Schmidt Cauchy--Schwarz on
$(X_t-I)\Omega\,\Omega$ against a unitary. For relative entropy
$D(\rho\|\sigma)=\operatorname{Tr}\rho(\log\rho-\log\sigma)$, use the
probabilities $r_i|\langle i|j\rangle|^2$ in the eigenbases of $\rho,\sigma$
with eigenvalues $r_i,s_j$ respectively. Jensen applied to $\log(r_i/s_j)$
gives the claim, omitting zero weights. This controls relative entropy via
a stronger moment, without assuming a quantum entropy factorization.

Crucially the projection in \eqref{eq:projection} is now $f_\eta=(\rho_t)_{\eta\eta}/\pi_\eta$,
nonnegative and of mean one. Write $U=\pi f^2$. Jensen with probability
$\pi f^2/U$ applied to $\log(1/f)$ gives
$\operatorname{Ent}_\pi f^2\ge U\log U$. Assume $Y\ge4$. If $U\ge Y/2$ this is
at least $Y\log Y/4$; if $U<Y/2$ then $\|X_t-f\|_r^2=Y-U>Y/2$.
In either case \eqref{eq:projection}, the seed comparison and
\eqref{eq:seed-bounds} give
\begin{equation}\label{eq:initial-decay}
 -(\log Y)'\ge c\min\{1,L^{-2}\log Y\}.
\end{equation}
Initially $\log Y\le\log\|\sigma^{-1}\|\le V\log2+2\beta\|H\|=O(V)$.
Integrating \eqref{eq:initial-decay} costs $O(V+L^2\log(2V))$ to reach $Y\le4$. Then \eqref{eq:seed-bounds}
gives $-(Y-1)'\ge cL^{-2}(Y-1)$. This proves \eqref{eq:preliminary-bounds} by \eqref{eq:state-moment}.

One further consequence describes coherence for slow observables. A
right-normalized gap eigenvector $X$ obeys $\|X-f\|_r=O(1/L)$ and
$\sum_e\pi|\nabla_e f|^2=O(L^{-2})$. For states the comparison in \eqref{eq:state-moment} is
to the full Gibbs matrix. In particular the argument does not predict
that the equilibrium off-diagonal entries disappear.

\section{Static limits and canonical conditioning}\label{sec:8}

Here we prove the equilibrium input for \eqref{eq:gap-upper}. Write $a$ for a real
dimensionless chemical potential, and
\[
 Z_\Lambda(\mathbf a)=\sum_\eta W(\eta)e^{\sum_x a_x\eta_x},\qquad
 P_\Lambda(a)=V^{-1}\log Z_\Lambda(a\mathbf1).
\]
The uniform-field law on all occupations will be denoted by $\nu_a$.
Its conditioning on $Q=K$ is $\pi$. Factoring $\prod_x(1+e^{a_x})$ out of
$Z_\Lambda$ leaves the product functional of Section~\ref{sec:5}, with one-site
weights $(1,e^{a_x})/(1+e^{a_x})$. Its norm is at most 1.04 for
$|\operatorname{Im}a_x|\le 1/2$, since the absolute denominator is at least
$(1+|e^{a_x}|)\cos(1/4)$. Thus the logarithm has an absolutely convergent
connected expansion as in \eqref{eq:clusters} in addition to the single-site terms.
For any fixed number of derivatives at real fields this also holds with
$b$ replaced by $\sqrt b$. Indeed apply Cauchy's formula on disks of radius
$1/4$ to each term, and absorb any fixed power of $|S|$ in the slack.
Equivalently for a direction of sup norm $M$ use a disk of radius $1/(4M)$.
All estimates are uniform for real $a$ in compact sets.

Allocate each term equally to its sites. A site at distance $R$ from the
boundary agrees with the infinite lattice for all clusters of size $<R$,
with the evident injectivity-radius restriction on tori. The summed tails
and their fixed derivatives are $O(e^{-cR})$. Thus $P_\Lambda$ and its
fixed derivatives converge on compact real intervals to a common bulk
pressure $P$ and its derivatives for the path and ring in one dimension,
and to the corresponding lattice pressure in higher dimension. The error
is $O(L^{-1})$ on the path and $O(e^{-cL})$ on a torus. In particular
$\operatorname{Cov}_{\nu_a}(n_x,n_y)$ decays exponentially in distance
by differentiating in the two fields. Its sum over $y$ is $P''(a)$ up
to the same local boundary error. These statements are grand canonical.

Conditional on the marks of Section~\ref{sec:6} and the bad bits, the
free bits are independent Bernoulli. Their parameter $p(a)=e^a/(1+e^a)$
need not equal the interacting mean $P'(a)$. The covering bound gives
\[
 \nu_a(\#\mathrm{bad}\ge V/2)\le 2^V b^{-V/2},\qquad
 P_\Lambda''(a)=V^{-1}\operatorname{Var}_{\nu_a}Q
 \ge (1-b^{-1})p(a)(1-p(a)).
\]
The conditional odds for a single bit lie between $e^{a-2\cdot0.1}$
and $e^{a+2\cdot0.1}$ by \eqref{eq:clusters}. Consequently there are unique
$a_L,a_*$ with $P_\Lambda'(a_L)=K/V$, $P'(a_*)=p_0$, for nontrivial sectors.
They stay in a compact interval for large $L$, $a_L\to a_*$ and
$\chi=P''(a_*)>0$. We will use the quantitative consequence
$\chi\ge\min(p_0,1-p_0)/4$. Indeed, the bounds on the odds give
$p(a_*)\ge e^{-0.2}p_0$ and $1-p(a_*)\ge e^{-0.2}(1-p_0)$.
Since $b\ge5$, the variance bound gives
$\chi\ge(4/5)e^{-0.4}p_0(1-p_0)$, which suffices.
For constant real $a$ in such an interval the marks also
yield
\begin{equation}\label{eq:characteristic}
 |\nu_a e^{i\theta Q}|\le C e^{-cV\theta^2},\quad |\theta|\le\pi,
\end{equation}
since the square of the free-bit characteristic modulus is
$1-4p(a)(1-p(a))\sin^2(\theta/2)$. The same bound with a fixed prefactor
holds for real fields $a_x=a+O(V^{-1/2})$. The proof applies on every
induced subgraph with its own number of vertices.

For a bounded smooth real macroscopic test $h$ sampled at cell centers,
take the torus test periodic and write $\bar h=\int h$, on unit volume.
Let $F_h=V^{-1/2}\sum_x h_x(n_x-\nu_{a_L}n_x)$. In the grand canonical
law the pair $(F_h,(Q-K)/\sqrt V)$ has limiting covariance
\[
 \chi\begin{pmatrix}\int h^2&\bar h\\ \bar h&1\end{pmatrix}.
\]
This follows from the summable covariance bound by replacing $h_y$ by
$h_x$ at cost $O(1/L)$ and averaging the local errors. The expansion of
its log moment generating function at bounded complex arguments is the
corresponding quadratic form divided by two, up to $o(1)$, because the
order-three remainder is $O(V^{-1/2})$ by the directional bound above.

To condition, integrate $e^{tF_h+i\theta(Q-K)}$ in $\theta$ over
$[-\pi,\pi]$, for real fixed $t$, and divide by the integral at $t=0$.
After $u=\theta\sqrt V$ the integrands are bounded by $C_t e^{-cu^2}$
by \eqref{eq:characteristic} for the tilted fields and the bounded real exponential moment.
The denominator before the change of variables, divided by $2\pi$, is
$\nu_{a_L}(Q=K)\sim(2\pi V\chi)^{-1/2}$. Gaussian integration gives
\begin{equation}\label{eq:canonical}
 \pi e^{t F_h}\ \longrightarrow\
 \exp\{\tfrac12\chi t^2(\int h^2-\bar h^2)\}.
\end{equation}
This also gives convergence in law and of moments. Indeed the bounds at
$\pm t$ give tightness and uniform integrability of smaller exponentials.
Every subsequential limit has the indicated moment generating function,
which determines the characteristic function by its absolutely convergent
series and hence determines the law by Gaussian smoothing and Fourier
inversion. The argument applies to all real linear combinations of finitely
many tests. In particular the constant mode is removed. For nonconstant
$h$, \eqref{eq:variance} gives the same limiting KMS variance. Exact uniform canonical
exponential clustering at all distances is neither used nor implied.

\subsubsection*{Local quantum insertions}

We detail the conditioning argument for neutral operators, since \eqref{eq:canonical}
alone says nothing about quantum local currents. For fixed finite support
$D$ and $\|O\|\le1$, consider
$\operatorname{Tr}(e^{(a+i\theta)Q}e^{-\beta H}O)$. In the ordered edge
expansion collect into one marked part the operator $O$ and \emph{all}
components meeting $D$. Let $S$ be $D$ together with their vertices. The
other components sum exactly to $Z_{\Lambda\setminus S}(a+i\theta)$.
If the marked part uses $m$ distinct bonds its absolute contribution before
this last factor is bounded by
$(1+e^a)^{|S|}(e^{\beta J}-1)^m$, by tracing on $S$ and summing multiplicities.
The number of such sets for fixed $D$ is at most
$\binom{m+|D|-1}{|D|-1} q^{2m}$ for nonempty $D$. Assign each component
to the first site of $D$ it touches and use the walk count in Section~\ref{sec:5},
allowing empty assignments. Also $|S|\le |D|+m$. For real fields
\[
 \frac{(1+e^a)^{|S|} Z_{\Lambda\setminus S}(a)}
      {Z_\Lambda(a)}\le e^{0.1|S|}
\]
by cancellation of clusters avoiding $S$. For small complex perturbations
the corresponding normalized product ratio using $1+e^{a+i\theta}$ has
the same bound in modulus, by absolute convergence. These bounds make
the sum absolutely convergent with an exponential tail in $m$ under \eqref{eq:preliminary}.

At $\theta=u/\sqrt V$ for bounded $u$ the insertion divided by
$Z_\Lambda(a_L+i\theta)$ therefore has a bulk limit $\omega(O)$, independent
of $u$. Indeed for a fixed marked set, the ratio of partition functions
after factoring the product weights involves only clusters meeting $S$,
with summable tails. This proves convergence for translates receding from
the boundary. For the entire Fourier integral divide instead by the real
partition function. Terms with $|S|\le V/2$ have an additional factor
$Ce^{-cV\theta^2}$ by \eqref{eq:characteristic} on the complement. The remaining terms have
exponentially small total by the tail in $m$. Fourier conditioning as for
\eqref{eq:canonical} proves
\begin{equation}\label{eq:local-limit}
 \operatorname{Tr}\sigma O\longrightarrow \omega(O).
\end{equation}
This defines the bulk equilibrium on local observables and the limit extends
by norm approximation to uniformly localized observables. For KMS pairings
of fixed local $X,Y$ use
$(X,Y)_s=\operatorname{Tr}\sigma(\Omega^{-1}X^*\Omega)Y$
and approximate the conjugation by \eqref{eq:imaginary}. This also works with $Y$ a localized
generator image using Section~\ref{sec:3}. Here and below boundary convergence means
along every sequence of sites at diverging boundary distance.

\renewcommand{\thesubsection}{\thesection\Alph{subsection}}
\section{A bulk current problem and its spectral implication}\label{sec:9}

The bulk current gives a trial energy; compactness and the slope of an
exchange field give the reverse inequality in
Sections~\ref{sec:9A}--\ref{sec:9D}. For mixing, Section~\ref{sec:9E}
treats arbitrary initial states, while Sections~\ref{sec:9F}--\ref{sec:9I}
construct a slow initial tilt in the smaller temperature range.
Sections~\ref{sec:9J}--\ref{sec:9M} return to the low spectrum, conditional
profile criteria and the transfer to reflecting cubes.

We formulate the current problem without inverting an operator at a
possible continuous spectral threshold. We work on the real vector space
of local Hermitian charge-preserving operators. Let $\theta_x$ denote spatial
translation. Label one seed of each type per unit cell by $a$ at the origin,
using the positive directions for swaps. For a fixed seed use the positive
bilinear form
\[
 [X,Y]_a=\lim \mathcal E_{a}(X,Y)
\]
on local operators translated into the bulk. The limit exists by \eqref{eq:local-limit} and
locality. It is real by Hermiticity. The orthogonal sum over seed types of
the completed quotients by the respective null spaces is a Hilbert
space $\mathcal D$. Write $[X]_a$ for the class in a component. This is a
Dirichlet space built from the KMS equilibrium representation. Define
\begin{equation}\label{eq:dipole}
 v(l)_a=\sum_x (l\cdot x)[n_x]_a,\qquad
 (\partial f)_a=\sum_x[\theta_x f]_a,\qquad l\in\mathbb R^d.
\end{equation}
The sums converge absolutely since
$\|[X]_a\|^2\le\|X\|\|G_a X\|$ in finite volume and the distant action
decays exponentially. Also $\sum_x[n_x]_a=0$ by charge conservation and
the same tail bound. Thus the origin used for a dipole is immaterial.

For clarity these dipoles have a continuity-equation interpretation. In
finite volume $G_a n_x$ sums to zero in $x$ for each seed, and the sum of
norms with any polynomial distance weight is bounded. Route $G_a n_x$
from the seed anchor to $x$ along a shortest lattice path with fixed
tie breaking. Add the routed signed amounts to oriented bonds, with the
opposite sign for reverse traversal. The incoming minus outgoing sum at
each site is $G n_x$. On the infinite lattice the series for each bond
converges in norm by the same exponential tails. The total directed moment
per anchor is $\sum_x (l\cdot x)G_a n_x$, now using displacements from that
anchor. Thus
\begin{equation}\label{eq:current}
 j_l(f)=\langle v(l),\partial f\rangle_{\mathcal D}
 =-\sum_{a,x,y}(l\cdot x)(G_a n_x,\theta_y f)_{s,\infty}
\end{equation}
is the negative equilibrium current pairing. Here the pairing is the bulk
limit defined above, the equality uses KMS symmetry, and absolute summability
follows by Cauchy--Schwarz in each component. Changing the routing does not
change the moment on the infinite lattice.

Let $\mathcal R=\overline{\{\partial f\}}$. Orthogonal projection gives
the exact primal and dual formulas
\begin{equation}\label{eq:variational}
 \begin{aligned}
 \chi\,l^t\mathsf D_{\rm var}l
 &=\inf_{f\ {\rm local}}\|v(l)+\partial f\|^2\\
 &=\sup_{w\in\mathcal R^\perp}\big(2\langle v(l),w\rangle-\|w\|^2\big)\\
 &=\|v(l)\|^2-\sup_{f\ {\rm local}}\big(2j_l(f)-\|\partial f\|^2\big).
 \end{aligned}
\end{equation}
Indeed the residual is the projection onto $\mathcal R^\perp$, and each
supremum follows by completing squares. Reflection and permutation of axes
preserve the total form, reanchoring reversed bonds if needed. This gives
$\mathsf D_{\rm var}=D_{\rm var} I_d$.

\subsubsection*{The infinite-volume current integral}

We next identify \eqref{eq:variational} with a time integral of the actual bulk dynamics.
For local neutral Hermitian $f,h$ use the static form
\[
 (f,h)_0=\sum_y\{(f,\theta_y h)_{s,\infty}-\omega(f)\omega(h)\}.
\]
We first justify convergence and the extensions of this expression.
Two separated bounded insertions in the ordinary grand canonical product
expansion have exponentially decaying connected correlation, also for
uniform complex fields with $|\operatorname{Im}a|\le1/4$.
Here are estimates including the dependence on support size.

Take $\|f\|,\|h\|\le1$ on supports of sizes $m,n\ge1$ at distance $R$.
Compute the coefficient of $zw$ in the logarithm with
$(I+zf)(I+wh)$ inserted on the right of the exponential. It is the
connected correlation. Group each selected insertion as an extra hyperedge
on its support, used once, into the connected components of the bond sets.
Within each component the insertions come last in the prescribed order.
Disjoint components factor as before. In the tree proof in Section~\ref{sec:5}
use $2^{|s(P)|}$ in place of $b^{|s(P)|}$ for spatial decay. In addition to
the ordinary polymers, those containing a prescribed nonempty subset of
the two insertions have total absolute activity, including this weight and
$e^{|s(P)|}$, bounded by
\[
 \left(\prod_{\rm selected}|z_i|\right)(4e)^r
 \sum_{k\ge0}\binom{r+k-1}k(4e q^2\,2\beta J)^k
 \le \left(\prod_{\rm selected}|z_i|\right) (5e)^r ,
\]
where $r$ is the sum of selected support sizes and $k$ counts ordinary
bonds. Indeed every component of the ordinary bonds must touch an insertion
and the marked-set count of Section~\ref{sec:8} applies. The $4$ allows both the
spatial weight and the product-functional norm. For ordinary polymers without insertions the site sum with this spatial
weight and tree exponent 1 is at most
$\sum_{k\ge1}(q^2(4e)^2\,2\beta J)^k$ in $d\ge2$. In $d=1$ use
$\sum_{k\ge1}(k+1)(4e)^{k+1}(e^{0.001}-1)^k<0.25$.
On disks of radii
$10^{-3}100^{-m},10^{-3}100^{-n}$ the site sum is therefore less than
$1/2$, enough for the rooted tree induction. Every contributing cluster
contains both insertions and connects them, so the sum of the sizes of
its polymers is at least $R$. Dropping the spatial weight and estimating
the coefficient on the two circles bounds the connected correlation by
$C100^{m+n}2^{-R}$. The same proof gives a uniform one-insertion bound
and works at finite-volume boundaries.

For real fields the KMS pairing uses $\Omega^{-1}f\Omega$ in the first
slot. For a neutral $f$ the chemical potential cancels from this conjugation.
In \eqref{eq:imaginary} each order-$k$ individual commutator has support size at most $m+k$
within distance $k$ of the initial support, and the sum of their norms with
coefficients is at most $\binom{m+k-1}{k}(q\beta J)^k$. For $k\le R/2$ use the
ordinary covariance estimate with distance at least $R/2$ and sum by \eqref{eq:imaginary}
with $100q\beta J$ in place of $q\beta J$. For larger $k$ use twice the
norm and the bound \eqref{eq:imaginary} with $2q\beta J$, gaining $2^{-R/2}$. Thus the
KMS covariance at real fields is bounded by
\[
 \|f\|\|h\|\min(2,C^{m+n}e^{-cR}).
\]
The first bound is KMS Cauchy--Schwarz. For supports in balls of radii
$r,s$, summation in the relative translation costs only a polynomial in
$1+r+s$, by using 2 until distance $C'(1+r+s)^d$ and the exponential
thereafter. These estimates prove absolute convergence and, by taking
large cubes of translates and dividing by volume, positivity of $(\ ,\ )_0$.
They extend the form continuously to sums of ball-supported terms with
exponentially decreasing norms. The same extension holds for $\partial$,
since the near seeds cost a polynomial and far seeds have exponential
decay. The bulk two-point terms here use the local grand canonical limit in \eqref{eq:local-limit}.
We take that limit before summing translations.

Write $G_\infty=\sum_{a,z}G_{a,z}$, the local limits of the generators
translated to $z$. The limit for each seed exists by Section~\ref{sec:3}. On an
operator supported on a ball of radius $r$, this sum converges in norm,
with polynomial cost in $1+r$. More precisely decompose each seed into
its innermost ball generator and successive ball differences $D_{a,z,k}$
of radius $k$ with norm at most $Ce^{-ck}$ and $D_{a,z,k}(I)=0$. Here and
below a fixed extra site in the radius for a bond is harmless. Only
intersecting balls contribute. The output is supported within radius
$r+2k+2$ for such a summand. These counts show that $G_\infty$ maps
exponentially localized operators into the same class, with possibly a
smaller exponent. On this class absolute summation and reindexing give
\begin{equation}\label{eq:bulk-generator}
 (f,-G_\infty h)_0=\langle\partial f,\partial h\rangle_{\mathcal D},
 \qquad j_l(f)=(J_l,f)_0,\qquad
 J_l=-\sum_{a,x}(l\cdot x)G_a n_x.
\end{equation}
For the first identity expand $G_\infty$, use stationarity seed by seed,
translate the seed to the origin, and sum over the two displacements.
Absolute convergence also follows directly by Cauchy--Schwarz in each seed
form and \eqref{eq:dipole}. For the second, $J_l$ has zero mean and exponential tails
by the ball difference estimates, and \eqref{eq:current} applies.

We give the finite-time construction of $T_t=e^{tG_\infty}$ used here.
First retain only seeds with anchors in a finite box and truncate their
Hamiltonian balls at a common radius. These generators have unital completely
positive contraction semigroups, also after removing any subset of seeds.
Contractivity on all matrices follows by applying complete positivity to
the positive two-by-two block matrix with diagonal $\|X\| I$ and off-diagonal
$X,X^*$. For a site $i$ set
$p_i(X)=\sup_{U_i}\|[U_i,X]\|$, with the supremum over one-site unitaries.
Replacing $X$ by its normalized partial trace tensored with identity on
a set $S$ costs at most $\sum_{i\in S}p_i(X)$, by averaging over the four
Paulis one site at a time. For each truncated evolution $X_t$,
variation of constants for $[U_i,X_t]$ with the full truncated generator
on this commutator gives
\[
 p_i(X_t)\le p_i(X_0)+\int_0^t\sum_j M_{ij}p_j(X_s)\,ds,\qquad
 M_{ij}=4\sum_{a,z,k:\ i,j\in B_{z,k}} Ce^{-ck}.
\]
Here $B_{z,k}$ is the supporting ball. The commutator of the operation
$[U_i,\cdot]$ with a ball difference is zero outside that ball and kills
matrices trivial on the ball. The partial trace estimate gives the displayed
bound. The row and column sums of $M_{ij}e^{c'|i-j|}$ are finite for small
$c'>0$. Iterating the inequality, or summing with weight $e^{c'|i|}$,
bounds $\sum_i e^{c'|i|}p_i(X_t)$ uniformly on bounded time intervals for
exponentially localized initial data, decreasing $c'$ as necessary.

Two truncations now form a Cauchy family on such data. In Duhamel's formula
the omitted ball differences cost at most
$\sum Ce^{-ck}\sum_{i\in B_{z,k}}p_i(X_s)$ over their indices. This
goes to zero uniformly on compact time intervals by the weighted bound,
since either $k$ is large or the ball is far away. The limit is translation
covariant, a contraction, and satisfies the semigroup law by norm convergence
on a dense local algebra and contractivity. The partial trace bound gives
ball approximations with uniform exponential tails. Truncating those tails
first shows convergence also in the static seminorm and after application
of $G_\infty$ in that seminorm, using the polynomial estimates above.
The integrated evolution equation therefore passes to the limit with
continuous integrand. In particular $dT_t f/dt=G_\infty T_t f$ in this
seminorm and in operator norm. The argument for continuity is the same
fixed-ball approximation followed by the uniform tail bound.

By \eqref{eq:bulk-generator}, differentiating $(T_u f,T_{t-u}h)_0$ gives zero. Hence $T_t$ is
symmetric for this form and is contractive in its seminorm by differentiating
the squared norm. Put $k(t)=(J_l,T_t J_l)_0=\|T_{t/2}J_l\|_0^2$. It is
nonnegative and nonincreasing. For $H_t=\int_0^t T_u J_l\,du$ we have
$-G_\infty H_t=J_l-T_tJ_l$. Consequently
\[
 2j_l(H_t)-\|\partial H_t\|^2
 =\int_0^t k(u)\,du+\int_t^{2t}k(u)\,du=\int_0^{2t}k(u)\,du .
\]
The left side is bounded by the last supremum in \eqref{eq:variational}, since $H_t$ is
approximable by local operators in both seminorms. Thus $k$ is integrable
and $\|T_tJ_l\|_0\to0$. Conversely for fixed local $f$,
$j_l(f)=\lim_t\langle\partial H_t,\partial f\rangle$ by \eqref{eq:bulk-generator}, while
$\|\partial H_t\|^2=\int_0^t k-\int_t^{2t}k$. Completing squares gives
the reverse inequality. This proves the bulk Green--Kubo identity
\begin{equation}\label{eq:green-kubo}
 \boxed{\displaystyle
 \chi\,l^t\mathsf D_{\rm var}l
  =\|v(l)\|^2-\int_0^\infty(J_l,T_tJ_l)_0\,dt .}
\end{equation}
In particular no assumed decay rate for current correlations enters this
formula.

\subsubsection*{Corrected density trials}

To prove \eqref{eq:gap-upper}, choose a smooth first mode $h$ along coordinate 1 with
$\int h=0,\int h^2=1$, and write $h'$ for that coordinate derivative.
For cell centers $y_x$ and any fixed local corrector $f$, our trial
observable in the Rayleigh quotient is the centered form of
\[
 X_L=\sum_x h(y_x)n_x+L^{-1}\sum_x h'(y_x)\theta_x f,
\]
omitting translates crossing the path boundary. The second sum including
its factor has KMS norm $o(\sqrt V)$ after centering. Here is one direct
estimate avoiding any uniform canonical covariance assertion. Its unscaled
sum centered by its \emph{grand canonical} mean has grand canonical ordinary
variance $O_f(V)$ by the two-insertion argument above, also valid for the
ordinary product without imaginary conjugation and in finite volume.
The positive square is neutral, so conditioning costs at most
$1/\nu_{a_L}(Q=K)=O(\sqrt V)$. Centering within the sector reduces variance,
and \eqref{eq:variance} bounds KMS variance by ordinary variance. This argument gives
$O_f(V^{3/2}/L^2)$ for the correction variance, sufficient when $d<4$.
For all dimensions the following improvement gives $O_f(V/L^2)$.

In the Fourier integral for the grand-canonically centered unscaled sum
$T$ use the two-insertion expansion at $a_L+i\theta$, $|\theta|\le1/4$.
The connected part of the normalized second moment is $O_f(V)$ uniformly
by the same cluster proof. The normalized mean of each centered summand
is $O_f(|\theta|)$ by analyticity on the larger strip and the one-insertion
bound. Thus the absolute integrand divided by the real partition function
is at most $C_f(V+V^2\theta^2)e^{-cV\theta^2}$ by \eqref{eq:characteristic}.
For $|\theta|>1/4$, apply the marked-part estimate in \eqref{eq:local-limit} to each pair
including overlapping supports. Only bounded support \emph{size} was used
there, so this costs $C_f V^2 e^{-cV}$. After integration and division by
the conditioning probability the second moment is $O_f(V)$ as claimed.
Consequently the variance of $X_L$ in the KMS metric divided by $V$ tends
to $\chi$ by \eqref{eq:canonical}.

For the numerator, in the seminorm of a seed anchored at $z$ subtract
$h(y_z)Q$ and multiply by $L$. For fixed displacements $r$ the coefficients
of $n_{z+r}$ become $h'(y_z)r_1+O(|r|^2/L)$, and those of the correction
become $h'(y_z)+O(|r|/L)$, with periodic displacements on the torus. All
tails in the seminorm are uniformly summable by the argument in \eqref{eq:dipole}.
Truncate at fixed distance, use \eqref{eq:local-limit} for the finitely many pairings, and
then let that distance increase. The bounded contributions of any fixed
boundary strip have vanishing average. This yields
\[
 \lim \frac{L^2}{V}\mathcal E(X_L,X_L)
 =\int |h'|^2\,\|v(e_1)+\partial f\|^2
 =\mu_1\|v(e_1)+\partial f\|^2 .
\]
The finite-dimensional minimum principle and \eqref{eq:variational} prove \eqref{eq:gap-upper}, including
strict positivity of the coefficient by the independent lower bound in
\eqref{eq:preliminary-bounds}. This minimization only uses corrected smooth density trials.

\subsection{Compactness and a trace-distance criterion}\label{sec:9A}

To isolate what is required of a dynamical fluctuation theorem, we
work on the path or torus under \eqref{eq:smallness}. For nested partitions
into $m=2^{kd}$ dyadic cubes, let $N_i$ count the particles in cell $i$
and define
\[
 Z_{L,i}=(N_i-\nu_{a_L}N_i)/\sqrt V,\quad 1\le i\le m.
\]
Their sum is zero on the slice. Their joint limiting reference law $\gamma_m$
is centered Gaussian with covariance
$\chi(m^{-1}I-m^{-2}\mathbf1\mathbf1^t)$. Let $\gamma$ be the consistent
Gaussian field on these partitions. Concretely, take independent standard
normals on the mean-zero Haar functions, using the normalized differences
on dyadic intervals, their products and constant factors in the other axes. For each step function use the finite
sum of its Haar coefficients times the normals, scaled by $\sqrt\chi$.
Step functions are dense in $L^2([0,1]^d)$ by approximation by continuous
functions and uniform continuity. The field $Z(h)$ therefore extends by
mean-square convergence and has covariance
$\chi(\int hg-\int h\int g)$ for tests $h,g$.

\begin{proposition}[Compactness and trace distance]\label{th:compactness}
Suppose $F_L$ are sector observables with
$\|F_L\|_r\le C$ and $\mathcal J(F_L)\le C/L^2$. Their diagonal projections
$f_L$ from Section~\ref{sec:4} are subsequentially strongly approximable by a single
$F\in L^2(\gamma)$ in the following sense. There are compactly supported
smooth functions $u_m$ of the first $m-1$ counts in fluctuation coordinates
such that $u_m\to F$ in $L^2(\gamma)$ and, on the subsequence,
\begin{equation}\label{eq:compactness}
 \lim_{m\to\infty}\limsup_{L\to\infty}
 \|F_L-u_m(Z_L)\|_r=0.
\end{equation}
In particular this holds for normalized gap eigenobservables, whose limits
have mean zero and norm one. For states with $F_L=\rho_L\sigma^{-1}$ the
limit is a probability density and
\begin{equation}\label{eq:trace-limit}
 \tfrac12\|\rho_L-\sigma\|_1\ \longrightarrow\
 \tfrac12\int |F-1|\,d\gamma.
\end{equation}
\end{proposition}

\begin{proof}
First the count probabilities satisfy a local central limit
estimate for each fixed partition. In the grand canonical ensemble,
multiply by $e^{i\sum_i \theta_i N_i}$. Except on an event of exponentially
small probability, at least half the sites in every cell are free by
the covering estimate of Section~\ref{sec:6} applied inside each cell. Therefore
the modulus of the characteristic function is at most
$C_m\exp(-c_m V\sum_i\theta_i^2)$ on the Fourier cube.
For $\theta_i=t_i/\sqrt V$ the centered characteristic function converges
to $\exp(-\chi\sum t_i^2/(2m))$ by the expansion of Section~\ref{sec:8}. The covariance
argument still works since jumps of the tests affect only $O_m(V/L)$ boundary sites with summable covariance tails. Fourier inversion and dominated
convergence, with the oscillatory factor of modulus one, give the
grand canonical local limit with error $o(V^{-m/2})$ uniformly in the
count vector. Divide by the conditioning probability in Section~\ref{sec:8}. On
each compact set of the first $m-1$ coordinates the canonical probabilities
are $V^{-(m-1)/2}$ times the continuous strictly positive Gaussian density
of those coordinates, plus $o(V^{-(m-1)/2})$. Indeed the product Gaussian
density on the zero-sum slice divided by the density of its sum at zero
is this conditional density, using the first $m-1$ entries and sum as
coordinates, with unit Jacobian. Weak convergence and tightness also follow,
by summing on compacts and then using total mass one.

For the next step let $\nu_z$ denote the canonical law given \emph{all} cell
counts. On each cell $B_i$ allow all transpositions at the rates of
Section~\ref{sec:5} with denominator $|B_i|$. This simultaneous conditional chain
has gap at least $1-5\delta$. To see it take an eigenfunction of the
smallest positive decay and a pair at maximum absolute one-swap difference
$D$. The coupling of \eqref{eq:coupling} in the discrepancy cell coalesces at rate at
least $1-\delta$. Each unmatched incident jump costs at most $D$ in
the difference, and their excess rate is bounded by $2\delta$. Over all
cells the disjoint-pair mismatches cost at most $2\delta D$, by summing
over the other site in its own cell and using the row sums of $H_{xy}$.
Matched moves cannot increase the difference. The generator equation
gives the bound after division by $D>0$. If the space is a singleton its
variance is zero. This proves the corresponding Poincar\'e estimate by
finite reversible diagonalization, with no density restriction in a cell.

Write $f=f_L$, $g(z)=\nu_z f$. A path interchanging two sites inside one
cell stays in it. In dimension one the prefix ratio argument of Section~\ref{sec:6} works at
fixed counts. In higher dimensions one uses the free paths there inside
the rectangular cell. For each base choose the vertical sign giving the
longer available side. Upward reach then has to be stopped at a height at
least $(\min {\rm side}-1)/2$. The extra failure probability is bounded by
$3(1+\max {\rm side})\alpha^{(\min {\rm side}-1)/2}/(1-\alpha)$ per
segment, tending to zero for fixed $m$. Congestion is unchanged up to
a factor two for the signs. There are no wraps in a cell. After conditioning
on the marks, bad bits and counts, permutations of the free sites within
a cell still preserve the law. The conditional gap and \eqref{eq:projection}
therefore give
\begin{equation}\label{eq:cell-gap}
 \pi|f-g|^2\le C\max_i (\operatorname{diam} B_i)^2\sum_e\pi|\nabla_e f|^2
 \le C(m^{-1/d}+1/L)^2.
\end{equation}
Here $C$ is independent of the number of cells.

We need genuine compactness of $g$ for fixed $m$. Transfer one particle
from cell $i<m$ to cell $m$ using a uniformly chosen pair $a\in B_i$,
$b\in B_m$, accepting with weight
$\eta_a(1-\eta_b)c_{ab}(\eta)$, and denote the adjacent count vector by $z'$.
Write $w(\eta)$ for the pair average of these weights. On compact fluctuation
sets $\nu_z w$ and the reverse average at $z'$ are bounded below by a
positive constant for large $L$ since the cell densities tend to $p_0$.
One within-cell transposition changes $w$ by at most $C_m/V$.
Indeed pairs containing a changed site have that total fraction, and for
all other pairs use the influence row sums of Section~\ref{sec:5}. The conditional
gap thus gives $\operatorname{Var}_{\nu_z}w\le C_m/V$ since the total
proposal rate is $O(V)$. The same holds for the reverse transfer.

The accepted edge measure between counts $z,z'$ has marginals proportional
to $w\nu_z$ and its reverse by detailed balance. Its total mass divided
by the probability of either count is bounded below on a compact set
and at most one. Changing each conditional mean to the accepted mean
therefore costs at most $C_m V^{-1/2}(\operatorname{Var}_{\nu_z} f)^{1/2}$
or the corresponding reverse bound by Cauchy--Schwarz. Comparing the two
accepted means by the mean squared edge difference and summing, we find
on any fixed compact set $K_0$ in fluctuation coordinates
\begin{equation}\label{eq:cell-differences}
 \sum_{z\in K_0}\pi(N=z)|g(z')-g(z)|^2
 \le C_{m,K_0}\left(\frac{\pi|f|^2}{V}
       +\frac1{V^2}\sum_{a<b}\pi|\nabla_{ab} f|^2\right)
 \le C_{m,K_0}/V .
\end{equation}
Here $z\in K_0$ refers to the centered and scaled entries of the integer
vector $z$. The last bound uses \eqref{eq:routes} and \eqref{eq:projection}. The same reasoning for
each $i$ controls all coordinate differences.

For clarity, interpolate by constants on cubes of mesh $V^{-1/2}$ in the
first $m-1$ entries. The local limit gives uniform upper and lower
comparability to Lebesgue integration on fixed compact boxes. Equation~\eqref{eq:cell-differences}
bounds the squared $L^2$ norm of each one-step difference by $C_{m,K_0}/V$.
Telescoping and using a slightly larger box bounds the norm of a translation
difference by $C_{m,K_0}(|t|+V^{-1/2})$ for small vectors $t$. Fractional
mesh shifts use the proportions of the overlapping cubes. Replacing by
averages on a fixed finer partition of the box of mesh $h$ thus costs
$O_{m,K_0}(h+V^{-1/2})$ by Jensen. Bounded vectors in each finite partition
have convergent subsequences. Taking successively larger boxes and smaller
$h$ proves local $L^2$ compactness. To control the tails, recall that \eqref{eq:seed-bounds} bounds
$\operatorname{Ent}_\pi|f|^2$ and $\pi|f|^2$ is bounded. For any event of
probability $p$ the integral of $|f|^2$ there is at most
$(\operatorname{Ent}_\pi|f|^2+\pi|f|^2\log 2)/\log(1/p)$ by Jensen on the
event and its complement. Apply this to count tails, using Jensen also
for $g$. The count law is tight. Hence for fixed $m$ the limit of $g$
is approximable in this varying $L^2$ norm by smooth compactly supported
tests, by cutting off and averaging or smoothing on bounded boxes.

A diagonal subsequence over $m$ allows us to choose tests with limiting
errors at most $1/m$ for the respective conditional means. Equations~\eqref{eq:projection}
and \eqref{eq:cell-gap} give \eqref{eq:compactness}. Joint convergence of every pair of fixed tests on a
common refinement shows that the chosen approximants are Cauchy in the
Gaussian space. This proves the assertion about norms and means. For a
state the diagonal projections are nonnegative densities, so $F\ge0$ and
$\int F=1$. In this case take real approximants.

For a fixed smooth approximant $u=u_m(Z_L)$,
$\|[u,\Omega]\|_{\rm HS}\to0$. Indeed \eqref{eq:variance} bounds its square by a constant
times the double commutator expectation. Each hopping entry contributes
the squared swap difference $O_m(1/V)$, on only $O_m(V/L)$ bonds. The operator norm bound follows by the maximum
absolute row sum of the real symmetric double commutator.
Thus $\|(u-1)\sigma\|_1$ lies between $\pi|u-1|$ and
$\pi|u-1|+\|[u,\Omega]\|_{\rm HS}$. The lower bound uses the diagonal sign
test, and for the upper one write $(u-1)\sigma=\Omega(u-1)\Omega+[u,\Omega]\Omega$
and split $u-1$ into positive and negative parts. Replacing $F_L$ by $u$
costs at most $\|F_L-u\|_r$ in trace norm after multiplication by $\sigma$.
Taking limits proves \eqref{eq:trace-limit}. \end{proof}

\begin{corollary}[A sufficient window criterion]\label{th:window}
At any observation times
$t_L$ suppose for a sequence of arbitrary initial states that

\begin{enumerate}
\item $D(\rho_{t_L-cL^2}\|\sigma)$ is bounded uniformly in $L$ for some fixed
   $c>0$ and $t_L\ge cL^2$.
\item The measured count fields at $t_L$ converge on all fixed partitions
   to one law with density $R$ relative to $\gamma$.

\end{enumerate}
Then the trace distance at $t_L$ tends to $\tfrac12\int|R-1|d\gamma$.
No uniform-in-time fluctuation limit is needed for this implication.
\end{corollary}

\begin{proof}
We first give a dimension-free approximation for noncommuting
states. Suppose $D(\rho\|\sigma)\le C$. For orthonormal eigenbases of
$\rho,\sigma$ with eigenvalues $r_i,s_j$ put $U_{ji}=\langle j|i\rangle$
and $A_{ji}=\sqrt{r_i}U_{ji}$, so $AA^*=\rho$ in the second basis.
For $M>1$ define
\[
 A'_{ji}=A_{ji}\frac{M s_j}{r_i+M s_j},\qquad \rho'=A'A'^* .
\]
Under probabilities $r_i|U_{ji}|^2$ the mean log ratio $\log(r_i/s_j)$
is $D(\rho\|\sigma)$, and its negative part has expectation at most
$1/e$ since $x\log(1/x)\le1/e$ on $[0,1]$ and the $s_j|U_{ji}|^2$ sum
to one. Discard indices of zero probability. Splitting at
$r_i/s_j=\sqrt M$ gives
\[
 \|A-A'\|_{\rm HS}^2\le M^{-1}+2(C+1/e)/\log M=:\eta_M^2 .
\]
Moreover $\|\sigma^{-1/2}A'\|\le\sqrt M/2$. Indeed its entries in nonzero
columns are
\[
 \frac{\sqrt M}{2}\,
 U_{ji}\operatorname{sech}\left(\tfrac12(\log r_i-\log(Ms_j))\right).
\]
The scalar multiplier is an average of row and column phases against a
probability density, by the hyperbolic secant transform proved in Section~\ref{sec:10},
step 3, with the argument rescaled. Thus its action on $U$ is an average
of unitaries, followed if necessary by deleting zero columns. In particular
$\rho'\le M\sigma/4$. Since $\|A'\|_{\rm HS}\le1$,
$\|\rho-\rho'\|_1\le2\eta_M$ by expanding the difference of the two products
and using Cauchy--Schwarz. For $\eta_M<1/4$ the normalized state
$\widetilde\rho=\rho'/\operatorname{Tr}\rho'$ satisfies
\begin{equation}\label{eq:entropy-truncation}
 \|\rho-\widetilde\rho\|_1\le4\eta_M,\qquad
 \widetilde\rho\le M\sigma,\qquad
 \operatorname{Tr}(\widetilde\rho^2\sigma^{-1})\le M .
\end{equation}
The last inequality follows from
$\|\sigma^{-1/2}\widetilde\rho^{1/2}\|^2\le M$.

Apply \eqref{eq:entropy-truncation} at time $t_L-cL^2$, then evolve the approximating state by
the same channel. Its trace norm error stays at most $4\eta_M$ by
contractivity. For this evolution the sandwiched matrix
$D_t=\sigma^{-1/4}\widetilde\rho_t\sigma^{-1/4}$ evolves by the
self-adjoint nonpositive discriminant of Section~\ref{sec:2}, by taking the
Hilbert--Schmidt adjoint of the observable similarity. Its squared
Hilbert--Schmidt norm is at most $\widetilde Y(t)$ by the arithmetic-geometric
mean applied entrywise in the energy basis. At every $t\ge t_L$, the
spectral bound $\sup_{r\ge0}r e^{-cL^2 r}=1/(ecL^2)$ gives
$\|D'_t\|_{\rm HS}\le C_M/L^2$. It follows that
$\|\widetilde\rho'_t\|_1\le C_M/L^2$ by trace duality, since
$\|\sigma^{1/4}U\sigma^{1/4}\|_{\rm HS}\le1$ for unitary $U$ by
Cauchy--Schwarz. For each fixed $\delta>0$, \eqref{eq:state-moment} gives a time in
$[t_L,t_L+\delta L^2]$ with $\mathcal J\le M/(\delta L^2)$ for the
approximating evolution. The state there differs from the original state
at $t_L$ by at most $4\eta_M+C_M\delta$ in trace norm.

Every subsequence has a further subsequence to which Proposition~\ref{th:compactness} applies
at these selected times. Its limiting density $F_{M,\delta}$ satisfies
$\int|F_{M,\delta}-R|d\gamma\le 4\eta_M+C_M\delta$.
Indeed the inequality holds when tested against any bounded continuous
finite-partition test of sup norm one by measurement contraction and weak
convergence. Such tests suffice for the full norm, by approximating a
bounded sign function in the finite measure $(|F_{M,\delta}|+|R|)d\gamma$.
Finite-cylinder sets generate the sigma field and the sets approximable
in measure by their algebra are closed under complements and countable
unions by finite-measure truncation. In a fixed finite dimension continuity
approximations follow by approximating rectangles with null boundaries.
Now \eqref{eq:trace-limit} bounds the error in the claimed distance by $4\eta_M+C_M\delta$
along the further subsequence. Let $\delta$ go to zero at fixed $M$ and
then take $M$ to infinity. \end{proof}

For the profile application let $\mathbf h$ be the vector of first real
orthonormal Laplace modes. Then $W=Z(\mathbf h)/\sqrt\chi$ is a standard
Gaussian vector. A deterministic shift $a e^{-s}$ has
\[
 R=R_s=\exp\{e^{-s}a\cdot W-\tfrac12 e^{-2s}|a|^2\},\qquad
 \tfrac12\int|R_s-1|d\gamma
 =2\Phi(|a|e^{-s}/2)-1
 =\operatorname{erf}(|a|e^{-s}/(2\sqrt2)).
\]
Here $\Phi$ is the standard normal distribution function. Integrate on
the half-space $R_s>1$ along the shift direction. Mixtures of shifts with
$|a|\le A$ have continuous limiting distances by dominated convergence
and distance at most the expression with $A$, by convexity. Thus the
worst-case formula would follow if every initial sequence admitted a
subsequence satisfying the criterion with such a mixture, and a sequence
attained a deterministic shift of length $A$. Section~\ref{sec:9L} gives a second sufficient criterion, in terms of an entropy bound and first moments.

\subsection{Stationary exchange differences in the measured ensemble}\label{sec:9B}

We give the replacement argument in detail. Orthogonal polynomials of
independent bits would give the wrong inner product here. Let $\mu$ be
the infinite-volume measured law at $a_*$. The expansion \eqref{eq:clusters} gives its
finite-set conditional probabilities by retaining terms meeting the set.
Indeed finite-volume conditional ratios converge uniformly as the boundary
recedes. There is exponential mixing of fixed local functions by Section~\ref{sec:9}.
For the joint process of bits and marks this also implies mixing under a
shift in any coordinate direction. Approximate marks by retaining only sets
of bounded diameter and use additional independent uniform variables for
the marking decisions. These approximations converge for any finite list
of sites by \eqref{eq:clusters}. Conditional on marks and bad bits the free bits are
independent with the free-bit parameter $p_f=p(a_*)$, by the positive expansion, first
on finite sets. In particular $p_f$ need not be $p_0$.

A stationary closed exchange field consists of real $L^2(\mu)$ functions
$\xi_e$ on the positive unit bonds, translated from $d$ functions.
The sum of the increments, evaluated after each successive swap, must
vanish on returning to the starting bit pattern by any finite list of
swaps. This condition includes loops on cylinder events. Each finite
permutation acts boundedly on $L^2$ by \eqref{eq:clusters}. There is thus a well-defined
increment $\xi_{ij}$ for any transposition, with the usual addition rule
on paths. Define the slope in direction $\alpha$ by
\begin{equation}\label{eq:marked-slope}
 b_\alpha(\xi)=\frac{\mathbb E\,1_{\{0\ {\rm free}\}}
      (\eta_0-\eta_{r e_\alpha})\,\xi_{0,r e_\alpha}}
                  {2p_f(1-p_f)},
\end{equation}
where $r$ is the distance to the next free site in that direction. The
expectation includes the marks. For $d=1$ in this argument we too use
$b=b_0$ in \eqref{eq:clusters}, which \eqref{eq:smallness} allows by the general walk bound. Any $r$
consecutive bad sites cost at most $b_0^{-r}$ even conditional on the bits.
A straight transposition of length $r$ has at most $2r$ steps, with each
change of variables costing at most $e^{0.05}$ in squared norm per step.
This proves the integrability and boundedness in \eqref{eq:marked-slope} and also the
corresponding square integrability with any fixed polynomial weight in $r$.

We claim that in the sum of the $d$ bond $L^2$ norms,
\begin{equation}\label{eq:closed-fields}
 \xi\in\left(b_\alpha(\xi)(\eta_0-\eta_{e_\alpha})\right)_\alpha+
 \overline{\left\{\left(\sum_x\nabla_{0,e_\alpha}\theta_x f\right)_\alpha:
                      f\ {\rm real,\ local}\right\}}.
\end{equation}
Here $\theta_x$ shifts the support by $x$. We prove this in two steps.

\paragraph{Long exchanges.} The dipole in \eqref{eq:closed-fields} has slope $b$ because
$\mathbb E 1_{\{0\ {\rm free}\}}r=1$ by assigning every integer on the
line to its preceding free site, including that site itself. Subtracting
the dipole leaves a field of zero slope. Our first goal is to show that
its long exchanges grow sublinearly:
\begin{equation}\label{eq:long-exchange}
 \max_{|i-j|_1\le l}\|\xi_{ij}\|_2=o(l).
\end{equation}
On a coordinate line list the free sites in increasing order, indexed
from the last one at or before zero. For $0\le x<l$ put $U_x^c=0$ if
$x$ is bad. At a free $x$, $U_x^c$ is the increment to its successor
after setting the bit at $x$ to $c$ and giving each free site strictly
to the left the original value of its successor. All remaining bits
retain their original values. Conditional on $x$ being free, the modified
configuration has the original conditional law with the bit at $x$ fixed
to $c$. The construction commutes with shifts. In particular $U_x^c$ is
square integrable. Its averages converge in $L^2$ to its mean by mixing
(approximate by finite functions and average covariances). The mean is
$(c-p_f)b_\alpha(\xi)$ because interchanging the two free bits changes the sign
of the increment, and equal bits give zero. This gives the formula by
conditioning on the two bits in \eqref{eq:marked-slope}.

For precision about the ends, on the event that 0 and $l$ are free,
move the bit initially at 0 successively to $l$ using consecutive free
sites. The sum differs in $L^2$ by $o(l)$ from
$\sum_{x=0}^{l-1} U_x^{\eta_0}$. Indeed for a bounded cylinder
approximation to the successor increment (as a function of bits and
marks on the free event), the two input patterns agree on its support
except within a fixed distance of the left endpoint. For the approximation
error the finite shift is a permutation of free bits up to the traveling
bit and the infinite shift has the conditional law just described. Thus
the error per summand is at most a constant times the approximation error
in joint $L^2$, by splitting on $c$. This proof permits marks depending
on the entire configuration, since the permutations are made after
conditioning on the marks. The reverse part of a transposition equals
the negative of the forward sum starting from the swapped pattern, with
the final step omitted. Its omitted step has bounded second moment by
the backward gap tail and the straight transposition bound. Equivalently
the two forward paths, stopping one step short, differ at the end by
one adjacent-free swap. On the event of free endpoints the full swap
preserves the joint law. Both forward sums divided by $l$ therefore tend
to zero there. The conditional probability of free endpoints is at least
$1-2/b_0$ for every bit configuration. This removes the event and proves
\eqref{eq:long-exchange} along lines. A coordinate route followed by its return uses boundedly
many long transpositions with bounded change-of-law factors. This gives
\eqref{eq:long-exchange} in all directions, including the maximum by separating bounded
lengths.

\paragraph{Localization of the primitive.} Interactions across a box boundary
bias the exterior law when the interior bits change. To estimate that bias
we use concentric lattice cubes $B\subset C$ of sides $l,3l$
(rounding by two sites is harmless),
$D=C\setminus B$, $m=|D|$. At fixed outside of $C$ and count in $C$,
integrate the increments over swaps inside $C$, subtracting the conditional
mean, to give $U$. This is measurable by a fixed finite choice of paths
on each slice. The conditional gap proved in Section~\ref{sec:9A} and \eqref{eq:long-exchange} give
\[
 \|U\|_2^2\le C_d |C|\max_{i,j\in C}\|\xi_{ij}\|_2^2=o(m l^2).
\]
Set $f_B=\mathbb E(U\mid\eta_B)$. The estimates below use bit oscillations
$\delta_i w$ (supremum of the absolute change under a flip). We write
$\operatorname{cov}_B$ for covariance conditional on the bits in $B$.
For a bounded function $w$ of the exterior with
$\delta_i w\le A e^{-a\,{\rm dist}(i,x)}$ for some $x\in B$, fixed $a>0$,
we have
\begin{equation}\label{eq:exterior-tilt}
 \|\operatorname{cov}_B(U,w)\|_2\le A\,o(l),
\end{equation}
uniformly in the center and also for dependence of $w$ on the fixed bits.
The functions used here have uniformly convergent local approximations.

Here are details proving this assertion. Condition further on the outside
of $C$ and $N_D$. On $D$ the solution $v$ of the centered exchange Poisson
equation for $w$ satisfies
$\|\nabla_{ij}v\|_\infty\le v_i+v_j$ with
\[
 v_i\le C A (e^{-a' {\rm dist}(x,i)}+1/m).
\]
Indeed \eqref{eq:coupling} holds with source $\delta_i w+\delta_j w$. Iterate its matrix
bound, separating the uniform averaging term. The inverse of
$(1-2\delta)I-H$ has exponentially summable rows and columns by the geometric
series with a small exponential weight, by \eqref{eq:clusters}. In the full series, use
this estimate before the first uniform averaging and bounded row sums for
the rest. Thus the conditional covariance is the exchange form of $U,v$.
After averaging back, the triangle inequality bounds its norm by
$m^{-1}\sum_{i<j}(v_i+v_j)\|\xi_{ij}\|_2=A\,o(l)$.

The conditional mean $w_0$ given the extra data has variance at most
$C A^2/m$ under the exterior law given $B$. We justify the bound uniformly.
Changing the count by one changes the mean by at most $CA/m$.
To compare $k$ to $k+1$ with $k\le m/2$, add a uniform hole. The direct
change costs $\sum\delta_i w/(m-k)$. The resulting law on the upper
slice is tilted relative to its Gibbs law by a multiple of
\[
 \frac1{k+1}\sum_{i:\eta_i=1} W(\eta^{i,0})/W(\eta),
\]
where only ratios with identical exterior are taken. This weight is bounded
above and below. For an unlike swap $ab$ its change is bounded by
$C/(k+1)$ from the two exchanged sites and the influence column sums.
In the Poisson form with $v$ on that slice, a specified pair is unlike
with probability at most $C(k+1)/m$ by the single-site odds comparison.
This gives the claimed $CA/m$. For $k>m/2$ the reverse comparison
deletes a particle instead. At fixed count, changing an exterior
bit $j\notin C$ tilts the law by a bounded ratio with exchange differences
bounded by $C(H_{ij}+H_{i'j})$ for the pair $ii'$. The same Poisson
comparison and the direct change give an oscillation of $w_0$ at most
\[
 C A\left(e^{-a''{\rm dist}(x,j)}
       +m^{-1}\sum_{i\in D} e^{-a''{\rm dist}(i,j)}\right).
\]
Indeed sum the product of the two endpoint bounds over $i,i'$ and divide
by $m$. The squared oscillations, including $m$ count-changing bits,
sum to at most $CA^2/m$ since $x$ is at distance at least $l-2$ from
the outside of $C$.

For the unconditioned-count exterior, the variance of a function is
bounded by a constant times the sum of squared bit oscillations. To verify
this on any finite region with arbitrary pinnings, run single-bit
conditional resampling at rate one per site. Two copies differing at a
single site $i$ coalesce there at rate one and disagree anew at $j$ at
rate at most $H_{ij}$, using a common uniform draw. Applying this to the
largest one-bit difference of an eigenfunction proves a gap at least
$1-\delta$ as in \eqref{eq:coupling}. The variance estimate follows by diagonalization.
To see uniqueness for arbitrary exterior pinnings, observe that at stationarity in the
same coupling, the disagreement probabilities are bounded by the geometric
series in $H$ applied to the outside influence vector, which decays
exponentially into the region. Increasing the regions and then passing
to uniform local approximations proves the variance assertion (the same
oscillation bounds hold with distant pins fixed). Conditional
Cauchy--Schwarz on $U,w_0$ now gives the remaining $A\,o(l)$ in \eqref{eq:exterior-tilt}.

For an edge $e$ inside $B$, comparison of the two conditional means
defining $\nabla_e f_B$ involves the change $U(\eta^e)-U(\eta)=\xi_e$
and a tilt by the swap ratio. The ratio is bounded on both sides.
Its exterior oscillations are bounded by
$C e^{-c\,{\rm dist}(e,B^c)}e^{-c\,{\rm dist}(i,e)}$ by \eqref{eq:clusters}. Using
\eqref{eq:exterior-tilt} for $U$ and the direct oscillation bound for the extra $\xi_e$ gives
\[
 \|\nabla_e f_B-\mathbb E(\xi_e\mid B)\|_2
 \le e^{-c\,{\rm dist}(e,B^c)} o(l).
\]
On a crossing edge it suffices to bound the single-bit difference of
$f_B$ at the inside endpoint $x$. Transfer the bit by exchanging $x$
with a uniformly chosen opposite bit in $D$, in the following weighted
sense. Start at the given inside pattern and average over $j\in D$
with weight $1_{\eta_j\ne\eta_x}/m$. Its forward marginal weight $w$
has exterior variance $O(1/m)$ and mean bounded below by the conditional
single-bit odds. The reverse marginal relative to the changed conditional
law is proportional to the average over eligible $j$ of the reverse
Gibbs ratios. Its exterior oscillations are bounded by
$C e^{-c\,{\rm dist}(i,x)}+C m^{-1}\sum_{j\in D}e^{-c\,{\rm dist}(i,j)}$.
For this last sum in \eqref{eq:exterior-tilt} use the variance estimate directly if it is
a separate weight. In general the same Poisson proof applies by adding
$C/m$ to all $v_i$, and adding
$C m^{-1}\sum_{j\in D}e^{-c\,{\rm dist}(i,j)}$ to the direct exterior
oscillation of $w_0$. Thus both marginal biases cost $o(l)$. The actual
transfer costs at most $C m^{-1}\sum_j\|\xi_{xj}\|_2=o(l)$ after
averaging over inside patterns. Their single-flip probability ratios are
bounded. This proves the crossing-edge estimate.

Finally use $f_B/|B|$ as a local trial in \eqref{eq:closed-fields}. Summing its translated
gradients at a fixed bond averages the internal conditional expectations,
which converge in $L^2$ to the desired bond field by local approximation
away from a fixed collar. Each layer has $O(l^{d-1})$ edges. The exponential
errors and crossing errors after division by $|B|$ are $o(1)$. This
proves \eqref{eq:closed-fields}. In particular the argument does not require a translation
invariant product measure on the full set of sites.

\subsection{Identification of the macroscopic slope}\label{sec:9C}

The nonconstant continuum modes are the real orthonormal sines and cosines
on the torus (one pair per nonzero integer vector modulo sign), or the
normalized cosines on the path, with eigenvalues $\mu_j$ of the negative
Laplacian. We sample a fixed finite list at cell centers and then take
$L$ large: on the torus $2\max_j\|k_j\|_\infty<L$ excludes aliases and
Nyquist frequencies. On a reflecting axis the discrete cosine indices
are $0\le k<L$, including the constant; the samples at $k=L$ all vanish.
For the continuum modes there is no upper cutoff.
Their completeness follows, for example, by convolution with products of
the nonnegative kernels $n^{-1}|\sum_{k=0}^{n-1}e^{2\pi ikx}|^2$, of
integral one and tending uniformly to zero away from the origin, with
even extension on the path. Put $W_j=F_{h_j}/\sqrt\chi$. Write $P$ for
a real bounded smooth function of finitely many $W_j$ with bounded first
two derivatives. Our smooth scalar weights $w$ are periodic or vanish at
the endpoints on a path. In passing from lattice to continuum we keep
the same notation for these tests. In particular $W_j$ in the limit
are independent standard normals.

We record a useful norm fact. For Hermitian $X$, \eqref{eq:projection} holds with $f$
replaced by its real part, with a possibly larger constant. Indeed for
any real diagonal $u$,
\begin{equation}\label{eq:measured-gradient}
 \|[u,\Omega]\|_{\rm HS}^2\le C \sum_e\pi|\nabla_e u|^2
\end{equation}
by \eqref{eq:variance}, since each hopping entry is multiplied by a squared difference,
and $|\sigma_{ij}|\le\sqrt{\pi_i\pi_j}$. This holds also in the grand
ensemble. If $a=\|\operatorname{Im} f\|_r$, $b=\|X-f\|_r$, then
$\|\operatorname{Im} f\|_s^2\le\|X-f\|_s^2\le b(b+2a)$ by entrywise
Cauchy--Schwarz with the two weights. The left side is at least
$a^2-C E_0(X)$ by \eqref{eq:measured-gradient}. This proves the assertion and in particular
\begin{equation}\label{eq:two-norms}
 \|X\|_r^2-\|X\|_s^2\le C\mathcal J(X).
\end{equation}
The last step uses \eqref{eq:measured-gradient} for the real projection and the triangle inequality
for the commutator. All these estimates hold in a grand ensemble on neutral
operators by summing sectors.

For right-normalized Hermitian eigenobservables $X_L$ orthogonal to the
constants with bounded rescaled decay rates, let $f_L$ denote the real
projection. By \eqref{eq:compactness} and \eqref{eq:two-norms} its
subsequential limit $F$ has norm one and mean zero. For a fixed weight
and test we extract further limits
\begin{equation}\label{eq:gradient-limit}
 \frac{L}{\sqrt V}\sum_z w_z\,
      \pi\big(P\,(\theta_z b)\nabla_{z,z+e_\alpha} f_L\big)
 \ \longrightarrow\ \mu(b\,\xi_\alpha[w,P])
\end{equation}
for all real local $b$, using a countable basis on finite supports.
The limiting functional is bounded on $L^2(\mu)$ by Cauchy--Schwarz,
\eqref{eq:projection}, \eqref{eq:dissipation} and \eqref{eq:local-limit}. Riesz representation gives the field. Translated
bonds give its stationary translates by shifting the sum. Omitting a
fixed boundary strip costs $o(1)$ by the same inequality. Products with
any fixed permutation of the bits can be passed to the limit by change of
variables. Its probability ratio is bounded and uniformly approximable
by local functions by \eqref{eq:clusters}, and changing $P$ by that permutation costs
$O(1/(L\sqrt V))$ in sup norm. Consequently every finite loop identity,
tested also on the cylinder event where it is a loop, passes to \eqref{eq:gradient-limit}.
This is precisely the closedness in Section~\ref{sec:9B}. These extractions can be
made simultaneously for any finite or countable list.

We compute its slope without differentiating $F$. For a smooth cylinder
$u$ define
\[
 B_\alpha(u;w,P)=\chi^{-1/2}\sum_j
 \left(\int w\,\partial_\alpha h_j\right)\mathbb E(P\,\partial_j u).
\]
We shall only need $w=\partial_\alpha h_i$ or individual components
thereof. In these coordinates the integrals vanish for $j\ne i$ by
orthogonality. Thus the expression extends continuously in Gaussian
$L^2$ by replacing $\mathbb E(P\,\partial_i u)$ by
$\mathbb E[u(W_iP-\partial_i P)]$. If a derivative vanishes, use zero.
Then
\begin{equation}\label{eq:slope}
 b_\alpha(\xi[w,P])=B_\alpha(F;w,P).
\end{equation}
To prove this replace the local test in \eqref{eq:gradient-limit} by the marked successor
expression in \eqref{eq:marked-slope}, summing over distances. The straight-path estimate
there, with Cauchy--Schwarz also over origins, gives a uniformly summable
tail. For each bounded distance the mark probabilities conditional on
bits are uniformly approximated by local functions by the covering bound
and \eqref{eq:clusters}. On each torus line the successor is cyclic, including
the wrap; a sole free site succeeds itself and an empty line contributes
zero. On a path only actual successors are used. This proves that the
limit of the marked sum is the numerator in \eqref{eq:marked-slope}.

The marked functional applied to any diagonal input is bounded by a
constant times its $L^2(\pi)$ norm, uniformly in $L$. Indeed swap on
each free pair to move the difference onto the test. The differentiated
$P$ costs at most $Cr/(L\sqrt V)$ per term before scaling, giving a bounded
total in $L^2$ by the gap tails. The remaining sum is, up to a factor
$-2P$, the sum on each free line of
$w_i(\eta_i-\eta_{\rm next})$ times $L/\sqrt V$. Conditional on marks
and bad bits the free bits form a uniform slice. Telescoping gives
coefficients of sum zero. Their moduli are bounded by $C/L$ times the
preceding gap, with the distances to the boundary added at the two
ends of an open line (in lattice units, including the end cell).
The variance of a linear statistic with zero-sum coefficients
on a uniform slice is at most twice their squared norm, by the elementary
two-site sampling probabilities. The gap tails prove the bound.

We can therefore replace $f_L$ by fixed smooth bounded functions of
finitely many $W_j$ and then pass to $F$. To see density for this use
\eqref{eq:compactness} and approximate the fixed dyadic tests by smooth mode sums in
spatial $L^2$ and Lipschitz composition. Joint convergence follows by
the same Fourier conditioning proof for mixed step and smooth weights.
For such an input $u$, Taylor expansion at each swap, using periodic
lifts across a wrap, gives the factor
\[
 \frac{r(\eta_i-\eta_{\rm next})}{L\sqrt{V\chi}}
       \sum_j\partial_j u\,\partial_\alpha h_j(y_i)
\]
with errors vanishing in the scaled sum by the first three gap moments.
Bounded local functions are asymptotically independent of the tested
fields by the insertion proof \eqref{eq:local-limit} with bounded real tilts of order
$V^{-1/2}$, followed by the exponential moment argument of \eqref{eq:canonical}.
The same holds with a fixed list of marks by approximation. The residual
factor is $\mathbb E\,1_{\{0\ {\rm free}\}} r(\eta_0-\eta_{\rm next})^2
=2p_f(1-p_f)$. This proves \eqref{eq:slope}.

\subsection{The quantum energy lower bound}\label{sec:9D}

We explain carefully how to test a signed eigenobservable without a
positivity assumption on its entries. A useful continuity principle
is as follows. For a list of local Hermitian neutral seed tests $h_a$ let
$h=( [h_a]_a )_a\in\mathcal D$. Then
\begin{equation}\label{eq:test-limit}
 \lim \frac L{\sqrt V}\sum_{z,a} w_z\,
       \mathcal E_{z,a}(f_L,(\theta_z h_a)P)
       =\mathcal B_h(\xi[w,P]).
\end{equation}
Here $\mathcal B_h$ is a continuous functional on closed diagonal
gradients with
\begin{equation}\label{eq:dipole-test}
 \mathcal B_h\left(\left(\sum_x\nabla_{0,e_\alpha}\theta_x f\right)_\alpha
             +\left(l_\alpha(\eta_0-\eta_{e_\alpha})\right)_\alpha\right)
   =\langle v(l)+\partial f,h\rangle_{\mathcal D}
\end{equation}
for diagonal local real $f$. In particular the map taking the displayed
field into $\mathcal D$ is bounded independently of $h$.

KMS symmetry moves the generator to the first slot.
In right coordinates the second slot becomes
$(\Omega\theta_z h_a\Omega^{-1})(\Omega P\Omega^{-1})$.
The second factor can be replaced by $P$ with right-norm error
$\|[\Omega,P]\|_{\rm HS}=O(1/L)$ by \eqref{eq:measured-gradient}. For the first slot,
\begin{equation}\label{eq:local-action}
 \sum_{z,a}\|G_{z,a}X\|_r^2\le C E_0(X).
\end{equation}
Moreover the vector of outputs is approximable, with error
$\epsilon E_0(X)^{1/2}$ in direct-sum norm, by finite sums of bounded
local left and right multipliers applied to nearby seed commutators.
To see this use
$J^*[X,J]/2+[J^*,X]J/2$ for the dissipative integrand.
For $J$ and $J^*$ use the time representation and the estimate for $v(t)$
in Section~\ref{sec:4}. For $B$ use \eqref{eq:coherent} with the products defining $R$ advanced
by the common time $\pm t$. The difference at small $t$ costs $C|t|$
by differentiating those products, using the same vector estimate.
For clarity, with the imaginary conjugation of a seed bounded by 2, the
product expansion of $[H,A]$ gives a vector growth exponent at most
$10^4 q^2 J$. Each incident bond contributes at most four signed products
of at most three factors with coefficients $\le 2J$, and the row and
column counts are bounded by $100q^2$ before the other factors of norm
at most 2 are included. This exponent is below $\pi/\beta$ in \eqref{eq:smallness}.
Hence the time tails, and the near-zero interval in \eqref{eq:coherent}, can first be
removed. On bounded times the linear differential system for $v$ can
be iterated with factorial remainder in direct-sum norm. Its coefficients
are products of real-time seeds with bounded left and right multiplication
norms. To approximate each by local operators in both norms, one may
control the right norm by applying \eqref{eq:imaginary} before real-time propagation, or use short
real-time Taylor steps with the imaginary conjugation included.
More explicitly, finite-time evolved seeds are in the closed span in
the two norms of their iterated Hamiltonian commutators. The map of time
into this pair of norms is analytic in a strip of uniform width by \eqref{eq:imaginary}
and real-time isometry, so any bounded linear functional annihilating
the Taylor coefficients annihilates the entire curve by continuation.
This argument applies with uniform finite-volume coefficients by taking
the bounded product of the two-norm spaces over volumes and seed locations.
At each finite Taylor order the formulas are local and translation
covariant in the bulk. Integrals on compact intervals use finite Riemann
sums. These observations prove \eqref{eq:local-action} and its approximation assertion.

For a diagonal $f_L$, the $Z$ commutator vanishes and the interchange
commutator is a signed swap difference times the interchange. In the
finite approximations just obtained, passing a multiplier through a
diagonal function expands into finitely many matrix units. Neutral
local matrix units change a pattern by a fixed local permutation on
their cylinder. In particular each difference can be put in the form
in \eqref{eq:gradient-limit} after a change of variables. The conditional coefficients of a
fixed local matrix $T$ in these expectations,
$(T\sigma)_{\eta\eta}/\pi_\eta$, are bounded and uniformly approximable
by local functions. One direct proof is to insert $I+zT$ in the
occupation product functional of Section~\ref{sec:5} and differentiate the
logarithm at zero. The marked polymer estimate of Section~\ref{sec:9} works for
occupation functionals and all coefficients outside a fixed collar
have exponentially small sum. This also proves convergence to the
infinite-lattice conditional coefficients. Moving $P$ over a fixed local
permutation costs $o(1)$ as in \eqref{eq:gradient-limit}. Hence each finite approximation
has the claimed limit. The approximations define a continuous functional
on closed fields because the same commutator calculations can be made with
the increments of any such field on a fixed finite set, by integrating
them there at fixed count and exterior as in Section~\ref{sec:9B}. Alternatively
one can first evaluate them on the dense set in \eqref{eq:closed-fields}. For precision,
on that set all direct-sum estimates apply per unit cell in the grand
ensemble by translation, with input norm exactly the sum of the squared
swap differences. This follows either by the same row and column sums
or by integrating a formal potential in a large cube, using only the
finite expressions and discarding a fixed collar. Differences of the
finite approximations have the same small norm bound there by the
convergent vector iteration (which uses just the product rule for
commutators). Each finite expression is continuous on the field space.
Density \eqref{eq:closed-fields} thus passes the error bounds to the whole closed space.
The actual limits on $f_L$ have the same approximation error by \eqref{eq:local-action}.
For the norm bound we give a modular calculation which also works in
finite volume. In KMS coordinates write $A=-G$, and let $M$ multiply
the $ij$ entry by $\cosh x_{ij}$, $x_{ij}=\tfrac12\log(\sigma_i/\sigma_j)$.
Then $S=(MA+AM)/2$ has quadratic form
$(\mathcal J(X)+\mathcal J(X^*))/4$ by \eqref{eq:dissipation}, since the $M$ metric
is the average of right and left metrics. Recover $A$ from $S$ entrywise
with multiplier
\begin{equation}\label{eq:phase}
 \frac{2}{\cosh x+\cosh y}
  =\operatorname{sech}((x+y)/2)\operatorname{sech}((x-y)/2).
\end{equation}
The transform in Section~\ref{sec:10} writes this as an average of left and right
diagonal phases on the operator space, with two independent variables
having density $\operatorname{sech}(\pi t/2)/2$. The phases on a tested
matrix give real-time evolution at times of modulus at most
$\beta(|t_1|+|t_2|)/4$. By the vector estimate of Section~\ref{sec:4},
$\mathcal J(\tau_s X)\le C e^{2\cdot10^4 q^2 J |s|} E_0(X)$.
Cauchy--Schwarz for $S$ and the exponential moments therefore give
\begin{equation}\label{eq:form-comparison}
 \mathcal E(X,X)\le C(E_0(X)+E_0(X^*)).
\end{equation}
For a formal diagonal potential the same bound holds per unit cell
by applying it separately to each seed, taking the bulk limit and summing
seed types. To justify this procedure take, at the origin, first all terms
of the potential within radius $R$, with linear coefficients on the
dipole. Their unrotated bond commutators are bounded by a constant
depending on the fixed potential times $1+{\rm dist}(e,0)$ uniformly
in $R$. The vector iteration with an extra weight
$e^{-{\rm dist}(e,0)/2}$ in the norms still works, increasing the
growth constant by at most $e^2$, so the phase and filter integrals
have a common integrable bound at the origin. Pass to the infinite
sum there, then apply the translation invariant per-cell vector
estimate to the resulting stationary commutators. This gives the
claimed bound with no dependence on the potential. The same truncation
justifies evaluation on formal potentials in \eqref{eq:dipole-test} by \eqref{eq:dipole}. This
completes \eqref{eq:test-limit}--\eqref{eq:dipole-test}.

\paragraph{Approximating the dual field.}
We need a sequence of seed tests $h^{(i)}$ for each direction $i$, with
\begin{equation}\label{eq:solenoidal}
 h^{(i)}\to w^{(i)}=\operatorname{proj}_{\mathcal R^\perp}v(e_i),
 \qquad
 \left\|-\sum_a G_a h^{(i)}_a\right\|_{0,r}\longrightarrow0.
\end{equation}
Here the latter seminorm sums centered ordinary grand canonical
covariances over translations, as in Section~\ref{sec:9} without modular
conjugation. It has the same continuity on exponentially localized
inputs. For $J=J_{e_i}$, the ordinary static seminorm squared of $T_tJ$
is nonincreasing and has derivative the negative of the per-cell
$\mathcal J$ of its formal translation sum. This follows from \eqref{eq:dissipation}
applied to a large cube of translates, divided by its volume. The
grand canonical limit is taken first at fixed cube. Expanding the commutators
gives absolutely summable overlap sums by the localization estimates.
The differentiated covariance series converge locally uniformly in time
as in Section~\ref{sec:9}. By \eqref{eq:two-norms} in the same limits the difference from the KMS
squared seminorm is bounded by a constant times this per-cell dissipation.
Along times going to infinity the latter tends to zero on a subsequence
by integration. The KMS seminorm tends to zero by \eqref{eq:green-kubo}. Hence the ordinary
one tends to zero as well. Now use $v(e_i)-\partial H_t$ with $H_t$
from Section~\ref{sec:9}. Its norm converges to the distance in \eqref{eq:variational}, so it
converges to the stated projection. Its negative seed image, in either
static seminorm, is $J+G_\infty H_t=T_tJ$, since translating a summand
does not change its class in a summed covariance. All sums of seed
images converge in the ordinary seminorm by the exponential tails and
polynomial support costs. Truncating first at fixed $t$ gives \eqref{eq:solenoidal} with
actual local tests.

For a fixed such list put $W=-\sum_a G_a h_a$ with finite-volume
copies $W_z$ at each origin. These have zero mean and exponentially
small two-point functions uniformly even in the sector. Indeed
$\operatorname{Tr}\sigma G_a(h_a O)=0$ and the product rule leaves
only terms containing $G_a O$ or a jump commutator with $O$ when
solving for $\operatorname{Tr}\sigma(G_a h_a)O$. For a distant localized
$O$ these are exponentially small. Use the conjugate identity if the
order is reversed. Thus by \eqref{eq:local-limit}
\begin{equation}\label{eq:weighted-variance}
 \lim V^{-1}\left\|\sum_z w_z W_z\right\|_r^2
   =\int w^2\,\|W\|_{0,r}^2.
\end{equation}
A missing boundary list is set to zero. In particular the bounded
remainder $Y_L=L(X_L-f_L)$ causes no difficulty in \eqref{eq:test-limit}. Moving
the generator onto the test, one has
$G_{z,a}(h_{z,a}P)=(G_{z,a}h_{z,a})P+O_h(1/(L\sqrt V))$
in operator norm. On a radius $r$ ball a neutral matrix changes the
smooth fields by at most $C(1+r)^{d+1}/(L\sqrt V)$ in commutator
norm, by subtracting the field at the center times the charge and
using the Fourier representation for smooth compactly supported
cylinders. We may restrict to these cylinders and constants. Sum the
shell estimates of Section~\ref{sec:3}. The error in the normalized sum is
$O_h(1/L)$. In pairing with $Y_L$ use right Cauchy--Schwarz, putting
$\Omega(\sum w_z W_z)P\Omega^{-1}$ in the second slot. Its right
norm is bounded by $\|P\|_\infty\|\Omega\sum w_z W_z\|_{\rm HS}$.
This is controlled by \eqref{eq:weighted-variance} since $W_z$ is Hermitian. Hence the error
from replacing $f_L$ by $X_L$ tends to zero in the successive limits
$L\to\infty$ and \eqref{eq:solenoidal}.

\paragraph{The Gaussian energy.}
Finally take test lists which are finite sums of
$w_z h_{z,a} P$ of the preceding kind. Their mean squared seed seminorms
converge to the squared norm of the corresponding
$\mathcal D$-valued functions in $L^2(dy\,d\gamma)$. This follows by
polarization from the same product rule, moving $P$ past $\Omega$ by
\eqref{eq:measured-gradient}, commuting it past local factors with vanishing error, and \eqref{eq:local-limit}
with the field tilts. For example, in the trace with factors
$\Omega P h^*\Omega(G_a h')P'$ the commutation errors are bounded
by Hilbert--Schmidt Cauchy--Schwarz and the other operator norms. For
the limiting local KMS factor use \eqref{eq:imaginary} as in \eqref{eq:local-limit}.

Apply the squared-norm inequality $\|u\|^2\ge2\Re\langle u,v\rangle-\|v\|^2$
in the sum of the seed spaces to $u=L[X_L]_{z,a}$ and to the above
tests divided by $\sqrt V$. Equations~\eqref{eq:closed-fields}, \eqref{eq:slope}--\eqref{eq:weighted-variance} show that only
the slopes survive since $w^{(i)}\perp\mathcal R$. Moreover
$\langle w^{(i)},w^{(k)}\rangle=\chi D_{\rm var}\delta_{ik}$.
This suggests the limiting test
$\chi^{-1/2}\sum_{j,i}\partial_i h_j(y)P_j\,w^{(i)}$
where in this formula $h_j$ denotes a Laplace mode. Orthogonality of
the integrated spatial gradients gives
\begin{equation}\label{eq:gaussian-lower}
 \liminf L^2\mathcal E(X_L,X_L)\ \ge\
 D_{\rm var}\sum_j\mu_j
 \left(2\mathbb E[F(W_j P_j-\partial_j P_j)]-\mathbb E P_j^2\right).
\end{equation}
Any finite list is allowed. A further extraction for each list does
not change the liminf along a realizing subsequence. Polynomials can be
tested by smooth cutoff and Gaussian integrability. Products of the
normalized Hermite polynomials, defined in one variable by the
coefficients of $e^{tx-t^2/2}=\sum H_n(x)t^n/n!$ divided in the basis
by $\sqrt{n!}$, are orthonormal by multiplying two generating functions.
Completeness follows since an orthogonal $L^2$ density has all finite-list
moments zero, hence zero Fourier transforms by the exponential series
and Gaussian integrability. Gaussian convolution gives zero on every
cylinder, hence zero as in Corollary~\ref{th:window}. The operator $W_j-\partial_j$
raises the normalized degree $k$ with factor $\sqrt{k+1}$ by the
generating function. Maximizing \eqref{eq:gaussian-lower} over finite polynomial lists gives
\[
 \liminf L^2\mathcal E(X_L,X_L)
 \ge D_{\rm var}\sum_{\mathbf k}|\widehat F_{\mathbf k}|^2
                    \sum_j\mu_j k_j
 =D_{\rm var}\sum_j\mu_j\int|\partial_j F|^2\,d\gamma
 \ge \mu_1D_{\rm var}.
\]
The middle expression defines the closed gradient energy. Use \eqref{eq:two-norms}
and \eqref{eq:dissipation} for the eigenvalue normalization. With \eqref{eq:gap-upper} this proves
Theorem~\ref{th:gap}. It also shows that any limiting normalized first eigenvector
is linear in the first modes. All arguments at the endpoints of a path
use the vanishing of the derivative of the cosine there.

\subsection{A thermally dressed Hamming filtration}\label{sec:9E}

To remove the additive volume term in \eqref{eq:preliminary-bounds} we
need an estimate uniform in volume at fixed dimension. A row indexed by $\eta$
should be compared with $\Omega|\eta\rangle$. Projecting only onto this
one line loses all information about the size of the remaining error.
We use every Hamming ball, transformed by the same positive matrix.

In this section work first on the whole spin space, in the bit basis
relative to a fixed $\eta$, now denoted by $|0\rangle$. Put
$T=e^{-\beta H/2}$, $a_i=|0_i\rangle\langle1_i|$, $m_i=a_i^*a_i$,
$D_i=T m_i T^{-1}$ (the sign is immaterial for \eqref{eq:projection}), and
$P_0=\sum D_i^*D_i$. Let $\Pi_k$ be the orthogonal increment from
$T\operatorname{span}\{|S\rangle:|S|<k\}$ to the analogous span for
$|S|\le k$. Here $S$ is a set of changed bits. We prove
\begin{equation}\label{eq:graded-form}
 \sum k\|\Pi_k u\|^2\le 2\langle u,P_0 u\rangle.
\end{equation}
For $U_e=T S_e T^{-1}$, $C_e=U_e^*U_e$, $c_e=\|T|\eta^e\rangle\|^2/
\|T|\eta\rangle\|^2$, we also prove
\begin{equation}\label{eq:dressed-swap}
 \sum_e|\langle u,(C_e-c_e)u\rangle|^2
   \le C_d(\beta J)^2\|u\|^2\langle u,P_0u\rangle .
\end{equation}
All constants in these estimates are uniform in the reference pattern.

\paragraph{A triangular change of basis.} Introduce commuting square-zero
variables $z_i$. The polynomial with coefficients
$\langle S|T^2|0\rangle/\langle0|T^2|0\rangle$ at $z_S=\prod_{i\in S}z_i$
has constant term 1. Write its logarithm as $\sum_{S\ne\varnothing}c_S z_S$,
and set $C=\sum c_S\prod_{i\in S}a_i^*$. Then
\[
 T^2|0\rangle=\langle0|T^2|0\rangle e^C|0\rangle,\qquad
 R=T e^{-C^*},\qquad R|0\rangle=T|0\rangle,\qquad
 R^*T|0\rangle=\langle0|T^2|0\rangle|0\rangle .
\]
Since $e^{-C^*}$ lowers degree except for its identity part, $R$ gives
the very same increasing spaces as $T$. Both the first row and the
first column of $R^{-1}P_0 R$ vanish.

Here are explicit bounds for the local expansions used below. For a
family of terms supported in sets $S$ use the bound
$M_b=\sup_i\sum_{S\ni i} b^{|S|}\|A_S\|$, including repetitions and
retaining the support of the input in a commutator expansion. We may
retain an entire connected envelope when expanding a term on fewer
sites. For $B=2^{30}$ the logarithm above satisfies
\begin{equation}\label{eq:log-column}
 M_B(C)\le 10^3 q^2 B^2\beta J.
\end{equation}
Indeed use the functional
$\bigotimes_i(\langle0_i|+z_i\langle1_i|)$ on the left and $|0\rangle$
on the right in Section~\ref{sec:5}, with the sum of absolute coefficients norm
in the polynomial algebra. It is submultiplicative and the functional
cost is at most $2^{|S|}$. Subtract the constant part of the logarithm.
The site sum is bounded by $\sum_{n\ge1}(8e^2 q^2 B^2\beta J)^n$.
This proves \eqref{eq:log-column} retaining the envelope even for a monomial on a subset.

For reference, conjugation of a family by $e^D$, $M_{2b}(D)\le t$,
maps the $2b$ bound to the $b$ bound with factor at most
$(1-20t)^{-1}$, with the same series minus one for the change. In a
commutator only intersecting supports occur. For a specified site in
one support, sum over the intersection site there and use the other
site bound. With a loss of a factor $e^\epsilon$ in the weight this
costs at most $4/(e\epsilon)$ times the two larger bounds, since
$\sup s e^{-\epsilon s}\le 1/(e\epsilon)$. For order $n$ use
$\epsilon=(\log2)/n$ at each step and $n!\ge(n/e)^n$. The displayed
factor follows. For multiplication of two lists carrying the same
anchor site and retaining it in both supports, the bound is at most
twice the product by putting the specified site on either side and
summing the other list at the anchor. The same proof works for lists
indexed by edges by retaining both endpoints and summing only matched
indices. The bounds remain valid for individual tagged terms such as
one specified site or edge. These rules also bound row and column sums
of the lists with one input site or edge and one output site, using a
factor $|S|$ for summing the latter.

We give details of the smallness bookkeeping to avoid any dependence
on the dimension of a sector. Set $t=10^3 q^2 B^2\beta J$. The generators
$\pm C,\pm C^*,\pm\beta H,\pm\beta H/2$ have $B$ bound at most $t$.
In the following three differences, lists before subtraction are
expanded with their original anchors retained.
\[
 R^{-1}P_0R-\sum_i m_i,\qquad
 R^{-1} C_e R-I,\qquad
 T^{-1}(R a_i^* R^{-1})^* T-a_i .
\]
Their respective $2^{12}$ bounds (summed as families over anchors)
are each at most
$\delta_0=10^6(q+1)^2 B^4 t$.
Indeed in the first two use
$e^{C^*}(T^{-2} M^* T^2)M e^{-C^*}$ for $M=m_i,S_e$.
The last uses $T^{-2} e^C a_i e^{-C} T^2$.
At most three conjugations and one anchored product are needed.
The input bounds are at most $(q+1)B^2$, the product costs a factor
two, and subtraction retains only orders with at least one generator.
For example the excess factor for three conjugations is at most
$(1-20t)^{-3}-1\le 100t$. For dimensions so large that this coarse
estimate matters, \eqref{eq:smallness} still gives $\delta_0<10^{-6}$
after using $B^6=2^{180}$ and $b_0^3=(512d)^6$.

Expand each matrix in normal order $\prod_U a_i^*\prod_W a_j$,
with possible overlap. The sum of coefficients costs at most $8^s$
times the operator norm on $s$ sites, as one sees by expanding into matrix units and
replacing each vacuum projection by $I-m_i$. In the first difference
all terms with $U$ or $W$ empty cancel by the two vacuum identities.
In the second only the constant $c_e-1$ is to be removed, using the
same identities for $R$. In the third all pure creation terms and the
constant cancel. To bound products conjugated back by $R$ or $T$,
an operator of norm one on $s$ sites costs at most $4^s$.
For $T$ use \eqref{eq:imaginary}. For $e^{\pm C^*}$ only terms touching the original
support need be retained, as its summands commute, giving $e^{2ts}$
before conjugation by $T$. To include the cost of new sites in \eqref{eq:imaginary}
use the same bound with the weights $2^{|S|}$ on these summands.
This proves the stated $4^s$ bound.

Write $p_i(u)=\|D_i u\|$, $p(u)^2=\sum p_i(u)^2$.
The annihilator $R a_i R^{-1}=T a_i T^{-1}$ costs at most $2p_i(u)$
on $u$, by $a_i=a_i m_i$. On the other side put
$q_i(u)=\|(R a_i^* R^{-1})^*u\|$. The third difference just estimated,
with a rightmost annihilator removed in each nonconstant term, gives
$\|q(u)\|_{\ell^2}\le 3p(u)$. Indeed the error matrix on $p_j(u)$
has row and column sums at most
$2\delta_0\sup_{s\ge1}s(32/4096)^s$, by retaining both the input
anchor and the chosen annihilation site. Here and below the row and
column bounds imply the $\ell^2$ bound by weighted Cauchy--Schwarz.
The identical argument on the second difference removes either a
leftmost creation or a rightmost annihilator, proving \eqref{eq:dressed-swap}, with
$\delta_0$ proportional to $\beta J$.

For the first difference denote its conjugate back by $E=P_0-R N R^{-1}$,
$N=\sum m_i$. Remove a creation on the left and an annihilator on the
right. For the portion with envelope size $\ge r$ the absolute value
of the resulting bilinear form is bounded by
\[
 6\delta_0\,2^{-r}p(u)p(v),\qquad r\ge0 ,
\]
using the row and column sums at the two chosen sites and
$(32/4096)^s\le 2^{-s}$. A term on $s$ sites raises filtration degree
by at most $s$ in the $R$ basis. Since $RNR^{-1}$ is triangular with
diagonal $k$ on the orthogonal increments, we have
\[
 | \langle u_k,P_0u_l\rangle-k\,1_{k=l}\langle u_k,u_l\rangle |
      \le6\delta_0\,2^{-|k-l|}p(u_k)p(u_l)
\]
for $u_j=\Pi_j u$, first for $k\ge l$, then by adjunction of $P_0$.
Consequently
$\langle u,P_0u\rangle\ge (1-18\delta_0)\sum p(u_k)^2$
and $\sum k\|u_k\|^2\le (1+6\delta_0)\sum p(u_k)^2$.
This proves \eqref{eq:graded-form}. Orthogonal projections onto the increasing spaces
commute with total charge because the spanning vectors are individually
of definite charge. Thus \eqref{eq:graded-form}--\eqref{eq:dressed-swap} restrict to the required slice.

\paragraph{\texorpdfstring{T\kern0.04em wo}{Two} uses of the row estimates.} For any matrix $X$ write
$u_\eta=\Omega X^*|\eta\rangle$ and $a(\eta)=\|u_\eta\|/\sqrt{\pi_\eta}$.
For the comparison of $u_{\eta^e}$ with $U_e u_\eta$ in \eqref{eq:projection}
we use the following bound, with the quotient set to zero at $u=0$:
\[
 |\|U_e u\|-\sqrt{c_e}\|u\||
 \le C|\langle u,(C_e-c_e)u\rangle|/\|u\|
\]
Together with \eqref{eq:graded-form} this yields
\begin{equation}\label{eq:row-bounds}
 \sum_e\pi|\nabla_e a|^2+
 \sum_{\eta,k} k\|\Pi_{\eta,k}u_\eta\|^2\le C E_0(X).
\end{equation}
Here the second term follows by \eqref{eq:graded-form} and the identity for $D_i u_\eta$
in Section~\ref{sec:4}. This is an estimate for row lengths, with no subtraction
of a global projection error per edge.

For $X=\rho\sigma^{-1}$ put $Y=\|X\|_r^2$, $p_\eta=\|u_\eta\|^2/Y$,
$e=E_0(X)/Y$. The overlap of $u_\eta$ with
$g_\zeta=\Omega|\zeta\rangle/\sqrt{\pi_\zeta}$ is bounded by
$\sqrt{\rho_{\eta\eta}\rho_{\zeta\zeta}/\pi_\zeta}$ by positivity.
The projection onto levels $\le k$ has norm on $u_\eta$ at most
$(C V)^{C(k+1)}$ times the largest such overlap for distance $\le k$.
For a proof write a unit vector of the span as $\sum_S b_S g_{\eta^S}$
with $|S|\le k$ and allowed counts. The product of the idempotents
$D_i$, $i\in S$, has norm at most $2^{|S|}$ and selects the supersets.
Pair the resulting vector with $g_{\eta^S}$. This bounds $|b_S|$
by $2^{|S|}+\sum_{U\supsetneq S}|b_U|$. Iterating, each strict chain
adds at most $k$ sites in total. List these sites in order with separators
to see at most $(2V)^{k+1}$ chains. Summing over $S$ proves the bound.
Let $b_\eta^{(k)}=\|\sum_{j\le k}\Pi_{\eta,j}u_\eta\|/\sqrt{\pi_\eta}$.
Then
\[
 \pi b^{(k)}\le (CV)^{C(k+1)} .
\]
Indeed ratios of $\pi$ within distance $k$ cost at most $e^{Ck}$ by
\eqref{eq:clusters}, and the sum of the geometric means of the two diagonal probabilities
over such ordered pairs is at most the number of possible displacements.

Choose $k=\lceil 2Ce\rceil$ with the constant of \eqref{eq:row-bounds}, capped at $V$.
Then $\pi[(b^{(k)})^2]\ge Y/2$. Write
$r_\eta=\pi_\eta b^{(k)}(\eta)^2/Y$, of mass $m\ge1/2$ and $r\le p$.
By the entropy chain rule with the binary label splitting $p$,
\[
 D(p\|\pi)+\log2\ge m D(r/m\|\pi)
 \ge m\log\frac{mY}{(\pi b^{(k)})^2}.
\]
The second inequality is Jensen applied to the square-root likelihood
ratio in the reverse direction. By \eqref{eq:complete-graph}, \eqref{eq:routes}, \eqref{eq:row-bounds},
$D(p\|\pi)\le CL^2 e$. The apparent additive $C\log V$ from the
projection bound disappears when $e$ is small because for $Ce\le1/2$ we may use
$k=0$, where $\pi b^{(0)}=1$ exactly. Otherwise $(k+1)\log(CV)\le
C e L^2$. Thus
\[
 \log Y\le C+C L^2 E_0(X)/Y .
\]
To integrate, put $y=\log Y$. By \eqref{eq:dissipation}, \eqref{eq:state-moment} and the seed
comparison of Section~\ref{sec:4}, $E_0(X)/Y\le -C y'$. Thus
$y'\le-c L^{-2}(y-C_0)$ for a fixed $C_0$. Since $y(0)=O(V)$, we obtain
$y(t)\le C_0+CV e^{-ct/L^2}$, the first estimate of Theorem~\ref{th:upper}.
After $O(L^2\log(2V))$ time, $Y$ is bounded independently of $V$.
Equations~\eqref{eq:seed-bounds}--\eqref{eq:state-moment} then give exponential decay of
$Y-1$ at rate at least $c/L^2$, so another $O(L^2\log(1/\epsilon))$
time, up to an additive $O(L^2)$, suffices for trace distance $\epsilon$.
This explains why the logarithmic cost per changed bit is harmless.

\subsection{Petz--R\'enyi information for a finite list of modes}\label{sec:9F}

Sections~\ref{sec:9F}--\ref{sec:9I} concern the torus. They give a lower
bound in a smaller explicit interval of inverse temperatures.
By particle-hole symmetry $p=\min(p_0,1-p_0)$ denotes the minority density.
If holes are used, replace $K$ in this part by $V-K$ and the
occupations by their complements. The rounding error remains at most
one. In this part write
\begin{equation}\label{eq:lower-range}
 Z(h)=(pV)^{-1/2}\sum h_i(n_i-K/V),\quad
 B_d=10^{10^5(d+1)^5},\quad 0<\beta J<B_d^{-1000}=c'_d.
\end{equation}
Tests are mean-zero real trigonometric polynomials, sampled at cell
centers on a fixed orthonormal real mode list. Time in this part
is diffusive unless a microscopic derivative is indicated.

\begin{theorem}[Mixing lower bound]\label{th:lower}
On the torus under \eqref{eq:lower-range} there exists $c>0$ such that
$d_L(cL^2\log V)\to1$. In particular the order for every fixed
$0<\epsilon<1$ is $L^2\log V$.
\end{theorem}

We start with a field whose size $A$ lies between two small positive powers of $L$. At this scale a displacement
which is a fixed small fraction of the field must have a very small
probability. An estimate for the mean alone would not allow iteration.
We prove a one-interval concentration bound and restore a bound on the
likelihood after each interval. Neither step requires a quantitative
rate in Theorem~\ref{th:gap}.

For a state $\rho$ define the Petz--R\'enyi moment by
$T_a=\operatorname{Tr}\rho^{1+a}\sigma^{-a}$, $0<a<1/4$.
The homogeneous differential identities also apply to unnormalized
positive inputs of nonzero mass. With $c_a=\sin(\pi a)/\pi$ and $s>0$ put
\[
 \rho X_s+s X_s\sigma=\rho,\quad
 d\nu=c_a s^{a-1}ds,\quad
 \int_* F=\frac1{aT_a}\int s F\,d\nu,\qquad
 I_a=\int_*\mathcal J(X_s).
\]
In mixed eigenbases the multiplier in $X_s$ is $r/(r+s b)$
for eigenvalues $r,b$ of $\rho,\sigma$. Completing the square gives
\[
 T_a=\int\max_X\{\operatorname{Tr}\rho(X+X^*-XX^*)
                    -s\operatorname{Tr}\sigma X^*X\}\,d\nu .
\]
The scalar integral follows from
$\int_0^\infty u^{a-1}/(1+u)\,du=\pi/\sin\pi a$ by integrating
$z^{a-1}/(1+z)$ on a slit plane (the two sides differ by $e^{2\pi i a}$
and the residue at $-1$ is $e^{i\pi(a-1)}$). Differentiation with
respect to a scalar multiple of $s$, or direct integration, gives
$\int_*\|X_s\|_r^2=1$. Under the original dynamics the envelope derivative
and \eqref{eq:dissipation} give
\begin{equation}\label{eq:petz-decay}
 -\partial_{\rm micro}\log T_a\ge a I_a .
\end{equation}
In fact the derivative of the maximum applies $G$ to the first test.
Replace $G(XX^*)$ by its product rule. The linear terms are
$2\Re\operatorname{Tr}\rho(1-X)(GX)^*=2s\Re(X,GX)_r$,
and the omitted term is minus the expectation of the positive jump
square of $X^*$. All differentiations are valid by first taking faithful
inputs (rational resolvents at zero and infinity have integrable bounds
on compact positive-definite sets), then approximation at fixed volume.
The positive evolutions used below preserve faithfulness by the invertible
no-jump term.

The static information estimates \eqref{eq:marginal} and
\eqref{eq:finite-modes} are for $\operatorname{Tr}\rho=1$. Indeed, under
$\rho\mapsto c\rho$ with $c>0$, the substitution $s\mapsto cs$ leaves
$I_a$ and the law $q$ below unchanged, whereas $T_a$ acquires the factor
$c^{1+a}$. Here $q$ denotes a probability law when it has
a configuration subscript or acts on a function. In degree bounds it
continues to mean $2d$. Define $q_\eta=\int_*\|\Omega X_s^*|\eta\rangle\|^2$.
Then
\begin{equation}\label{eq:marginal}
 \frac{\log T_a}a\le D(q\|\pi)+ C(1+I_a\log(2V)),\qquad
 \sum_e\pi|\nabla_e\sqrt{q/\pi}|^2\le C I_a.
\end{equation}
The second bound is Minkowski and \eqref{eq:row-bounds}. We prove the first to account
for the difference between a quantum likelihood and measured data.

The unitary Fourier transform in $v=\log s$ separates the two spectral
powers in the resolvent. The matrix function
$(c_a/a)^{1/2}e^{(1+a)v/2} X_{e^v}\Omega$
has transform equal, up to the sign of the frequency variable, to
\[
 k_a(t)\rho^{(1+a)/2+it}\sigma^{-a/2-it}.
\]
Indeed translate $v$ by $\log(r/b)$ entry by entry and use the
preceding scalar integral with complex argument. Thus
$|k_a(t)|^2$ is a probability density proportional to
$|\sin(\pi((1+a)/2+it))|^{-2}$, uniformly comparable to
$e^{-2\pi|t|}$. All Fourier norm identities here follow by integrating
the Fourier inversion formula with a Gaussian convergence factor and
letting it tend to one (the scalar functions and their derivatives
decay exponentially). In particular $q$ is the row marginal of
these squared amplitudes divided by $T_a$. The squared norms after
projection to levels $k$ of \eqref{eq:graded-form} give masses $m_{\eta k}$ with row
sums $q_\eta$ and $\sum k m_{\eta k}\le C I_a$.

\paragraph{A Blaschke factor on the Fourier strip.}
For a logarithmic frequency estimate use the same functions on the
$t$ side. Multiply $k_a(t)$ by a factor of modulus one on the
real axis to cancel its pole in the lower half-plane between $0$ and
$-(1-a)i/2$, if present. In detail the scalar transform is a constant
times $1/\sin(\pi((1+a)/2+it))$ for the convention with the displayed
powers. Its possible pole there is at $-i(1-a)/2$.
Multiplication by the Blaschke factor $(t+i(1-a)/2)/(t-i(1-a)/2)$ cancels that pole.
The resulting $k(t)$ has the same modulus, uniformly bounded phase
derivative, and is bounded by $C e^{-\pi|{\rm Re}\,t|}$ on the closed
strip. Our Fourier convention assigns frequency $x$ to $e^{it x}$.
The mean frequency of the normalized full matrix, summed also over
the orthogonal projections, is
$\partial_a\log T_a+O(1)$ by applying $-i\,d/dt$ in mixed eigenbases.
It is at least $\log(T_a)/a-O(1)$ by convexity of the scalar log moment
and $T_0=\operatorname{Tr}\rho=1$. Zero eigenvalues contribute zero.

For each projected row the exponential moment of frequency with exponent
$1-a$ is its squared integral norm on the lower line, by contour translation
and Fourier isometry. There the matrix without $k$ is
$\rho^{1+it}\sigma^{-1/2-it}$. Pair its row $\eta$ with $g_\zeta$ as
in Section~\ref{sec:9E}. The modulus is at most
$\sqrt{\rho_{\eta\eta}(\sigma^{it}\rho\sigma^{-it})_{\zeta\zeta}/\pi_\zeta}$.
Consequently the normalized exponential moment on this piece, \emph{before}
division by $m_{\eta k}$, is at most
\[
 \frac{(CV)^{Ck} C}{T_a\pi_\eta}
         \rho_{\eta\eta}\,d_{\eta k},
 \qquad
 d_{\eta k}=\frac1{N_k}\sum_{{\rm dist}(\eta,\zeta)\le k}
       \int \frac{e^{-2\pi|t|}}{\int e^{-2\pi|u|}du}
                    (\sigma^{it}\rho\sigma^{-it})_{\zeta\zeta}\,dt .
\]
Distance is Hamming distance and $N_k$ the common slice ball size.
Here we used the projection estimate following \eqref{eq:row-bounds}, including
its exact level-zero case. The slice balls are regular, so each
$d_{\cdot k}$ sums to $\operatorname{Tr}\rho=1$. Jensen on each piece bounds
$(1-a)$ times the mean frequency by the sum against $m_{\eta k}$ of
the log of the display divided by $m_{\eta k}$. In that sum replace
$\log\rho_{\eta\eta}$ by $\log q_\eta$ by nonnegativity of classical
relative entropy. Also
$\sum m_{\eta k}\log(d_{\eta k}/m_{\eta k})
\le \sum m_{\eta k}(k+1)\log2$ by comparison with the subprobability
$2^{-k-1}d_{\eta k}$. Moving $-\log T_a$ to the left proves \eqref{eq:marginal}.

We need a form of the classical two-scale entropy bound allowing an
additive logarithm. Given any $\epsilon>0$ there is a finite initial
mode list $\mathcal H$, containing the first group, such that for every
state of trace one, all large $L$ and all $0<a<1/4$,
\begin{equation}\label{eq:finite-modes}
 \log T_a/a\le \epsilon L^2 I_a+
   10^5\sum_{h\in\mathcal H} q Z(h)^2+C_{\epsilon,p,d}\log(2V)+C V q(\mathcal B).
\end{equation}
In this formula the numerical coefficient is independent of the
length of the list and of $p$. We give the details since uniformity
of this coefficient is useful for a temperature bound independent of
the density.

Partition into $m$ nearly equal boxes as in Section~\ref{sec:9A}, with $m$
fixed for now, and put
$Y_B=(N_B-|B|K/V)/\sqrt{p |B|}$. First, for any count vector $z$,
\begin{equation}\label{eq:count-cost}
 -\log\pi(N=z)\le 100\sum_B Y_B^2+C_{m,p}\log(2V).
\end{equation}
Here is one proof. In the grand law tilt the field separately in each
box to match all the counts in mean. For interior target densities the
minimizer of $\log Z-\sum a_B z_B$ exists by coercivity (all bit
patterns have positive weight) and is unique by strict convexity.
At any fields with box means $r_B$ the Hessian of $\log Z$ dominates
$\frac14\operatorname{diag}(|B|r_B(1-r_B))$ by conditioning on marks
and using the one-bit odds as in Section~\ref{sec:8}. Along a segment in mean
space the Hessian of the Legendre transform is the inverse matrix
(by differentiation). Thus the rate cost from the uniform original
mean is at most four times the sum of binary relative entropies times
the box volumes, bounded by $16\sum Y_B^2$ by $\log x\le x-1$ for
large $L$. Boundary means are obtained by fixing those boxes empty
or full, equivalently by taking limits of their fields to infinity.
To see why the transform extends continuously to such faces, recall that on
the finite pattern set its value relative to the original law is
the minimum relative entropy with the prescribed means by the
exponential tilt identity. Compactness gives lower semicontinuity
and mixing an optimizer with the original law gives the reverse
one along the segment.

At the matching fields the probability of the exact counts is at
least $V^{-C_m}$ uniformly. For detail, the variance of each count
is at most $C |B| r_B(1-r_B)$. This follows by the single-flip
resampling gap proved in Section~\ref{sec:9B}, keeping the actual conditional
variance in its Dirichlet form and using the odds bound. With probability
at least $1/2$ the conditional means given marks and bad bits differ
from the desired counts by at most $C_m\sqrt{|B| r_B(1-r_B)}$
simultaneously, and at least half of each box is free. For boxes with
$\min(z_B,|B|-z_B)$ larger than a sufficiently large constant depending
on $m$, the independent free binomials therefore hit the required
numbers with probability at least $c_m/\sqrt V$ each. This follows
from $\log n!=(n+1/2)\log n-n+O(1)$ by summing trapezoidal errors
of $\log x$, and the binary entropy bound. For the finitely small
counts use instead the following argument, which also avoids requiring
the minority bits to be free. Chebyshev gives a vector of counts in
the small boxes within a fixed distance of the targets, jointly with
the large boxes at their targets, of probability at least $c_m V^{-m}$.
Indeed on the good conditional-mean event the remaining small binomials
are within a bounded distance with conditional probability at least
$1/2$, by increasing this distance. Each change of one small count costs
at most $C_m V^2$ in probability ratio by a single flip and the odds
bound (the matching odds lie between $c/V$ and $CV$ for nonfixed
boxes). Fixed boxes require no change. This proves the assertion.
Undo the tilt and condition on the total to prove \eqref{eq:count-cost}.

For the conditional entropy given all counts, if some density lies
outside $[p/2,1-p/2]$, it suffices to use the crude $CV$ bound, with a
coefficient depending on the partition and $p$ in front of $\sum Y_B^2$.
To keep the numerical coefficient in \eqref{eq:finite-modes} we will use the resulting
estimate only when such counts have negligible mass, or absorb this
exception separately as specified below. For interior counts we have,
with $g=\sqrt{q/\pi}$, integrated conditional entropy at most
\begin{equation}\label{eq:cell-entropy}
 C_{p,d} L^2 m^{-2/d}\sum_e \pi|\nabla_e g|^2+C_{m,p}\log(2V).
\end{equation}
Indeed reveal a uniform permutation of sites in each box, at each
step choosing the next site uniformly from the union of all unrevealed
sets. Equivalently use a uniform global permutation. With $n$ sites
remaining, except with probability $C_m e^{-c_{m,p}n}$ over permutations
at every fixed pattern of the given counts, box sizes are comparable to
$n/m$ and all remaining densities are interior by a factor two. For
the sampling tail one can expose a sample successively. The martingale
of its final number of successes has increments of range at most one,
by the formula for the remaining expected count. Conditional exponential
moments after centering are bounded by $e^{t^2/8}$ by the second derivative
bound for a variable of range one. Optimize and sum over boxes. Stop
the estimates at $n=C_{m,p}\log V$, charging later increments by $Cn$
in total using the smallest conditional probability of the remaining
patterns. Earlier exceptional histories cost $O(1)$ after integration
by the same crude bound per step and the exponentially small permutation
probability. This use of probabilities is under $g^2\pi$ with independent
reveal order, since exceptionality is determined by the revealed bits.

On good histories \eqref{eq:coupling}--\eqref{eq:increment} apply to the simultaneous conditional chain
with denominator $n_B$ in each remaining box. The influence iteration
uses the block averaging matrix $P$ (average within each remaining
box) instead of global averaging. More explicitly the incident terms
are bounded by $\delta(I+P)v$ and disjoint terms by $H(I+P)v$
on single-site majorants. Both row and column sums are at most
$4\delta$. The variance factors in \eqref{eq:increment} are bounded below by $c_p$,
so averaging over the next site costs at most
$C_p n^{-1}\sum_B n_B^{-1}\sum_{i<j\in B\,{\rm remaining}}
\nu|\nabla_{ij}g|^2$. Drop the good event after using $1/n_B\le C m/n$.
Each fixed pair remains with probability $n(n-1)/(V(V-1))$.
Summation costs $C_p m/V$ per pair. Apply the within-box paths of
Section~\ref{sec:9A} to prove \eqref{eq:cell-entropy}.

In \eqref{eq:finite-modes} $\mathcal B$ denotes the exceptional initial counts above.
They will have exponentially small mass in the application.

To finish, for any real array $v$,
\begin{equation}\label{eq:test-entropy}
 q Z(v)^2\le C_p\big(1+D(q\|\pi)+\log V\big)\, V^{-1}\sum_i v_i^2.
\end{equation}
In the unconditioned law the log moment of a centered linear statistic
is bounded by $C t^2\sum v_i^2$ by the uniform single-flip variance
bound at all tilted fields and twice integrating. Conditioning costs
$O(\sqrt V)$ by \eqref{eq:canonical}. Integrate the tail to bound the exponential of
a small multiple of the standardized square and use scalar Jensen
under $q$. Approximate the normalized indicators of the fixed boxes
in spatial $L^2$ by their common orthogonal Fourier projection, including
the constant. By Bessel's inequality the sum of squares of the retained
statistics is at most the sum over the list (up to $1+o(1)$ from
rounding, or use discrete projection directly). The summed errors
by \eqref{eq:test-entropy} are arbitrarily small multiples of the displayed entropy
plus $O(\log V)$. Apply \eqref{eq:count-cost}--\eqref{eq:cell-entropy}, absorb, take the partition sufficiently
fine for the energy coefficient in \eqref{eq:marginal}, and absorb $C I_a\log V$
for large $L$. This proves \eqref{eq:finite-modes} with the specified exceptional term.

\subsection{Weak drift estimates close to the interchange clock}\label{sec:9G}

Here $G^0$ denotes \eqref{eq:generator} at $\beta=0$, so that the transport on occupations
is the lattice Laplacian, with unit rate on each edge. This comparison
is with the zero-parameter sampler itself. A Hamiltonian plus dephasing
has different equations even at infinite temperature.

Brackets denote integration of a family $X$ against an arbitrary positive
measure, with
$\langle\|X\|_r^2\rangle=1$, $e=\langle E_0(X)\rangle$.
Set $Z=Z(h)$, $R_h=(G-G^0)Z$, and
$M(h)^2=\int|\nabla h|^2$. We only use $h$ in a fixed finite mode
space. Here $b=\beta J$ is the interaction parameter, not the marking
constant in \eqref{eq:preliminary}. Put $e'=e+L^{-2}\log^2(2V)$. The following
estimates hold as $L\to\infty$, with $p$ and the mode space fixed,
whenever $e=o(1)$ and $L^2e=o(V)$,
\begin{equation}\label{eq:weak-drift}
 \begin{split}
 |\langle\operatorname{Tr}\sigma X^*R_h X\rangle|
 &\le B_d^2 b^{1/4} M(h)\sqrt{e'}/L,\\
 |\langle\operatorname{Tr}\sigma X^*X\,\sigma^z R_h\sigma^{-z}\rangle|
 &\le B_d^3 b^{1/4} e^{|{\rm Im}\,z|} M(h)\sqrt{e'}/L,\qquad
                              |{\rm Re}\,z|\le 2 .
 \end{split}
\end{equation}
The bounds allow averaging in the imaginary part against densities
decaying as $C e^{-2|{\rm Im}\,z|}$. Without the smallness of $e$, the
same estimates hold with a fixed constant depending also on $p$ and the
mode space. We prove them and give additional product estimates needed
for the change of measure.

\paragraph{Averaged local limits.}
In spatially averaged bounded local pairings with two copies
of $X$, the two copies can be treated as scalar weights at equilibrium
up to $o(1)$. More precisely, for uniformly translated fixed neutral
matrices $U,V_1$,
\begin{equation}\label{eq:local-pairings}
 \frac1V\sum_i v_i\langle\operatorname{Tr}\sigma X^* U_i X (V_1)_i\rangle
    =\frac1V\sum_i v_i\,\omega(U V_1)+o(1)
\end{equation}
for uniformly bounded scalar weights $v_i$. Indeed replace $X$ by its
diagonal projection at squared cost $O(e)$ from \eqref{eq:projection}, and commute the
local matrix through that projection at averaged squared cost $O(e/V)$
by finite permutations and \eqref{eq:clusters}. Use the conditional coefficients after
\eqref{eq:local-action}. The measured row probability $\pi a^2$, with
$a^2(\eta)=\langle\|u_\eta\|^2\rangle/\pi_\eta$, has relative entropy
$O_p(L^2 e)$ by \eqref{eq:row-bounds}. This is $o(V)$ under the stated hypotheses. The weights
from the diagonal projection and from the rows differ by $O(\sqrt e)$
in total variation. A bounded sum of local terms divided by $V$
has exponentially small fixed-deviation probabilities under $\pi$ by
the one-bit coupling in Section~\ref{sec:9B}. Indeed, on exposing bits, a change of
one revealed bit changes the conditional expectation by at most the
oscillation vector multiplied by $(I-H)^{-1}$, by the stationary
coupling there. Thus the increments are $O(1/V)$ in the grand law,
and the martingale argument of \eqref{eq:cell-entropy} and \eqref{eq:canonical} suffice. The entropy
inequality on events gives \eqref{eq:local-pairings}. Uniform local limits of the matrices
also work when their needed right multiplication norms are uniformly
approximated. All uses below involve only analytic conjugates of
products of evolved seeds. The approximation in \eqref{eq:local-action} applies.

We detail the bounds on products used in applying \eqref{eq:local-pairings}. In operator
expressions we use the shifted letters $Z_i+I=2n_i$ and $S_e-I$
and their real-time translates, denoting a generic one by $D$.
We allow $\sigma^z D\sigma^{-z}$, $|{\rm Re}\,z|\le 10$.
The norm is at most 4 by \eqref{eq:imaginary}, and both ordinary equilibrium square
norms are at most $100p$ in the limit. Indeed the unrotated squared
norm is at most $8K/V$. For the imaginary-time series every touching
product is neutral and kills the empty pattern on at most $2+k$ sites
(after subtraction of scalar bond parts). The expectation of the
nonempty projection is at most $(2+k)K/V$. Sum \eqref{eq:imaginary} with this extra
square-root factor, and use stationarity under real time. Products
with a shifted letter therefore have a factor $\sqrt p$ in equilibrium
norm, and the trace of a product with at least two shifted letters
has a factor $p$ by Cauchy--Schwarz, moving one letter around the trace
with one additional modular conjugation if necessary. These bounds
hold for averaged pairings by \eqref{eq:local-pairings}. In estimates of first-order
expressions a product containing one commutator with $X$ and at least
one other shifted letter is paired with $X$. The factor containing
the remaining letter, on either side of the commutator, gives the
same $\sqrt p$ by \eqref{eq:local-pairings} and right-norm duality. For example
$\operatorname{Tr}\sigma X^*U [D,X] V_1$ tests the commutator against
$U^*X\sigma V_1^*\sigma^{-1}$. Commutators on $X^*$ in a trace may
equivalently be adjointed. We only use adjoints of commutators on $X$,
with both $D$ and $D^*$ allowed.

\paragraph{Bounds for time evolution.}
We give the expansion estimates used in this comparison.
Use time in units of $\beta$ for the letters. The derivative of a seed
at time $t$ is a sum of products of shifted letters at that time, obtained
by commuting with $2S+(\Delta-1)ZZ-I$ on incident bonds. A lone shifted
letter may always be replaced by its square times $\pm1/2$. In
particular the derivative has at least two letters after expansion
(the scalar parts of a commutator cancel). Product-rule expansion
with one marked factor $[D,X]$ gives the vector bound of Section~\ref{sec:4},
now with exponent $10^4 q^2 b$ in these time units. An imaginary
shift of modulus $\le 12$ costs at most a further factor 4 for the
vector estimate by the same differential inequality along the
imaginary segment, using \eqref{eq:imaginary} for the other factors. Differences
from time zero cost $10^6 q^2 b (|t|+12)e^{10^4q^2 b |t|}$, by integration.
The same estimates apply with a polynomial weight in the distance
traveled since a chain of $n$ incident steps travels at most $2n+2$.
More explicitly, for a bond or site $i$ write
$D_i(t)$ for either kind of letter. To expand
$[Z,D_i(t)]$ solve the differentiated product system with unknowns
$[Z,D_j(t)]$ as in \eqref{eq:local-action}. Its initial data vanish for sites. On edges
they are the swap commutator times the difference of the two sampled
weights divided by $\sqrt{pV}$. The sum of absolute coefficients,
including multiplication norms, of paths of length $n$ is bounded
in both rows and columns by
$(10^5q^2 b |t|)^n/n!$, with the initial bound on the marked factor
taken separately. This is also true for the system with $[D_i(t),X]$.
For a second field commutator one differentiates a second factor
or the marked one, using the same system. For a commutator with $X$
of a field commutator use the product rule on its paths, with at most
$3n+4$ choices. One can also replace the field commutator on a
generator by the sum of the site actions with coefficients
$(h_j-h_i)/\sqrt{pV}$, since every generator kills $Q$.
In this formulation the same path bounds follow from the system for
$[n_j,D_i(t)]$. At its initial endpoint only two sites contribute.
The additional factor in a field difference routed to the anchor
is bounded by $2n+4$ in units of a nearest-neighbor difference.
For each fixed path, summing squared field differences and dividing
by $pV$ costs at most
$(2n+4)^2 M(h)^2/(pL^2)$ by discrete translation and telescoping.

These estimates may be summed before integration in \eqref{eq:generator} and \eqref{eq:coherent}.
In \eqref{eq:coherent} use the first derivative of the advanced products for
$|t|/\beta\le1$. In particular $B_A$ has an extra factor $b$.
For the gain the difference from the interchange clock has a factor
$b$ by subtracting the time-zero products, with the Gaussian integral
at zero equal to one. The following loose accounting bounds all
the fixed-order constants used here by $B_d$ (before products of
separate inequalities). The expansions just described with at most
two field commutators or one field and one matrix commutator have
at most four marked paths, including a possible time derivative.
One can bound their coefficient sums by
\[
 (10^8(q+1))^{40}
 \prod_{\rm paths}\sum_{n\ge0}(n+10)^{12}
             (10^8 q^2 b(1+|t|))^n/n!
\]
times the extracted factors and at most $(1+|t|)^8$, where $|t|$
can be replaced by the sum of absolute times and imaginary shifts.
Indeed each differentiation of a word of length at most $3n+4$
costs at most that many choices, touched sites and route lengths cost
at most $2n+4$ each, and one may bound the norms of unmarked letters
by 4, also after right multiplication. Initial differentiated factors
cost at most $10^6(q+1)^2$ each. For time-zero subtractions use the
integrated derivative, retaining its $b$. Use
$(n+10)^{12}\le 10^{24}2^n$ and the exponential series.
The remaining integrals are Gaussian, or have tail $4e^{-2\pi|t|}$
in \eqref{eq:coherent}. An extra real modular time $u$ costs at most $C e^{|u|/2}$
after absorbing the polynomial. Here one may absorb all fixed factors
in $10^{2000}(q+1)^{200}$. Thus infinite sums admit dominated
convergence in the use of \eqref{eq:local-pairings} by first using the bounds without $p$,
then taking the averaged limit. In particular there is no requirement
that \eqref{eq:local-pairings} hold for supports growing with $L$. Equations~\eqref{eq:dissipation} and the
time-zero differences also give $E_0(X)\le 4\mathcal J(X)$ in \eqref{eq:lower-range}
by reverse triangle. The argument works after integration over $X$.

\paragraph{Reduction to the measured drift.}
To prove \eqref{eq:weak-drift}, for each seed split the field into its part on
the seed support and the remaining part, after subtracting $h_i Q$
in unnormalized units. For the remaining part $F$, $[A,F]=0$ for
the time-zero seed. The following argument ensures summability even
though the field itself need not have bounded norm. Write
\[
 \operatorname{Tr}\sigma X^* G_i(F) X=
 \operatorname{Tr}\sigma X^*[G_i(F),X]
       -\mathcal E_i(\Omega^{-1}X^*X\Omega,F).
\]
The first term uses the product rule on
$G_i(F)=\int w(J^*[F,J]+[J^*,F]J)/2+i[B_i,F]$.
There is a factor $b$ since the marked commutator starts at zero
at this seed. The zeroth-order contribution of the scalar part of
a jump can be combined with its adjoint or left in that formula, since
every nonzero term of the first time derivative of $[F,J]$ contains
at least two shifted letters by the product rule on the seed derivative,
using $[n_j,D]$ as a difference of products of shifted letters.
The same holds for the coherent term by \eqref{eq:coherent}. After commuting through
$X$ there is thus still a shifted letter.

For the second term use exactly the multiplier identity \eqref{eq:phase} for
this single seed. The polarized form under its integral is
\[
 \tfrac14\int w\,\operatorname{Tr}\sigma
 \{[J,U]^*[J,V]+[J,V^*]^*[J,U^*]\},
\]
where $U,V$ are the two indicated arguments rotated by the two real
times of \eqref{eq:phase}. Move the common real rotation of $U$ and the two
powers of $\Omega$ off $X^*X$ by cyclicity. The result consists
of terms with $[D,X^*X]$ and a modular conjugate of a rotated
field commutator. For example
$[J,U]^*=\Omega\,\tau_s([X^*X,\tau_{-s}(\Omega^{-1}J^*\Omega)])\Omega^{-1}$
for the first rotation $s$. The other factor, after undoing its real
rotation, is a commutator of $F$ with a time-translated jump.
It has the factor $b$ and a shifted letter by the preceding path
bounds. Expand $[D,X^*X]$ by the product rule and take adjoints
where needed. The two applications of Cauchy--Schwarz are over the
paths and then over seeds, testing the marked matrix commutator
against $X$ with the other factors. The coefficient bounds and \eqref{eq:local-pairings}
give total cost at most $B_d b M(h)\sqrt e/L$, including both terms.
In this estimate the path weights are the field differences from
the anchor, set to zero on the original support. Along an edge the
new difference is bounded by the old one plus the two endpoint
corrections on the original support. These corrections cost at most
two further nearest-neighbor differences. The exponential tails of
the two phases in \eqref{eq:phase} cover their real-time growth. This argument
avoids multiplying a nonlocalized field by a small per-seed error.

For the part on the seed support only a swap with $j=i+e_\alpha$
contributes, with coefficient $(h_j-h_i)/\sqrt{pV}$ at $n_j$.
Use stationarity on $X^*n_j X$ and solve for the term with just
$G_i(n_j)$. Replace the other terms of the product rule by their
time-zero expressions \emph{keeping the expectation $\sigma$}. Their
difference has cost at most $B_d b M(h)\sqrt e/L$ by the same bounds applied to $(G_i X)^*n_j X$, its adjoint, and the jump cross
terms with a commutator on $X$ or its adjoint. Every term has a
remaining shifted letter from $n_j$ or its commutator. For a product
of two differentiated $X$ factors one may expand one commutator
without estimating its derivative. The resulting time-zero expression
is exactly
\[
 \operatorname{Tr}\sigma\{X^* S_e n_j S_e X-S_e X^* n_j X S_e\}.
\]
Here $e$ as an edge index is distinct from the energy $e$.
With $a^2$ the averaged squared row length divided by $\pi$, \eqref{eq:dressed-swap}
changes this, after integration, to
$\pi[n_i(a^2-(a^2)^e)]$ at total cost at most
$B_d b M(h)\sqrt e/L$. Indeed the second term before replacement is
$\sum_\eta \eta_j\langle\|U_e u_\eta\|^2\rangle$.
Rowwise Cauchy--Schwarz in \eqref{eq:dressed-swap} retains
$\sum_{i,\alpha}(h_j-h_i)^2\pi(\eta_j a^2)$ in the first factor.
For a fixed test the rescaled weights $L^2(h_j-h_i)^2$ are uniformly
bounded on our finite mode list. Applying \eqref{eq:local-pairings} to
these weights and undoing the scaling gives the bound
$(p+o(1))\sum_{i,\alpha}(h_j-h_i)^2$.

\paragraph{Exchange along the marked lines.}
For any fixed positive
direction write $\ell_i=h_{i+1}-h_i$ on its lines. Replace the
nearest-neighbor term by
\[
 \mathbb E\,1_{\{i\ {\rm free}\}}\eta_i
                  (a^2-(a^2)^{i,i+r}),
\]
using the cyclic successor, with $r=L$ for a sole free site and zero
contribution from a line with no free sites.
The error in the weighted sum with divisor $\sqrt{pV}$ is at most
$B_d b^{1/4} M(h)\sqrt e/(10L)$. Here and in the rest of this proof
one may strengthen the marked-set parameter in \eqref{eq:clusters} to
$b_1=b^{-1/3}/(100q^2)$ by the walk estimate there.
The omitted adjacent terms have conditional marking probability
$\le2/b_1$. A gap of length $r>1$ costs $b_1^{-(r-1)}$.
Telescope $a-a^{i,i+r}$ by the straight transposition with squared
norm cost per prefix at most $e^{0.1r}$. Pair it with
$\eta_i(a+a^{i,i+r})$ using Cauchy--Schwarz. Changing variables
in the latter costs a bounded ratio for the final transposition,
with a particle required at one endpoint. Weighted summation gives
the factor $\sqrt{p+o(1)}$ by \eqref{eq:local-pairings} for each fixed $r$. For the first
factor use \eqref{eq:row-bounds} and the length $2r$ bound. The series
$\sum_{r\ge2}2r e^{0.1r}b_1^{-(r-1)}$ is $O(1/b_1)$, with the same
summable majorant before the averaged limit if the factor $\sqrt p$
is dropped. The constants in \eqref{eq:row-bounds} here can be taken below $10^{10}(q+1)^4$
by \eqref{eq:graded-form}--\eqref{eq:log-column}, \eqref{eq:imaginary}, and the displayed row comparison.

Given the marks, the last expression is the expectation of
$1_{\{i\ {\rm free}\}}(\eta_i-\eta_{i+r})a^2$ by interchange.
Subtract the ordinary time-zero drift $\pi((\eta_i-\eta_{i+1})a^2)$.
After telescoping, the resulting unnormalized function of the bits,
before multiplication by $a^2$, is
\[
 W=\sum_i\eta_i\{\mathbb E[1_{\{i\ {\rm free}\}}
           (\ell_i-\ell_{{\rm prev}(i)})\mid\eta]-(\ell_i-\ell_{i-1})\}.
\]
It has mean zero by stationarity of the marks under translations
and uniform one-point expectations. We need the pairing with $a^2$,
not just its equilibrium variance. The bit oscillations obey a
convolution bound
\begin{equation}\label{eq:oscillation}
 \delta_j W\le \sum_i K(j-i)|\ell_i-\ell_{i-1}|,\qquad
 \sum K\le 10^5(q+1)^4/b_1 .
\end{equation}
To verify this expand the difference from the predecessor into
successive first differences of $\ell$. The coefficient at distance
zero differs by the probability of a bad site. Each subsequent
coefficient requires $s\ge1$ specified bad sites and one free site,
so is bounded by $b_1^{-s}$. For its oscillation couple the marks
with the same uniform variables. A change requires some set $S$
meeting these $s+1$ sites and containing the flipped site, with
probability at most $2\|\phi_S\|_\infty$, and the remaining prescribed
bad sites outside $S$ must be covered. The latter costs at most
$2b_1^{-s+|S|}$ by conditioning on the changed mark, using the two
marginal laws. For summation over the flipped site use \eqref{eq:clusters} with
$2b_1$ (also allowed) to pay $|S|$. At distance zero use directly
$\sum_{S\ni i}2|S|\|\phi_S\|_\infty$. Including the factor $\eta_i$
and summing the geometric series gives \eqref{eq:oscillation}.
It matters here that we need a bound in terms of the \emph{first}
derivative of the test, uniformly in a fixed, but possibly very long,
list of modes. We prove the following replacement for this purpose.
For a local bit function $f$ set
$\alpha(f)=\sum_x\operatorname{Cov}_\mu(f,n_x)/\chi$.
For bounded smooth weights $v$ of zero discrete sum, with uniformly
bounded first derivatives, we have
\begin{equation}\label{eq:replacement}
 \frac1{\sqrt V}\pi\left[a^2\sum_i v_i\theta_i(f-\alpha(f)n_0)\right]
          =o(L\sqrt{e'}).
\end{equation}
The additive logarithm in $L\sqrt{e'}$ simplifies conditioning. It
suffices that $\pi a^2=1$, $D(\pi a^2\|\pi)\le C_p L^2e$ and
$\sum\pi|\nabla a|^2\le C e$, as above.

Here are details. First take fixed finite support and subtract the
grand mean as well as the linear projection, writing $g$ for the result.
In a cube $B$ of side $l$ sum the interior translates of $g$ to obtain
$S_B$, omitting a fixed collar. Set
$U_B=\mathbb E_\mu(S_B\mid N_B,\eta_{B^c})$. We have
$\mu U_B^2=o(l^d)$. To check this, at fixed exterior use the grand
canonical measure in the box with interactions \eqref{eq:clusters} meeting it. Its
log generating function for the count and $S_B$ is analytic on a
fixed bidisk after subtracting its constant, with absolute cluster
bounds proportional to $|B|$. One can see this by expanding
$e^{\phi_S}=1+(e^{\phi_S}-1)$ under the independent bit law, and
likewise for the translates of $g$ with a small complex coefficient.
To apply the connected-component and tree proof of Section~\ref{sec:5} and
bound the connected families of selected sets, root at a specified
site and attach intersecting sets by trees as there, using
$\sum_{S\ni x}e^{4|S|}\|e^{\phi_S}-1\|\le 10^{-2}$ by \eqref{eq:lower-range}
and then choosing the extra coefficient so the same sum for its
terms is $\le10^{-2}$. This leaves two units of exponential weight
for the polymer logarithm and the complex one-bit functional.
One can retain the outside sites of crossing interactions in their
envelopes. The same argument shows that normalized covariances
converge to the bulk covariance sums uniformly in the exterior by
discarding a fixed boundary collar and then increasing it. In
particular the normalized cross covariance tends to zero.
The conditional mean of $S_B$ has variance $O(l^{d-1})$ over the
exterior by the one-bit influence coupling because the change due to an
outside bit is bounded by the sum over interior sites of exponentially
decaying influences, whose squares sum to $O(l^{d-1})$. Its mean is
zero.

For the conditional count inversion, the marked-site estimate \eqref{eq:characteristic}
still holds inside the box under pinnings. For the centered $S_B$
inserted once, divide by $\sqrt{|B|}$ and differentiate the analytic
expansion in the extra coefficient. At $\theta=u/\sqrt{|B|}$ the
centered insertion tends to zero because the limiting cross
covariance is zero. For $|\theta|$ in the fixed small disk the
bound is $C|u|e^{-c u^2}$ by the mixed derivative bound. Outside
the disk discard the bounded support of each insertion from the
free bits in \eqref{eq:characteristic}, giving an exponentially small error even after
summing. Thus the centered conditional expectation divided by
$\sqrt{|B|}$ tends uniformly to zero for counts within any fixed
number of standard deviations, by the positive local normal limit.
The fourth centered moment is $O(|B|^2)$ by the analytic bound.
Cauchy--Schwarz and Chebyshev remove the count tails. This proves
the claim on $U_B$.

Let $n_B$ be the number of translates retained in $S_B$ after omitting
the collar. We average over overlapping boxes by summing translates of
$U_B/n_B$. Their sum of absolute covariances in the
grand law is $o(1)$ as $l\to\infty$. Indeed shifts within $4dl$
cost $O(l^d)o(l^d)$ before division by the squared volume. Farther
away truncate the dependence on exterior bits at a quarter of the
separation, at polynomial-in-$l$ cost times an exponential. This
follows by discarding the longer crossing interactions in the
conditional ratios. For the remaining supports use the disagreement
coupling or condition on one support to bound the covariance by a
polynomial in the separation times an exponential. For fixed $l$
the same bounds apply on tori using the torus conditional mean.
Replacing $S_B$ by $U_B$ in the normalized weighted sum costs
$O_{l,p}(\sqrt e)$. To see this, fix the exterior and count and solve the
bounded finite-box Poisson equation for their difference on the
box slice. The inverse is uniformly bounded for fixed $l$ by
the gap in Section~\ref{sec:9A} and the positive minimum conditional mass.
Pair against $a^2$, sum the square-root differences and use the
bounded overlap of boxes. Replacing the weights by their box averages
incurs $O_{l,p}(L^{-1})(L\sqrt{e'} )$ by the oscillation martingale
bound and entropy, since the coefficient errors are $O_l(1/L)$
and their sum is zero.

For fixed $l$, approximate $U_B$ by a cylinder in the norm given by
the sum of bit oscillations and sup norm. The tail vanishes in this
norm by the same exponential estimate, since the sites inside the
truncation contribute at most its volume times the sup error. With
zero-sum weights the error after division by $\sqrt V$ is at most
$C_p L\sqrt{e'}$ times this norm, by the grand martingale estimate
and conditioning. For the fixed cylinder the log moment of its
centered normalized sum at parameter $t$ is at most
$(\epsilon_l+o(1))t^2+O_l(|t|^3/\sqrt V)$ for $|t|=o(\sqrt V)$,
where $\epsilon_l\to0$ if the cylinder is chosen sufficiently
accurately. This is the same connected expansion with small extra
coefficients, and the covariance bound just proved (approximation
errors have small variance by the martingale estimate). At
$t=\pm K L\sqrt{e'}$ for fixed $K$, conditioning costs $O(\log V)$.
The relative entropy inequality, followed by $l\to\infty$ and then
$K\to\infty$, proves \eqref{eq:replacement}. It extends to the local limits with
summably small oscillation tails here. Indeed, the susceptibility bound
$\chi\ge p/4$ of Section~\ref{sec:8} gives $|\alpha(f)|\le 20\sum\delta_i f$
once we expose a single bit and retain its variance $p(1-p)$ in the
influence coupling.

Expand $W$ as a sum of second differences of $h$ times translates
of one function, as in \eqref{eq:oscillation}. This function has oscillation sum at
most $10^5(q+1)^4/b_1$. For each fixed truncation of the gaps and
of the marks its torus coefficients converge exponentially to the
bulk ones by \eqref{eq:clusters}. The omitted tails tend uniformly to zero in
oscillation sum by the proof of \eqref{eq:oscillation}. Apply \eqref{eq:replacement} with weights
$L^2(\ell_i-\ell_{i-1})$. It follows that the measured marked drift
in a direction is $(1+\alpha)$ times the ordinary measured Laplacian
drift in that direction plus $o(\sqrt{e'}/L)$, with
$|\alpha|\le 2\cdot10^6(q+1)^4/b_1$.
The marked drift itself is at most $B_d^{1/2}M(h)\sqrt e/L$ in
absolute value by the same straight-path estimate including length
one. Thus we can divide by $1+\alpha$. The symmetry of axes gives
the same coefficient for all directions. Together these estimates
prove the first bound in \eqref{eq:weak-drift}, including its uniformity on the unit
sphere of a fixed mode list by linearity. Without the smallness
conditions the rough bound follows directly by the complete exchange
Poisson estimate on $W$ with \eqref{eq:oscillation}, \eqref{eq:routes} and \eqref{eq:row-bounds}, allowing the norm
of the second derivatives on the fixed list. No small coefficient
is needed in that bound.

\paragraph{The modular estimate.}
For the second line of \eqref{eq:weak-drift}, first move $R_h$ across $X$. The commutator
cost is at most $B_d b M(h)\sqrt e/L$ by the product estimates since
in $R_h$ differences from time zero supply a $b$, and each term
has at least two shifted letters, as in the proof for $F$ above.
For a modular conjugation use the scalar identity
\[
 \frac{e^{zx}-1}{e^x-1}
  =z\int_0^1 e^{(tz-1/2)x}\,dt\,\frac{x}{2\sinh(x/2)} .
\]
The last multiplier averages real modular rotations with density
$(\pi/2)\operatorname{sech}^2(\pi t)$, by the substitution
$u=e^{2\pi t}$ and integration of $u^{ix/(2\pi)}/(1+u)^2$
using the scalar integral of Section~\ref{sec:9F}. Apply the ratio to $R_h$
in the energy basis, with $x$ a log eigenvalue difference of $\sigma$,
obtaining $D$. Then for $Y=X^*X$,
$\operatorname{Tr}\sigma Y(\sigma D\sigma^{-1}-D)=
\operatorname{Tr}\sigma[D,Y]$. Expand the commutator on $X$ and
$X^*$ and use the same product bounds, including the extra rotations.
This proves \eqref{eq:weak-drift}.

\subsection{An exponential test on one diffusive interval}\label{sec:9H}

Set $\kappa=1/(10^5(d+1)^2)$ and take
$L^\kappa\le A\le L^{2\kappa}$, $T=\log(2)/(4\pi^2)$.
For an endpoint $0\le u\le T$ let $h(t)$ on $0\le t\le u$ be the
backward lattice heat test on our list with final Euclidean coefficient
norm one. Thus $F=Z(h(t))$ satisfies
$\partial_{\rm micro}F=-G^0 F$. The lattice rates on diffusive
time are $4L^2\sum_\alpha\sin^2(\pi k_\alpha/L)$, so the coefficient
norm is at most one and $\int_0^u M(h(t))^2dt\le1$ for large $L$.
Write $r=B_d^{-10} A$, $a=B_d^{-15}$.
We use the following estimate for a complex variable $|z|\le r$.
For each jump $J$ and the no-jump coefficient $d_i=-R_i/2-iB_i$
replace $D=J,d_i$ by
\begin{equation}\label{eq:taylor}
 D_z=\sum_{n=0}^{N}\frac{z^n}{n!}\operatorname{ad}_F^n D,\qquad
 N=\lfloor L^{6\kappa}\rfloor.
\end{equation}
For the positive evolution we pair $D_z$ on the left with $D_z^*$ on
the right, including the extra no-jump term $z\partial_{\rm micro}F$
and its adjoint. The product argument of Section~\ref{sec:2} gives
positivity, not trace preservation. For any nonzero positive input
and the resulting unnormalized matrix $\rho_z$,
\begin{equation}\label{eq:tilted-moment}
 \log T_a(\rho_z(u))\le\log T_a(\rho_z(0))+ B_d^5 r^2+o(A^2).
\end{equation}
All $o$ estimates in this part are uniform on the indicated ranges for
fixed parameters. We give the derivation because an extensive error
in \eqref{eq:tilted-moment} would not give a mixing lower bound.

First we justify the truncation estimates. The $n$-fold commutators
in \eqref{eq:taylor} in operator norm, also after any fixed modular conjugations
with real exponent of modulus $\le 5$, are bounded for $n\ge1$ by
\begin{equation}\label{eq:nested-commutators}
 \left(\frac{C_{p,\mathcal H}(n+1)^{3d+6}}{L\sqrt V}\right)^n .
\end{equation}
For the ordinary norm use the neutral ball differences in Section~\ref{sec:3},
subtracting the value of the field at the anchor in every commutator.
For conjugated norms apply the conjugation first so that the seed and
single-site charges have exponential ball tails by \eqref{eq:imaginary} and real-time
propagation, also in \eqref{eq:coherent} by the argument there. The conjugated
site terms sum to $Q$ before weighting, so the same subtraction works.
At each step only balls meeting the accumulated support contribute.
For prescribed radii $r_0,\ldots,r_n$ there are at most
$(C(1+\sum r_j+n))^{dn}$ choices of anchors, and each coefficient
difference costs at most $C_{\mathcal H}(1+\sum r_j+n)/(L\sqrt{pV})$.
Sum with the exponential tails, reserving half the exponent for
summability and bounding the remaining power by its maximum. This
proves \eqref{eq:nested-commutators} also for adjoints. The sum from degree three onward
is $O_{p,\mathcal H}((r/(L\sqrt V))^3)$ per seed. To prove this for $n\ge4$,
absorb $(n+1)^{(3d+6)n}$ into a geometric bound on the excess
$n-3$ factors, using $n\le L^{6\kappa}$. Degree two costs
$O_{p,\mathcal H}((r/(L\sqrt V))^2)$. For imaginary $z$ the
difference from the exact unitary conjugation is bounded by the next
Taylor term using the integral remainder and \eqref{eq:nested-commutators}. The same bound
holds for any fixed multiple of $r$. The total trace-norm error in
the corresponding two-sided evolution on imaginary arguments with
the \emph{same} analytic variable on both sides is $e^{-L^{5\kappa}}$
or smaller on bounded diffusive intervals. Indeed the exact propagator
acts by unitary multipliers at the two ends and the true channel
between them, a trace-norm contraction also for non-Hermitian inputs
by duality. Duhamel's formula and the exponential series then bound the perturbation.
The added time derivative is exact since these fields commute.

For \eqref{eq:tilted-moment} write $K=J_z-J$. Split the new observable generator as
$\widetilde G(Y)+H^*Y+YH$ with
\begin{equation}\label{eq:tilted-generator}
 \begin{split}
 \widetilde G(Y)-G(Y)&=\sum\{[J^*,Y]K+K^*[Y,J]+K^*YK-\tfrac12\{K^*K,Y\}\},\\
 H&=z\partial_{\rm micro}F+\sum(d_{i,z}-d_i)
                +\sum(J^* K+\tfrac12 K^*K)=zR_h+H_2 .
 \end{split}
\end{equation}
Jump sums include their measures. The linear identity follows from
$J^*[F,J]+[F,d_i]=G_i F$ after integration. The unital part has
jump squares for $J+K$. Apply the variational derivative \eqref{eq:petz-decay} with
$\widetilde G$. The extra unital stationarity defect is
$a\int_*\operatorname{Tr}\sigma(\widetilde G-G)(X_s^*X_s)$
in the log derivative. The other contribution is
\begin{equation}\label{eq:tilted-trace}
 2\Re\,T_a^{-1}\int\operatorname{Tr}\rho (X_s+X_s^*-X_sX_s^*)H\,d\nu
 =2\Re\left\{T_a^{-1}\operatorname{Tr}\rho^{1+a}\sigma^{-a} H
             +a\int_*\operatorname{Tr}\sigma X_s^*H X_s\right\}.
\end{equation}
The identity follows from the optimizer equation
$\rho(1-X_s)=sX_s\sigma$ and the scalar integral for $X_s$.
For the first trace set $P=\sigma^{-a/2}\rho^{1+a}\sigma^{-a/2}/T_a$.
In an eigenbasis of $\sigma$, put $x=\log(\sigma_i/\sigma_j)$ for
entry $ij$. Partial fractions in $s$ and the integral in
Section~\ref{sec:9F} give
\[
  \left(\int_*\Omega X_s^*X_s\Omega\right)_{ij}
     =P_{ij}\frac{\sinh(ax/2)}{a\sinh(x/2)} .
\]
The multiplier is one at $x=0$ by continuity. Its inverse is
\[
 \int_{-1/2}^{1/2}e^{t x}\,dt\,\frac{ax}{2\sinh(ax/2)}.
\]
Thus the first term of \eqref{eq:tilted-trace} inside braces equals an average of
$\int_*\operatorname{Tr}\sigma X_s^*X_s\sigma^w H\sigma^{-w}$
with $|{\rm Re}\,w|\le2$ and imaginary part of density
$(\pi/(2a))\operatorname{sech}^2(\pi t/a)$.
Indeed the trace against $P$ uses $\sigma^{-a/2}H\sigma^{a/2}$
and converting the sandwiched moment back adds a half power.
No condition number of the Gibbs state enters here.

At each time we evaluate $I=I_a$ and the static information bounds on
$\rho_z/\operatorname{Tr}\rho_z$. The derivative is still that of
$\log T_a(\rho_z)$, including the derivative of
$(1+a)\log\operatorname{Tr}\rho_z$. If $I\le L^{-3/2}$ then
\eqref{eq:local-pairings} is applicable by
$e\le4I$, including in dimension one. With $D=r M(h)/L$,
the contribution of $H_2$ to \eqref{eq:tilted-trace} is at most
$B_d D^2+o(r^2/L^2)$. The sum of the squared right norms, integrated
with $\int_*$, of $K X_s$, $X_s K$ and the corresponding adjoint
letters and conjugates with real exponents up to two is bounded by
$B_d D^2+o(r^2/L^2)$. To see the first claim, order two in \eqref{eq:tilted-generator}
has either two first field commutators or a double field commutator.
Each has two field differences and at least two shifted letters after
expanding the commutators, since a field commutator starts with a
commutator with $n_j$, and a scalar drops out. The estimates before
\eqref{eq:weak-drift} with \eqref{eq:local-pairings} therefore cancel the divisor $p$ in the product of
field differences. In the second claim square the first-order terms
and apply the identical argument. Terms of higher total order cost
$O_{p,\mathcal H}(V(r/(L\sqrt V))^3)=o(r^2/L^2)$ by \eqref{eq:nested-commutators}, also for
the integrated inverse multiplier by real-time isometry. In the
unital defect expand $[J^*,X^*X]$ by the product rule. The single
commutator on $X$ or its adjoint costs $C\sqrt I$ by Section~\ref{sec:4} and
the vector bounds for $J,J^*$. The remaining $K$ tests this against
one of the just bounded vectors, with at most one extra power of
$\sigma$ by cyclicity. The quadratic part uses the same squared
bounds. Finally $\int_*\sum\|[J+K,X_s]\|_r^2\ge I/2-
2\int_*\sum\|[K,X_s]\|_r^2$. Thus the log derivative is bounded by
\[
 -a I/2+B_d^2 a D\sqrt I+
 10 B_d^3 b^{1/4}D\big(2\sqrt I+L^{-1}\log(2V)\big)
 +2B_d^2 D^2+o(r^2/L^2),
\]
where an $o(r/L)\sqrt I$ error can instead be absorbed with $aI/16$.
For $I>L^{-3/2}$ use the rough forms of the bounds with constants
depending on the fixed parameters and $r/L$ instead of $D$.
Since $r/L=o(L^{-3/4})$, the negative term dominates for large $L$.
All convergence assertions in the small range are uniform by applying
the arguments to arbitrary sequences in that range. Completing the
square, using $a=B_d^{-15}$, $b<B_d^{-1000}$ and integrating over
microscopic time proves \eqref{eq:tilted-moment}.

\subsection{Probability bounds from exponential tests}\label{sec:9I}

We give some details about analytic continuation. A large real exponential
of a field need not preserve the operator domain of a uniform modular
estimate. In \eqref{eq:taylor} only a finite Taylor polynomial is used. The next
preparation restricts modular frequencies at the initial endpoint as
well. This avoids making a uniform locality assertion for large real
exponentials of a quasi-local jump.

Let $\mathbf Z$ be the chosen real mode vector. Write $K_0=10^{12}$.
Suppose an initial probability matrix $\rho$ satisfies
\begin{equation}\label{eq:input}
 \rho\le e^{K_0 A^2}\sigma,\qquad
 \mathbb P_\rho\{|\mathbf Z-m|>0.002 A\}\le \epsilon_L,\qquad |m|\le2A.
\end{equation}
For now suppose $\epsilon_L$ is exponentially small in $A^2$ with
any fixed positive exponent. We will also use a variant for branching
into smaller boxes below. Let $\phi$ be the convolution on the fixed
mode space of the indicator of the ball of radius $0.003 A$ with
the standard Gaussian. The actual input to the interval is
$\rho'=\phi(\mathbf Z-m)\rho\phi(\mathbf Z-m)$ normalized.
Its trace-norm distance to $\rho$ is $O(\sqrt{\epsilon_L}+e^{-c A^2})$
by Hilbert--Schmidt Cauchy--Schwarz. We claim for all $0\le u\le T$
\begin{equation}\label{eq:concentration}
 \mathbb P_{\rho'(u)}
 \{|\mathbf Z-S(u)m|>0.02 A\}\le e^{-c_* A^2},
\end{equation}
where $S(u)$ is the exact lattice heat multiplier on the list and
$c_*>0$ is fixed. Below we will use a frequency-restricted form
of the input at $z=0$, equally close, to retain domination by $\sigma$.

For the initial test put
$P_z=\phi(\mathbf Z-m)\exp(z h(0)\cdot(\mathbf Z-m))$, identifying
$h$ with its coefficient vector. Its sup norm for $|z|\le r$ is
at most $\exp(0.003 A r+r^2/2)$ by the Gaussian integral.
Take a smooth real even multiplier $b_*(x)$ equal to 1 for $|x|\le1$,
zero for $|x|\ge2$, between zero and one, and apply
$b_*(\operatorname{ad}_{\log\sigma}/R)$ to $P_z$ to obtain $P_z^\circ$,
where $R=10 K_0 A^2$. The operator norm costs a fixed factor by
Fourier integration against real modular rotations. The conjugated
norm $\|\sigma^{-1/2}P_z^\circ\sigma^{1/2}\|$ costs at most
$C(1+R)^2 e^R$ times the original sup norm by bounding, for the rescaled
multiplier with the additional factor $e^{-Rx/2}$, the Fourier
integral by its function and second derivative $L^1$ norms.

For purely imaginary $z$ in this range
\begin{equation}\label{eq:frequency-cut}
 \|(P_z^\circ-P_z)\Omega\|_{\rm HS}\le e^{-2 K_0 A^2}.
\end{equation}
In fact for $U=\exp(i v\cdot\mathbf Z)$ with $|v|\le C A$, fixed $C$,
both $ \|\sigma^{\pm1} U\sigma^{\mp1}\|_r^2$
are bounded by $C'\sqrt V \exp(C' |v|^2/L^2)$.
To check this, the trace after cycling is a product of two exponentials
of the Hamiltonian and its rotation by $U$, with time coefficients
summing to $-\beta$ and absolute sum at most $5\beta$. For instance
the plus sign gives $\operatorname{Tr}\sigma^{-1}U^*\sigma^2 U$.
Their grand trace with the chemical weight for the total charge
dominates the sector numerator because every sector trace is nonnegative.
The cost of conditioning is $O(\sqrt V)$. In the grand trace each
rotated hopping has phase difference at most
$C_{p,\mathcal H}|v|/(L\sqrt V)$. With a complex scalar varying
these phases, the ordered-word proof of Section~\ref{sec:5} applies unchanged
to the two consecutive exponential series, using the sum of absolute
time coefficients and increasing each bond bound by $e$ for phase
modulus at most one. The first derivative of the trace at zero is
zero by cyclicity (or transpose symmetry). The logarithm changes by
at most $C V$ times the squared maximal phase by Cauchy's estimate,
proving the claim. Projecting onto log frequencies above $R$ now
costs $e^{-R}$ in right norm. The Fourier transform of $\phi$ is
bounded by $C_{\mathcal H} A^{|\mathcal H|}e^{-|v|^2/2}$ with the
chosen normalization of the transform. The extra imaginary plane
wave just shifts the frequency by at most $r$. Split the integral at
$|v|=10\sqrt{K_0} A$ and use the trivial right norm bound for the
remainder. This proves \eqref{eq:frequency-cut}. The same argument holds with
$\phi$ replaced by a convolution of the indicator of any measurable subset of the ball.

Prepare $P_0^\circ\rho (P_0^\circ)^*$ normalized as the common
input $\rho''$. It is within $e^{-K_0 A^2}$ in trace norm of $\rho'$
by \eqref{eq:frequency-cut}, \eqref{eq:input}, and it is dominated by $e^{30K_0 A^2}\sigma$ by
the conjugated norm estimate. This domination persists by positivity.
For analytic continuation the pairing is different. We use $P_z^\circ$
on the left and $(P_{\bar z}^\circ)^*$ on the right, and pair each
$D_z$ of \eqref{eq:taylor} with $(D_{\bar z})^*$, likewise for the
extra no-jump term. The trace at time $u$ divided by the initial
normalization at zero defines $\Psi(z)$. It is entire by finite-dimensional
power series; the mixed evolution need not be positive. On imaginary arguments
we have, by \eqref{eq:taylor}, \eqref{eq:frequency-cut}, and the commuting endpoint fields,
\begin{equation}\label{eq:characteristic-tilt}
 \Psi(iy)=\mathbb E_{\rho''(u)}
   e^{2iy(h(u)\cdot\mathbf Z-h(0)\cdot m)}+O(e^{-c K_0 A^2}),
 \quad |y|\le r.
\end{equation}
Indeed the exact imaginary two-sided evolution is obtained by
multiplying the evolved input on both sides by $e^{iyF(t)}$,
undoing these multipliers at the starting endpoint. This also
explains the factor two in \eqref{eq:characteristic-tilt}.

On the full disk $|z|\le r$ the geometric mean of the traces of the
two separate positive evolutions at $z$ and $\bar z$ bounds the modulus
of the analytic mixed trace by Cauchy--Schwarz in the gain expansion with
the same jump times and indices on both sides. For a positive
matrix $D$, $(\operatorname{Tr} D)^{1+a}\le T_a(D)$ by scalar
Jensen in the mixed eigenbases. If $D\le M\sigma$ then
$T_a(D)\le M^a\operatorname{Tr} D$ by log convexity between 0 and
1 and $\operatorname{Tr}D^2\sigma^{-1}\le M\operatorname{Tr} D$.
The two initial positive evolutions have trace at most
$C e^{0.006 Ar+r^2}$ and domination constant at most $e^{30 K_0 A^2}$.
Thus \eqref{eq:tilted-moment} gives
\begin{equation}\label{eq:disk}
 |\Psi(z)|\le \exp(0.007 A r)
\end{equation}
for large $L$. This calculation uses $30 K_0 a\ll B_d^{-10}$
and $B_d^5 r^2\ll A r$.

For clarity, here is the Fourier step giving an exponential probability
from this disk information alone. Smooth the real random variable
in \eqref{eq:characteristic-tilt} (without the factor two) by a centered Gaussian with variance
$v_0=A/(80 r)$, a fixed constant. Its density is the inverse integral
of the characteristic function times $e^{-2v_0 y^2}$, with phase
$e^{-2iyx}$ and normalization $1/\pi$. Discard $|y|>0.8r$ and
use \eqref{eq:characteristic-tilt}, at cost $O(e^{-c A r})$ uniformly in $x$. For
$x\ge0.015 A$ move the integral of $\Psi(z)e^{2v_0 z^2-2zx}$
from the imaginary segment to real part $0.5r$. The bound on the
horizontal segments has exponent at most
$(0.007+0.00625-0.016)Ar$, and on the displaced segment at most
$(0.007+0.00625-0.015)Ar$. Both are negative, and reflection gives
the other tail. Integrating up to twice the deterministic support
bound $C_{p,\mathcal H}\sqrt V$ costs only a polynomial, and the
remaining smoothed tail is bounded by the Gaussian tail. An independent
Gaussian is nonnegative with probability $1/2$, so the same tail
estimate up to a factor two holds before smoothing. A fixed finite
net of unit vectors with covering radius $1/4$ proves \eqref{eq:concentration}, for
example with $c_*=B_d^{-11}$. The proof works unchanged when
$\epsilon_L=o(1)$, since its only use was a lower bound on the
normalization at zero. The error in \emph{replacing} the input is then
$O(\sqrt{\epsilon_L}+e^{-c A^2})$.

\subsubsection*{Restoring domination and dividing the output by measured fields}

Fixing $\epsilon$ in \eqref{eq:finite-modes} so that
$30 K_0 e^{-0.98T/\epsilon}<1$ fixes the mode list independently of
$L$. The preceding bounds for unit heat
tests used their integrated squared first derivatives, allowing this
order of choices. Let $\rho_t$ be the true evolution from $\rho''$.
For any event projection $P_E$ in the occupation basis, the probability
$q$ of Section~\ref{sec:9F} satisfies, at order $0<b'<1/4$,
\[
 q(E)\le(\operatorname{Tr}\rho_t P_E)^{1-b'}
                (\operatorname{Tr}\rho_t^2\sigma^{-1})^{b'} .
\]
Indeed use the Fourier representation there and interpolate
$P_E\rho_t^{(1+z)/2}\sigma^{-z/2}$ in Hilbert--Schmidt norm on the
strip $0\le{\rm Re}\,z\le1$. The squared boundary bounds are the
two displayed quantities, the second by removing $P_E$. The scalar
strip bound follows by testing a unit Hilbert--Schmidt vector, dividing
by the geometric interpolation of the boundary constants and applying
the maximum principle on rectangles with a factor $e^{\delta(z^2-1)}$,
then letting $\delta\downarrow0$. Also $T_{b'}\ge1$.
With $b'=B_d^{-14}$ we have $30K_0 b'\ll c_*$. By \eqref{eq:concentration} and
domination, $q$ has exponentially small mass off the $0.02 A$
ball there. Its probability of the exceptional block counts in \eqref{eq:finite-modes}
is exponentially small in $V$ by domination and the grand martingale
bound. Since $|\mathbf Z|\le C_{p,\mathcal H}\sqrt V$, \eqref{eq:petz-decay} and
\eqref{eq:finite-modes} on diffusive time imply
\begin{equation}\label{eq:reset}
 f=\log T_{b'}/b',\qquad
 f'\le-\epsilon^{-1}(f-10^6 A^2),\qquad
 f(t)\le 2\cdot10^6 A^2\quad (0.98T\le t\le T).
\end{equation}
For the last assertion use $f(0)\le30K_0 A^2$ and scalar integration.

Write $m_t(\eta)=(\rho_t)_{\eta\eta}$. Restricting the maximum in
Section~\ref{sec:9F} to diagonal matrices gives
$\sum m_t(m_t/\pi)^{b'}\le T_{b'}$. Consequently the measured mass
on $m_t/\pi>e^{10^7 A^2}$ is at most $e^{-b' A^2}$ in this last
interval. We explain why we may split this law into small boxes and
continue from the corresponding states. This step is essential since
an occupation measurement at an arbitrary time can disturb a state
substantially.

We integrate \eqref{eq:petz-decay}, divide by $a$ and pass to the limit
$a\downarrow0$ at fixed volume. The left endpoint bound is the relative entropy,
at most $30K_0 A^2$ by \eqref{eq:state-moment}. By the Fourier representation and Fatou
the integrated quantity controlled on the right is
\begin{equation}\label{eq:integrated-information}
 L^2\int_0^T E(t)\,dt\le 30K_0 A^2,\quad
 E(t)=\int_{\mathbb R}|k_0(v)|^2
       \mathcal J(\rho_t^{1/2+iv}\sigma^{-1/2-iv})\,dv .
\end{equation}
The squared Fourier normalization at zero is its continuous limit.
For these matrices $X_v$, $X_v\sigma X_v^*=\rho_t$ for every $v$.
Project onto a diagonal $f_v$ by \eqref{eq:projection}. Replacing $X_v\Omega$ by
$f_v\Omega$ and then by $\Omega f_v$ costs $C\sqrt{E(t)}$ in
integrated Hilbert--Schmidt norm by \eqref{eq:measured-gradient}, also valid for complex tests
by real and imaginary parts. On taking the products with their
adjoints and integrating, Cauchy--Schwarz shows
\begin{equation}\label{eq:measured-approximation}
 \|\rho_t-\Omega\operatorname{diag}(m_t/\pi)\Omega\|_1\le C\sqrt{E(t)}.
\end{equation}
For the replacement of $|f_v|^2$ by $m_t/\pi$ use the row lengths
before commuting through $\Omega$, whose squared differences in
$\ell^1$ cost at most twice the Hilbert--Schmidt error. The map from
a classical signed law to this sandwiched matrix is contractive from
$\ell^1$ to trace norm. Furthermore the joint experiment of drawing
$\eta$ with law $m_t$, then measuring the unit vector
$\Omega|\eta\rangle/\sqrt{\pi_\eta}$ at $\zeta$, has
\begin{equation}\label{eq:coupling-error}
 \mathbb P\{|\mathbf Z(\zeta)-\mathbf Z(\eta)|>\delta A\}
   \le C_\delta \left(\sqrt{E(t)}+E(t)+L^{-2}\right)
\end{equation}
for any fixed $\delta>0$. Indeed replace the input law by
$\int |k_0|^2\pi|f_v|^2$ as above. For a bounded smooth cutoff
$u$ in the rescaled mode vector $\mathbf Z/A$, the difference
multiplied by $f_v(\eta)$ in the matrix of $\Omega$ has squared
norm bounded by twice the squared norms of $[u f_v,\Omega]$ and
$u[f_v,\Omega]$. Equation~\eqref{eq:measured-gradient} and the discrete product rule bound
their integral by $C(E(t)+L^{-2})$ since a hop changes a mode by
$O(1/(L\sqrt V))$. Finitely many cutoffs suffice to separate pairs
at distance $\delta A$ in the ball $|\mathbf Z(\eta)|\le3 A$,
covering the outside in the second variable as well. The remaining
error from \eqref{eq:concentration} is smaller than $L^{-2}$, proving
\eqref{eq:coupling-error}.

\subsubsection*{Iteration and starting state}

For a branch let $A$ be the norm of the first-group component of its
center $m$, and require the remaining component to have norm at most
$A$. At a time $t$ between $0.98T$ and $T$, the first-group factor
lies between $0.49$ and $0.52$ for large $L$ and every higher factor
is at most $0.27$, by the discrete rates. Retain the measured law on
the ball in \eqref{eq:concentration} and below the likelihood threshold following \eqref{eq:reset}.
Partition this ball into sets of diameter at most $0.0002 A$ by
a fixed scaled mesh. The number is bounded in terms of the list alone.
For centers $m'$ in the retained sets the first-group norms $A'$
satisfy
\[
 0.46 A\le A'\le0.55 A,\qquad |m'_{\rm higher}|\le A'.
\]
For each nonempty set of mass $w$ form the state
$\Omega\operatorname{diag}(1_{\rm set}m_t/\pi)\Omega/w$.
Discard sets of mass less than $L^{-1/16}$. All others are
dominated by $e^{K_0(A')^2}\sigma$ by the likelihood bound.
The sum of the errors in \eqref{eq:input} for these children weighted by their
masses is bounded by the right side of \eqref{eq:coupling-error} with $\delta=0.0005$.

At each iteration use the \emph{same} observation time for all current
branches. Averaging \eqref{eq:integrated-information} over this last interval gives such a
time with branch-weighted sum of $E(t)$ at most
$C L^{4\kappa-2}$. Discard branches with $E(t)>L^{-1}$.
The lost weight is at most $C L^{4\kappa-1}$. Thus by \eqref{eq:measured-approximation}--\eqref{eq:coupling-error}
and the mass cutoff each remaining child satisfies \eqref{eq:input} with error
$O(L^{-7/16})$ or less. Contractivity and convexity give total
trace-norm error per iteration $O(L^{-1/16})$ including the input
preparation, discarded weights and approximation by \eqref{eq:measured-approximation}. The constant
does not depend on the number of branches. One may leave discarded
weight absent from the comparison mixture, using its trace deficit
as an additional error of the same order.

To start, choose a first mode $h$ and $A=L^{2\kappa}$. Tilt $\pi$
by $\exp(t Z(h))$ with $t=A p/\chi$. The measured vector under
this tilt lies within $0.0005 A$ of $A h$ in mode coordinates,
except with probability $e^{-c A^2}$. For detail, the grand expansion
of Section~\ref{sec:8} at $a_L$ for any test vector $\mathbf t$ of length
$O(A)$ is
\[
 \log \nu_{a_L}\exp(\mathbf t\cdot\mathbf Z)
 =\frac{\chi}{2p}|\mathbf t|^2+o(A^2)
\]
uniformly, by the order-three bound $O_{p,\mathcal H}(A^3/\sqrt V)$.
The tilted grand mean of $Q$ differs from $K$ by $O_p(A^2)$ because
the linear term vanishes by translations. The variance divided by
$V$ tends to $\chi$, and Fourier inversion with the free-bit bound
therefore still gives conditioning probability asymptotic to
$(2\pi\chi V)^{-1/2}$, as $A^2=o(\sqrt V)$. The log moment estimate
thus holds for $\pi$. Exponential Markov with small multiples of
$A$ in each of the finitely many signed directions proves the claim.
The likelihood exceeds $e^{100 A^2}$ only on an exponentially small
tail by the same estimate and $\chi\ge p/4$. For the square root
$f$ of the untrimmed likelihood, $\sum\pi|\nabla f|^2\le C A^2/L^2$
by the hop bound and normalization. Prepare the sandwiched state of
this classical law after trimming and normalizing. By \eqref{eq:measured-gradient} for the
untrimmed $f$ its measured law changes by $O(A/L)$, and trimming
costs exponentially little in trace norm. This gives \eqref{eq:input} at the
start.

Since $0.46>e^{-2}$, all amplitudes stay in range throughout
$\lfloor\kappa\log L/2\rfloor$ iterations. The sum of all errors tends to zero.
The final measured first group has norm at least $L^\kappa/2$ with
probability tending to one. Its equilibrium law is tight by \eqref{eq:canonical}.
Measurement contraction shows that the distance tends to one, at a
common elapsed time at least $0.98 T L^2\lfloor\kappa\log L/2\rfloor$.
Monotonicity gives Theorem~\ref{th:lower}, for example with
$c=T\kappa/(4d)$. This lower bound concerns existence of starts,
while the upper bound of Theorem~\ref{th:upper} is uniform over all states.

\subsection{Spectral separation and the remaining Schur term}\label{sec:9J}

Here we return to \eqref{eq:smallness} and use the normalization of Section~\ref{sec:9C}.
Put $A_L=L^2(-G)$ on the KMS complement of constants and let
$m=2d$ on the torus or $1$ on the path. The first $m$ eigenvalues
converge to $\lambda$ and the next has lower limit at least $2\lambda$.

Indeed apply the trial construction of Section~\ref{sec:9} simultaneously to all
first modes with reflected and permuted trials. The Gram matrices after
normalization converge to identity by \eqref{eq:canonical}, \eqref{eq:measured-gradient} and the correction
norm estimate. Their energy matrices approach $\lambda I$ as trial
accuracy increases, by polarization in the seed forms and the orthogonal
projection in \eqref{eq:variational}. First take the thermodynamic limit with fixed trials.
A diagonal choice of increasing accuracies gives actual corrected spaces
$P_L$ of dimension $m$ with these two properties. Here and below we
also write $P_L$ for the orthogonal projection. The minimum principle
and Theorem~\ref{th:gap} give the first assertion. For the next one take $m+1$
orthonormal Hermitian eigenvectors along any subsequence with bounded
rescaled eigenvalues in this list. The eigenvectors have bounded right
norm by \eqref{eq:dissipation}, \eqref{eq:two-norms} and absorption. By polarization of \eqref{eq:two-norms}, \eqref{eq:compactness} and
simultaneous compactness the limits are orthonormal in Gaussian space.
The first $m$ limits span the entire first linear group by \eqref{eq:gaussian-lower}. Every
other nonconstant Hermite product has energy at least $2\lambda$,
so \eqref{eq:gaussian-lower} on the last vector proves the lower bound. The argument applies
also to complex eigenspaces by choosing the basis in the real Hermitian
space and complexifying.

Let $Q_L$ denote the projection onto the exact first spectral group. By the spectral
decomposition, $\|(1-Q_L)P_L\|=o(1)$ since all trial energies are
$\lambda+o(1)$ uniformly on the unit sphere. The reverse bound with
$P_L,Q_L$ exchanged follows from equal rank and the equal singular
values of the overlap matrix and its adjoint. In blocks for $P_L$
and its complement write
\[
 A_L=\begin{pmatrix}B&C^*\\C&E\end{pmatrix}.
\]
It follows that $B=\lambda I+o(1)$ and $E\ge(2\lambda-o(1))I$.
In particular the \emph{entire} complementary compression is separated.
At the auxiliary shift $s_L=\min(\lambda,L^2g_L)$, positivity and
completion of squares give
\[
 C^*(E-s_L)^{-1} C\le B-s_L I=o(1).
\]
The resolvents at $s_L$ and $\lambda$ differ by a relative $o(1)$ on
the complement. Thus
\begin{equation}\label{eq:schur-error}
 \|(E-\lambda)^{-1/2} C\|^2=o(1).
\end{equation}
The argument gives no estimate on the speed of this convergence.
There is a useful more precise reduction. On the tori the generator commutes with
translations, reflections and axis permutations. The uncorrected
first-mode space is also at angle $o(1)$ to $Q_L$ by the norm
of the corrections. Orthogonal projection to $Q_L$ is therefore an
invertible intertwiner on that space. Over the complex numbers the
$2d$ characters are distinct, and reflections and axis permutations
act transitively on them. A commuting operator is diagonal there with
all diagonal entries equal. Thus for all sufficiently large $L$ the
first group is exactly degenerate. On the path it is simple. Consequently
the full $m$-dimensional Schur complement vanishes at $r=L^2g_L$ because
the projection of the eigenvectors onto $P_L$ is invertible. The
resolvent identity and \eqref{eq:schur-error} give
\begin{equation}\label{eq:schur-identity}
 B-\lambda I-C^*(E-\lambda)^{-1}C
 =(L^2 g_L-\lambda)\left[I+C^*(E-L^2g_L)^{-1}(E-\lambda)^{-1}C\right],
\end{equation}
where the bracket is $I+o(1)$. This is an equivalence for the desired
rate and allows cancellation between the two corrections on the left.

As a dynamical consequence, for any normalized first-mode observable
$W_j$ centered in the sector, its KMS distance to $Q_L W_j$ tends to
zero. Hence at every diffusive time $t\ge0$
\[
 \|e^{t L^2G}W_j-e^{-t L^2g_L}W_j\|_s=o(1)
\]
uniformly in $t$ by contraction. This is an absolute equilibrium
error. It cannot be multiplied by a factor of order $\sqrt V$ without
a new estimate.

\subsection{Low spectrum and Ornstein--Uhlenbeck evolution}\label{sec:9K}

We give a further consequence of the energy argument to clarify the
scope of the Gaussian statement. In this section use \eqref{eq:smallness}, the path or
torus, and the standard coordinates $W_j$ of Section~\ref{sec:9C}. Put
$\lambda_j=D_{\rm var}\mu_j$. List the numbers
$\sum_j k_j\lambda_j$ for finite nonnegative multi-indices in increasing
order with multiplicity, including zero. Each bounded interval contains
only finitely many entries.

\begin{proposition}[Low spectrum and evolution of equilibrium shifts]\label{th:spectrum}
Every fixed eigenvalue in the ordered list of
$L^2(-G)$ converges to the corresponding number in this Gaussian list.
For any bounded continuous real cylinder $f$ the evolution
$e^{tL^2 G}f(W_L)$ at fixed $t\ge0$ is approximated in KMS norm by
the Gaussian evolution
\begin{equation}\label{eq:mehler}
 U_t f(w)=\mathbb E\, f\big((e^{-\lambda_j t}w_j+
                \sqrt{1-e^{-2\lambda_j t}}\,N_j)_j\big),
\end{equation}
evaluated at $W_L$, with independent standard $N_j$.
In particular, for a fixed real vector $b$ the normalized state
\[
 \rho_{L,b}=\frac{\Omega\exp(b\cdot W_{L,{\rm first}})\Omega}
                    {\pi\big[\exp(b\cdot W_{L,{\rm first}})\big]}
\]
has trace distance after $tL^2$ converging to
$\operatorname{erf}(|b|e^{-\lambda t}/(2\sqrt2))$.
Here $b$ belongs to the first real eigenspace and is independent
of volume. The limit concerns an equilibrium-scale preparation.
\end{proposition}

\begin{proof}
We give the upper trial for a smooth compactly supported
cylinder $u$. Fix local Hermitian neutral correctors $f_i$ for the
coordinate dipoles. For each $j$ put
\[
 T_j=\sum_{z,i}\partial_i h_j(y_z)\theta_z f_i
       -\nu_{a_L}\left(\sum_{z,i}\partial_i h_j(y_z)\theta_z f_i\right)I ,
\]
using the quantum grand expectation in this formula, omitting the
translates crossing the boundary. Section~\ref{sec:9} gives $\|T_j\|_r=O(\sqrt V)$.
With $u_j=\partial_j u$ the trial is
\[
 U_L=u(W_L)+\frac1{2L\sqrt{V\chi}}\sum_j\{T_j,u_j(W_L)\}.
\]
The correction tends to zero in KMS norm. Indeed
$\|u_j T_j\|_r=O(\sqrt V)$, and
$\|[T_j,u_j]\|\le C\sqrt V/L$ by the hop estimate for each
fixed translate, using Fourier integration of $u_j$.

We justify the energy calculation because a product rule directly
in the KMS seminorm would need justification. In the phase representation from \eqref{eq:phase}, undo each real rotation on its own commutator.
For a fixed rotated jump $D$ at anchor $z$ the commutator
$L\sqrt V [D,U_L]$ is, in right norm, asymptotic to
\begin{equation}\label{eq:cylinder-gradient}
 \chi^{-1/2}\sum_{j,i}\partial_i h_j(y_z)u_j(W_L)
   \left(\sum_x (x-z)_i[D,n_x]+\sum_x [D,\theta_x f_i]\right).
\end{equation}
In this display one can put the multiplier on the right instead.
The rotations undone on individual commutators are restored when
pairing them. More explicitly, in $[J,\tau_s U_L]$ first use
$D=\tau_{-s}J$ and then apply $\tau_s$ to \eqref{eq:cylinder-gradient}. In that expression
$\tau_s u_j(W_L)$ can be replaced in right norm by $u_j(W_L)$ since
$\|[H,u_j(W_L)]\|_r=O(1/L)$, as verified below. Products with a
fixed rotated local factor on the right are bounded in this norm
by \eqref{eq:imaginary} and real-time isometry. For a localized factor one can
instead put the multiplier on the right and use ordinary bounded
left multiplication. To replace a multiplier on the right of a
fixed local product by one on the left, approximate first by local
terms in ordinary norm and use the hop estimate.

Here are details for the Hamiltonian estimate. For each smooth
density coordinate $W_j$, $[H,W_j]$ is a sum of centered two-site
currents with coefficients $O(1/(L\sqrt V))$. The grand means vanish
by transpose symmetry. The ordinary canonical squared norm is
$O(1/L^2)$ by the two-insertion conditioning estimate in Section~\ref{sec:9}.
Taylor expansion of the entrywise swap difference in $[H,u_j]$
leaves an operator-norm remainder $O(1/L^2)$, by summing the
second-order error over the bonds. The first derivatives multiply
$[H,W_k]$ on the left. Integration in real time gives the assertion.

For \eqref{eq:cylinder-gradient}, decompose the rotated jump into neutral balls with
exponential tails. On a ball of radius $R$ all field commutators
cost $C(1+R)^{d+1}/(L\sqrt V)$ times the matrix norm. Taylor
expansion to first order has error bounded by the square of that
factor times the matrix norm, by integrating exponentials of the
commuting fields twice against the Fourier transform of the test.
This uses only the parts of the fields inside the ball after
subtracting its central weight times the charge. Smooth spatial
weights then give the displayed dipole with error $O_R(1/L)$
after rescaling. In the correction, commutation with $T_j$ produces
the second sum. Differentiating the multiplier instead costs
$O_R(1/L)$ in right norm when $T_j$ is on the right. To move it
there use
\[
 \|[T_j,[D,u_k(W_L)]]\|
 \le C_R\|D\|\big(1/(L\sqrt V)+1/L^2\big).
\]
Indeed $O_R(1)$ touching translates cost the first bound. For
disjoint translates the two commutators on an exponential act on
disjoint local factors and cost $O_R(1/(L^2 V))$ per translate.
All $C_R$ grow at most polynomially by these estimates. The
ball bounds after real rotations have at most polynomial cost in
$1+|s|$ as well. It suffices to use a single ball of radius $\lceil C(1+|s|)\rceil$
in \eqref{eq:propagation}, then sum the outer geometric tail. Thus the phase integrals
are dominated and any fixed boundary strip has negligible average.

Insert \eqref{eq:cylinder-gradient} in the polarized identity of \eqref{eq:phase}. The pairings of local
factors times bounded smooth multipliers converge to the equilibrium
local pairing times the joint Gaussian moment of the multipliers by
\eqref{eq:local-limit} with field tilts, as in Section~\ref{sec:9D}. Undoing the phase integrals
recovers exactly the seed forms in \eqref{eq:dipole} by the same finite dipole
truncations as in the proof of \eqref{eq:form-comparison}. Hence the limiting rescaled energy is
\[
 \frac1{\chi}\int\mathbb E\left\|
   \sum_{j,i}\partial_i h_j(y) u_j(W)(v(e_i)+\partial f_i)
                    \right\|_{\mathcal D}^2\,dy .
\]
Taking increasingly accurate fixed correctors gives the Gaussian
energy by \eqref{eq:variational}. The argument works simultaneously for a finite list
by polarization. Smooth cutoffs of Hermite products converge with
their derivatives in Gaussian $L^2$ by the Gaussian tails. The minimum
principle therefore gives the ordered upper bounds.

For the reverse bounds take a simultaneous compactness subsequence of
any fixed number of orthonormal eigenvectors as in Section~\ref{sec:9J}.
The first vector tends to the constant up to sign. Successively,
after all strictly lower groups have been exhausted, the limit of
the next vector is orthogonal to their entire span. Equation~\eqref{eq:gaussian-lower}
and the upper bound force equality and membership in the next
Gaussian eigenspace. Orthogonality fills out this group exactly.
This proves the spectral assertion including multiplicities.

For each fixed group the projection of $f(W_L)$ onto the group
therefore converges in the sense of \eqref{eq:compactness} in KMS norm to its Gaussian
projection. To see this without choosing bases in multiple eigenspaces,
take simultaneous subsequential limits and use the expansion in any
orthonormal basis of the limiting group, approximating the basis
functions by bounded smooth cylinders. The overlaps converge by
\eqref{eq:measured-gradient}, \eqref{eq:compactness} and joint convergence. For the complement of sufficiently
many whole groups the squared norm of the input is arbitrarily small
in the limit by completeness, so contraction proves evolution by
the diagonal Gaussian eigenvalues. Formula \eqref{eq:mehler} realizes this evolution
by integrating the Hermite generating functions. It gives a bounded
continuous cylinder for a bounded continuous input, which proves
the asserted KMS norm comparison by approximating on compact sets.

Finally the exponential input in the proposition also admits this
comparison by truncation, using \eqref{eq:canonical} at larger fixed multiples of
$b$. The Gaussian output is the likelihood of a shift
$e^{-\lambda t}b$ by \eqref{eq:mehler}. KMS symmetry intertwines this observable
evolution with the state evolution by the map $X\mapsto\Omega X\Omega$.
The trace norm of $\Omega X\Omega$ is at most $\|X\|_s$ by trace duality as in Corollary~\ref{th:window}.
For a bounded smooth cylinder the trace distance to equilibrium after
this map converges to the Gaussian total variation by \eqref{eq:measured-gradient} and
the sign-test argument for \eqref{eq:trace-limit}. Approximation and the half-space
integral prove the result. \end{proof}

\subsection{A conditional criterion using entropy and the first mean}\label{sec:9L}

There is a way to avoid assuming a dynamical central limit theorem for
arbitrary starts as an input to Corollary~\ref{th:window}. We state it on the torus in
\eqref{eq:smallness}. Let $t_L(s)=L^2(\frac12\log V+s)/\lambda$, and write
\[
 H_L(s)=\sup_{\rho_0}D(\rho_{t_L(s)}\|\sigma),\qquad
 M_L(s)=\sup_{\rho_0}\big|\operatorname{Tr}\rho_{t_L(s)}
                          W_{L,{\rm first}}\big|.
\]
Take limits only at fixed $s$ (these times are eventually positive).

\begin{proposition}[Conditional worst-case profile]\label{th:profile}
Suppose $H_L(s)$ is bounded in $L$
for each fixed $s$ and for some finite $A\ge0$
\begin{equation}\label{eq:entropy-criterion}
 \limsup_{n\to\infty}2 e^{-2n}\limsup_{L\to\infty}H_L(-n)\le A^2.
\end{equation}
Then $\limsup_L d_L(t_L(s))\le\operatorname{erf}(A e^{-s}/(2\sqrt2))$.
If also
\begin{equation}\label{eq:mean-criterion}
 \limsup_{n\to\infty} e^{-n}\liminf_{L\to\infty} M_L(-n)\ge A,
\end{equation}
there is equality in the limit for every $s$. Neither hypothesis
is asserted for the worst state by the preceding mixing bounds.
\end{proposition}

\begin{proof}
Consider any sequence of starts and the observation times
$s,-1,-2,\ldots$. At each such time the measured fields on any fixed
dyadic partition or finite list of modes are tight. Indeed the classical
entropy of measurement is bounded by the quantum entropy, by restricting
the maximum in Section~\ref{sec:9F} to diagonal tests and differentiating the
resulting inequality at order zero. The event estimate in Section~\ref{sec:9A}
then gives tightness from the static limit. Take a diagonal subsequence
of joint limits of the spatial measurements at each time, without
requiring measurements at different times on the same sample.
Each limiting law has relative entropy with respect to the Gaussian
field at most the limsup of the entropy bound at that time. For
detail, each finite marginal satisfies the entropy inequality tested
with any bounded continuous function by passing to the limit.
To identify the variational supremum with entropy, first optimize
the constants on the atoms of a finite partition, approximating indicator functions in both
measures by continuous tests, and then use truncations of the log
density, or a growing constant on a singular set. The event entropy
bound extends from cylinder sets to all measurable sets by approximation
in the sum of the two laws, as in Section~\ref{sec:9A}, giving absolute continuity
on the countable product. Approximation of bounded tests by simple
cylinders proves the full entropy bound. Existence of the common law
can equivalently be seen by compact containment on countably many
coordinates (choose marginal tail errors summing to an arbitrary
$\epsilon$), or by the consistent finite probabilities. Under the
reference law the dyadic fields and the smooth modes are related by
their mean-square expansions. Absolute continuity preserves these
relations, using almost surely convergent subsequences of the partial
sums.

The laws $\nu_s,\nu_{-n}$ so obtained satisfy
$\nu_s f=\nu_{-n} U_{(s+n)/\lambda} f$ for bounded continuous mode
cylinders and $-n<s$. Indeed the KMS-norm error in Proposition~\ref{th:spectrum}
can be tested against an arbitrary state dominated by $M\sigma$
at cost at most $\sqrt M$ times that norm, by \eqref{eq:entropy-truncation} and the
sandwiched norm estimate following it. For a state with bounded
relative entropy use \eqref{eq:entropy-truncation} with fixed $M$ and let $M\to\infty$ after
the thermodynamic limit. Both observable sup norms are bounded by
$\|f\|_\infty$. This proves the identity, and the same one holds
between any two of the indicated times.

The entropy inequality with a test $a|W_J|^2$ on a fixed finite
coordinate set $J$, $0<a<1/2$, gives
\[
 a\,\nu_{-n}|W_J|^2\le \limsup_L H_L(-n)
                  -\tfrac12 |J|\log(1-2a).
\]
Thus $e^{-n} W_{\rm first}$ under $\nu_{-n}$ is tight. Along a
subsequence converging to a vector law $B$, its limiting second
moment is at most $A^2$ in the sense $\mathbb E|B|^2\le A^2$ by
lower semicontinuity and then $a\uparrow1/2$. Every fixed higher
mode multiplied by $e^{-n\lambda_j/\lambda}$ tends to zero in
mean square. Apply \eqref{eq:mehler} between $-n$ and $s$ and pass to this
subsequence. The limiting law at $s$ is exactly a mixture of Gaussian
shifts with mixing vector $e^{-s}B$ in the first group. The same
mixing law works at all the indicated times. In particular no
almost-sure radius restriction is needed because convexity of total variation
and concavity and monotonicity of $\operatorname{erf}$ on $[0,\infty)$
bound the distance by the single-shift expression with
$\mathbb E|B|\le A$. Apply Corollary~\ref{th:window} (using bounded entropy at
an earlier fixed parameter) to conclude the upper bound, taking
near-worst starts.

For the lower bound there is a minor uniform-integrability issue
for first moments at finite volume. For each fixed $t$ all the
first-coordinate exponentials at $\pm t$ are bounded in equilibrium
expectation by \eqref{eq:canonical}. For a state with entropy bound $C$, test its
measured law with $t |W_j|1_{|W_j|>R}$. Taking first the limsup
in volume, then $R\to\infty$, bounds the first-moment tails by
$C/t$ since the exponential at $2t$ is bounded. Now let $t\to\infty$.
Thus for fixed $n$ a maximizing sequence for $M_L(-n)$ has limiting
mean $e^n\mathbb E B$ in the above extraction. Along integers realizing
\eqref{eq:mean-criterion} the corresponding vector laws can depend on $n$, but
$|\mathbb E B|\to A$ while $\mathbb E|B|^2\le A^2$. They concentrate
about their means in mean square. At fixed $s$ the distance of the
mixture from the single shift with its mean is at most
$e^{-s}\mathbb E|B-\mathbb E B|/\sqrt{2\pi}$ by the Gaussian
translation formula. Apply this along any subsequence realizing
the liminf of the worst distance at $s$, choosing the maximizing
starts separately for each fixed $n$ and then increasing $n$.
This proves the lower bound. \end{proof}

\subsection{Reflecting cubes without boundary fields}\label{sec:9M}

For clarity we give the boundary modifications, including the one
in the moderate-deviation argument. On $\{1,\ldots,L\}^d$ keep
precisely the internal nearest-neighbor edges in $H$ and in the list
of swaps. There is no added surface field. In particular the diagonal
part of $H$ in occupation notation has linear term
$-2\Delta\sum_x \deg(x)n_x$. Its coefficient generally changes on
a face. The stationary one-point function cannot simply be set to
$K/V$ in the proof.

\begin{corollary}[Reflecting cubes]\label{th:cube}
Theorems~\ref{th:gap} and \ref{th:upper} hold on reflecting cubes in \eqref{eq:smallness},
and Theorem~\ref{th:lower} holds there in \eqref{eq:lower-range}, with $\mu_1=\pi^2$, first group
of dimension $d$, and the same bulk coefficient as on the torus.
The equilibrium evolution of Proposition~\ref{th:spectrum} and the conditional
criterion of Proposition~\ref{th:profile} hold with these Neumann modes.
\end{corollary}

\begin{proof}
The finite basis consists of products of $1$ and $\sqrt2\cos(\pi k y)$,
$1\le k\le L-1$, sampled at cell centers. Orthogonality and the lattice eigenvalues
$4\sum_\alpha\sin^2(\pi k_\alpha/(2L))$ follow from summing the
geometric series and reflecting the endpoint value into the first
ghost cell. For the continuum system, with $k_\alpha\ge0$ unrestricted,
the integrated gradient products in each direction are diagonal with
entries $\pi^2 k_\alpha^2$. Completeness follows by even extension in
each coordinate.

The graph estimates through \eqref{eq:complete-graph} are degree estimates. For \eqref{eq:routes}
use the rectangular path argument of Section~\ref{sec:9A} with one cell.
For every pair the route in coordinate order lies in the cube.
In each vertical direction the available distance on the longer
side is at least $(L-1)/2$, and the sum of the failure probabilities
over all directions is below $1/2$ for large $L$. In counting paths
a fixed vertical edge and a given absolute offset allow at most
two choices of the base. All estimates have the same powers of
$L$. Small sizes can be absorbed by finiteness and primitivity.
Equations~\eqref{eq:seed-bounds} and \eqref{eq:graded-form}--\eqref{eq:row-bounds} therefore apply.

The allocation of connected terms in Section~\ref{sec:8} gives a summed boundary
error $O(L^{d-1})$ since the number of sites at each distance to the
boundary is at most $2dL^{d-1}$. With the finite-volume matching
chemical potential the centered covariance limits \eqref{eq:canonical}--\eqref{eq:local-limit} follow
unchanged. This bound also applies on cutting the finitely many
cells in Section~\ref{sec:9A}. In the trial-energy and dual tests all fixed
collars occupy fraction $O(1/L)$, and the estimates of Sections~\ref{sec:9} and \ref{sec:9D} are uniform up to the boundary. The stationary exchange
field is extracted only in the bulk. In \eqref{eq:slope} the free-line sum
along a coordinate is taken only for sites having a successor. If the
free sites are $i_1<\cdots<i_m$ with $m\ge2$, the endpoint coefficients
are $w_{i_1}$ and $-w_{i_{m-1}}$. Their moduli are at most $Ci_1/L$
and $C(L+1-i_m+r)/L$, respectively, where $r=i_m-i_{m-1}$ is the
last incoming gap. Here $w=\partial_\alpha h_j$ vanishes
on the two faces normal to the line. No tangential derivative is required
to vanish there.
The coefficient sum on each line is zero, including lines with
fewer than two free sites. Thus the conditional slice variance
argument and slope calculation still apply. Section~\ref{sec:9K} needs only
these same collar bounds. In \eqref{eq:schur-identity} the first-group symmetries are
now the $d$ distinct sign characters of the $d$ coordinate reflections,
permuted transitively by axis permutations. For this argument project
the \emph{centered} first coordinates onto the spectral group. They
transform by the indicated signs since the sector state has the
same spatial symmetries. These observations prove the spectral,
upper-mixing and Gaussian claims, including the proof of Section~\ref{sec:9L}.

For the lower bound in Sections~\ref{sec:9F}--\ref{sec:9I} use
\begin{equation}\label{eq:cube-drift}
 Z(h)=(p V)^{-1/2}\sum_i h_i(n_i-\pi n_i),\qquad
 R_h=G Z(h)-\{G^0 Z(h)-\pi G^0 Z(h)\}.
\end{equation}
All inequalities on projection and information are independent of
the centering. In \eqref{eq:count-cost} initially use the actual grand mean of each
box. Its density tends to $p$ for any fixed partition, and the
Hessian and Chebyshev arguments are unchanged. The difference
between the grand and canonical mean of a count divided by
$\sqrt{p |B|}$ is $o(1)$ by \eqref{eq:canonical} for step tests with exponential
moments. Thus \eqref{eq:finite-modes} holds, increasing the constant of the count
estimate by at most a factor two before absorption, well within
$10^5$. For \eqref{eq:test-entropy} the squared difference of the grand and canonical
means for any test is bounded by $C_p\log(2V)\sum v_i^2/V$ by
the grand exponential bound and conditioning. This fits its
additive logarithm. The conditional and path estimates in \eqref{eq:cell-entropy}
are already for rectangles.

For \eqref{eq:weak-drift} the spatially averaged local limit \eqref{eq:local-pairings} follows by deleting
a fixed collar and then increasing its width. The commutator and
product estimates use the same path bounds, since omitting edges
only decreases their absolute majorants. In sums of squared field
differences a fixed path displacement restricts the sum to a subset
of origins. For any bounded path length the deleted collars give
vanishing errors by Cauchy--Schwarz and their volume fraction,
and longer paths are controlled by the summable bounds in Section~\ref{sec:9G}.
For the marked calculation consider one open line numbered $1,\ldots,L$.
There is no wrap between its last and first free sites.
Set $\ell_0=\ell_L=0$ and $\ell_i=h_{i+1}-h_i$ for $1\le i<L$.
For a given realization of marks let $I_i$ indicate a free site and
$P(i)$ its preceding free index, zero if none. With $S(i)$ indicating
that a later free site exists, the coefficient of $\eta_i$ in the
telescoped difference is
\begin{equation}\label{eq:endpoints}
 I_i(S(i)\ell_i-\ell_{P(i)})-(\ell_i-\ell_{i-1}).
\end{equation}
This identity includes the last free site. Indeed its incoming
coefficient is $-\ell_{P(i)}$ and it has no outgoing edge. Conditional
on marks the expectation of the new free-swap drift in equilibrium is
zero. The ordinary time-zero drift in this comparison must consequently
be centered, exactly as in \eqref{eq:cube-drift}.

For the predecessor part of \eqref{eq:endpoints}, with $S(i)$ first replaced by one,
the proof of \eqref{eq:oscillation} still applies, stopping the backward sum at index
one. In the additional term $-I_i(1-S(i))\ell_i$ use
$\ell_i=-\sum_{j=i+1}^L(\ell_j-\ell_{j-1})$ and the requirement that
all $L-i$ later sites be bad. At $i=L$ the term vanishes. At distance
$r\ge1$ the coefficient has modulus at most $b_1^{-r}$ and the sum
of its oscillations is at most
$C(r+1)b_1^{-r}$ by the single changed mark proof of \eqref{eq:oscillation}, with an
extra $2^{-|S|}$ available for the spatial tail of a changed set.
The second differences including the two ends are bounded by
$C_h/L^2$ by the Neumann condition. These extra centered terms make
an $o(L\sqrt{e'})$ contribution in the normalization of \eqref{eq:replacement} because
for a collar of fixed width the oscillation vector of the unnormalized
sum of bounded local terms has squared norm $O(L^{d-1})$. The
martingale and entropy estimate of \eqref{eq:replacement} thus gives
$O(L^{-1/2}) L\sqrt{e'}$ after division by $\sqrt V$. Outside the
collar the absolutely summable tail makes the bound arbitrarily
small. The same argument removes fixed-width boundary discrepancies
in the predecessor coefficients. More explicitly, truncate first
both the gaps and the influencing marked sets to a fixed radius.
In the interior their conditional probabilities then equal the
bulk ones by the restriction property in \eqref{eq:clusters}. The discarded terms
have arbitrarily small oscillation sum per translate, dominated
by the summable majorants of \eqref{eq:oscillation}. Center all these sums by their
actual canonical means before using the martingale estimate.

For completeness the centered form of \eqref{eq:replacement} is valid on the cube
for arbitrary bounded smooth weights. Replace each occurrence of
a spatial sum by the sum minus its canonical expectation. In the
overlapping-box proof take only full boxes, deleting a fixed collar
as just described. The change from averaging the weights is still
$O_l(1/L)$ in the interior. For the cylinder approximation to $U_B$
the centered grand log moment estimate is unchanged by the cluster
proof, with boundary errors $o(1)$ in the normalized variance.
Changing its center to the canonical one, after normalization by
$\sqrt V$, costs $O_l(\sqrt{\log(2V)})$ by concentration and
conditioning, which is $o(L\sqrt{e'})$. For fixed $l$ the conditional
box averages agree with their infinite-volume approximations in the
bulk after a fixed further truncation of the exterior, by \eqref{eq:clusters}.
This proves the asserted centered replacement with the identical
bulk slope $\alpha$. Its use in \eqref{eq:endpoints} gives $(1+\alpha)$ times
the \emph{centered} ordinary drift. In the rough bound without small
energy, apply the global Poisson estimate to the centered sum. Both
the end weights and their oscillations have the same $O_h(L^{-2})$
sup bound. Thus \eqref{eq:weak-drift} holds for \eqref{eq:cube-drift}, including the second line
since the added scalar commutes with everything.

The backward heat field now satisfies
$\partial_{\rm micro} F=-G^0 F+\pi G^0 F$ by summation on internal
edges. Hence \eqref{eq:tilted-generator} has linear term $zR_h$ with exactly \eqref{eq:cube-drift}.
With $T=\log(2)/\pi^2<1$, the bound on integrated $M(h)^2$, the two
spectral factors in the iteration, and all logarithmic cutoffs still
hold. For the starting tilt, in the grand log moment the change
of centering is $o(A)$ for each fixed list by \eqref{eq:canonical}. The mixed
covariance of the standardized field with $Q$ is $O(\sqrt V/L)$
by the summed boundary error and zero discrete sum. Thus the tilted
grand count mean changes by $O(A\sqrt V/L+A^2)=o(\sqrt V)$,
which suffices for the same Fourier conditioning. The phase estimate
of \eqref{eq:frequency-cut} uses only internal bond differences. This finishes the
extension. \end{proof}

\renewcommand{\thesubsection}{\thesection.\arabic{subsection}}
\section{Finite certificates and error bounds}\label{sec:10}

The companion program \texttt{verify.py} uses only the Python standard
library. Table~\ref{tab:gaps} reports all nine spectral enclosures.

The cases are the periodic chain at $\Delta=1$, $K=L/2$, where
$h=2S-I$. The inverse temperature $1/4096$ lies in \eqref{eq:preliminary} and the two
larger inverse temperatures lie outside it. The finite-dimensional
construction and the enclosures hold independently of \eqref{eq:preliminary}. The operator space has dimension
$\binom{L}{L/2}^{2}$.

\begin{table}[htbp]
\centering
\caption{Periodic half-filled chains at $\Delta=1$. The interval is an
outward enclosure. The two rightmost columns use its midpoint.}
\label{tab:gaps}
\small
\begin{tabular}{@{}rrrcrr@{}}
\toprule
$L$ & $\beta$ & $\binom{L}{L/2}^{\!2}$ & Gap interval &
$L^2g_L$ & $L^2g_L/(4\pi^2)$\\
\midrule
$4$ & $1/4096$ & $36$ & $[2.0009671,\,2.0009774]$ & $32.015556$ & $0.810964$\\
$4$ & $1/16$ & $36$ & $[2.2924357,\,2.2924460]$ & $36.679054$ & $0.929091$\\
$4$ & $1/8$ & $36$ & $[2.6429327,\,2.6429430]$ & $42.287006$ & $1.071142$\\
\addlinespace[3pt]
$6$ & $1/4096$ & $400$ & $[1.0006414,\,1.0006517]$ & $36.023276$ & $0.912480$\\
$6$ & $1/16$ & $400$ & $[1.2051937,\,1.2052040]$ & $43.387159$ & $1.099010$\\
$6$ & $1/8$ & $400$ & $[1.4878302,\,1.4878405]$ & $53.562073$ & $1.356743$\\
\addlinespace[3pt]
$8$ & $1/4096$ & $4900$ & $[0.5861910,\,0.5862013]$ & $37.516554$ & $0.950305$\\
$8$ & $1/16$ & $4900$ & $[0.7184788,\,0.7184891]$ & $45.982973$ & $1.164762$\\
$8$ & $1/8$ & $4900$ & $[0.9144934,\,0.9145037]$ & $58.527907$ & $1.482529$\\
\bottomrule
\end{tabular}
\end{table}

The script enumerates full-space swaps and tests charge conservation,
joint signatures and slice connectivity by integers. The site seeds are
diagonal, and each off-diagonal hopping entry exchanges unlike bits.
Thus both preserve charge as well. Hence
the charge and commutant tests apply to the continuous jumps by Section~\ref{sec:2}.
It checks the gain and loss exponent identities for KMS symmetry and
stationarity by clearing the common hyperbolic denominators and comparing
polynomials of degree at most two in each of the four energies. For an
unordered pair of affine exponents it suffices to compare their sum and
product, of degrees at most one and two. Equality
on $\{-1,0,1\}^4$ suffices by one-variable interpolation in succession.
For example the stationary gain exponent for intermediate $i$ equals
the exponent of the contribution to $R_{kl}$ plus the exponent of
$\sqrt{\sigma_k\sigma_l}$, omitting normalization. The two weighted losses
give the same factor after summation. The separate numerical residuals
for the rounded matrices test the implementation of these identities.
Small residuals alone would not establish exact balance or kernel simplicity.

Here are details justifying the eigenvalue enclosure. Norms on matrix
operators in this discussion are Hilbert--Schmidt induced unless the
ordinary matrix norm is specified. The script builds the positive
discriminant of $-G$ in Section~\ref{sec:2} \emph{plus} eight times the orthogonal projector
onto $\sigma^{1/2}$. Its smallest eigenvalue is $\min(g_L,8)$. The
upper certificate lies below 7 before a small error allowance.

\paragraph{Step 1. Basis.} Floating-point Jacobi rotations only propose a basis $W$ and
   diagonal energies $E$. Convert to dyadics with denominator $B=2^{64}$.
   This $B$ is a numeric scale, unrelated to the Hamiltonian correction.
   The script verifies Frobenius errors below $10^{-12}$ in $W^*W-I$,
   $HW-WE$, and the translation characters, with the latter roots
   approximated to $1/B$ per component by integer square roots. It verifies
   complement parity and the reflection-conjugation gauge exactly.
   The extra root error in the Frobenius test is below $10^{-17}$ since
   $n\le70$. Distinct translation roots are separated by more than $0.76$.
   Projecting each column to its exact character therefore changes the
   matrix by at most $1.4\cdot10^{-12}$ in Frobenius norm. This projection
   preserves the other two symmetries. The projected Gram matrix differs
   from identity by less than $4\cdot10^{-12}$ in operator norm. The
   polar unitary $U$ preserves all labels and the gauge because the Gram
   matrix is real and block diagonal. By taking square roots of its
   eigenvalues we have $\|U-W\|<5\cdot10^{-12}$. Thus
   $\delta=\|H-UEU^*\|<2.5\cdot10^{-10}$, using $\|H\|\le24$ and
   $\|E\|\le25$. A seed $W^*AW$ differs from $U^*AU$ in operator norm by
   $\epsilon_A<1.1\cdot10^{-11}$.

\paragraph{Step 2. Blocks.} In the exact $U$ basis for $UEU^*$ the $ij$ matrix unit
   has character $(k_i-k_j\bmod L,s_i s_j)$, where $s$ denotes spin
   complement parity. Summing translated gains enforces equality of
   these labels and supplies a factor $L$. For entry $ij,kl$ only the
   origin seed of parity $s_i s_k$ contributes, namely $Z_0$ for $-1$
   and $S_{01}$ for $+1$. The losses require equality of the sector basis labels
   of their row and column. Reflection-conjugation fixes every basis vector, fixes $Z_0$
   and sends $S_{01}$ to the neighboring translate. Thus in the averaged
   gain and loss the complex products are real. Explicitly the two
   translation phases cancel in $\overline{A_{ki}}A_{lj}$, and likewise
   for the loss. For $W$ the script takes the real part and enforces the
   same label rules. This equals pinching by the abstract labels after
   averaging translates with the diagonal characters in place of the
   physical translations and then taking the real part. Both operations
   are norm contractions. The seed error estimate applies to this
   construction, since for $U$ it gives exactly the original sum.
   No block is discarded.

\paragraph{Step 3. Perturbation.} The total effect of the basis and energy errors is
   below $6\cdot10^{-8}$. For details take independent centered real
   Gaussians $T,N$ of variances $1/4,1/8$. Then
   $F(x,y)=\mathbb E e^{i(T+N)x+i(-T+N)y}$, and $C(x,y)$ has the same
   representation with multiplier $e^{1/4+2iN}$. Consequently the gain is
   an average of left and right multiplications by real-time evolved seeds,
   with appropriate signs of the two times. The loss matrix $R_A$ is
   obtained from the second average at $I$. A unitary evolution of a
   norm-one seed changes by at most $2\beta |t|\delta$ by Duhamel.
   Since $\mathbb E|T\pm N|\le\sqrt{3/8}$, the transformed gain changes by
   at most $3\beta\delta$ per seed and $R_A$ by $4\beta\delta$ in ordinary
   matrix norm, with $\|R_A\|\le1.3$. For the multiplier
   $f(\beta\operatorname{ad}_H)=\operatorname{sech}(\beta\operatorname{ad}_H/4)$
   in \eqref{eq:loss}, the scalar Lipschitz constant is at most $1/4$.
   For Hermitian matrices $D,E$, the Frobenius bound
   $\|f(D)-f(E)\|_{\rm F}\le\operatorname{Lip}(f)\|D-E\|_{\rm F}$
   follows entrywise between their two eigenbases. Here the Frobenius
   norm of the \emph{superoperator} $\operatorname{ad}_{H-UEU^*}$ is at most
   $\sqrt{2n}\|H-UEU^*\|_{\rm F}\le\sqrt{2}\,n\delta$.
   A useful sharper operator bound avoids this dimension factor.
   For real $v$,
   $\operatorname{sech}(v/4)=\int_{\mathbb R} 2\operatorname{sech}(2\pi t)
   e^{itv}\,dt$. To verify it, integrate $e^{izv}/\cosh(2\pi z)$ on a
   rectangle of height $i/2$ and let the vertical sides go to infinity.
   The pole at $i/4$ has residue $e^{-v/4}/(2\pi i)$ and the two horizontal
   contributions give the factor $1+e^{-v/2}$. The density has mass 1 and
   second moment $1/16$ by differentiating at zero. Hence the multiplier
   changes by at most $\beta\delta/2$ in operator norm by Duhamel on
   the two-sided unitary action. The two loss multiplications together
   change by at most $\sqrt n(4+1.3/2)\beta\delta$, using the Frobenius
   bound on the input matrix $R_A$ and the factor $1/2$ in \eqref{eq:loss}.
   At fixed energies replacing seeds costs at most
   $(3+4\sqrt n)\epsilon_A$ per seed by the same averages. The lifted
   projector costs at most $16\beta\delta$. Indeed along the straight line
   between Hamiltonians the derivative of $e^{-\beta H/2}$ in Frobenius
   norm is at most $\beta\delta/2$ times its Frobenius norm, by differentiating
   the exponential in an eigenbasis and using the bound of the logarithmic
   mean by the arithmetic mean. For the latter bound integrate
   $a^s b^{1-s}\le sa+(1-s)b$ from 0 to 1. Normalization and passage to a
   rank-one projector cost at most a factor four before the lift weight 8.
   Substitution of $2L\le16,n\le70,\beta\le1/8$ gives the stated allowance.

\paragraph{Step 4. Rounding.} The products $W^*AW$ and real products of their entries
   use exact integers. For exponentials of grid points, the input decimal
   division is exact at precision 110 and correctly rounded \texttt{Decimal.exp}
   followed by scaling and nearest-integer rounding costs less than $1/B$
   in value for the tested range. The symmetric Gaussian exponent is
   rounded first, giving total Gaussian error at most $2/B$ since it is
   nonpositive. All other exponent arguments are exact grid points.
   With $|\beta E_i|\le25/8$, $e^{-(x+y)/4}<23$, so the product for $C$
   costs at most $50/B$. Each real seed product has modulus at most 4.
   Thus the $R$ entry error is at most $(8\cdot70\cdot4\cdot50+1)/B$.
   The denominator in \eqref{eq:loss} is at least 2 before rounding, with error at most
   $2/B$ and $|R_{ij}|\le 16\cdot 1.3(1+\epsilon_A)^2$. For the lift,
   $e^{-\beta E_i/2}\le5$ and the squared norm is at least $ne^{-25/8}$,
   with norm-square error $\le11n/B$. Applying the quotient rule for
   differences gives less than $10^6/B$ error for a lift entry (already
   $n\ge6$). Together these bounds give less than $10^7/B$ per assembled
   entry, or $4900\cdot10^7/B<3\cdot10^{-9}$ in operator norm. The code
   allows $10^{-7}$ rounded upward for all errors together.

\paragraph{Step 5. Eigenvalue bounds.} A trial vector in block $(1,-1)$ is proposed by
   inverse iteration and rounded to integers. An exact integer quotient
   rounded up gives an upper bound for the lowest eigenvalue of the
   assembled matrix. Subtract a shift lower by approximately $10^{-5}$.
   For each block eliminate the last variable by its positive pivot.
   In a remaining $k$ by $k$ Schur complement the program rounds every
   entry of the negative outer product down in integer units, symmetrically,
   then subtracts $kI$. The symmetric rounding error has norm $\le k$
   by its row sums, so the resulting matrix is below the true Schur
   complement in quadratic form. Inductively positive pivots certify
   strict positivity of the original shifted block by completing squares.
   This also covers complex trial vectors by real and imaginary parts.
   The minimum principle moves both endpoints by at most the norm allowance
   in step 4. Endpoints are printed with outward decimal rounding.

The positive gaps in Table~\ref{tab:gaps} belong to the untruncated
filtered dynamics. The enclosures make no inference about the
thermodynamic limit or about a four-site obstruction on even rings
of at least 48 sites.

\subsubsection*{Additional finite certificates}

The same program performs the following additional tests. The general
arguments above are analytic.

\paragraph{Local trials.} The complete first-momentum odd-parity block of the rounded symmetric
  discriminant is used at $L=6,8$ and $\beta=1/16$. In the proposed
  reflection gauge take the entries of $Z_0$, $Z_{-1}Z_0 Z_1$ and
  $S_{-1,0}Z_1+Z_{-1} S_{0,1}$ in this block, multiplied by the
  two rounded Gibbs quarter powers. The words are even under reflection,
  so their matrix elements in that gauge are real. Restriction to one
  momentum difference implements Fourier summation up to a common
  scalar. Projection off the first vector $v$ gives two columns $U$.
  With $A$ the rounded block in integer units, minimize energy at fixed
  overlap by solving $U^t A U c=-U^t A v$ over the rationals.
  The program checks strict decrease, the exact square-completion
  identity and the two normal equations. This is a support-three
  Galerkin experiment. It does not certify an infinite-volume minimizer.

\paragraph{Compression.} For $w=v+Uc$ put $b=w^tAw/\|w\|^2$,
  $r^2=\|Aw\|^2/\|w\|^2-b^2$. The certificate adds $2B$ times the
  rank-one projector onto $w$, rounds entries down with symmetry and
  pays the block dimension in integer units for the norm error.
  Positivity above $t$ proves compression above $t$ on $w^\perp$.
  For $b<t$ the Schur bound $b-r^2/(t-b)$ follows by completing
  squares on this complement. In dimension 38 the script also forms
  the exact compression in a rational, nonorthogonal basis and solves
  the full shifted system at the enclosure's lower test shift, checking
  the scalar Schur correction against the resolvent bound. Table~\ref{tab:schur}
  gives the corresponding quantities divided by $B$ and rounded for display.
  For gap enclosures use Table~\ref{tab:gaps}.

\begin{table}[htbp]
\centering
\caption{First momentum, odd parity, at $\beta=1/16$.
The quotients and compression bounds concern the rounded block.}
\label{tab:schur}
\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$L$ & Block size & Initial & Corrected & Schur bound & Threshold\\
\midrule
$6$ & $38$ & $1.207509281$ & $1.205667731$ & $1.198000866$ & $1.538527135$\\
$8$ & $320$ & $0.719495330$ & $0.718756335$ & $0.714725789$ & $1.051812287$\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Exchange identities.} On the half-filled slice of eight sites the weights
  are proportional to $(101/100)^{\sum\eta_i\eta_{i+1}}$. For a nonconstant
  primitive the script checks the forward-and-return adjacent-swap path
  for every pair and every half-filled string. It also checks the exact conditional
  gradient identity in a four-site box, requiring a nonzero boundary
  covariance. The script also enumerates all compatible marked-bond subsets and
  verifies their total mass, integration by parts on the next free site,
  and telescoping to the predecessor, including gaps longer than one.
  It also tests the reflecting endpoint formula \eqref{eq:endpoints} on all eight-site
  bit and free-site patterns.
  This rational law serves as a test of the transfer identities in
  Sections~\ref{sec:9B} and~\ref{sec:9G}. It differs from the diagonal
  of an XXZ Gibbs state.

\paragraph{Dressing and resolvents.} For a rational positive six-by-six dressing on the four-site slice
  the program constructs all the orthogonal increments, pulls \eqref{eq:graded-form} back by
  congruence and checks positivity off the exact kernel for all six
  reference configurations. The dressing has diagonal $4096+i$ and
  unit entries at Hamming distance two. It tests the filtration algebra
  independently of the cluster proof. Three positive rational resolvent
  parameters for noncommuting two-by-two matrices test the Sylvester
  optimum, the derivative by implicit differentiation and the
  unintegrated trace identity in \eqref{eq:tilted-trace}. Further rational calculations
  check the phase multiplier in \eqref{eq:phase}, the linear and full unital
  splitting \eqref{eq:tilted-generator} on three-by-three matrices with two Taylor tilts,
  and \eqref{eq:schur-identity} on a five-by-five matrix with a two-dimensional first group.

\paragraph{Scalar bounds.} Rational upper bounds test the cluster series, the conjugation and
  degree estimates, the influence and path constants for
  $d=1,2,3,4,5,8,16,32,64,256$. The code also checks the two-point
  entropy majorant, sample Mellin inversion factors, the Fourier
  rectangle margins, and iteration inequalities. These finite tests
  do not replace the analytic arguments
  in Sections~\ref{sec:9F}--\ref{sec:9I}. In particular the finite spectral examples are
  outside \eqref{eq:smallness} and \eqref{eq:lower-range}.

\section{What remains open at the cutoff window}\label{sec:11}
Set $t_L(s)=L^2(\frac12\log V+s)/\lambda$. The estimates above
separate two questions. How accurately does the limiting diffusivity
locate the first spectral group at this time? Which shifts of this
group can arise from arbitrary initial states?

\subsection*{The rate needed from a current corrector}

Let $\lambda=\mu_1D_{\rm var}$. There is a reduction more precise than
requiring two unrelated one-sided bounds. In the KMS Hilbert space
orthogonal to constants we use $P_L$ as in Section~\ref{sec:9J}. Here
$r_L$ is the rescaled gap itself, not the auxiliary lower shift:
\[
 L^2(-G)=\begin{pmatrix}B&C^*\\C&E\end{pmatrix},\qquad r_L=L^2g_L .
\]
The proof gives $E\ge(2\lambda-o(1))I$, $B\to\lambda I$, and
$\|(E-\lambda)^{-1/2}C\|^2\to0$. In particular a sequence of additional
complementary eigenvectors with coefficient tending to $\lambda$ is
excluded. For large $L$ the first group has exactly the first-mode
multiplicity, by the torus characters and signed permutations, or the
coordinate reflections and axis permutations of the cube. At $r_L$ its effective matrix is zero. Hence
\[
 \begin{aligned}
 S_L&=B-\lambda I-C^*(E-\lambda)^{-1}C\\
 &=(r_L-\lambda)\{I+C^*(E-r_L)^{-1}(E-\lambda)^{-1}C\}.
 \end{aligned}
\]
The braces are $I+o(1)$ in norm by the separation and \eqref{eq:schur-error}.
Consequently $\|S_L\|=o(1/\log L)$ is necessary and sufficient
for the rate $L^2g_L-\lambda=o(1/\log L)$ in this construction. Proving each error
separately that small is sufficient. There may be cancellation.

The construction of $P_L$ uses fixed local trials to any prescribed
accuracy followed by diagonal selection of the volume. There is no
quantitative relation between the accuracy and the first admissible
volume in this selection. For example for a unit coordinate let
$k(t)=(J_1,T_tJ_1)_0$ and $H_T=\int_0^T T_t J_1\,dt$. The exact
uncut trial has excess energy
\[
 \|v-\partial H_T\|^2-\chi D_{\rm var}=\int_{2T}^\infty k(t)\,dt .
\]
This follows by expanding the square using \eqref{eq:variational} and \eqref{eq:green-kubo}. Integrability and
positivity alone do not bound the last display by $o(1/\log L)$
at $T=c\log\log L$ or even $T=L^\eta$. For example the function
\[
 k_*(t)=\int_0^{e^{-1}} e^{-xt}\frac{dx}{(\log(1/x))^2}
\]
is nonnegative, decreasing, completely monotone, and has total integral
one by positive integration. Its tail at $T\ge e$ is at least
$e^{-1}/\log T$ by restricting to $x\le 1/T$. This example shows the limitation
of a qualitative integrability argument. We make no identification of
$k_*$ with the current correlation of the XXZ model. A joint estimate must also
control the localization error of $H_T$, the finite-volume covariance errors
of the growing trial and the complementary response. The stationary
gradient proof uses an ergodic average along a marked line and approximation
of an arbitrary square-integrable field by local functions. Neither
passage supplies a uniform modulus on the family of growing trials.

Even a small relative error in the rate matters. If
$r_L=\lambda(1+\delta_L)$ then
\[
 \sqrt V e^{-g_L t_L(s)}
   =e^{-s}\exp[-\delta_L(\tfrac12\log V+s)] .
\]
If $\delta_L=c/\log L$, the extra multiplier therefore tends to
$e^{-dc/2}$. Absolute convergence of the equilibrium two-time
correlation in Section~\ref{sec:9J} cannot distinguish these shifts.

\clearpage
\subsection*{A rate alone does not determine the worst state}

There are two distinct missing dynamical estimates. At
$t_L(s)=L^2(\tfrac12\log V+s)/\lambda$, sufficient inputs to Corollary~\ref{th:window}
are the following, with subsequences allowed for every sequence of
initial states.
\begin{itemize}
\item At $t_L(s)-aL^2$ for some fixed $a>0$ there is a uniform bound on
  the relative entropy with respect to the sector Gibbs matrix.
\item At $t_L(s)$ the joint measured fields on every fixed dyadic partition
  converge to a mixture of the equilibrium Gaussian field shifted only
  in the first real eigenspace, with standardized shifts $e^{-s}b$
  satisfying $|b|\le A_*$. At least one sequence must realize a
  deterministic shift of length $e^{-s}A_*$.

\end{itemize}
The trace-norm passage for arbitrary matrices is proved in Section~\ref{sec:9A}.
For one shift the likelihood ratio crosses one on a half-space, giving
$2\Phi(|b|e^{-s}/2)-1$. Convexity bounds every mixture by the maximum
of the single-shift distances. Thus those inputs, including attainment,
would give the profile $\operatorname{erf}(A_*e^{-s}/(2\sqrt2))$.

There is a second sufficient route. Proposition~\ref{th:spectrum} proves convergence
of every fixed spectral group and the Ornstein--Uhlenbeck evolution of
bounded equilibrium fields. In particular it gives the error function
for states prepared with a fixed Gibbs-sandwiched exponential tilt.
Proposition~\ref{th:profile} deduces a mixture law for general initial states under
the entropy hypothesis \eqref{eq:entropy-criterion}. Writing $H_L(s)$ for the worst relative
entropy and $M_L(s)$ for the largest norm of the mean standardized first
group, it would suffice to prove, for the same $A_*>0$,
\[
 \limsup_{n\to\infty}2e^{-2n}\limsup_{L\to\infty} H_L(-n)\le A_*^2,
 \qquad
 \limsup_{n\to\infty}e^{-n}\liminf_{L\to\infty} M_L(-n)\ge A_* .
\]
The first bound also gives bounded entropy at each fixed parameter by
monotonicity, since the limit of \eqref{eq:petz-decay} after division by $a$ gives relative entropy
decay as $a$ decreases to zero. In this approach the first inequality bounds the second moment
of the mixing vector and the second forces asymptotic concentration
for suitable starts. Neither inequality has been established at this
precision. An order bound on a mixing time does not imply them.

The second-moment inequality in Section~\ref{sec:9E} has an unspecified rate
$c$ in diffusive units. Its right side at the claimed center is
$C+C V^{1-c/(2\lambda)}e^{-cs/\lambda}$. It does not establish an
order-one bound there. The sharper finite-list inequality \eqref{eq:finite-modes}
requires control of the actual low-mode moments, including the
exceptional-count term. The proof in Sections~\ref{sec:9G}--\ref{sec:9I} uses a fixed
tolerance relative to the size of a moderate initial field and an
iteration of comparisons with classical branches. Even per-step factors
in $[0.46,0.55]$ give a ratio of possible amplitudes
$(0.55/0.46)^n$ after $n$ steps. At $n$ proportional to $\log L$ this
is a power of $L$. The argument is confined to a range growing
strictly between equilibrium fluctuations and order $\sqrt V$.
It establishes neither the required absolute precision nor the
transfer of a general macroscopic initial profile into that range.

In particular one cannot use initial occupation maximizers for the
linear heat equation to specify $A_*$. At positive inverse temperature
the diagonal does not have an autonomous exclusion generator here.
One needs to derive the density-dependent macroscopic evolution and
its asymptotic first-mode map, or supply a different argument identifying
the complete set of attainable shifts. A static Gaussian theorem and
the equilibrium linear response describe neither of these. The generator
with Hamiltonian transport and bulk dephasing has a different instantaneous
current, including at $\beta=0$. Its combinatorial formulas for correctors
and its bounds on the off-diagonal part of a state cannot simply be
substituted. At equilibrium the off-diagonal part of $\sigma$ is nonzero
on any nontrivial connected slice, since otherwise its logarithm would be
diagonal, which contradicts the hopping entries of $H$.

\subsection*{Other parameter ranges and boundaries}

The smallness of the conjugated occupation commutators and the conditional
exchange influences is used before any limit is taken. The logarithm of
the configuration-column polynomial in Section~\ref{sec:9E} must also be small
in a support-weighted norm. Absent these estimates, uniqueness of the
Gibbs state in a sector does not give a uniform diffusive lower bound.
In one dimension Sections~\ref{sec:chain}--\ref{sec:chain-entropy}
replace these smallness assumptions for gap and upper mixing bounds.
The separate argument of Sections~\ref{sec:cutoff}--\ref{sec:leading-time}
also proves leading-time cutoff on the chain. Neither argument gives a
higher-dimensional low-temperature gap bound.

Section~\ref{sec:9M} treats the unmodified reflecting cube by centering the
ordinary drift at its actual equilibrium expectation. In particular
the first and last free sites have different endpoint coefficients in
\eqref{eq:endpoints}. The surface error bounds there are qualitative. They do not
give a uniform comparison of the phase shift at logarithmic times.
Quantitative centering thus remains
open for both boundary conditions.

Finally exponential localization does not imply an exactly four-site
jump representation. Cutting the tails changes the KMS identity in
general. Nonconserving rapid mixing theorems concern different generators.
The calculations in the script are finite algebra, finite spectral
enclosures and tests of constants. None is a test for an infinite-volume
tail, a worst-case profile or a strictly local no-go theorem.

\section{One dimension at every finite temperature}\label{sec:chain}

\begin{theorem}[All-temperature bounds on the path and ring]\label{th:chain}
Let $d=1$ and fix $0<\beta<\infty$ and $\Delta$. For the Gaussian generator
\eqref{eq:generator} on the periodic chain or the reflecting chain with
only its interior bonds, there is a constant $c(\beta,\Delta)>0$ such that
\begin{equation}\label{eq:chain-gap}
 g_{L,N}\ge c(\beta,\Delta)L^{-2},\qquad 1\le N\le L-1 .
\end{equation}
For $N=\lfloor p_0L\rfloor$, $0<p_0<1$, we have $g_L\asymp L^{-2}$ and
\begin{equation}\label{eq:chain-mixing}
 t_{\rm mix}(\epsilon)\le C_{\beta,\Delta,p_0} L^2
      \big(\log L+\log(1/\epsilon)\big),\qquad 0<\epsilon<1 .
\end{equation}
The latter bound is for the supremum over all density matrices in the
sector. No constant is required to stay bounded as $\beta J\to\infty$.
\end{theorem}

In one dimension a cut has bounded cost even when the interaction is
not small. This lets us replace the perturbative projection and exchange
estimates by a bound along pinned strings, a canonical comparison in
Section~\ref{sec:chain-exchange} and a conditional entropy estimate in
Section~\ref{sec:chain-entropy}. The resulting contraction gives the
fixed-density $O_\epsilon(L^2\log L)$ mixing upper bound
\eqref{eq:chain-mixing} and the uniform sector upper bound
\eqref{eq:chain-allmix}, without a matching lower bound or sharp leading
constant.

With $P_N$ the charge projection put
\[
 \tau=\beta/2,\qquad T=e^{-\tau H},\qquad M=T^2,\qquad
 \sigma=P_N M/\operatorname{Tr}(P_N M).
\]
We form $T,M$ on the full space before taking sector compressions. The
right norm $\|X\|_r^2=\operatorname{Tr}\sigma X^*X$ and the bare form
$E_0(X)$ of Section~\ref{sec:4} refer to the current geometry and sector.
Our target for the gap is
\begin{equation}\label{eq:chain-bare}
 \inf_{z\in\mathbb C}\|X-zI\|_r^2\le C L^2 E_0(X).
\end{equation}
Indeed $E_0(X)\le C\mathcal J(X)$ by the first part of Section~\ref{sec:4}:
the interval count and the Gaussian test there use no density or
small-temperature-parameter assumption in dimension one. The test
integrates against the full noise; it does not change the jumps.
By \eqref{eq:dissipation} and KMS symmetry, a gap eigenoperator is
centered and $\mathcal J(X)=2g_{L,N}\|X\|_r^2$. This uses the reality
of the eigenvalue, not self-adjointness in the right norm.

\subsection{Local conjugations and cuts}\label{sec:chain-cuts}

For an operator $B$ on an interval of length $m$, decompose
$e^{zH}B e^{-zH}$ by the number $j$ of enlargements of the interval.
At level $j$ the terms are supported in its $j$-neighborhood and the
sum of their norms is at most
\begin{equation}\label{eq:chain-growth}
 \|B\| e^{2J|\operatorname{Re} z|(m+j)}(4J|z|)^j/j! .
\end{equation}
Evolve first with the Hamiltonian internal to the current interval.
Duhamel's formula for the difference from full evolution inserts a
commutator with one of at most two crossing bonds followed by full
evolution for the remaining time. Enlarge by one site and repeat. The
fractions of time in the internal evolutions sum to one, and the ordered
simplex has volume $1/j!$. This works with deleted bonds and on the ring,
including when the interval fills it. Charge is preserved termwise for
charge-preserving $B$. Below, a superexponential tail at radius $r$ means
a bound $C_a e^{-ar}$ for every fixed $a>0$.

Cut a bounded number of bonds, $H=H_0+V_c$. For $0\le u\le\tau$,
\[
 W(u)=e^{-uH}e^{uH_0},\qquad W'(u)=-W(u)e^{-uH_0}V_c e^{uH_0}.
\]
By \eqref{eq:chain-growth} the coefficient is uniformly bounded and
truncating it to radius $r$ about the cuts costs a superexponential
error. Integrating this equation and the inverse equation bounds both
$W$ and $W^{-1}$ uniformly, also for the truncated solution. Variation
of constants bounds the solution error by a constant times the coefficient
error. At separated cuts with disjoint neighborhoods the truncated
solution factors over the cuts. Since $T=W(\tau)e^{-\tau H_0}$, with
$M_0=e^{-\beta H_0}$ we obtain
\begin{equation}\label{eq:chain-cut}
 C^{-1}M_0\le M\le C M_0 .
\end{equation}
This is an operator inequality, also valid after compression. It does
not use operator monotonicity of the exponential. One cut compares the
normalized right norms on the ring and path in both directions. All
path seeds occur on the ring, so it suffices to prove \eqref{eq:chain-bare}
on the path. We will not pay a fixed cut cost at every scale.

For charge-preserving $B$ on an interval $I$ of length $m$ we have
\begin{equation}\label{eq:chain-comm}
 \|[X,B]\|_r\le C e^{Cm}\|B\|
       \left(\sum_{U\text{ internal to }I}\|[X,U]\|_r^2\right)^{1/2},
\end{equation}
where $U$ runs through site and bond seeds. Cut $I$ free and replace its
weight by the identity. By \eqref{eq:chain-cut} and $\|H_I\|\le Jm$ the
metrics with the same normalization compare within $Ce^{Cm}$. In the
replacement metric left and right multiplication by internal
charge-preserving unitaries are isometries. Average conjugations of $X$
by products of site $Z$'s and permutations in $I$. The average is diagonal
in the string on $I$, with outside coefficients depending only on the
count there, hence commutes with $B$. Each averaging unitary is a word
of length at most $m+m^2$ in internal seeds. Telescoping bounds the
distance to the average by this length times the square root in
\eqref{eq:chain-comm} in the replacement norm. Both multiplications by
$B$ cost at most $\|B\|$ there. Absorb the polynomial in the exponential.

For a family of terms of radius $j$ about each site or bond, a given
seed is counted at most $C(j+1)$ times in the squared estimates. Thus
the direct-sum norm of the commutators costs at most $Ce^{Cj}$ times the
largest local norm times $\sqrt{E_0(X)}$. Sum \eqref{eq:chain-growth}
in this bound to obtain
\begin{equation}\label{eq:chain-dressed}
 \sum_{B\in\{n_i\}_i\,\cup\,\{S_e\}_e}\|[X,TBT^{-1}]\|_r^2\le C E_0(X).
\end{equation}

\subsection{Propagation through a pinned string}\label{sec:chain-pin}

On any open interval use the metric
$\langle u,v\rangle_M=\langle Tu,Tv\rangle$, conjugate linear first.
Fix a computational string $\eta$. Let $F_I$ consist of vectors pinned
to $\eta$ on $I$, arbitrary elsewhere. Let $P$ be the metric projection
onto $\mathbb C|\eta\rangle$. We claim, uniformly in the string, that
\begin{equation}\label{eq:chain-pin}
 \|(1-P)v\|_M^2\le C\sum_i\operatorname{dist}_M(v,F_{\{i\}})^2 .
\end{equation}

For the cut after $j$, put $R_j=F_{[1,j]}$, $L_j=F_{[j+1,L]}$ and let
$P_j$ project onto $R_j$. In the cut product metric the distance of
$u\in L_j$ to $R_j$ equals its distance to the string line. By
\eqref{eq:chain-cut} the former in the true metric is at least a fixed
positive multiple of the latter. Pythagoras gives
\begin{equation}\label{eq:chain-angle}
 \|(P_j-P)u\|_M\le\theta\|u\|_M\quad(u\in L_j),\qquad \theta<1 .
\end{equation}
Moreover $P_j u$ can be approximated in this norm by a vector in
$R_j\cap L_{j+b}$ with error $C_a e^{-ab}\|u\|_M$ for $j+b\le L$.

Indeed normalize the two string factors $x,y$ in the cut metrics.
Write $u=z\otimes y$ and use primes to indicate application of the
cut factors $T_l,T_r$, so $\|z'\|\le C\|u\|_M$. In these coordinates
the metric is $K_c=W(\tau)^*W(\tau)$. The projection normal equations give
\[
 (T_l\otimes T_r)P_j u=x'\otimes D^{-1}B y',\qquad
 D=\langle x'|K_c|x'\rangle_l,\quad B=\langle x'|K_c|z'\rangle_l .
\]
The subscript denotes a partial matrix element. The operator $D$ is
bounded and uniformly positive. Truncating the cut solution at radius
$\lfloor b/2\rfloor$ approximates $D^{-1}B$ by an operator $O$ on the
initial part of the right interval with norm at most $C\|u\|_M$ and
superexponential error times $\|u\|_M$, by the inverse difference identity.
To return to the original coordinates truncate $T_r^{-1}OT_r$ to the
first $b$ right sites by \eqref{eq:chain-growth}. The error must still
be small after applying $T_r$. For each discarded term $D_h$ supported
on at most $b/2+O(1)+h$ sites,
\[
 \|T_rD_h y\|\le\|T_rD_h T_r^{-1}\|\le C e^{C(b+h)}\|D_h\|.
\]
The factorial for $h\ge b/2-O(1)$ absorbs this cost. This proves the
local approximation, also after centering by $1-P$.

Consequently, for $u\in L_j$ and $v\in R_{j+r}$,
\begin{equation}\label{eq:chain-pairing}
 |\langle(1-P)u,(1-P)v\rangle_M|
       \le C e^{-c\sqrt r}\|u\|_M\|v\|_M .
\end{equation}
Center $v$ and take $b=\lfloor\sqrt r\rfloor$. At cuts
$j,j+b,\ldots$ replace the left vector by the localized approximation
to its centered projection, for $\lfloor r/b\rfloor$ steps. The centered
right vector belongs to every target $R_{j+sb}$, so the exact projections
preserve the pairing. At each step the error is at most $Ce^{-b}$ times
the current norm times $\|v\|_M$, and the next norm is at most
$\theta+Ce^{-b}$ times the current one. Sum the geometric series for
large $r$ and enlarge $C$ for bounded $r$.

\subsection{The metric across a pinned interval}\label{sec:chain-buffer}

Let an interval $K$ of length $r$ separate exterior intervals $X,Y$.
For large $r$ there are positive invertible factors $D_X,D_Y$, possibly
depending on the string, such that
\begin{equation}\label{eq:chain-buffer}
 \begin{gathered}
 (1-\epsilon_r)D_X\otimes D_Y\le \langle\eta_K|M|\eta_K\rangle_K
                 \le(1+\epsilon_r)D_X\otimes D_Y,\\
 \epsilon_r\le C e^{-c r^{1/4}} .
 \end{gathered}
\end{equation}
This relative comparison is needed for vectors, not just diagonal entries.
Cut $K$ free, conjugate the compression by $T_X^{-1}\otimes T_Y^{-1}$
and divide by $\|T_K|\eta_K\rangle\|^2$. The result is the expectation
of $W^*W$ on $K$ in $\psi=T_K|\eta_K\rangle/\|T_K|\eta_K\rangle\|$.
Up to superexponential error in $s=\lfloor r^{1/4}\rfloor$, $W^*W$
is the product of two uniformly bounded, uniformly positive operators
on the radius-$s$ cut neighborhoods. For contractions $B,D$ on the
respective ends of $K$ of width $s+O(1)$,
\[
 |\langle BD\rangle_\psi-\langle B\rangle_\psi\langle D\rangle_\psi|
          \le C e^{-c\sqrt r} .
\]
Apply \eqref{eq:chain-pairing} on $K$ to the pullbacks of $B^*\psi,D\psi$
by $T_K^{-1}$. Truncate the conjugated operators to the outer thirds via
\eqref{eq:chain-growth}; the metric errors are superexponential in $r$
by the estimate for discarded terms in Section~\ref{sec:chain-pin}.
The original vector norms are at most one and a gap of order $r$ remains.
Expand each cut operator in matrix units on its exterior neighborhood
only. There are $e^{O(s)}$ terms of bounded norm. Replacing the joint
expectation by the tensor product of the separate expectations therefore
costs $Ce^{O(s)-c\sqrt r}$ in operator norm besides the truncation error.
The separate expectations are uniformly positive. Undo the conjugation
and normalization to get \eqref{eq:chain-buffer}.

Write $d_I=\operatorname{dist}_M(v,F_I)$. For overlapping intervals
$I,J$ with overlap $K$ of length $r$, work first in $F_K$. In the product
metric in \eqref{eq:chain-buffer}, the two projections impose separate
exterior constraints and commute. The squared distance to the intersection
is at most the sum of the two squared distances. Thus
\[
 d_{I\cup J}^2\le\frac{1+\epsilon_r}{1-\epsilon_r}(d_I^2+d_J^2).
\]
This holds on the full space by splitting off $F_K^\perp$ orthogonally.
For bounded $|I|$ the estimate $d_I^2\le C\sum_{i\in I}d_{\{i\}}^2$
holds uniformly in the surroundings: cut $I$ free and replace its metric
by the identity, where the pin projections commute. At length $n$ take
$r=\lfloor\sqrt n\rfloor$ and average over overlap starts in the middle
third. Each child has length at most $3n/4$ for large $n$ and any site
is counted twice with probability at most $Cr/n$. The comparison constant
is at most $1+C n^{-1/2}$ times the maximum at lengths at most $3n/4$.
The inverse square roots sum geometrically starting at the smallest
scale. This proves \eqref{eq:chain-pin}.

\subsection{Column means and their exchange energy}\label{sec:chain-columns}

On the path put
\[
 w(\eta)=\langle\eta|M|\eta\rangle,\quad
 \psi_\eta=T|\eta\rangle/\sqrt{w(\eta)},\quad
 \mu(\eta)=w(\eta)\bigg/\sum_{|\xi|=N}w(\xi)\quad (|\eta|=N).
\]
Here $w$ is a string weight, distinct from the frequency density in
Section~\ref{sec:2}. For an observable $X$ set
$a_\eta=\langle\psi_\eta,X\psi_\eta\rangle$ and
$v_\eta=X\psi_\eta-a_\eta\psi_\eta$. The identity
$\sigma=\sum_\eta\mu(\eta)|\psi_\eta\rangle\langle\psi_\eta|$ gives
\begin{equation}\label{eq:chain-split}
 \inf_z\|X-zI\|_r^2=\mathbb E_\mu\|v_\eta\|^2+\operatorname{Var}_\mu a .
\end{equation}
These columns are not an orthonormal basis. For $D_i=T n_i T^{-1}$,
apply \eqref{eq:chain-pin} to $T^{-1}X\psi_\eta$. The ordinary single-pin
projector before applying $T$ gives an admissible approximant, so the
single-pin distance is at most
$\|(D_i-\eta_i)X\psi_\eta\|=\|[D_i,X]\psi_\eta\|$. Averaging and
\eqref{eq:chain-dressed} bound the first term by $C E_0(X)$.

For a bond $e$ let $D_e=T S_e T^{-1}$, $\eta'=S_e\eta$,
$r_e=w(\eta')/w(\eta)$. Then $D_e\psi_\eta=\sqrt{r_e}\psi_{\eta'}$ and
$C^{-1}\le r_e\le C$ by \eqref{eq:chain-growth} and $D_e^{-1}=D_e$.
At fixed $\eta$ the vectors $b_e=(D_e^*D_e-r_e)\psi_\eta$ have a uniformly
bounded Gram operator. Indeed before centering their pullbacks use
\[
 T^{-1}D_e^*D_e T=T^{-2}S_e T^2 S_e .
\]
For bonds at distance $r$, truncate these expressions to radius
$\lfloor r/4\rfloor$ by \eqref{eq:chain-growth}, again with superexponential
error in the vector metric. They vary only in a prefix and suffix separated
by order $r$. After centering, \eqref{eq:chain-pairing} bounds the Gram
entries by $Ce^{-c\sqrt r}$. Bounded row sums and duality give
$\sum_e|\langle b_e,v\rangle|^2\le C\|v\|^2$. Now use the exact identity
\begin{equation}\label{eq:chain-bond}
 r_e(a_{\eta'}-a_\eta)=
 \langle D_e\psi_\eta,[X,D_e]\psi_\eta\rangle+\langle b_e,v_\eta\rangle .
\end{equation}
Summing, averaging and using \eqref{eq:chain-dressed} yields
\begin{equation}\label{eq:chain-columns}
 \mathbb E_\mu\|v_\eta\|^2+
 \sum_e\mathbb E_\mu|a_{S_e\eta}-a_\eta|^2\le C E_0(X).
\end{equation}
The Gram bound avoids paying the within-column variance once per bond.
It remains to control the classical variance of the means. We use
$\mu$ only for static inequalities, not as a law of motion for diagonals.

\section{Canonical exchanges with arbitrary pins}\label{sec:chain-exchange}

Let $U$ be any ordered subset of $m$ free sites on the path, with all
other spins fixed arbitrarily. The full weight $w$ is evaluated on completed
strings even when the number of particles changes. Let $\mu_{U,K}$ be
the normalized law with $K$ particles on $U$. Write $\mu=\mu_{U,K}$ and
$\eta^{ij}$ for the string with entries $i,j$ interchanged. We prove
\begin{equation}\label{eq:chain-complete}
 \operatorname{Var}_\mu f\le \frac C m\sum_{i<j\text{ in }U}e_{ij},
 \qquad e_{ij}=\mathbb E_\mu|f(\eta^{ij})-f(\eta)|^2 .
\end{equation}
All constants are uniform in the ambient length, free set, pins and count.
This uniformity permits induction by adding pins.

Cutting a single site free in \eqref{eq:chain-cut} bounds the odds for
one versus zero given the rest in $[b,b^{-1}]$ for some $0<b<1$.
Every transposition thus changes $w$ by a bounded factor. With a
contiguous string of $r$ sites fixed, the diagonal of
\eqref{eq:chain-buffer} factors the weights on its two sides up to
relative error $Ce^{-c r^{1/4}}$ for large $r$. The same comparison holds
after multiplying by separate nonnegative weights and summing separately.
In particular changing a spin at $j$ changes the single-site log odds at
$i$ by at most $\alpha(|i-j|)$, where
$\alpha(d)=C e^{-c d^{1/4}}$ with $C$ enlarged at small distances.
These properties hold also for holes.

\subsection{Arrival rates at low density}\label{sec:chain-dilute}

Represent the occupied free sites by a set $A$. For $j\notin B$ let
$r_j(B)=w(B\cup\{j\})/w(B)$, retaining all original pins. Consider
the continuous-time moves
\begin{equation}\label{eq:chain-arrival}
 i\to j:\quad m^{-1}r_j(A\setminus\{i\}),\qquad i\in A,\quad j\notin A .
\end{equation}
For $B=A\setminus\{i\}$, multiplying the rate by $w(A)$ gives
$w(B)r_i(B)r_j(B)/m$, proving reversibility.

For neighbors $O\cup\{x\},O\cup\{y\}$ in the metric counting the particles
to move, we match departures $x,y$ and destinations $y,x$, with identity
matches elsewhere. Matched moves occur together at the lesser rate and
on one side alone at the excess rate. Moves from $x,y$ to a common vacancy have
identical rates and coalesce at total rate at least $b(m-K-1)/m$.
Common departures to $y,x$ and direct discrepancy exchanges cannot
increase the distance. Only unmatched rates from a common departure to
a common vacancy $j$ can increase it, by one. Per departure the excess
at $j$ is bounded by
\[
 C[\alpha(|j-x|)+\alpha(|j-y|)]/m .
\]
This is the advantage of the arrival rate: there is no removal cost
depending on the distance of the departure from $x,y$. Summing costs
at most $C(K-1)/m$. For $0<K\le\delta m$, with $\delta>0$ sufficiently
small, the drift at distance one is at most $-c<0$, since $1/m\le\delta$.
For a real nonconstant eigenfunction choose an oriented neighboring pair
attaining its positive Lipschitz seminorm. The metric is a path metric,
so the coupled generator on the difference is at most $-c$ times this
seminorm. Hence the gap is at least $c$. The reversible variance inequality
and the upper rate bound give \eqref{eq:chain-complete}, also for complex
$f$ by separating real and imaginary parts. Use holes if $m-K\le\delta m$;
empty and full sectors have zero variance.

\subsection{Mixing before conditioning on the count}\label{sec:chain-grand}

For $\delta m\le K\le(1-\delta)m$ choose the real tilt $h$ so that
$\nu\propto w e^{hS}$, $S=\sum_{i\in U}\eta_i$, has mean count $K$.
The mean increases strictly from zero to $m$, with derivative the
variance. The odds bound gives $|h|\le C_\delta$. The field remains
fixed under subsequent pinnings. Conditional probabilities of either value at a free
site are at least $a>0$, even with only partial information on the rest.

For bounded functions on a prefix and suffix separated by $r$ sites,
uniformly with arbitrary pins,
\begin{equation}\label{eq:chain-cov}
 |\operatorname{Cov}(f,g)|\le C\|f\|_\infty\|g\|_\infty e^{-c r^\gamma},
 \qquad \gamma=1/8 .
\end{equation}
In fact suffix laws for two pasts before the gap differ by at most this
order in total variation. Expose sites from left to right including the
deterministic pins. For histories agreeing on the last $l$ sites the
two next-spin laws have distance at most
$d_l=\min(1-2a,Ce^{-c l^{1/4}})$, by the relative factorization across
the agreeing string after summing the common future weights. Couple
maximally at each step. The probability to agree for $s$ steps is at
least $\prod_{l\ge0}(1-d_l)>0$. Try disjoint runs of length
$s=\lfloor\sqrt r\rfloor$ in the gap. The failure probability is at
most $Ce^{-c\lfloor r/s\rfloor}$. After the first success the probability
of any later mismatch is at most $\sum_{l\ge s}d_l$. This proves
\eqref{eq:chain-cov}, also in reverse order. Distances can be weakened
to ranks in $U$ before any further pins are added.

Write $\nu_D$ for conditioning on specified values at $D\subset U$.
The count $S$ includes those fixed entries. If $m'$ sites remain free,
\begin{equation}\label{eq:chain-count-var}
 cm'\le\operatorname{Var}_{\nu_D} S\le Cm'.
\end{equation}
The upper bound follows by summing \eqref{eq:chain-cov}. At remaining
sites let $Y_i=\eta_i-\mathbb E[\eta_i\mid\text{all other sites}]$.
Then $\operatorname{Cov}(S,\sum_iY_i)\ge cm'$ by the conditional
variances. For $i\ne j$, conditioning off $i$ gives
$|\mathbb E Y_iY_j|\le C\alpha(|i-j|)$ by the variation of the conditional
mean at $j$. Thus $\operatorname{Var}(\sum_iY_i)\le Cm'$ and the lower
bound follows by Cauchy--Schwarz.

Let $\kappa_j$ be the cumulants of $S$, the coefficients of $z^j/j!$
in the formal logarithm of its moment generating function. Uniformly for
integers $j\ge1$,
\begin{equation}\label{eq:chain-cumulants}
 |\kappa_j(\nu_D)|\le m(Cj)^{Cj},\qquad
 |\kappa_j(\nu_D)-\kappa_j(\nu)|\le |D|(Cj)^{Cj} .
\end{equation}
Indeed for $j$ possibly repeated sites, expanding the logarithm gives
the sum over partitions of products of block moments with coefficient
$(-1)^{p-1}(p-1)!$ for $p$ blocks. For $j\ge2$ split the ordered indices
at the largest successive gap $g$. Making the two groups independent
kills the joint cumulant by factorization. Each mixed moment changes by
at most $Ce^{-c g^\gamma}$ by \eqref{eq:chain-cov}, using a trivial bound
if $g=0$. The partition count, factorial and telescoping cost are at most
$(Cj)^{Cj}$. For the change upon adding a pin at $t$, take the largest
gap including $t$. If both groups contain original indices, each cumulant
separately has this decay. If $t$ alone is separated, conditioning changes
each moment by at most $Ce^{-c g^\gamma}/a$. This also covers $j=1$;
the unconditioned mean bound is immediate. At largest gap $g$ the number
of tuples is at most $m j!(g+1)^{j-1}$ without an anchor, and at most
$(j+1)!(g+1)^j$ with $t$ anchored. Sum over gaps and telescope the pins
to obtain \eqref{eq:chain-cumulants} by multilinearity.

\paragraph{Cumulant growth.}
Explicitly, $\sum_{g\ge0}(g+1)^j e^{-c g^{1/8}}\le(Cj)^{8j}$:
reserve half the exponential for summation and maximize the other
factor in $g^{1/8}$. This estimate by itself concerns the gap sum, before
partition and ordering factors. Even the full estimates in
\eqref{eq:chain-cumulants} can use $(Cj)^{8j}$ in place of $(Cj)^{Cj}$:
take $s=\lfloor r^{4/5}\rfloor$ in the coupling to get $\gamma=1/5$,
so the gap sum costs $(Cj)^{5j}$. There are at most $j^j$ partitions,
the coefficients cost at most $j!$, and ordering costs at most $(j+1)!$;
the remaining polynomial factors are absorbed into $C^j$. We need only
the coarser form for polylogarithmic orders.

\subsection{A uniform lattice expansion}\label{sec:chain-lattice}

Let $m$ be large, $k=k(m)=\lfloor m^{1/10}\rfloor$ and $|D|\le2k$. Put
\[
 \delta_D=\mathbb E_{\nu_D}S-K,\qquad v_D=\operatorname{Var}_{\nu_D}S,
 \qquad v=v_\varnothing,\qquad p_D=\nu_D(S=K).
\]
By \eqref{eq:chain-count-var}--\eqref{eq:chain-cumulants}, $v_D\asymp m$
and $|\delta_D|+|v_D-v|\le Ck$. Uniformly in the patterns,
\begin{equation}\label{eq:chain-local}
 \sqrt{2\pi v}\,p_D=1-\frac{v_D-v}{2v}-\frac{\delta_D^2}{2v}
     +O\left(\frac{1+|\delta_D|}{m}+\frac{k^4}{m^2}\right).
\end{equation}
The variance correction must be kept until ratios are taken.

\paragraph{Outer frequencies.}
Fix an integer $A_0$ with $A_0\gamma>2$, and put
$R=\lceil(\log m)^{A_0}\rceil$. Greedily select at least $cm/R$
remaining sites separated by $R$ and condition on all others. Their
conditional law is within $O(m^{-12})$ in total variation of independent
Bernoulli variables of parameters in $[a,1-a]$. Indeed fix reference
values for the other selected spins in each single-site conditional.
Varying these spins costs at most $Cm\alpha(R)$ in log odds, also after
averaging unspecified ones. Couple sequentially to bound the error by
$Cm^2\alpha(R)$, smaller than any inverse power. Since
$|1-p+pe^{it}|^2=1-4p(1-p)\sin^2(t/2)$, the characteristic function
of $S$ has modulus at most $e^{-cmt^2/R}+O(m^{-12})$ on $[-\pi,\pi]$.
In the variable $u=t\sqrt{v_D}$ the integral outside
$|u|\le U_0=(\log m)^{A_0+2}$ is $O(m^{-2})$.

\paragraph{Central frequencies.}
For $X=(S-\mathbb E_{\nu_D}S)/\sqrt{v_D}$ we use an even cumulant cutoff
$q\in[U_0^4,U_0^4+2]$ and write $P_q(z)=\sum_{j=2}^q\kappa_j(X)z^j/j!$.
On $|z|\le\sqrt q$, terms of degree $j\ge3$ sum absolutely to $o(1)$:
each is bounded by $m^{1-j/2}(Cq)^{Cj}$ by \eqref{eq:chain-cumulants},
geometrically summable since $q$ is polylogarithmic. Thus
$|\exp P_q(z)|\le e^{q/2+1}$. Its coefficients through degree $q$ agree
with those of $\mathbb E e^{zX}$. Cauchy's coefficient estimate and
evenness give $\mathbb E|X|^q/q!\le e^{q/2+1}q^{-q/2}$. Taylor's
real-axis remainder for $e^{iuX}$ through degree $q-1$ and the
coefficient tail for $\exp P_q(iu)$ are both $O(m^{-12})$ on
$|u|\le U_0$ since $U_0/\sqrt q\le1/U_0$. No uniform zero-free disk for
the moment generating function is assumed. Separating the cubic yields
\begin{equation}\label{eq:chain-central}
 \mathbb E e^{iuX}=e^{-u^2/2}\left(1+
 \frac{\kappa_3(\nu_D)(iu)^3}{6v_D^{3/2}}+O((u^4+u^6)/m)\right)+O(m^{-12}).
\end{equation}
The fourth term is $O(u^4/m)$ at fixed order, and for the terms from
degree five on the extra $m^{-1/2}$ absorbs every fixed power of $\log m$
in the geometric bound. The cubic is $O(|u|^3/\sqrt m)$.

In lattice inversion multiply by $e^{iu\delta_D/\sqrt{v_D}}$. The
normalized Gaussian integral gives $e^{-\delta_D^2/(2v_D)}$. The odd
cubic integrates to zero at zero shift and costs $O(|\delta_D|/m)$
after shifting, by $|e^{ix}-1|\le|x|$. Other errors integrate to
$O(1/m)$. Expand the Gaussian and $\sqrt{v/v_D}$; the products of
corrections and denominator replacements cost $O(k^4/m^2)$. This proves
\eqref{eq:chain-local}.

\subsection{Separated blocks and a signed projection estimate}\label{sec:chain-project}

Arrange the $m$ free sites cyclically in rank order only for choosing
blocks; this adds no interaction. Let $B,C$ be length-$k$ blocks with
gaps at least $R$ on both arcs. Each has at most two components in
linear order. Use subscripts $B,C,BC$ for specified patterns. Their
grand-canonical probabilities factor up to relative error $O(m^{-10})$.
Expose one block one site at a time. Pinning the other changes each
next probability by at most $Ck e^{-cR^\gamma}$ by \eqref{eq:chain-cov}
for singleton pairs, adding one pin at a time. Divide by the single-site
lower bound $a$ and multiply. This never divides by a small whole-pattern
probability. Moreover
\begin{equation}\label{eq:chain-additive}
 \delta_{BC}=\delta_B+\delta_C+O(m^{-10}),\qquad
 v_{BC}-v=(v_B-v)+(v_C-v)+O(m^{-10}).
\end{equation}
Each site is at distance at least $R/3$ from one block. Adding that block,
with or without the other, changes the mean there negligibly. For the
variance sum covariances over pairs. Pairs at distance at least $R/4$
have negligible covariance under every pinning. Otherwise one of the
blocks is at distance at least $R/4$ from the interval of the pair;
adding its pins changes the joint and single moments negligibly by
\eqref{eq:chain-cov}. The bounds survive summation, even for a wrapping block.

Since $\mu=\nu(\cdot\mid S=K)$, the ratio of joint to product pattern
probabilities under $\mu$ is the grand-canonical ratio times
$p_{BC}p_\varnothing/(p_B p_C)$. By \eqref{eq:chain-local} and
\eqref{eq:chain-additive}, this equals
\begin{equation}\label{eq:chain-signed}
 1-\delta_B\delta_C/v+E_{BC},\qquad
 |E_{BC}|\le C\left(\frac{1+|\delta_B|+|\delta_C|}{m}+\frac{k^4}{m^2}\right).
\end{equation}
In particular the one-block marginals of $\mu,\nu$ compare by a bounded
factor. Also $\mathbb E_\mu\delta_B^2\le Ck$: the contribution from $B$
is its centered count, of variance $O(k)$ under $\nu$. The contribution
off $B$ is uniformly bounded. Telescope the pins and sum
$Ce^{-c d^\gamma}$ from \eqref{eq:chain-cov} over pairs of rank distance
$d$ straddling a block endpoint. There are at most $d$ per endpoint for
each $d$, and at most four endpoints. Thus $E_{BC}$ has $L^2$ norm at
most $C(\sqrt k/m+k^4/m^2)$ under the product of canonical marginals.

For centered $f$ let $P_B f=\mathbb E_\mu[f\mid\eta_B]$. We claim
\begin{equation}\label{eq:chain-avg}
 \frac1m\sum_{B\text{ cyclic length }k}\|P_B f\|_2^2
       \le\frac{k}{m}(1+C m^{-1/30})\|f\|_2^2 .
\end{equation}
We first consider $h_0=\lfloor m/(k+R)\rfloor$ blocks separated by gaps of at least
$R$. For centered block functions $f_B$ put $z_B=\mathbb E_\mu(\delta_B f_B)$.
In $\|\sum_B f_B\|_2^2$ the off-diagonal rank-one contribution in
\eqref{eq:chain-signed} is
\[
 (\sum_B|z_B|^2-|\sum_B z_B|^2)/v\le C(k/m)\sum_B\|f_B\|_2^2 .
\]
Taking absolute values before summing would lose this sign. The remaining
off-diagonal terms are bounded by
$C h_0(\sqrt k/m+k^4/m^2)\sum_B\|f_B\|_2^2$ by Cauchy--Schwarz. By
duality of summation and the column of projections on centered functions,
\[
 \sum_{B\text{ chosen}}\|P_B f\|_2^2
 \le[1+C(k/m+k^{-1/2}+k^3/m)]\|f\|_2^2 .
\]
Average over cyclic rotations. Each start occurs $h_0$ times and
$1/h_0\le(k/m)(1+C(R/k+k/m))$ for large $m$. All relative errors are
$O(m^{-1/30})$, proving \eqref{eq:chain-avg}.

\subsection{Deletion without a loss at short distances}\label{sec:chain-delete}

Let $Q_m(f)$ be the unnormalized sum of $e_{ij}$ over pairs of cyclic
rank distance at least $k(m)$. Let $A_m$ be the least uniform constant
in $\operatorname{Var}_\mu f\le A_m Q_m(f)/m$. If $k=1$ all pairs are
retained. Otherwise $m\ge1024$ and $m-4k\ge m/2$. For any family of
omitted pairs of maximum incidence degree $d_0$,
\begin{equation}\label{eq:chain-shell}
 \sum_{\text{family}}e_{ij}\le C(d_0/m)Q_m(f).
\end{equation}
Average over at least $m-4k$ intermediate sites $l$ far from both
endpoints, using $(ij)=(il)(jl)(il)$. Squared telescoping costs a factor
three, intermediate laws cost a bounded factor by the transposition ratio,
and each retained edge is used for at most $Cd_0$ choices before dividing
by the number of intermediates. Thus the dilute cases of
\eqref{eq:chain-complete} give a bounded restricted constant as well.
At bounded sizes every sector has uniformly comparable weights by a
bounded number of transpositions. All-pair exchanges connect it and
\eqref{eq:chain-shell} compares to retained pairs. For $m=1$ the variance
is zero.

For large intermediate $m$ condition on a uniform cyclic length-$k$ block.
With $x=k/m$, the mean conditional variance is at least
$[1-x(1+C m^{-1/30})]\operatorname{Var}_\mu f$ by \eqref{eq:chain-avg}.
For each pattern the remaining law belongs to the same pinned class at
$m'=m-k$. Apply the restricted inequality there. A retained parent pair
survives with probability $1-2x$, as no chosen block contains both
endpoints. Deletion only decreases cyclic distance. Newly usable edges
thus lie in the shell of parent distances $[k(m'),k(m))$, of incidence
at most $2(k(m)-k(m'))$. Use \eqref{eq:chain-shell} for that shell.
For fixed surviving endpoints averaging the conditional energy over
patterns gives exactly $e_{ij}$. The constant required for intermediate
densities is at most
\begin{equation}\label{eq:chain-recursion}
 \begin{aligned}
 &A_{m'}\frac{1-2x+C(k(m)-k(m'))/m}{(1-x)[1-x(1+C m^{-1/30})]}\\
 &\hspace{12mm}\le A_{m'}\left[1+C\left(xm^{-1/30}+
                       \frac{k(m)-k(m')}{m}\right)\right].
 \end{aligned}
\end{equation}
Take the maximum with the uniform dilute bound. The first error sums by
comparison to the integral of $s^{-1-1/30}$ over disjoint steps $[m',m]$.
For the second the numerator telescopes on each dyadic range $[D,2D)$
to at most $k(2D)$, giving a summable $O(D^{-9/10})$. Hence
$\sup_m A_m<\infty$, proving \eqref{eq:chain-complete}.

\paragraph{Return to adjacent bonds.}
With all $L$ sites free realize $(ij)$, $i<j$, by adjacent swaps at
$i,\ldots,j-1,j-2,\ldots,i$. Every prefix permutes at most six contiguous
original pieces without changing their internal orders: two exterior
intervals, two individual traveling endpoints and at most two pieces of
the interior. By \eqref{eq:chain-cut} the weight before and after the
permutation is comparable to the product of the open weights of these
pieces. The products agree by uniformity of the interaction. Thus every
prefix has bounded change of measure, independently of path length.
Squared telescoping and at most two uses of each edge give
\begin{equation}\label{eq:chain-path}
 e_{ij}\le CL\sum_{i\le u<j}e_{u,u+1},\qquad
 \frac1L\sum_{i<j}e_{ij}\le CL^2\sum_{u<L}e_{u,u+1},
\end{equation}
since any edge is covered by at most $L^2$ pairs. Apply
\eqref{eq:chain-complete} to the column means in \eqref{eq:chain-split}
and use \eqref{eq:chain-columns}. This proves \eqref{eq:chain-bare}, hence
\eqref{eq:chain-gap} on both geometries. The upper bound at interior
density is Theorem~\ref{th:balance}, proved in Section~\ref{sec:3}.

\section{Entropy and worst-case mixing on the chain}\label{sec:chain-entropy}

Write $\operatorname{Ent}_\mu Y=\mathbb E_\mu[Y\log(Y/\mathbb E_\mu Y)]$
for $Y\ge0$ with the usual zero convention. In the pinned class of
Section~\ref{sec:chain-exchange} we prove for real $f$ and $0<K<m$ that
\begin{equation}\label{eq:chain-lsi}
 \operatorname{Ent}_\mu(f^2)\le C\ell(m,K)Q_m(f)/m,\qquad
 \ell(m,K)=1-\log[(K/m)(1-K/m)].
\end{equation}
The empty and full sectors have zero entropy. The variance argument needed
only pairs of blocks. For entropy we must control an entire family at once.

\subsection{A product test at intermediate densities}\label{sec:chain-product}

With the tilt of Section~\ref{sec:chain-grand} and $k=\lfloor m^{1/10}\rfloor$,
we use $h_1=\lfloor m/(k+b_0)\rfloor$ cyclic rank blocks $B_j$ of length
$k$ with gaps at least $b_0=\lceil k/(\log m)^2\rceil$; here $b_0$ denotes
only the separation in ranks. At least $cm/(\log m)^2$ sites remain
unselected. For nonnegative functions $g_j$ on the blocks with
$\mathbb E_\mu g_j=1$, set
\[
 a_j^2=\mathbb E_\mu(\sqrt{g_j}-1)^2,\qquad a_{\rm tot}=\sum_j a_j^2 .
\]
For large $m$ we claim
\begin{equation}\label{eq:chain-product}
 \log\mathbb E_\mu\prod_j g_j\le C m^{-1/30} a_{\rm tot},
\end{equation}
using $-\infty$ if the expectation vanishes.

By \eqref{eq:chain-local}, the one-block canonical and grand-canonical
marginal ratios are $1+O(k^2/m)$. By canonical centering and
Cauchy--Schwarz on $(\sqrt{g_j}-1)(\sqrt{g_j}+1)$,
\begin{equation}\label{eq:chain-smallg}
 \mathbb E_\nu|g_j-1|\le C a_j,\qquad
 |\mathbb E_\nu(g_j-1)|\le C(k^2/m)a_j .
\end{equation}
The grand joint marginal of any subfamily is the product of the
marginals up to relative $O(m^{-D})$ for every fixed $D$. Use the
sequential single-site argument of Section~\ref{sec:chain-project} with
at most $m^2$ comparisons at separation $b_0$. Since
$p_\varnothing\ge c/\sqrt m$,
\[
 \begin{aligned}
 \log\mathbb E_\mu\prod_j g_j
 &\le C+\tfrac12\log m+C(k^2/m)\sum_j a_j\\
 &\le C+\tfrac12\log m+C k^{3/2}m^{-1/2}\sqrt{a_{\rm tot}} .
 \end{aligned}
\]
This proves \eqref{eq:chain-product} when $a_{\rm tot}\ge m^{1/10}$.
Henceforth $a_{\rm tot}<m^{1/10}$, so $\prod_j\mathbb E_\nu g_j$ and
all its subproducts are bounded by a constant.

\subsection{Conditioning a family by Fourier inversion}\label{sec:chain-inversion}

For patterns $E$ on any subfamily indexed by $J_E$, with individual
patterns $E_j$, use the original $v=\operatorname{Var}_\nu S$ and define
\[
 Z_E(u)=\mathbb E_{\nu_E} e^{iu(S-K)/\sqrt v},\qquad Z=Z_\varnothing,
 \qquad I=\int_{-\pi\sqrt v}^{\pi\sqrt v}Z(u)\,du
         =2\pi\sqrt v\,p_\varnothing\asymp1 .
\]
Put $U_1=(\log m)^{A_0+4}$ with $A_0$ as in Section~\ref{sec:chain-lattice}.
Uniformly in these patterns, the integral of $|Z_E|$ outside $|u|\le U_1$
in the inversion interval is $O(m^{-D})$ for every fixed $D$. Indeed the
outer-frequency proof now has at least $cm/[R(\log m)^2]$ separated free
sites and its product approximation error is smaller than any inverse
power. On $|u|\le U_1$ we have $Z\ne0$ and
\begin{equation}\label{eq:chain-joint}
 Z_E(u)=Z(u)\prod_{j\in J_E}\frac{Z_{E_j}(u)}{Z(u)}\,(1+O(m^{-D})).
\end{equation}

To prove this relative estimate, take even $q\in[U_1^4,U_1^4+2]$.
The Taylor argument of Section~\ref{sec:chain-lattice}, centered at each
conditional mean but scaled by the original $\sqrt v$, gives $Z_E$ as
the exponential of the degree-$q$ cumulant polynomial for $(S-K)/\sqrt v$
at $iu$, up to relative $O(m^{-D})$. In fact \eqref{eq:chain-cumulants}
still holds, the quadratic coefficient is bounded by
\eqref{eq:chain-count-var}, the higher terms on $|z|\le\sqrt q$ sum to
$o(1)$ and the linear phase is treated exactly. The centered Taylor
error is bounded by $Ce^{Cq}(U_1/\sqrt q)^q$, negligible even divided by
$e^{-C U_1^2}$, a lower bound on the modulus of the approximating
exponential on the integration range.

For $1\le l\le q$ the change in a cumulant of $S$ upon pinning $E$ is
the sum of individual block changes up to $O(m^{-D})$. To see this, consider
the mixed second difference upon adding two single pins from distinct
blocks, with arbitrary other pins present. Inserting both pin sites into
the ordered list of $l$ cumulant indices produces a gap of size at least
$b_0/(l+1)$. If original indices lie on both sides, each of the four
cumulants is bounded by
$(Cl)^{Cl}\exp[-c(b_0/(l+1))^\gamma]$ by the partition argument for
\eqref{eq:chain-cumulants}. Otherwise one of the pins is separated from
all indices by this gap. Differencing first in the separated pin allows
the moment-change bound both with and without the other pin. Summing over
$m^l$ tuples, telescoping at most $m^2$ pin pairs and summing the
polynomial terms including $U_1^l$ still gives less than every inverse
power: $q$ is polylogarithmic and $b_0$ grows as a positive power up to
logarithms. The cumulant polynomials thus add in differences, proving
\eqref{eq:chain-joint}.

For functions $h_j$ on any subfamily, joint marginal factorization and
inversion now give
\begin{equation}\label{eq:chain-inversion}
 \begin{aligned}
 \mathbb E_\mu\prod_{j\in J_E}h_j
 &=I^{-1}\int_{-U_1}^{U_1} Z(u)\prod_{j\in J_E}
     \mathbb E_\nu\left[h_j\frac{Z_{E_j}(u)}{Z(u)}\right]du\\
 &\quad+O(m^{-D})\prod_{j\in J_E}\mathbb E_\nu|h_j| .
 \end{aligned}
\end{equation}
Here $E_j$ inside each expectation is the random block pattern. Sum the
errors over patterns using that the absolute value of $Z$ times the
product of ratios is at most two by \eqref{eq:chain-joint} and $|Z_E|\le1$.
Increase $D$ in that estimate to absorb factors of $U_1$. The resulting
formula holds for signed functions and empty products as well.

\subsection{The sign of the simultaneous tilt}\label{sec:chain-sign}

Let $x_j(u)=\mathbb E_\nu[(g_j-1)Z_{E_j}(u)/Z(u)]$. By conditioning,
$\mathbb E_\nu[Z_{E_j}(u)/Z(u)]=1$. We have
\begin{equation}\label{eq:chain-centered}
 \begin{aligned}
 \mathbb E_\mu\prod_j g_j-1
 &=I^{-1}\int_{-U_1}^{U_1} Z(u)\left[\prod_j(1+x_j)-1-\sum_jx_j\right]du\\
 &\quad+O(m^{-2})a_{\rm tot} .
 \end{aligned}
\end{equation}
If $a_{\rm tot}\ge m^{-8}$, use \eqref{eq:chain-inversion} for the
product, the constant and each linear term (of zero canonical mean)
with $D=20$, using the bounded grand subproducts and \eqref{eq:chain-smallg}.
If $a_{\rm tot}<m^{-8}$, expand in $g_j-1$ and apply the formula only
to subsets of size at least two. The sum of error weights is bounded by
$C(\sum_j a_j)^2 e^{C\sum_j a_j}\le Cm a_{\rm tot}$. This gives the
relative error even for arbitrarily small tilts.

For one block, \eqref{eq:chain-cumulants} and the relative expansion
used in \eqref{eq:chain-joint} imply on the central range
\[
 Z_{E_j}(u)/Z(u)=1+iu\delta_{E_j}/\sqrt v+O((1+U_1)^2 k^2/m).
\]
Indeed the quadratic term changes by $O(U_1^2 k/m)$ and orders from
three up by less, while $|\delta_{E_j}|\le Ck$. Set
$D_1=v^{-1/2}\sum_j\mathbb E_\nu[(g_j-1)\delta_{E_j}]\in\mathbb R$ and
$P_1=1+U_1$. By \eqref{eq:chain-smallg},
\[
 \begin{aligned}
 |D_1|&\le C\sqrt{k a_{\rm tot}},\\
 \sum_j x_j&=iuD_1+e(u),\qquad
 |e(u)|\le C P_1^2 k^{3/2}m^{-1/2}\sqrt{a_{\rm tot}},\\
 \sum_j |x_j|^2&\le C P_1^4 k^2 m^{-1} a_{\rm tot} .
 \end{aligned}
\]
The last two bounds tend to zero in this range. Expanding $\log(1+x_j)$
to first order and using $|e^{iuD_1}-1|\le|uD_1|$, the bracket in
\eqref{eq:chain-centered} equals
\[
 e^{iuD_1}-1-iuD_1+
 O\left(\sum_j|x_j|^2+|uD_1||e(u)|+|e(u)|^2\right).
\]
The integrated error is bounded by $C P_1^6 k^2m^{-1/2}a_{\rm tot}$.
In the main term replace $Z$ by $e^{-u^2/2}$ at cost at most
$C P_1^8 k m^{-1/2}a_{\rm tot}$ by \eqref{eq:chain-central} with the
enlarged polylogarithmic range and $|e^{iz}-1-iz|\le z^2/2$ for real $z$.
The real part of the remaining Gaussian integral is nonpositive because
$\cos(uD_1)-1\le0$. Taking real parts and using $\log y\le y-1$ proves
\eqref{eq:chain-product}.

For an auxiliary law $\chi$ relative to $\mu$ (not the susceptibility)
put $g_j=\chi_{B_j}/\mu_{B_j}$.
Then $a_j^2\le D(\chi_{B_j}\Vert\mu_{B_j})$ by
$t\log t-t+1\ge(\sqrt t-1)^2$. Jensen under $\chi$ applied to
$(\prod_j g_j)d\mu/d\chi$ on its support and \eqref{eq:chain-product}
give
\[
 \sum_j D(\chi_{B_j}\Vert\mu_{B_j})\le D(\chi\Vert\mu)
             +C m^{-1/30}\sum_j D(\chi_{B_j}\Vert\mu_{B_j}).
\]
Use the density $f^2/\mathbb E_\mu f^2$, absorb the small term and
average rotations as in Section~\ref{sec:chain-project}. Since
$1/h_1\le(k/m)(1+C/(\log m)^2)$, we obtain
\begin{equation}\label{eq:chain-projent}
 \frac1m\sum_B\operatorname{Ent}_\mu(\mathbb E_\mu[f^2\mid\eta_B])
 \le\frac{k}{m}\left(1+\frac{C}{(\log m)^2}\right)\operatorname{Ent}_\mu(f^2).
\end{equation}

\subsection{A one-site entropy bound at low density}\label{sec:chain-one}

Let $0<p=K/m\le\delta$, decreasing the fixed $\delta$ as needed and
using the intermediate-density estimates with this new $\delta$.
Normalize $\mathbb E_\mu f^2=1$ and write $p_i=\mathbb E_\mu\eta_i$,
$q_i=\mathbb E_\mu f^2\eta_i$. The transposition ratio compares the
probabilities of $10$ and $01$ at each pair. Summing over the second
site yields $cp\le p_i\le Cp$. We prove
\begin{equation}\label{eq:chain-dual}
 \sum_i\frac{(q_i-p_i)^2}{q_i+p}\le C Q_m(f)/m .
\end{equation}
It is important not to replace the denominator by a density-independent
estimate at a cost of $1/p$.

For real coefficients $u_i$ solve the finite mean-zero Poisson equation
$-\mathcal A h=\sum_i u_i(\eta_i-p_i)$ for the reversible generator
of \eqref{eq:chain-arrival}. We claim there are $v_i\ge0$ with
\begin{equation}\label{eq:chain-poisson}
 |h(\eta^{ij})-h(\eta)|\le v_i+v_j,\qquad
 \sum_i(q_i+p)v_i^2\le C\sum_i(q_i+p)u_i^2 .
\end{equation}
In the coupling of Section~\ref{sec:chain-dilute} use the sum of $v_i$
over the symmetric difference as distance, initially $v_x+v_y$. Moves
from $x,y$ to a common vacancy have identical rates and contribute at
most $-c_0(v_x+v_y)$ to the drift. For departures from $z\in O$ to
$y,x$ an unmatched move increases the distance by at most $v_z$ at
rate at most $C/m$. Direct discrepancy exchanges do not increase it.
An unmatched common departure $z$ to a common vacancy $j$ costs at most
$v_z+v_j$ times the excess rate in Section~\ref{sec:chain-dilute}.
Thus the total drift is bounded above by
\[
 -c_0(v_x+v_y)+C\sqrt{p/m}\|v\|_{\ell^2}
       +Cp[(Bv)_x+(Bv)_y],\qquad B_{ij}=\alpha(|i-j|).
\]
Here $m^{-1}\sum_{z\in O}v_z\le\sqrt{p/m}\|v\|_{\ell^2}$, and $B$ has
bounded row and column sums. For $u\ne0$ choose
\[
 v=C_1(I-C_2p B)^{-1}
       (|u|+C_3\sqrt{p/m}\|u\|_{\ell^2}\mathbf1).
\]
Choose $C_2,C_3$ large compared with $C/c_0$ and $C_1$ large compared
with $1/c_0$. Then take $\delta$ small enough that the Neumann series
is nonnegative with norm at most two and $C_3\sqrt p\le1$. Thus
$\|v\|_2\le4C_1\|u\|_2$ and substitution gives drift strictly less
than $-(|u_x|+|u_y|)$ by leaving slack in $C_3$. Also
$\|v-C_1|u|\|_2\le C\sqrt p\|u\|_2$. Since $q_i\le1$, this proves the
weighted norm bound. At an oriented neighboring pair maximizing the
Lipschitz ratio for $h$, the coupled generator difference is minus the
difference of the source and at most the maximal ratio times the metric
drift. The metric is a path metric by matching discrepant sites, so the
ratio cannot exceed one. This proves \eqref{eq:chain-poisson}; $u=0$ is
immediate.

Reversible summation by parts with $f^2$ and $h$ and Cauchy--Schwarz
on $\nabla(f^2)=(f'+f)\nabla f$ give
\[
 \begin{aligned}
 \left|\sum_i u_i(q_i-p_i)\right|
 &\le C\sqrt{Q_m(f)/m}\left(\mathbb E_\mu f^2\frac1m
              \sum_{i\in A,j\notin A}(v_i+v_j)^2\right)^{1/2}\\
 &\le C\sqrt{Q_m(f)/m}\left(\sum_i(q_i+p)u_i^2\right)^{1/2} .
 \end{aligned}
\]
We used \eqref{eq:chain-shell} for the unrestricted gradient and
reversibility to put $f^2$ at the starting point. Duality gives
\eqref{eq:chain-dual}. Binary relative entropy with parameters $q_i,p_i$
is at most $C\ell(m,K)(q_i-p_i)^2/(q_i+p)$: for $q_i\le2p_i$ use the
chi-square bound from $\log t\le t-1$, otherwise use $q_i\log(1/p_i)$
and $q_i-p_i\ge q_i/2$. Thus, restoring homogeneity,
\begin{equation}\label{eq:chain-one}
 \sum_i\operatorname{Ent}_\mu(\mathbb E_\mu[f^2\mid\eta_i])
       \le C\ell(m,K)Q_m(f)/m .
\end{equation}
At high filling apply this to holes.

\subsection{Propagation of the density factor}\label{sec:chain-propagate}

Let $B_m$ be the least uniform constant in \eqref{eq:chain-lsi}. At
bounded sizes atoms in each nonempty sector are uniformly bounded below.
Normalize $\mathbb E f^2=1$; then
$\operatorname{Ent}(f^2)\le\operatorname{Var}(f^2)\le4\|f\|_\infty^2
\operatorname{Var}(f)$. Section~\ref{sec:chain-delete} bounds the base
constants.

At intermediate densities we combine block deletion with the exact
decomposition into conditional entropy and entropy of the conditional mean. For a
fixed string, after deleting a uniform length-$k$ block the new density
$p'=K'/(m-k)$ satisfies $\mathbb E_B p'=p=K/m$ and $|p'-p|\le Cx$,
$x=k/m$. Both stay in a fixed interior interval for large $m$. For a
retained parent edge the chance of deleting an endpoint is $2x$. Taylor
expansion of $1-\log[p'(1-p')]$ hence gives
\[
 \mathbb E_B[\mathbf1_{\text{endpoints survive}}\ell(m-k,K')]
        \le(1-2x)\ell(m,K)+Cx^2 .
\]
Indeed the linear term has zero unconditional mean and size $O(x)$
on the excluded event. The comparison is pointwise before multiplying
by the squared edge difference. For newly usable shell edges the density
factor is bounded and \eqref{eq:chain-shell} applies. Using
\eqref{eq:chain-projent} as in \eqref{eq:chain-recursion}, the constant
needed here is at most
\begin{equation}\label{eq:chain-entropy-step}
 B_{m-k}\left[1+C\left(\frac{x}{(\log m)^2}+x^2+
                  \frac{k(m)-k(m-k)}{m}\right)\right].
\end{equation}

In the dilute case delete one uniform site and use \eqref{eq:chain-one}
divided by $m$. An edge of nonzero gradient has unlike endpoints. Given
survival, the probability of deleting a particle is $(K-1)/(m-2)$.
Writing $H_0=m-K$ for the number of holes, the conditional mean change
in $\ell$ is
\[
 2\log(1-1/m)+\frac{K-1}{m-2}\log\frac K{K-1}
      +\frac{H_0-1}{m-2}\log\frac{H_0}{H_0-1}\le C/m^2,
\]
with zero terms at count one, since $z\log(1+1/z)\le1$. Thus the child
density factor does not consume the $1/m$ gain from edge removal. The
survival factor $(1-2/m)/(1-1/m)$ for retained pairs, together with
\eqref{eq:chain-shell} for the shell, gives a required constant at most
\[
 B_{m-1}\left[1-1/m+C/m^2+C(k(m)-k(m-1))/m\right]+C/m .
\]
For large $m$ this is at most
$\max(B_{m-1},C')[1+C(k(m)-k(m-1))/m]$ for fixed $C'$. Along any
sequence of the two types of steps the shell increments sum as in
\eqref{eq:chain-recursion}, while $x/(\log m)^2+x^2$ in
\eqref{eq:chain-entropy-step} sums by comparison with the integrals of
$1/(s\log^2 s)$ and $s^{-19/10}$. This proves \eqref{eq:chain-lsi}.

\subsection{Relaxation of the full state by classical entropy comparison}\label{sec:chain-mix}

For $X\ge0$ on the path, \eqref{eq:chain-lsi}, \eqref{eq:chain-path}
and \eqref{eq:chain-columns} give
$\operatorname{Ent}_\mu(a^2)\le C\ell(L,N)L^2 E_0(X)$ for its column
means. Normalize $\operatorname{Tr}\sigma X=1$, put $y=\|X\|_r^2$ and
$z=\mathbb E_\mu a^2$. Then $a\ge0$, $\mathbb E_\mu a=1$, $1\le z\le y$
and $y-z\le C E_0(X)$. Jensen under density $a^2/z$ applied to
$\log(1/a)$ gives $z\log z\le\operatorname{Ent}_\mu(a^2)$. For $z\ge y/2$
we have $y\log y\le2z\log z+y\log2$. Otherwise $y\le C E_0(X)$ and
$\log y\le CL$ since $y\le\|X\|\le\|\sigma^{-1}\|\le e^{CL}$ by the norm
bound on $H$. Restoring homogeneity gives, for nonzero $X\ge0$,
\begin{equation}\label{eq:chain-moment}
 \|X\|_r^2\log\frac{\|X\|_r^2}{(\operatorname{Tr}\sigma X)^2}
      \le C\ell(L,N)L^2 E_0(X)+C\|X\|_r^2 .
\end{equation}
One cut in \eqref{eq:chain-cut} compares the norms, positive means and
bare energies in the needed directions on the ring. The bounded ratio
inside the logarithm changes only the final constant.

For any initial sector state $\rho_0$ we now use the sandwich likelihood
$X_t=e^{tG}(\sigma^{-1/2}\rho_0\sigma^{-1/2})$. It is positive of mean
one and KMS symmetry gives $\rho_t=\sigma^{1/2}X_t\sigma^{1/2}$.
Unlike the right likelihood of Section~\ref{sec:7}, it evolves under $G$.
By cyclicity both have the same squared right norm
$y(t)=\operatorname{Tr}\rho_t^2\sigma^{-1}$, which satisfies
$-y'(t)=\mathcal J(X_t)\ge c E_0(X_t)$ by \eqref{eq:dissipation} and
Section~\ref{sec:4}. Divide \eqref{eq:chain-moment} by $y(t)$ and
integrate to get
\begin{equation}\label{eq:chain-decay}
 \log y(t)\le C+e^{-ct/(L^2\ell(L,N))}\log y(0)
           \le C+CL e^{-ct/(L^2\ell(L,N))} .
\end{equation}
After time $C L^2\ell(L,N)\log L$ the moment is uniformly bounded.
Applying \eqref{eq:chain-bare} to $X_t-I$ then gives exponential decay
of $y-1$ at rate $c/L^2$. The trace distance is at most $\sqrt{y-1}/2$
by Hilbert--Schmidt Cauchy--Schwarz on
$\sigma^{1/2}(X_t-I)\sigma^{1/2}$. At fixed interior density $\ell(L,N)$
is bounded. This proves \eqref{eq:chain-mixing} and completes the proof
of Theorem~\ref{th:chain}. There is no restriction on entanglement within
the sector; the distance does not involve an untouched reference system.

\paragraph{Uniformity over all nontrivial sectors.}
Keeping the density factor throughout gives, for $1\le N\le L-1$,
\begin{equation}\label{eq:chain-allmix}
 t_{\rm mix}(\epsilon)\le C_{\beta,\Delta} L^2
       \big(\ell(L,N)\log L+\log(1/\epsilon)\big).
\end{equation}
Since $N(L-N)\ge L-1$, we have $\ell(L,N)\le1+\log(2L)$.
Consequently the worst-case mixing upper bound is
$O_{\beta,\Delta,\epsilon}(L^2\log^2 L)$ uniformly over all sectors of
positive dimension greater than one. This additional logarithm is an
upper-bound cost, not a claim of a slower mixing order in a dilute sector.

\section{What first-mode statistics do not determine}\label{sec:hidden}

Section~\ref{sec:11} separates the accuracy of spectral centering from
control of the whole state. We give explicit tests of both issues. The
examples are not alternative descriptions of the XXZ generator.

\subsection{A scalar residual and an atomic current tail}\label{sec:atomic}

For the abstract block problem of Section~\ref{sec:11}, take
$\lambda=1$, $E=3$, $r=1+u$, $|u|\le1/4$, and $B=r+|C|^2/(3-r)$.
The determinant and trace give bottom eigenvalue $r$, and
\[
 B-1-|C|^2/2=u\left(1+\frac{|C|^2}{2(3-r)}\right).
\]
Taking $C\to0$ allows an arbitrary $u\to0$. Even $B=1$ permits any
such negative $u$ by setting $|C|^2=-u(3-r)$. Direct sums replicate any
fixed first multiplicity. Qualitative separation thus leaves the modulus
of the Schur residual undetermined.

More generally, for $k(t)=\int_{(0,\infty)}e^{-xt}\,d\nu(x)$ with
$\nu$ positive and $F(a)=\int_{(0,a]}x^{-1}d\nu(x)$, $F(\infty)<\infty$,
positive integration gives
\[
 e^{-2}F(1/T)\le\int_{2T}^\infty k(t)\,dt
     \le F(T^{-1/2})+e^{-2\sqrt T}F(\infty).
\]
Thus the tail is $o(1/\log T)$ exactly when
$F(a)=o(1/\log(1/a))$ as $a\downarrow0$. Given any nonincreasing
$b_j\downarrow0$, put mass $2^{-j}(b_j-b_{j+1})$ at $2^{-j}$ for $j\ge1$.
Then $F(2^{-j})=b_j$ exactly, with all positive moments finite. Even
bounded spectral support at the high-frequency end does not force the
needed low-frequency modulus. The fixed comparison constants in
Theorem~\ref{th:chain} do not supply this modulus or a quantitative
comparison of the localized response to the finite-volume Schur term.

\subsection{A reversible hidden coordinate}\label{sec:profile-example}

Here the dimensionless clock is $u=\lambda t/L^2$, with
$T_0=\tfrac12\log V$, and $\Phi$ is the standard normal distribution function.

\begin{samepage}
\begin{proposition}[A first-mode obstruction]\label{th:hidden}
There are reversible finite chains with the same simple gap one,
second positive eigenvalue two, and the same standardized first-mode
laws from corresponding point starts. They have the same equilibrium
tilt profiles and the same leading worst-case clock $T_0$ with bounded
window in $u$. One has limiting worst-case distance
$2\Phi(e^{-s}/2)-1$ at $u=T_0+s$. For any fixed $s_0\in\mathbb R$ the
other can have limiting worst-case distance
\begin{equation}\label{eq:hidden-profile}
 1-\mathbb E_{Z\sim N(0,1)}\min\{1,\Phi(s-s_0)\exp(e^{-s}Z-e^{-2s}/2)\} .
\end{equation}
No constant amplitude in the error function gives this second profile.
\end{proposition}
\end{samepage}

\begin{proof}
Take $V$ independent signs $\xi_i$ flipping at rate $1/2$, with uniform
equilibrium, and retain only the count of plus signs. The symmetric
sums of products over sets of $j$ signs, $0\le j\le V$, are nonzero
mutually orthogonal count functions of eigenvalue $j$ for the negative
generator, exhausting the count space. Thus the first eigenvalue is
simple and the standardized coordinate is $X=V^{-1/2}\sum_i\xi_i$.
For any point starts with sign average $b_V\to b$, at $u=T_0+s$ the
count coordinate $X$ converges in law to $N(b e^{-s},1)$. Its
characteristic function from signs $\xi_i(0)$ is
\[
 \prod_i\left(\cos(t/\sqrt V)+i\xi_i(0)e^{-s}V^{-1/2}\sin(t/\sqrt V)\right)
       \longrightarrow e^{-t^2/2+itb e^{-s}}.
\]
The maximum absolute mean is exactly $e^{-s}$, attained at the endpoints.
Under equilibrium $X$ converges to $N(0,1)$ by the same calculation.
These weak limits also follow by smoothing with a fixed Gaussian, using
Fourier inversion, then letting its width decrease using tightness from
the bounded second moments.

From the all-plus state the likelihood against equilibrium is
\[
 R_V=\prod_i(1+V^{-1/2}e^{-s}\xi_i),\qquad
 \log R_V=e^{-s}X-e^{-2s}/2+O_s(V^{-1/2}).
\]
Integrating $1-\min(1,R_V)$ under equilibrium and splitting the limiting
normal densities at their midpoint gives $2\Phi(e^{-s}/2)-1$.
No other count start gives more: before lumping the distances for point
starts are identical by sign flips, and the all-plus likelihood already
depends only on the count. An equilibrium tilt proportional to $e^{bX}$
is a product bias $\tanh(b/\sqrt V)$ and evolves at fixed $u$ to bias
$e^{-u}\tanh(b/\sqrt V)$. The same calculation gives the shift profile
$2\Phi(|b|e^{-u}/2)-1$.

Independently append a birth--death coordinate on $0,\ldots,n$ with
\[
 n=\lfloor T_0^2\rfloor,\qquad a=n/(T_0+s_0),\qquad
 \text{down rate }a,\quad \text{up rate }a\varepsilon_V,\qquad
 \varepsilon_V=V^{-3},
\]
for sufficiently large $V$, suppressing jumps out of the interval.
The invariant law is proportional to $\varepsilon_V^j$ by detailed
balance. Its gap is at least $a(1-\sqrt{\varepsilon_V})^2$: on successive
differences of an eigenfunction the generator has diagonal
$-a(1+\varepsilon_V)$, subdiagonal $a$ and superdiagonal $a\varepsilon_V$
with zero outside differences. Diagonal similarity makes both
off-diagonals $a\sqrt{\varepsilon_V}$, so the bound follows from
$2|xy|\le x^2+y^2$. The hidden gap tends to infinity. It changes no
fixed low eigenvalue eventually, nor any first-mode tilt with the hidden
coordinate at equilibrium.

Up to $T_0+s$ the probability of any proposed up-jump is at most
$a\varepsilon_V(T_0+s)=o(1)$ uniformly over starts. The hidden equilibrium
is within $o(1)$ of a point mass at zero. Ignoring up-jumps with this
error, the least probability of being at zero occurs from $n$ and is
\[
 q_V=\Pr\{\operatorname{Poisson}(a(T_0+s))\ge n\}
          \longrightarrow q(s)=\Phi(s-s_0).
\]
The mean differs from $n$ by $a(s-s_0)$ and $a/\sqrt n\to1$. For a
Poisson variable of mean $z$ the centered scaled characteristic function
is $\exp[z(e^{it/\sqrt z}-1-it/\sqrt z)]\to e^{-t^2/2}$.

Against the hidden point mass only the output at zero contributes to
the overlap. At any fixed return probability the all-plus count is
again optimal: sign flips preserve overlap with the corresponding
subprobability, and lumping can only increase the overlap, with equality
for the all-plus likelihood. By convexity point starts suffice. The
worst distance therefore equals $1-\mathbb E\min(1,q_V R_V)+o(1)$,
where the expectation is under count equilibrium. Bounded convergence
in distribution gives \eqref{eq:hidden-profile}.

For each finite $s$ it strictly exceeds the count-only profile since
$0<q(s)<1$. Its excess is at most $1-q(s)=o(e^{-s})$ as $s\to+\infty$.
The right tail would force amplitude one for any matching profile
$\operatorname{erf}(A e^{-s}/(2\sqrt2))$, contradicting strict inequality.
The limits at the two ends are one and zero respectively, giving the
same leading clock and a bounded window.
\end{proof}

Both chains are commutative KMS semigroups; total variation is trace
distance for diagonal states. Neither chain models conservative XXZ
dynamics. The first-mode mean is unchanged by the extra coordinate, but
the probability of a nonzero hidden state tends to $1-q(s)>0$ from the
top, while its equilibrium probability is at most $2V^{-3}$. Grouping
the relative entropy into these two events and using Jensen shows that
it diverges at each fixed $s$. Without this coordinate the worst entropy
tends to $e^{-2s}/2$ by the product Bernoulli formula, with equality in
lumping for the all-plus start. The failure is on the entropy side of
Proposition~\ref{th:profile}, not the mean side. For an independent
hidden coordinate whose equilibrium approaches a point mass, the same
overlap argument shows that vanishing worst nonreturn probability at
each $s$ is necessary and sufficient for the count-only profile. A
global bound such as \eqref{eq:chain-decay} supplies no such information
at the proposed center.

\subsection{Entropy production versus persistence}\label{sec:persistence}

The all-temperature upper gap estimate gives a mixing lower bound of
order $L^2$ at interior density and fixed $\epsilon<1/2$ by the last
argument of Section~\ref{sec:3}. The logarithm requires more. An exact
production identity illustrates the distinction. For two faithful states
$\rho,\omega$ evolving by the same predual generator and $s>0$, put
\[
 F_s=\sup_X\{\operatorname{Tr}\rho(X+X^*-XX^*)
                          -s\operatorname{Tr}\omega X^*X\} .
\]
The unique optimizer solves $\rho X+s X\omega=\rho$ by completing the
positive quadratic form. Differentiate just the explicit dependence on
the states since the first variation vanishes. With
$\Gamma(Y)=G(Y^*Y)-G(Y^*)Y-Y^*G(Y)$, the sum-integral of squared noise
commutators, the product rule cancels the terms linear in $G(X)$ by
the optimizer equation, leaving
\[
 -\dot F_s=\operatorname{Tr}\rho\Gamma(X^*)+s\operatorname{Tr}\omega\Gamma(X).
\]
In the eigenbases with eigenvalues $p_i,q_j$ the value is
$\sum_{i,j}|\langle i|j\rangle|^2p_i^2/(p_i+s q_j)$. Partial fractions
give $D(\rho\Vert\omega)=\int_0^\infty(F_s-1/(1+s))\,ds/s$.
Integrating nonnegative time differences first gives a positive
production representation.

Positivity does not show that a moderate charge tilt persists. For
example, it would suffice to find initial states and times $cL^2\log L$
at which a standardized smooth charge mode has mean diverging in absolute
value and variance little-oh of its squared mean, with bounded stationary
second moment. Spectral measurement and Chebyshev's inequality would give
distance tending to one. Neither evolving estimate follows from the
identity. Theorem~\ref{th:lower} remains restricted to its stated range.

\subsection{Finite tests of the comparisons}\label{sec:chain-checks}

In addition to the certificates of Section~\ref{sec:10}, \texttt{verify.py}
tests the comparison identities and records 2,300 rows in 14
exact-arithmetic tables. The following small
systems distinguish several comparisons that are not interchangeable.

\paragraph{Endpoints and columns.}
On two reflecting sites at $N=1$, $H=-\Delta I+2X$ and $S=X$ in the
site basis, with opposite site $Z$'s. Their frequencies in the swap
eigenbasis are $\pm4$, independent of $\Delta$. With $f(u)=e^{-u^2/4}$,
$a=f(u-4\beta)$ and $b=f(u+4\beta)$, the filtered site matrices are
$\pm\left(\begin{smallmatrix}0&a\\b&0\end{smallmatrix}\right)$ and the
bond matrix is $f(u)\operatorname{diag}(1,-1)$. For $Z_1$ the half-sum
of squared commutator norms at this frequency before weighting is
$|a-b|^2+2|f(u)|^2$. In contrast the uniform-sector Dirichlet form for
bare unit-rate swaps on $\sum_i i n_i$ is $N(L-N)/L$: each of $L-1$
interior bonds contributes half the probability of unlike endpoints.
On three open sites at $N=1$, $\Delta=1$, $\beta=\log2$,
\[
 H=\begin{pmatrix}0&2&0\\2&-2&2\\0&2&0\end{pmatrix},\qquad
 M=\tfrac14\begin{pmatrix}13&-21&9\\-21&43&-21\\9&-21&13\end{pmatrix}.
\]
The energies are $2,0,-4$. The ratio from site one to site two is
$43/13$, and the correction in \eqref{eq:chain-bond} can be nonzero.
Thus the column swap is not an isometry.

\paragraph{Exchange and conditioning.}
For weights $4^{\#\{\text{adjacent occupied pairs}\}}$ on 64 open sites
numbered from zero, take common occupied set $\{1\}$ and discrepancies
$2,62$. With rates divided by 64, the matched-move distance drift is
$7/16$ for Metropolis rates but $-59/64$ for \eqref{eq:chain-arrival}.
This tests a coupling, not the Metropolis gap. On the uniform slice with
$k=1$ a nonzero centered linear statistic has average projection ratio
$1/(m-1)$, not $1/m$, since distinct occupations have correlation
$-1/(m-1)$. At $m=6,K=3$ normalize $2^{\eta_0},2^{-\eta_2},2^{\eta_4}$
separately to mean one. Their product has expectation $46/45$; with
all positive exponents it has expectation $14/15$. The error in a
product estimate cannot simply be set to zero. A prefix of the
adjacent path on six sites has order $0,2,4,3,1,5$, requiring all six
pieces in the comparison of \eqref{eq:chain-path}.

The other checks cover deletion shells, density changes, the mixed
optimizer and its commutator cost, the scalar Schur identity, atomic
tails and finite hidden-state overlaps. These are finite identities and
examples, not numerical proofs of the uniform estimates or the limiting
profiles.

\section{Leading-time cutoff on the path and ring}\label{sec:cutoff}

The moment estimate \eqref{eq:chain-decay} controls relaxation from an
arbitrary state but does not identify the coefficient of $L^2\log L$.
To find that coefficient, we track a finite list of density modes at
amplitudes between equilibrium fluctuations and macroscopic deviations.
We first construct states whose charge imbalance persists and then show
that no state can take longer to mix to leading order.

\begin{theorem}[All-temperature one-dimensional cutoff]\label{th:cutoff}
Fix $0<\beta<\infty$, a real $\Delta$ and $0<p_0<1$. Let
$N=\lfloor p_0L\rfloor$. Use the untruncated Gaussian CKG generator
\eqref{eq:generator} on the ring or the reflecting path with just its
native bonds. Write $\chi=p'(a_*)$ for the susceptibility at density
$p_0$ in Section~\ref{sec:free-sites}, and $q$ for the cell energy in
\eqref{eq:cell-infimum}. Both are strictly positive and finite. Set
\begin{equation}\label{eq:cutoff-rate}
 D_*=q/\chi,\qquad \lambda=\mu_1 D_*,\qquad
 \mu_1=\begin{cases}
  \pi^2 &\text{on the reflecting path},\\
  4\pi^2 &\text{on the periodic ring}.
 \end{cases}
\end{equation}
For the supremum over all quantum states in this sector,
\begin{equation}\label{eq:chain-separation}
 \lim_{L\to\infty}d_L(cL^2\log L)=
 \begin{cases}
  1 &\text{if }0<c<1/(2\lambda),\\
  0 &\text{if }c>1/(2\lambda).
 \end{cases}
\end{equation}
Consequently, for every fixed $0<\epsilon<1$,
\begin{equation}\label{eq:leading-time}
 \frac{t_{\rm mix}(\epsilon)}{L^2\log L}\longrightarrow\frac{1}{2\lambda},
 \qquad t_{\rm mix}(\epsilon)=\Theta_{\beta,\Delta,p_0,\epsilon}(L^2\log L).
\end{equation}
Under \eqref{eq:smallness} in dimension one, $q=\chi D_{\rm var}$
with the normalization of \eqref{eq:variational}.
\end{theorem}

The scalar $q$ in \eqref{eq:cutoff-rate} measures the energy of a
corrected density gradient, not the number of neighbors. The lower
bound uses a sequence of initial states; it cannot hold for
each state, since the Gibbs state is stationary. The upper bound includes
every entangled state in the sector. One can choose $c>0$ in the first
case of \eqref{eq:chain-separation} independently of the \emph{fixed}
interior density, but the onset of the estimate need not be uniform in
$p_0$. We make no such assertion for bounded $N$. The chain estimates also allow $\Delta=0$:
the bounds use $J=2+|\Delta|$ and the nonzero hopping, not a lower bound
on $|\Delta|$.

\subsection{Conventions and proof strategy}\label{sec:cutoff-inputs}

We retain $G$ on observables, $\sigma$ for the sector Gibbs state,
$\rho_t$ for an evolving state and $d_L(t)=\sup_{\rho_0}\|\rho_t-\sigma\|_1/2$.
Write $\Omega=\sigma^{1/2}$, $U=\sigma^{1/4}$ and
$\pi_\eta=\sigma_{\eta\eta}$ in occupation coordinates. Inverses are
on the sector. We use $a$ as a seed index, reserving $A$ for a fluctuation
amplitude. The symbol $q$ now denotes the cell energy, not the coordination
number. Norms of matrix vectors are Hilbert--Schmidt norms; multipliers
carry the operator norm. Thus $\|X\|_r=\|X\Omega\|_{\rm HS}$, and
$\pi f^2=\mathbb E_\pi[f^2]$. We use the following estimates throughout:
\begin{itemize}
\item Section~\ref{sec:2} gives KMS symmetry and stationarity seed by seed.
The sum $E_0(X)$ of squared bare commutator norms is at most
$C\mathcal J(X)$ by Section~\ref{sec:4}, with
$\mathcal J(X)=-2\operatorname{Re}(X,GX)_r$ by \eqref{eq:dissipation}.
The locality and cut estimates are \eqref{eq:chain-growth} and
\eqref{eq:chain-cut}.
\item The single-pin inequality \eqref{eq:chain-pin} controls distance
to the string line in the Gibbs metric. For a cut string vector, end
insertions of width $O(r^{1/4})$ across a length $r$ have covariance
$O(e^{-c\sqrt r})$ by \eqref{eq:chain-pairing} and the conjugation
argument in Section~\ref{sec:chain-buffer}. The relative error across
a pinned buffer is $O(e^{-c r^{1/4}})$ by \eqref{eq:chain-buffer}.
\item Sections~\ref{sec:chain-exchange} and~\ref{sec:chain-entropy}
give bounded odds at field zero, summable variation of the log odds,
and \eqref{eq:chain-cov}--\eqref{eq:chain-local} for grand-canonical
coupling and local conditioning. By \eqref{eq:chain-complete} and
\eqref{eq:chain-path}, the nearest-neighbor Poincar\'e constant on an
interval of $m$ sites at fixed count is $Cm^2$ at all densities, also
with a fixed exterior by cutting two bonds. The corresponding entropy
bound \eqref{eq:chain-lsi} costs at most $Cm^2$ on compact interior
density intervals. These estimates concern a static classical law.
\end{itemize}

The proof occupies Sections~\ref{sec:matrix-comparison}--\ref{sec:leading-time}.
In place of the perturbative drift estimate we use a weighted squared
matrix norm. The closed fields and dual tests of Sections~\ref{sec:9B}--%
\ref{sec:9D} have counterparts here using an external reservoir on one
side, a doubled Hilbert space and a finite-time unitary average. The
same cell energy bounds the cost of a density displacement from below
in \eqref{eq:cell-lower} and the cost of conjugating the evolution from
above in \eqref{eq:weighted-derivative}, to arbitrary fixed accuracy.
The moving linear weight tracks the displacement. The stationary negative
weight restores the likelihood bound at the \emph{observed} profile.

To iterate, we recover the full state at one time common to the current
branches. The weighted sum of their errors is then small, and the new
inputs all start the next interval on the same clock. This is why a
fixed-interval estimate suffices without extrapolating convergence of a
first-mode mean to logarithmically many diffusive time units.

\subsection{Event likelihoods and the KMS norm}\label{sec:four-cycle}

Here $p=\operatorname{Tr}\sigma P>0$ denotes the equilibrium mass of an
event projection $P$, not a particle density. Expanding
the commutator and using $P^2=P$ gives
\begin{equation}\label{eq:event-deficit}
 \|P/p\|_s^2=\frac{\operatorname{Tr}(\Omega P\Omega P)}{p^2}
 =\frac1p-\frac{\|[P,\Omega]\|_{\rm HS}^2}{2p^2},
 \qquad \|P/p\|_r^2=\frac1p .
\end{equation}
Consider four sites on the ring with one particle, $\Delta=1$ and
$\beta=\log 2$. The diagonal bond interactions cancel and $H$ is twice
the cycle adjacency matrix. Let $P_+,P_-$ project onto the constant and
alternating vectors and put $P_0=I-P_+-P_-$. Their energies are $4,-4,0$,
respectively. Thus
\[
 T=e^{-\beta H/2}=P_+/4+4P_-+P_0,\qquad
 \operatorname{Tr}T^2=289/16,\qquad T_{11}=25/16,\quad T_{31}=9/16.
\]
For $Q_h=\operatorname{diag}(1,0,-1,0)$ and $P=1_{Q_h\ge1}$, $p=1/4$.
Consequently
\[
 \|P/p\|_s^2=\frac{T_{11}^2}{p^2\operatorname{Tr}T^2}
 =\frac{625}{289}\ne 4,\qquad
 \operatorname{Tr}(Q_h\Omega P\Omega/p)=
 \frac{T_{11}^2-T_{31}^2}{p\operatorname{Tr}T^2}=\frac{8}{17}.
\]
The stationary ordinary second moment of $Q_h$ is $1/2$, whereas its
KMS square is $4/17$. Even at time zero the prepared mean is below the
event threshold. Spectral Jensen for an autocorrelation uses the
centered KMS square, not the ordinary variance. It gives no general
lower bound for the cross correlation of an event and a field.

\section{Coercivity in the self-adjoint representation}\label{sec:matrix-comparison}

We begin the proof of Theorem~\ref{th:cutoff} in the Hilbert space of matrices
with Hilbert--Schmidt norm, writing $L_D,R_D$ for left and right multiplication.
Throughout this proof a local doubled test is a finite sum of $L_P R_D$
with $[P,Q]=[D,Q]=0$. We impose the same separate neutrality on every
local approximant. Commuting only with the difference of the two charges
would allow an insertion to move a matrix out of its fixed sector.
Put $\mathcal U X=UXU$ and
\[
 H_a^{\rm s}=-\mathcal U G_a\mathcal U^{-1},\qquad \mathsf H=\sum_a H_a^{\rm s},\qquad
 E(\Psi)=\langle\Psi,\mathsf H\Psi\rangle .
\]
Each summand is positive semidefinite, preserves Hermiticity and kills $\Omega$.
It is a bounded, exponentially localized operator on the doubled chain, conserving
the two charges separately. We specify a useful stronger version of locality. For
each summand there are approximants at radius $r$, sums or integrals of $L_K R_D$
with neutral local factors, with errors $Ce^{-cr}$ in the sum-of-products norm
(infimum of sums of products of norms). The left factors can simultaneously be
measured with $\|K\|+\|\Omega^{-1}K\Omega\|$ in place of $\|K\|$; the right
factors can likewise be given any fixed finite set of modular conjugations.
Conjugations here and below use the full Gibbs exponential on neutral local
operators.

To see this, apply \eqref{eq:chain-growth} to the jumps with any required fixed
imaginary times, or to the local approximants before conjugation. For a real time
$|t|\le b r$, the tail beyond radius $r$ in the real-time shell expansion, even
multiplied on shell $m$ by $C e^{Cm}$ for subsequent imaginary times, is
exponentially small if $b$ is small enough. For larger times use uniform norms of
the conjugated full evolutions (conjugate first), and the time tail. For the
coherent term use \eqref{eq:coherent},
\[
 B_a=\beta^{-1}\int_0^\infty(\tau_t R_a-\tau_{-t}R_a)/\sinh(2\pi t/\beta)\,dt.
\]
Here the jump times and the common additional time can all be restricted to
modulus $\le b r$ for approximation, with the same estimate after decreasing $b$.
At zero take the difference by integrating the time derivative, starting with the
local commutator with the Hamiltonian in each differentiated factor. This retains
a factor $t$ also in the error. The conjugations in $\mathcal U$ just add fixed
imaginary times. This proves the assertion by telescoping approximants. The same
bounds hold up to the endpoints; a term in the bulk agrees with its infinite-line
approximation until the approximating ball meets the boundary. Approximations may
be made on the whole doubled chain before restriction.

More explicitly, at a small real time relative to the radius one may apply the
complex-time expansion directly with the fixed imaginary part already included.
Each term with $j$ growth steps then costs at most $C e^{Cj}(C(1+|t|))^j/j!$,
including the cost of any required further conjugation of that local term by
\eqref{eq:chain-growth}. For $j$ beyond a fixed fraction of $r$, choose $b$ so $C
e^{C+1}(1+br)/j$ is eventually below $1/2$. Products use the sum of the individual
real times along each evolution and a fixed finite number of such factors.

For large times one must estimate the \emph{full} conjugated operators before
using the Gaussian or the $1/\sinh$ tail, not sum an exponentially growing
real-time bound against the latter. In particular we may and do include both signs
of all required modular exponents on both factors, so the estimates apply to
adjoints too.

For a real diagonal $f$ put $D(f)=\sum_e\pi|\nabla_e f|^2$, with $\nabla_e
f(\eta)=f(\eta^e)-f(\eta)$. Two elementary estimates are
\begin{equation}\label{eq:matrix-pins}
 \|[f,\Omega]\|_{\rm HS}^2\le C D(f),\qquad
 \|X-f_X\|_r^2+D(f_X)\le C\mathcal J(X),\quad f_X(\eta)=(X\sigma)_{\eta\eta}/\pi_\eta .
\end{equation}
The first follows in the energy basis from $(\sqrt a-\sqrt b)^2\le (a-b)(\log
a-\log b)/4$ and hence a bound by $\beta\operatorname{Tr}\sigma[f,[H,f]]/4$. In
the occupation basis only hoppings enter and $|\sigma_{ij}|\le\sqrt{\pi_i\pi_j}$.
The same argument for real and imaginary parts gives the complex version.

For the second estimate write $e_\eta=\Omega|\eta\rangle$ and decompose
$\Omega X^*|\eta\rangle=\overline{f_X(\eta)}e_\eta+v_\eta$, with
$v_\eta\perp e_\eta$. Inequality~\eqref{eq:chain-pin} bounds
$\sum_\eta\|v_\eta\|^2=\|X-f_X\|_r^2$ by
$C\sum_i\|[n_i,X]\|_r^2$ using the single-pin approximants before multiplication
by $\Omega$. For $D_e=\Omega S_e\Omega^{-1}$, $c_e=\pi_{\eta^e}/\pi_\eta$, compare
the two projections using
$\Omega X^*|\eta^e\rangle=D_e\Omega X^*|\eta\rangle+\Omega[X^*,S_e]|\eta\rangle$.
After multiplying the difference of coefficients by $\sqrt{\pi_{\eta^e}}$, its
absolute value is at most the norm of the last term plus $c_e^{-1/2}|\langle
(D_e^*D_e-c_e)e_\eta/\sqrt{\pi_\eta},v_\eta\rangle|$. The vectors in this pairing
have bounded Gram norm: apply the same pin inequality to a linear combination,
which is orthogonal to $e_\eta$. The single-pin errors are bounded by the matrix
of norms $\|[\Omega n_i\Omega^{-1},D_e^*D_e]\|$, with bounded row and column sums
by \eqref{eq:chain-growth}. On the ring the pin inequality follows by one cut and
norm comparison, and this commutator estimate uses circular distances. This proves
\eqref{eq:matrix-pins}, including for non-Hermitian $X$.

For Hermitian $X$, the second estimate holds with the real part of $f_X$. Indeed
put $a=\|\operatorname{Im} f_X\|_r$, $b=\|X-f_X\|_r$. The KMS square of
$\operatorname{Im} f_X$ is at least $a^2-C D(f_X)$ by \eqref{eq:matrix-pins}, and
at most $\|\mathcal U(X-f_X)\|^2\le b(b+2a)$ by Cauchy--Schwarz between left and
right norms. This gives $a^2\le C\mathcal J$. Consequently
\[
 0\le\|X\|_r^2-\|\mathcal U X\|^2=\tfrac12\|[X,\Omega]\|^2\le C\mathcal J(X).
\]
Also $\|\mathcal U X-X\Omega\|\le\|[X,\Omega]\|$ by diagonalizing $\sigma$.

\paragraph{Band argument.}
On the real Hermitian space let $M$ represent the squared right norm in
$\Psi=\mathcal U X$ coordinates. Then $0\le M-I\le C(M\mathsf H+\mathsf H M)$ as
forms. Compress to $\mathsf H\le b$ with $2Cb<1/2$, keeping the same names. With
$P=I/2-C\mathsf H$ this says $PM+MP\le I$. Integrating against $e^{-sP}$ on both
sides gives $M\le(I-2C\mathsf H)^{-1}$, hence $0\le M-I\le C'\mathsf H$. On this
band $\mathcal J(X)\le C'' E(\Psi)$ by Cauchy--Schwarz for $M-I$ and $\mathsf
H^3\le b^2\mathsf H$. The complementary vector has square norm at most $E/b$.
Applying \eqref{eq:matrix-pins} only to the band gives, for \emph{every} Hermitian
$\Psi$,
\begin{equation}\label{eq:band-bound}
 \boxed{\quad \Psi=f\Omega+R,\quad f\text{ real diagonal},\qquad
           D(f)+\|R\|^2\le C E(\Psi).\quad}
\end{equation}
There is no right-norm bound on the discarded band in this assertion. This
distinction will allow us to tilt entirely in the self-adjoint representation.

\section{Static estimates at intermediate amplitudes}\label{sec:moderate}

Write $h_j$ for a fixed finite initial list of real orthonormal nonconstant
Laplace modes on the unit interval with Neumann boundary, or the circle (both
members of each pair), $-h_j''=\mu_j h_j$. Sample at cell centers $x_i=(i-1/2)/L$,
and define
\begin{equation}\label{eq:intermediate-scale}
 \begin{gathered}
 Z(h)=L^{-1/2}\sum_i h(x_i)(n_i-p_0),\qquad Z_j=Z(h_j),\quad Y_j=Z_j/A,\\
 L^\xi\le A\le L^{1/2-\xi},\qquad 0<\xi<1/4\text{ fixed}.
 \end{gathered}
\end{equation}
Here $Z_j$ denotes a mode, not the single-site Pauli seed; we identify
diagonal observables with functions of the occupation string. The first application
(Section~\ref{sec:chain-lower}) only needs $L^\kappa\le A\le L^{2\kappa}$ with
$\kappa=1/32$. The symbol $\xi$ for a fixed power in \eqref{eq:intermediate-scale}
is unrelated to the exchange fields in Section~\ref{sec:exchange-fields}. The
following details establish the needed equilibrium statements at general fixed
temperature.

\subsection{The bulk law and free sites}\label{sec:free-sites}

In this section $a$ is a real chemical potential and $\pi$ remains the
canonical law. The grand-canonical diagonal weights are $w(\eta)e^{a\sum\eta_i}$ with
$w(\eta)=\langle\eta|e^{-\beta H}|\eta\rangle$. In the next arguments a
stretched-exponential bound means $Ce^{-c r^\nu}$ with some $\nu>0$, allowed to
decrease. We record why the local estimates are uniform also when passing to the
bulk or using a circle.

For a fixed central interval, ratios of weights for two patterns there, at a
common fixed exterior, depend up to stretched-exponentially small relative error
only on the surrounding $r$ bits on either side. This includes changes to the
Hamiltonian \emph{beyond} these bits. Also $\langle e_\eta,O
e_\eta\rangle/\pi_\eta$ for fixed local $O$ has such a uniform local limit. Here
is a cut argument. Cut out the central interval and the two buffers, separately,
and write $T=e^{-\beta H/2}=W T_{\rm cut}$. As in Section~\ref{sec:chain-cuts},
$W$ up to superexponential error at radius $s=\lfloor r^{1/4}\rfloor$ factors into
the group at the central interval and the outer groups, with bounded norms and
inverses.

Take the expectation of $W^*W$ or $W^* O W$ in the normalized product of the cut
string vectors. Separate the two ends of each buffer by \eqref{eq:chain-pairing},
expanding in matrix units of the end neighborhoods if necessary, at cost
$e^{O(s)}$. The resulting error is stretched exponential. The outside factor in
the denominator is bounded below and cancels; the cut scalar weights outside
cancel as well. This works if the two remote exteriors are joined. Close to an
actual endpoint only the side needing comparison is buffered. In particular log
odds have uniform stretched-exponential variation, and a collective change on an
arbitrary distant set costs the corresponding tail.

For a local doubled test it suffices by linearity to treat one term
$L_P R_D$ with both factors charge preserving. Moving the right factor
through $\Omega$ by imaginary conjugation gives $P\Omega
D=P(\Omega D\Omega^{-1})\Omega$ and $\langle f\Omega,B\Omega\rangle=\sum
f_\eta(B\sigma)_{\eta\eta}$ for real $f$; $(B\sigma)_{\eta\eta}/\pi_\eta$ is the
string-vector insertion of $\Omega^{-1} B\Omega$. We first approximate the
conjugated factors by neutral local ones using \eqref{eq:chain-growth}.
At fixed exterior, a diagonal $f$ constant on each count slice of the
support commutes with the left factor because that factor preserves the count.

On the line the grand laws at bounded $a$ have a translation invariant bulk limit
$\mu_a$. Indeed, \eqref{eq:chain-cov} bounds the effect of a newly pinned site
on a bounded local expectation by a summable stretched exponential in its distance
(divide by the lower bound for a bit probability). For a site between two parts of
a fixed support one may use the trivial estimate within its hull. To compare long
volumes, condition outside a common interval around the test. In a concentric half
interval use identical surrounding bits in the two specifications: the single-flip
ratios differ by a stretched-exponential error by the buffer estimate, so
telescoping over the half interval compares the whole conditional laws.

Changing the intervening bits has a summable tail effect by \eqref{eq:chain-cov}
on the open volume. This proves convergence with a stretched-exponential boundary
error, also for a bulk interval in a ring by the conditional comparison to an open
volume. The same estimates with bounded position-dependent fields hold on open
intervals: the coupling proof of \eqref{eq:chain-cov} only uses uniform
conditional probabilities and the pinned-buffer estimate after reweighting. In
particular the oscillation bound for the Doob martingale on exposing sites in
order is a summable convolution of bit oscillations (use the future coupling in
\eqref{eq:chain-cov}).

Thus a function with bit oscillations $v_i$ has centered log moment at parameter
$t$ at most $Ct^2\sum v_i^2$, by the bounded-increment exponential inequality,
obtained by integrating the bound on the second derivative of the conditional log
moment. We can pass probability bounds to the ring by one cut. All grand-law
comparisons after conditioning on the total also follow by one cut with a bounded
factor.

Here $p(a)=\mu_a\eta_0$ is the interacting bulk mean, distinct in
general from the free-bit parameter $p_f(a)=e^a/(1+e^a)$ below. Write
$\chi(a)=\sum_j\operatorname{Cov}_{\mu_a}(\eta_0,\eta_j)$. The derivative
$p'=\chi$ follows by differentiating finite volumes and using \eqref{eq:chain-cov}
and the bulk limit, locally uniformly. By \eqref{eq:chain-count-var} it is
positive, and $p$ ranges from zero to one by the odds bound. Thus $p(a_*)=p_0$
fixes $a_*$ uniquely; put $\chi=\chi(a_*)$, $\mu=\mu_{a_*}$. The same argument for fixed local
insertions with summable oscillation tails gives two bounded derivatives on
compact field intervals: split products across the largest gap as for
\eqref{eq:chain-cumulants}, truncating the insertion at a fraction of the gap.

In particular the first two derivatives for a fixed-support insertion with norm
one on an interval of length $r$ are bounded by a polynomial in $1+r$ (sum over
one or two other sites, using the trivial bound within the interval). These
estimates need no sign condition on the interaction.

We need an auxiliary marking of the \emph{classical} law. Write $\log w$ as the
sum of single-bit log odds contributions, turning on bits in order from the zero
string. For each contribution telescope by radius the odds with the already
specified bits within that radius, setting the others to zero. This gives interval
terms (balls on the circle) of norm bounded by a stretched exponential in their
radius, with a bounded radius-zero term. Their bulk translates converge with the
same type of boundary error away from the ordering seam. In each factor $e^V$
split off $e^{\min V}$, keeping the nonnegative difference as the other choice.

Given the bits, select these choices independently with their normalized
probabilities; mark the support when the difference is chosen. A site is free if
not covered. Given the choices and covered bits, free bits are independent
Bernoulli of parameter $p_f=e^a/(1+e^a)$ in the grand law and a uniform slice at
fixed total. This construction passes to the bulk by summable tails. The
probability, conditional on \emph{any} bits, of two prescribed sites being free is
bounded below, since the sum of oscillations of terms touching either is bounded.

The probability of no free site on a stretch of length $r$ has
stretched-exponential upper bound uniformly: ignore factors of radius above $\sqrt
r$ with a union bound, then test sites separated by $3\sqrt r$ using independent
choices. The same statements cover end gaps. Bulk bits with marks are mixing under
translation, by approximation by finitely many local choices and
\eqref{eq:chain-cov}.

\subsection{Fluctuation costs and local replacement}\label{sec:replacement}

On a free open interval of size $m$ the grand mean is $mp(a)+O(1)$, variance
$m\chi(a)+o(m)$ uniformly on compact field intervals. For a bounded insertion on
$r$ consecutive sites, conditioning on the count at its grand mean changes its
expectation by $O((1+r)^C/m)$ for $r\le(\log m)^C$ with any fixed logarithmic
exponent (the power in the error can be taken fixed). Indeed divide the lattice
probability with the pattern pinned by that without pins, using
\eqref{eq:chain-cumulants}--\eqref{eq:chain-local}; the mean shift and variance
change are $O(r)$, uniformly over patterns. For larger finite-volume boundary
errors use the grand buffer estimates above.

The result holds for a uniformly stretched-exponentially approximable insertion by
decomposing into radius differences and summing with the polynomial costs. The
analogous grand and canonical expectations at distance $s$ from the boundary
differ from their bulk formulas by an additional stretched exponential in $s$.

For piecewise continuous fixed bounded tests of zero spatial mean with Riemann-sum
error $O(1/L)$ (in particular our smooth modes and fixed step tests),
\begin{equation}\label{eq:moderate-pressure}
 \log\pi\exp(A Z(h))=\tfrac12\chi A^2\int h^2+o(A^2).
\end{equation}
It suffices to use the path. Expand the grand log moment at $a_*$ through order
two. The third derivative in the bounded-field direction before scaling is $O(L)$
by the largest-gap proof of \eqref{eq:chain-cumulants}, also along the real tilted
segment by \eqref{eq:chain-cov}. Covariance summability and the bulk limit give
the quadratic coefficient. The tilted mean count differs from $N$ by
$O(1)+o(A\sqrt L)+O(A^2)$ by the same expansion and the zero integral. Adjust the
uniform field by $o(A/\sqrt L)$ to match it by \eqref{eq:chain-count-var}, at log
cost $o(A^2)$ after subtracting the field times $N$.

The probability of the mean count there is comparable to $L^{-1/2}$ by the proof
of \eqref{eq:chain-local}: the sparse-site Fourier bound uses just bounded odds
and variation, and \eqref{eq:chain-count-var}, \eqref{eq:chain-cumulants} were
uniform for these bounded added fields. The untilted conditioning costs $O(\log
L)$ as well. This proves \eqref{eq:moderate-pressure}, uniformly for coefficients
in compact sets. The same grand concentration and conditioning give for any array
$v$, with $\|v\|_L^2=L^{-1}\sum v_i^2$,
\begin{equation}\label{eq:mode-entropy}
 \omega Z(v)^2\le C\|v\|_L^2(1+\log L+D(\omega\Vert\pi))
\end{equation}
for every probability $\omega$; the grand centering error is $O(\|v\|_L)$ by the
summable boundary errors. Integrate the subgaussian tail for a small exponential
of the normalized square and apply Jensen under $\omega$. Here and below
$D(\omega\Vert\pi)$ denotes classical relative entropy, not the energy $D(f)$.

Suppose $\pi f^2\le C$ and $D(f)\le C A^2/L^2$. The homogeneous entropy of $f^2$
is $O(A^2)$ by \eqref{eq:chain-lsi} and \eqref{eq:chain-path}. Thus its weighted
spatial averages of bounded local observables differ by $o(1)$ from the bulk
averages (grand concentration, conditioning, and entropy on the exceptional
event); the same holds for uniformly locally approximable observables. This
statement also holds in $f\Omega$ for bounded local doubled observables
neutral on each copy. We commute the left factors through $f$ up to an
error tending to zero using the local count
projection and \eqref{eq:chain-growth}, or the estimate in
Section~\ref{sec:cell-energy} below, then use the insertion formula in
Section~\ref{sec:free-sites}.

Thus for continuous $w$ and fixed local $K$, a finite sum of $L_P R_D$
with both $P$ and $D$ charge preserving,
\[
 L^{-1}\sum_i w(x_i)\langle f\Omega,(\theta_i K)f\Omega\rangle
   = (\pi f^2)\int w\ \langle\Omega,K\Omega\rangle_{\rm bulk}+o(1).
\]
For a fixed-radius insertion the oscillations of the corresponding spatial average
are $O(1/L)$, so deviation by a fixed amount costs $e^{-cL}$ after conditioning.
Under $f^2\pi$ this event has mass $O((1+A^2)/L)$ by the binary entropy bound,
also if the whole mass is small (use homogeneity). For a uniformly approximable
insertion we first fix the radius of its separately neutral approximants.
The commutation error averaged over positions is
$O_K(\sqrt{D(f)/L})$ by \eqref{eq:shell-gradient}. This proves the formula without
a concentration assertion for noncommuting measurements.

We need one more order for a scalar local function $V_i$ with
stretched-exponential uniform local approximations and the corresponding bulk
translates up to summable boundary errors. For bounded smooth weights
$b_i=b(x_i)$,
\begin{equation}\label{eq:scalar-replace}
 \frac{1}{A\sqrt L}\sum_i b_i\pi f^2\left[V_i-\mu V-\frac{(d/da)\mu_a V|_{a_*}}{\chi}(\eta_i-p_0)\right]=o(1).
\end{equation}
Here $V$ itself is held fixed on differentiating. To verify this, split into
nearly equal intervals of length $m\asymp\sqrt L$. In each interval replace $f$ by
its conditional mean at fixed exterior and internal count. The total error for
bounded summands before scaling is $O(m^2\sqrt{L/m}\sqrt{D(f)})=o(A\sqrt L)$ by
the conditional Poincar\'e bound and Cauchy--Schwarz. The conditional distribution
in one box may have boundary interactions. To apply the open-box expectation
estimate one can pin collars of width $r=(\log L)^C$ on the \emph{inside} of both
ends: equivalently compare to the free-box law reweighted on the collars.

Indeed the ratio to the free-box weight has oscillation $O(L^{-10})$ in its log on
changing the interior at fixed collars, by telescoping the log odds and the buffer
estimate, taking $C$ large. Under the free-box law with collars prescribed, use
\eqref{eq:chain-local} at the field matching the full box count, with the collar
bits among the pins. Grand expectations away from these pins change by summable
boundary errors by \eqref{eq:chain-cov}. Thus for count $k$ in a compact interior
range around $p_0 m$ the conditional expectation of the bracket summed with
weights is bounded by
\[
 C(\log L)^C+C(k-mp_0)^2/m.
\]
This uses Taylor expansion in the matching density and the two derivative bounds;
it also holds outside the range by the trivial bound. Changes of $m$ by rounding
are understood per box. The $f^2\pi$ integral of the sum of the quadratic terms is
$O(L/m+A^2+\log L)$: cut the boxes apart at cost $e^{O(L/m)}$ by sequential
\eqref{eq:chain-cut}, use the bounded grand exponential moment of a small multiple
of each square divided by $m$, then condition and apply the entropy inequality.
After replacement by the conditional means the same upper bound holds by Jensen on
each box. These errors are $o(A\sqrt L)$, proving \eqref{eq:scalar-replace}.

\section{Exchange fields on the line}\label{sec:exchange-fields}

Here is the static closed-field step, including the localization issue at strong
interaction. A stationary real increment $\xi\in L^2(\mu)$ assigns its translate
to each directed exchange from a string to the swapped string, on edges oriented
spatially to the right. It is called closed if the sum along every finite swap
list is zero on the event that the list returns to the original string. Thus
$\xi_{ij}$, the increment along a transposition, is unambiguous. All these
assertions can be imposed off one null set because finite permutations have
bounded change of law.

In fact a permutation obtained by cutting into a bounded number of strings and
translating the pieces has a \emph{uniform} bound, by cutting the Hamiltonian
between pieces before and after and using \eqref{eq:chain-cut}, then taking the
bulk limit. All prefixes of the straight adjacent-transposition path and its
return have boundedly many pieces.

With $r$ the distance to the next free site to the right, set
\[
 b(\xi)=\frac{\mathbb E\,1_{0\ {\rm free}}(\eta_0-\eta_r)\xi_{0r}}{2p_f(1-p_f)},\qquad p_f=p_f(a_*).
\]
This is a bounded functional: the $L^2$ cost of a length-$r$ transposition is
$O(r)\|\xi\|_2$, and even conditional on all bits the gap probability has a
stretched-exponential bound. For the dipole $\eta_0-\eta_1$ the slope is one: the
mean of $1_{0\ {\rm free}}r$ is one by assigning each integer to the preceding
free site including that site itself. We claim
\begin{equation}\label{eq:closed-line}
 \xi\in b(\xi)(\eta_0-\eta_1)+
 \overline{\left\{\sum_j\nabla_{01}\theta_j u:u\ \text{real local}\right\}}^{L^2(\mu)}.
\end{equation}
Here $\theta_j$ translates the support by $j$.

\paragraph{Sublinear increments at zero slope.}
First subtract the dipole. A zero-slope field satisfies $\max_{|i-j|\le
m}\|\xi_{ij}\|_2=o(m)$. To see this use the marking in
Section~\ref{sec:free-sites}. At a free site $x$ evaluate its increment to its
free successor with bit $c$ inserted at $x$, the free bits strictly to the left
shifted back one free position (each taking its successor's old value), and those
on the right unchanged. Put zero at covered sites. Conditional independence of the
free bits gives this stationary $L^2$ variable mean $(c-p_f)b(\xi)$: on averaging
over $c$ the two means have weighted sum zero by swapping the free pair, and the
difference follows from the slope formula. Its spatial averages converge in $L^2$
to the mean by mixing.

On the event that $0,m$ are free, move the bit at zero to $m$ by successive free
swaps. The sum differs in $L^2$ by $o(m)$ from the sum of those stationary
variables on $[0,m)$ with $c=\eta_0$. For a bounded cylinder approximation of the
successor increment as a function of bits and marks, the inputs agree outside a
fixed neighborhood of the starting end in the sense that each test centered beyond
that neighborhood sees identical inputs. For the $L^2$ approximation error, at
each free $x$ the finite shift from 0 to $x$ is a permutation conditional on the
marks and covered bits; the infinite shift with prescribed $c$ costs at most
$1/\min(p_f,1-p_f)$ in squared norm.

Drop additional endpoint restrictions for these bounds and sum the errors. The
return portion is the reverse of the corresponding path from the transposed
pattern except for the last free swap, whose $L^2$ cost is bounded by the backward
gap estimate. The full endpoint swap preserves the marked law on the free event.
Closedness therefore gives $o(m)$ there for the transposition increment. Remove
the event by its uniform conditional lower probability given the bits. Translation
and separation of bounded lengths give the maximum assertion.

\paragraph{Localization with a one-sided reservoir.}
An interval $B$ of length $m$ is extended on the right by a reservoir $D$ of
the same length. On $C=B\cup D$ we integrate the increments at fixed exterior and count,
by finite paths, obtaining a potential $V$ centered conditionally.
\eqref{eq:chain-complete} gives $\|V\|_2^2\le C m\max_{i,j\in
C}\|\xi_{ij}\|_2^2=o(m^3)$. Now integrate $V$ over the \emph{independent marginal}
of the entire exterior of $B$, obtaining $u_B$ on $B$. The product of the two
marginals and the true law are comparable with constants independent of $m$, by
two cuts. For internal edges the gradient is just the marginal average of $\xi_e$,
with no boundary reweighting derivative.

Away from a fixed collar this approaches $\xi_e$ in $L^2$, uniformly as the collar
grows, by local approximation and the same comparison.

For a change at an endpoint of $B$, compare the two values of $u_B$ by exchanging
it with $j\in D$, averaged uniformly in $j$. Under the exterior marginal let
$q_j(c)$ be the conditional probability for bit $c$ at $j$ given the rest of that
exterior. In the value with endpoint $c$ insert the weight
$1_{\eta_j=1-c}/q_j(1-c)$, in the other value insert $1_{\eta_j=c}/q_j(c)$. At
fixed remaining bits the weighted difference integrates exactly a transposition
increment. Its averaged $L^2$ cost is $o(m)$ by bounded odds and the cut
comparison.

The average inserted weight on either side differs from one in $L^2$ by
$O(m^{-1/2})$: the centered weights have conditional mean zero and off-diagonal
covariances bounded by a summable function of separation by varying one bit in the
other weight. For the marginal odds this follows by summing over $B$ with the
intervening pinned string when both indices are in $D$ (the buffer comparison of
\eqref{eq:chain-buffer}, then a bulk limit). Cauchy--Schwarz in the exterior,
followed by the $B$ integral, bounds the error by $O(m^{-1/2})\|V\|_2=o(m)$. This
proves the needed crossing-edge estimate.

Summing translates of $u_B/m$ proves \eqref{eq:closed-line}: the two crossing
terms tend to zero, and the internal ones give the desired average. No uniform
weak-interaction coupling for the complete-exchange generator was assumed.

\paragraph{A closed field of limiting exchange increments.}
For a sequence of real $f$ as in Section~\ref{sec:replacement} and a smooth weight
$w$ periodic on the circle or zero at both endpoints, we take subsequential limits
\begin{equation}\label{eq:limit-increment}
 \frac{L}{A\sqrt L}\sum_i w(x_i)\pi\big[f(\theta_i v)\nabla_{i,i+1} f\big]
      \longrightarrow \mu(v\xi[w])
\end{equation}
on real local tests $v$. Inside the expectation, $f$ multiplies the
translated test $\theta_i v$ and the exchange increment of $f$.
Cauchy--Schwarz and the local average result bound this
functional in $L^2(\mu)$, so extraction on a countable basis suffices. The field
is closed. Indeed translating the edge translates the test, and in changing
variables by any fixed finite permutation the density ratio has a uniform local
approximation by Section~\ref{sec:free-sites}. Replacing the extra shifted $f$ by
$f$ costs at most $C\sqrt L D(f)/A=o(1)$ by the fixed paths. Thus every finite
loop identity passes to the limit, also tested on the cylinder event making it a
loop. Fixed end strips contribute $o(1)$ by Cauchy--Schwarz.

\paragraph{The marked slope.}
The slope is explicit:
\begin{equation}\label{eq:free-slope}
 b(\xi[w])=-\lim\frac{\pi f^2 Z(w')}{2\chi A}.
\end{equation}
In \eqref{eq:limit-increment} we sum the marked successor test over gaps
and apply the finite permutation argument along the exchange path.
On the ring successors and predecessors are cyclic, including the wrap;
a sole free site succeeds itself and an empty sum is zero. On the path
only existing pairs enter, with zero missing end weights. The tails are uniform by
the gap estimate conditional on bits and the $O(r)$ straight path cost after
summing over origins. At fixed gap the selection probabilities have uniform local
approximations away from ends and the ordering seam. This seam concerns
the approximation of the marks, not a cut in the ring. After removing
the gap truncation the numerator of the slope becomes
\[
 -\frac{\sqrt L}{A}\sum_i w(x_i)\mathbb E_\pi[f^2 1_{i\ {\rm free}}(\eta_i-\eta_{\rm next})],
\]
by marked slice symmetry: the cross product of $f$ and its swap cancels.
Telescoping the full sum after subtracting $p_f$ from each bit gives
the outgoing weight minus the incoming weight at each free site. In
particular the wrap contributes to both ends of a cyclic ordering.
Taylor expansion, with a periodic lift of $w$ on the ring, gives
$-(A\sqrt L)^{-1}\sum_i w'(x_i)\pi f^2
V_i+o(1)$, where $V_i$ is the conditional-on-bits expectation of $1_{i\ {\rm
free}}r_{\rm prev}(\eta_i-p_f)$. On the path missing end gaps cost $o(1)$ by the vanishing
boundary weights and the uniform gap moments.

The insertion has the tails of \eqref{eq:scalar-replace}, by truncating the gaps
and radii; the ordering seam contributes only a summable boundary error. Its bulk
expectation at field $a$ is $p_f(a)-p_f(a_*)$ by the assignment identity and
conditional independence. Applying \eqref{eq:scalar-replace} gives
\eqref{eq:free-slope} because the free-site variance cancels:
\[
 \frac{d}{da}p_f(a)=p_f(a)(1-p_f(a)),\qquad \frac{p_f'(a_*)}{2\chi p_f(1-p_f)}=\frac1{2\chi}.
\]
In particular, for $w=h'_j$ the slope is $\mu_j\lim\pi f^2Y_j/(2\chi)$.

To clarify the order of the two operations here, truncate the \emph{increment}
test in \eqref{eq:limit-increment} at gap $R$ to identify its bulk limit: a gap
$r$ costs at most $C r e^{-c r^\nu}$ after scaling, since
$\sum_i\pi|f(\eta^{i,i+r})-f(\eta)|^2\le C r^2 D(f)$ by the piece permutations.
Then remove the truncation. The telescoping calculation is for the
\emph{untruncated} finite-volume marked functional. For the locality of $V_i$ at
distance $R$, ignore gaps greater than $R/3$ and terms of the marking expansion of
radius greater than $R/4$ meeting the relevant stretch; the cost, even weighted by
gap length, is stretched exponential.

In particular one does not bound the differentiated test by multiplying a fixed
tail error by $\sqrt L/A$.

\section{The cell energy and its lower bound}\label{sec:cell-energy}

For clarity, write $H_z$ for one $H_a^{\rm s}$ anchored at $z$, with the seed type
suppressed. There are two types in the bulk. Here $K$ denotes a local
\emph{operator on matrices}, not a charge. We work in the separately
neutral test space of Section~\ref{sec:matrix-comparison}, require $K$
to preserve Hermiticity and use the self-adjoint such $K$ as potentials.
Put $N_i=(L_{n_i}+R_{n_i})/2$. The cell seminorm
for a tuple $k=(k_a)$ is
\[
 \|k\|_{\rm cell}^2=\sum_{a\ {\rm at}\ 0}\lim\langle k_a\Omega,H_a^{\rm s} k_a\Omega\rangle .
\]
Bulk limits here use the translation invariant grand state of
Section~\ref{sec:free-sites} in the doubled representation; for a fixed insertion
they also hold in the canonical bulk by the conditioning and cut estimates (or by
conditioning an inner box and then increasing it). For the ring, to see the latter
directly, cut the seam: the change of diagonal weights, divided by a constant, is
bounded above and below and is uniformly approximable on the seam collars by
telescoping the log odds. Canonical local limits for a central test together with
fixed collars follow from \eqref{eq:chain-local} with these sites pinned and
\eqref{eq:chain-cov}. The insertion formula handles doubled tests.

In the real completion modulo null vectors the dipole and exact gradients are
\begin{equation}\label{eq:cell-infimum}
       v_a=\sum_i i N_i,\qquad (\partial K)_a=\sum_i\theta_i K ,
 \qquad q=\inf_{K=K^*}\|v+\partial K\|_{\rm cell}^2.
\end{equation}
Sums in a component are in its seminorm: a remote local operator has exponentially
small seminorm by commuting it through the seed acting on $\Omega$. Constants
times total left or right charge have zero seed energy. In \eqref{eq:cell-infimum}
the sum is over all lattice translates in the line, and $K$ is local and
Hermiticity preserving. Let $v_\perp$ be the minimizing vector in the closure; it
is perpendicular to all exact gradients.

In fact $0<q<\infty$. Apply the gap bound \eqref{eq:chain-gap} to the vector
\[
 \left(\mathcal Z(h)+\frac{1}{L\sqrt L}\sum_i h'(x_i)\theta_i K\right)\Omega,
 \qquad \mathcal Z(h)=(L_{Z(h)}+R_{Z(h)})/2.
\]
Its centered norm stays bounded below for a nonconstant unit mode. For example on
the path the canonical variance of $Z(h)$ tends to $\chi$ by the conditioning
argument for \eqref{eq:moderate-pressure} at bounded rather than growing
parameter: the difference of the mean count is $o(\sqrt L)$, the variance ratio
tends to one, and \eqref{eq:chain-local} at the adjusted field gives a
conditioning ratio tending to one. This gives convergence of moments by uniform
exponential integrability. The symmetrization error is $O(L^{-1})$ by
\eqref{eq:matrix-pins}, and the corrector has norm $O_K(L^{-1/2})$.

The energy times $L^2$ tends to $\int |h'|^2\|v+\partial K\|_{\rm cell}^2$:
subtract the anchor value times the total charge at each seed, Taylor expand fixed
distances and then use the summable polynomially weighted remote bounds. This
proves strict positivity. Write $D_*=q/\chi$ and $B=\operatorname{diag}(D_*\mu_j)$
on any chosen list.

\subsection{\texorpdfstring{T\kern0.04em wo}{Two} locality estimates}\label{sec:cell-locality}

If $K$ is a left factor with the simultaneous approximants of
Section~\ref{sec:matrix-comparison}, then
\begin{equation}\label{eq:shell-gradient}
 \|[K,f]\Omega\|\le C\sum_{r\ge1}e^{-cr}
 \left(\sum_{e\subset B_r}\pi|\nabla_e f|^2\right)^{1/2}.
\end{equation}
Balls in this paragraph can be enlarged by a fixed amount. On each telescoping
shell of $K$ we subtract from $f$ its conditional expectation at fixed exterior
and ball count. The latter is scalar on each such slice and commutes with
the shell because the left factor preserves the ball count.
Left multiplication costs its norm and right multiplication costs the norm after
conjugating by $\Omega^{-1}$ on the left. The conditional interval gap of
Section~\ref{sec:cutoff-inputs} then suffices, since the shell decay absorbs
polynomial factors. The same argument
works for the whole ball on a circle by a cut. Thus $\sum_z\|H_z f\Omega\|^2\le C
D(f)$ by $H_z\Omega=0$ and \eqref{eq:shell-gradient} on the left factors.

The corresponding errors on truncating the commutator expansions to a fixed radius
$r$ are at most $C e^{-cr}\sqrt{D(f)}$ in direct-sum norm. This use of conditional
variance avoids multiplying an arbitrary exponential localization tail by an
exponentially bad modular condition number.

For a fixed list of local tests $k_a$ set $D_z=H_z k_z$ (including the type in $z$
for sums). Define
\[
 V(k)=\lim_{m\to\infty}m^{-1}\left\|\sum_{z\in[1,m]} D_z\Omega\right\|^2_{\rm bulk} .
\]
The limit is a summable covariance sum, since for separated centers the two $H$'s
can be moved across the distant factors with exponentially small error and kill
$\Omega$. For $f$ as in Section~\ref{sec:replacement}, along a subsequence with
$\pi f^2\to m_f$,
\begin{equation}\label{eq:image-variance}
 \frac1L\left\|\sum_z w(x_z) D_z f\Omega\right\|^2
               \longrightarrow m_f \int w^2\, V(k).
\end{equation}
At fixed separation use the doubled local average of
Section~\ref{sec:replacement}. At large separation swap the two $H$'s in the inner
product, commuting them also past the opposite local tests. The bound is
$C_k(\|H_z f\Omega\|\|H_{z'}f\Omega\|+e^{-c|z-z'|}\pi f^2)$ using the geometry's
distance. The first term after summing and dividing by $L$ is $O_k(D(f))$. This
proves \eqref{eq:image-variance}.

\subsection{Tests with small summed image}\label{sec:cell-tests}

We require local tuples $k$ with
\begin{equation}\label{eq:small-image}
                  k\longrightarrow v_\perp,\qquad V(k)\longrightarrow0 .
\end{equation}
Here is a construction that does not require a decay rate for a current. It is
convenient to compute the two norms on auxiliary periodic chains in the
\emph{grand} doubled unit vector proportional to $e^{(-\beta H+a_* Q)/2}$. Each
$H_z$ kills it since seeds are neutral. The cell limits and the variance formula
follow as before. For a local self-adjoint tuple $h$ put $J=\sum_z H_z h_z\Omega$
in this finite system. The column map $u\mapsto(H_z^{1/2}u)_z$ gives
\[
 \|\mathsf H^{-1/2} J\|^2\le\sum_z\|H_z^{1/2}h_z\Omega\|^2,
\]
using zero inverse on the kernel. Add to each component the same correction vector
$-g_T(\mathsf H)J$, where
\[
 g_T(x)=\int_0^T(1-t/T)\sin(tx)\,dt=(1-\sin(Tx)/(Tx))/x.
\]
The summed image is now $\operatorname{sinc}(T\mathsf H)J$, of squared norm per
site $\le C\|h\|_{\rm cell,L}^2/T$ since $x\operatorname{sinc}^2(Tx)\le C/T$. The
total squared component energy cannot increase: its change on the spectral measure
of $J$ is the integral of $(\operatorname{sinc}^2(Tx)-1)/x$. These are finite
spectral-theorem identities.

The correction is a sum of translates of a quasi-local \emph{self-adjoint},
Hermiticity-preserving potential applied to $\Omega$. Indeed use the sine
combination of conjugations by $e^{\pm it\mathsf H}$ on the anti-self-adjoint
$[H_z,h_z]$, dividing the difference by $2i$. Applied to $\Omega$ it gives
$\sin(t\mathsf H)H_z h_z\Omega$. The involution taking a matrix to its adjoint is
antilinear and interchanges the two conjugations, so the combination preserves
Hermiticity. For fixed $T$ it is exponentially local uniformly in volume. For
detail, decompose the doubled Hamiltonian into ball shells with exponentially
summable norms.

Duhamel iteration for the commutator of an evolved local observable with a distant
one gives paths of overlapping shells, with factor $2\|H_{\rm shell}\|$ per step
and $|t|^n/n!$. This follows by removing the homogeneous commutator with terms
meeting the starting support by unitary evolution at each iteration. For small
$c>0$, $\sup_i\sum_{S\ni i}|S|e^{c\operatorname{diam} S}\|H_S\|<\infty$, so
summing over successive intersection sites bounds the result by
$C|\operatorname{supp}h|e^{C|t|-c\operatorname{dist}}$ times the two norms.
Duhamel against the Hamiltonian restricted to a ball gives the same type of tail
by summing crossing shells.

Shells can be chosen self-adjoint, neutral and Hermiticity preserving by
symmetrization. This also proves existence of the thermodynamic approximants.

Replacing this correction by local potentials converges in component energy and in
the summed-image seminorm: in a component an operator of radius $r$ at distance
$s$ costs at most $C\|K\|\min(1,C e^{-c(s-r)/2})$, and the image $H_z\theta_i
K\Omega$ satisfies the analogous bound. For the latter's summed variance, pairs at
distance $>4(r+|i-z|+1)$ additionally have exponentially small inner products by
moving the $H$'s, as in \eqref{eq:image-variance}. Splitting at that distance and
taking the geometric mean of the two bounds for the far terms costs only a
polynomial in $1+r$ after summing the translated inputs. Thus exponentially small
shells are summable in both norms.

The same reasoning permits truncation of $v+\partial K$ to a local tuple before
applying this construction. Start with near-minimizers of \eqref{eq:cell-infimum},
truncate with cell error tending to zero, take $T$ large and approximate the
correction by local potentials. Their corrected tuples have distance tending to
zero from the affine space in \eqref{eq:cell-infimum} and squared norm at most
$q+o(1)$, so converge to $v_\perp$ by orthogonality. The summed-image estimate
proves \eqref{eq:small-image}.

Strictly, the starting $[H_z,h_z]$ here is itself a sum of exponentially decaying
shells. Apply the path estimate to radii at most half the target radius and use
unitarity on the remaining shells. The resulting correction at each origin is the
negative integral with weight $1-t/T$, summed over seed types at that origin. In
the corrected tuple one adds its \emph{full translation sum to each component}.
This is what gives $J-\mathsf H g_T(\mathsf H)J$, rather than separate inversions
of the seed generators.

\subsection{The cell pairing of a diagonal field}\label{sec:cell-pairing}

For any fixed local self-adjoint Hermiticity-preserving tuple $k$, the limit of
\begin{equation}\label{eq:diagonal-pairing}
 \frac{L}{A\sqrt L}\sum_z w(x_z)\operatorname{Re}\langle H_z f\Omega,k_z f\Omega\rangle
\end{equation}
is a continuous real linear functional of the closed field $\xi[w]$. To verify
this, expand $H_z f\Omega=[H_z,L_f]\Omega$ and approximate the commutator by
finite left and right factors by \eqref{eq:shell-gradient}. The error in
\eqref{eq:diagonal-pairing} is $O_k(e^{-cr})$. For fixed radius each entry of
$[K,f]$ is a multiplier times $f(\eta')-f(\eta)$ with strings differing by a local
permutation. Split into local matrix units and telescope each permutation in
adjacent swaps. Commute the other $f$ past fixed local left factors if necessary:
the error in \eqref{eq:diagonal-pairing} is $O_k(\sqrt L D(f)/A)$ by
\eqref{eq:shell-gradient}.

Inner products then have a diagonal factor $f\nabla f$ and a uniformly locally
approximable coefficient by the insertion formula in Section~\ref{sec:free-sites};
after any fixed change of variables use the ratio and extra-$f$ argument of
\eqref{eq:limit-increment}. Specifically a term $L_M L_{\nabla f} R_D\Omega$ pairs
with $L_P L_f R_F\Omega$; move the right factors around the trace to get diagonal
differences on either side of $M^*P$, slide $f$ to the other difference at the
stated cost, then use the diagonal of the remaining product with $\sigma$. This
yields \eqref{eq:limit-increment} with a finite sum of local tests up to uniform
approximation.

For precision about continuity as the radius increases, evaluate the same finite
expressions on a dipole plus a translate-sum gradient from \eqref{eq:closed-line}.
They give the real cell pairing of the \emph{left} potential increments with $k$,
by the same commutator identity on $\Omega$. The shell bound
\eqref{eq:shell-gradient} in the bulk bounds the error by $C_k e^{-cr}$ times the
bond $L^2(\mu)$ norm of the field: on each ball use the conditional variance of
the potential with the exterior and count fixed, bounding the gradients by their
stationary squared norm times the number of bonds. This argument applies to the
formal potential since on any fixed ball only finitely many summands change.

It also bounds the cell norm of the left potential by $C\|\xi\|_2$: use $\langle
F\Omega,H_z F\Omega\rangle$ with $F$ the left potential, or equivalently the
double commutator $-\langle\Omega,[F,[F,H_z]]\Omega\rangle/2$. For each shell
subtract the local count-conditional mean in both commutators. The two
outer-square terms are bounded by $C\pi|F-\bar F|^2$ times the shell cost, since
the diagonal of $K\Omega D$ paired rowwise with $\Omega$ is bounded by
$\pi_\eta\|\Omega^{-1}K\Omega\|\|D\|$ (move $K$ through $\Omega$). The middle term
uses the ordinary operator norm. This proves the asserted bound with the
exponentially summable shell costs.

Formal sums follow by truncation: for a fixed local primitive and dipole the
truncated potentials have at most polynomial growth in radius of the local
gradient bounds, so the remote tail vanishes. The Hermitian part of the left
potential vector is its symmetrization, which is a contraction for the seed energy
since $H_z$ commutes with the adjoint involution. It has the same real pairing
with $k_z\Omega$. Thus \eqref{eq:closed-line} extends the expression in
\eqref{eq:diagonal-pairing} to the cell pairing with a vector in
\[
                     b(\xi[w])v+\overline{\operatorname{ran}\partial}.
\]
In particular along \eqref{eq:small-image} it tends to $q b(\xi[w])$. This
argument only uses \eqref{eq:shell-gradient} for the \emph{diagonal} potential,
not for the original matrix.

\subsection{The lower estimate for Hermitian matrices}\label{sec:energy-bound}

Let $\Psi$ be Hermitian with $\|\Psi\|=1$ and $L^2 E(\Psi)/A^2$ bounded.
The decomposition \eqref{eq:band-bound} gives $\Psi=f\Omega+R$. By
\eqref{eq:mode-entropy} the laws of a fixed list $Y$ under $\pi f^2$ are tight
with bounded second moments. Along any weak limit $\nu$ we have
\begin{equation}\label{eq:cell-lower}
 \liminf L^2 E(\Psi)/A^2\ \ge\ \int\frac{y\cdot B y}{4\chi}\,d\nu(y).
\end{equation}
First, for a possibly subnormalized vector satisfying the decomposition bounds of
\eqref{eq:band-bound}, test the squared energy against the list of vectors $A
w(x_z) k_z f\Omega/(L\sqrt L)$ in the separate seed forms. The scaled cross term
from $R$ is bounded by $C\sqrt{V(k)}$ in the limit by \eqref{eq:image-variance}.
The diagonal term is \eqref{eq:diagonal-pairing}, and the squared tests tend to
$m_f\int w^2\|k\|_{\rm cell}^2$. With $w=\sum t_j h'_j$, the tests of
\eqref{eq:small-image} and the slope formula \eqref{eq:free-slope} give the lower bound
\[
 q\sum_j\mu_j\left(t_j\int y_j\,d\nu/\chi-m_f t_j^2\right).
\]
Optimizing gives the right side of \eqref{eq:cell-lower} with the mass times the
quadratic of the mean instead of the mean quadratic, interpreting zero mass as
zero. Here the argument for the cross term needs only $\|R\|=O(A/L)$,
$D(f)=O(A^2/L^2)$, not Hermiticity of the individual localized vector.

To obtain \eqref{eq:cell-lower}, multiply $\Psi$ on the left by a finite smooth
partition $p_l(Y)$ with $\sum p_l^2=1$, compactly supported pieces and one
constant outside a compact set. The sum of energies differs from the original by
$O_p(1/(A^2 L^2))$: the partition identity gives double commutators, and on a
radius-$r$ shell commutation with a smooth test costs $C_p(1+r)^2/(A L\sqrt L)$
per commutator. Indeed use Fourier inversion with integrable weighted transform
and subtract the anchor value times the local charge. Two commutators use this
twice, as the fields commute. The new diagonal parts $p_l f$ obey the gradient
bound by the single-hop estimate.

Apply the mean bound on each part, refine on compact sets and exhaust the space,
dropping nonnegative outside terms. This proves \eqref{eq:cell-lower}, with no
uniform-integrability requirement for the squares.

\section{Exponential weights on the full matrix}\label{sec:weighted-matrix}

Unless physical time is indicated, $t$ in
Sections~\ref{sec:weighted-matrix}--\ref{sec:leading-time} is in units of $L^2$:
here $\rho_t=e^{tL^2G^*}\rho_0$. We again use the positive sandwich
likelihood $X_t=\Omega^{-1}\rho_t\Omega^{-1}$; by KMS
symmetry $\Psi_t=\mathcal U X_t$ satisfies $\dot\Psi_t=-L^2\mathsf H\Psi_t$. Fix a
list of modes, put $\mathcal Y_j=\mathcal Z(h_j)/A$, and use one of the following
real functions, with $R_0$ a fixed large number:
\begin{equation}\label{eq:matrix-weights}
 u_t(y)=z(t)\cdot y,\qquad
 u(y)=-\frac{R_0^2}{4\chi}(1-e^{-|y|^2/R_0^2}).
\end{equation}
The varying $z$ and its derivative range over compact sets. For a fixed local
self-adjoint corrector $K$ in \eqref{eq:cell-infimum} write
\[
 \alpha=\frac{A}{L\sqrt L},\quad \gamma=\frac1{A L\sqrt L},\quad
 F_0=A^2u_t(\mathcal Y),\qquad
 F=F_0+\frac{\alpha}{2}\sum_{i,j} h'_j(x_i)\{\partial_j u_t(\mathcal Y),\theta_i K\}.
\]
Omit translates that do not fit the path. This $F$ is self-adjoint on matrices and
preserves Hermiticity. These are tests, \emph{not} changes to $G$. Define
\[
 y_t=\|e^F\Psi_t\|^2,\quad H_t=A^{-2}\log y_t,\quad
 \psi=e^F\Psi_t/\sqrt{y_t},\qquad e=L^2 E(\psi)/A^2 .
\]
The scalar $H_t$ is not the spin Hamiltonian. Let $q_K=\|v+\partial K\|_{\rm cell}^2$.

\subsection{The weighted derivative}\label{sec:weight-derivative}

We prove these two estimates, uniform for fixed choices in \eqref{eq:matrix-weights}:
\begin{equation}\label{eq:crude-derivative}
 \dot H_t\le -2e+C_K(1+\sqrt e),
\end{equation}
and, along sequences with $e$ bounded, $\pi f^2$ converging in the mode
coordinates to $\nu$ in \eqref{eq:band-bound},
\begin{equation}\label{eq:weighted-derivative}
 \dot H_t=-2e+2\int\left(\dot u_t(y)+q_K\sum_j\mu_j|\partial_j u_t(y)|^2\right)d\nu(y)+o(1).
\end{equation}
For a varying parameter take its subsequential limit on the right. We include
details about the error in exponential conjugation, since an extensive remainder
would invalidate \eqref{eq:weighted-derivative}.

First note that for any unit Hermitian $\psi$ the expectation of $|\mathcal Y_j|$
is $\le C(1+\sqrt e)$ for large $L$. Indeed choose $f$ by the band proof of
\eqref{eq:band-bound}, with bounded $\pi f^2$ even for large $E$. For $E$ bounded
this follows from \eqref{eq:band-bound}; for the low band directly it follows from
the bounded metric comparison there. By \eqref{eq:chain-lsi} and
\eqref{eq:chain-path} and \eqref{eq:mode-entropy}, $\pi f^2 Y_j^2\le C(1+e)$. The
error in vector norm in \eqref{eq:band-bound}, multiplied by $\|Y_j\|_\infty\le
C\sqrt L/A$, is $O(\sqrt{e/L})$. The same estimates apply to $\Omega f$ and right
multiplication, using \eqref{eq:matrix-pins}.

For bounded $e$ both left and right fields therefore have uniformly bounded second
moments, and the joint averaged field has the same weak limit as the left one:
$\|(L_{Z_j}-R_{Z_j}) f\Omega\|\le 2\|Z_j\|\|[f,\Omega]\|+\|[Z_j,\Omega] f\|$ can
instead be estimated directly by the joint measure $|\Omega_{\eta\zeta}|^2
f_\eta^2$. For clarity, for \emph{bounded Lipschitz tests} $p$ of $Y$, the squared
difference of their two values under that measure is
\[
 \|[p(Y),\Omega] f\|^2\le 2\|[p(Y)f,\Omega]\|^2+2\|p\|_\infty^2\|[f,\Omega]\|^2=o(1)
\]
by \eqref{eq:matrix-pins} and the hop bound; the reversed order has the same norm
for real diagonals. Tightness and then truncation give the assertion including
convergence of first moments. This bounded-test argument, not an operator-norm
estimate on an unbounded rescaled field times an arbitrary likelihood, suffices.

For the conjugation use the shell decomposition of $\mathsf H$. On a neutral local
operator $D$ of radius $r$, $[\mathcal Y_j,D]$ costs $C\gamma(1+r)^2\|D\|$, with
support unchanged, by subtracting the anchor charges. A product on several such
supports costs the sum of these bounds. For the functions in
\eqref{eq:matrix-weights} derivatives of positive order are constants or Fourier
integrals with all polynomial absolute moments. Thus commutation of a function
$p(\mathcal Y)$ past a local factor costs $C_p\gamma(1+r)^2$, with one local
commutator and bounded diagonal Fourier factors interspersed, by the identity for
$[e^{is\cdot\mathcal Y},D]$ obtained by integrating along the segment.

Moving these Fourier factors to one side gives the first-order formula
\[
 [p(\mathcal Y),D]=\sum_j(\partial_j p)(\mathcal Y)[\mathcal Y_j,D]+O_p(\gamma^2(1+r)^4\|D\|).
\]
The error has the same product description with two local commutators. For a
linear function the formula is exact. These estimates also apply inside products,
by the product rule.

\paragraph{The first three commutators.} Commuting $F_0$ with one of these words
costs $O(\alpha)$ since $A^2\gamma=\alpha$, times a fixed polynomial in shell
radii and Fourier variables. In commuting the correction, a translated $K$ meeting
one of the local supports has polynomially many positions; the other terms must
commute through a function and cost $O(\alpha L\gamma)$ in sum. The same estimate
covers moving a coefficient $\partial_j u$ past the word. Each use adds at most
one translated support, and each resulting commutator with $\mathcal Y$ is again
on the same support.

Consequently for orders one through three the sum of absolute product bounds per
starting shell after $n$ commutators is at most $C_K\alpha^n$ times a fixed
polynomial in $1+r$ times its norm, since $L\gamma=o(1)$. In the leading terms of
order two one may drop all nonmeeting commutators from the correction and move
coefficients to the left, with relative-scale error $O_K(L\gamma+\gamma)$ times
such a polynomial. This means an \emph{absolute} error of that factor times the
order-two bound, even if the leading term vanishes.

These product bounds at order three are integrable also after conjugation by $e^{s
F}$ for $0\le s\le1$. For $F_0$, on a fixed support remove the contribution of the
exterior and the anchor charges from the argument of $u$, retaining these
commuting quantities as parameters. The variation of the exponent on that support
is at most $C\alpha(1+r)^2$, so the cost is at most $\exp(C\alpha(1+r)^2)$, by
bounding both real exponentials after subtracting the parameter-dependent scalar.
This is $\le C e^{o(1)r}$ since $r\le L$ and $\alpha L=o(1)$. Apply separately to
each local factor; all diagonal Fourier factors commute with $F_0$. The correction
conjugated by $e^{sF_0}$ has norm $O_K(L\alpha)=o(1)$.

Differentiating $e^{sF}e^{-sF_0}$ and its inverse now bounds both by $1+o(1)$ in
norm, with difference from the identity $o(1)$. These facts justify the integrated
Taylor remainder, which totals $O_K(L\alpha^3)=o(A^2/L^2)$.

\paragraph{The coefficient of the double commutator.}
Since $[F,\mathsf H]$ is skew-adjoint, it contributes zero real part. In the
double commutator the leading operator at a seed is obtained by freezing the
coefficients $b_j=\partial_j u(\mathcal Y)$ to the left and taking $\alpha^2$
times the double commutator with the formal potential
\[
 \sum_j b_j h'_j(x_z)\left(\sum_i(i-z)N_i+\sum_i\theta_i K\right).
\]
Indeed for the linear field subtract anchor charges on each local shell, and
Taylor expand $h_j$ and $h'_j$ there with error $O((1+r)^C/L)$ on the indicated
scale. The same expansion works on the enlarged support in the second commutator.
On the ring use local lifts of distances, the exponentially small large shells
being negligible. Only terms intersecting the previous support enter. The omitted
boundary translates affect a vanishing fraction at fixed radius. This proves a
uniform $O_K(L\alpha^2)$ bound. In the bounded-$e$ limit, the averaged expectation
is the bulk one integrated against $\nu$: for a bounded Lipschitz coefficient in
$Y$ use the joint-field argument above and apply the local average of
Section~\ref{sec:replacement} to $f$ multiplied by a bounded smooth test of $Y$
(polarize, then approximate on compact sets).

The vector remainder has norm $o(1)$. For a self-adjoint potential $P$ the bulk
expectation of $[P,[P,H_z]]$ is $-2\langle P\Omega,H_z P\Omega\rangle$, by the
null-vector identity, first for finite sums and then by the shell bounds.
Orthogonality of the spatial derivatives gives $-2q_K\sum_j\mu_j b_j^2$ after the
spatial average. Finally $(d e^F/dt)e^{-F}=\dot F_0+o(1)$ in operator norm for the
linear choice: the derivative correction is $O_K(L\alpha)$ and $[F,\dot F_0]$
costs $O_K(L\alpha^2)$ with the same conjugation bounds. The other choice is
stationary. Differentiating the squared norm gives \eqref{eq:crude-derivative},
\eqref{eq:weighted-derivative}, including the factor two.

\subsection{Input and observation estimates}\label{sec:observation}

The measured law $m_t(\eta)=(\rho_t)_{\eta\eta}$ has likelihood
$m_t/\pi$ relative to equilibrium. Write $W(\eta)=\exp(A^2 u_t(Y(\eta)))$. For an
initial diagonal likelihood $X_0=g\ge0$, $\pi g=1$, and for every observation
time, respectively,
\begin{equation}\label{eq:weight-transport}
 y_0\le(1+o(1))\pi(Wg)^2,\qquad
 \pi(Wm_t/\pi)^2\le(1+o(1))y_t .
\end{equation}
In this formula $\pi(Wg)^2$ means the expectation of the square. Moreover when $e$
is bounded,
\begin{equation}\label{eq:observation-limit}
        \|W m_t/(\pi\sqrt{y_t})-f\|_{L^2(\pi)}=o(1).
\end{equation}
Here are the modular details. Conjugation of $\mathcal Y$ by $\mathcal U^{\pm1}$
changes it by sums of neutral local shells of total norm $O(1/(A\sqrt L))$; the
bound persists after conjugation by $e^{sF_0}$ for $|s|\le1$. Indeed differentiate
the imaginary-time conjugated charge field, using $[H,Z_j]$, a sum of local
currents with coefficients $O(1/(L\sqrt L))$, and use \eqref{eq:chain-growth} at
fixed imaginary times and the support estimate of
Section~\ref{sec:weight-derivative}. Thus $\mathcal U^{\pm1}F_0\mathcal
U^{\mp1}-F_0$, also conjugated by $e^{sF_0}$, has norm $O(A/\sqrt L)=o(1)$.

For the nonlinear function use its Gaussian Fourier representation and Duhamel
between $is\cdot\mathcal Y$ and its perturbation, bounded by $C|s|/(A\sqrt L)$
times $\exp(C|s|/(A\sqrt L))$ before integration. Finite-dimensional similarity
justifies the functional calculus. As for $F-F_0$, this proves that $e^F\mathcal U
e^{-F_0}\mathcal U^{-1}$ and $\mathcal U^{-1}e^{F_0}\mathcal U e^{-F}$ differ from
the identity by $o(1)$ in operator norm.

The map $T:g\mapsto\mathcal U\operatorname{diag}(g)$ is a contraction from
$L^2(\pi)$ by the left-right norm inequality; $T^*\Psi_t=m_t/\pi$. Multiplication
by $W$ before $T$ is the action of $e^{F_0}$ on the diagonal before $\mathcal U$,
and after $T^*$ it acts on the diagonal after $\mathcal U$. This proves
\eqref{eq:weight-transport}. Also $T^*(f\Omega)=f+O_{L^2(\pi)}(\sqrt{D(f)})$: for
a diagonal test $g$ of unit norm compare $\operatorname{Tr}g^* U f\Omega U$ to
$\operatorname{Tr}g^* f\sigma$ by Cauchy--Schwarz using $\|U f
U-f\Omega\|\le\|[f,\Omega]\|$. Equation~\eqref{eq:band-bound} and the same
conjugation estimate give \eqref{eq:observation-limit}. No sign of a tilted matrix
is assumed in these norm estimates.

\section{Localized entropy for the stationary weight}\label{sec:local-entropy}

We prove a uniform implication for subsequences of bounded $e$, for the second
weight of \eqref{eq:matrix-weights} on a list of length $k$. Given $\varepsilon>0$
we can choose a \emph{larger fixed} list $m\ge k$ such that, along a further
subsequence with limits $e_\infty,\nu$ for the energy and this enlarged vector,
\begin{equation}\label{eq:localized-entropy}
 \limsup H_t\le \varepsilon e_\infty+
 \int\left(\frac{|y_{1:m}|^2}{2\chi}+2u(y_{1:k})\right)d\nu(y).
\end{equation}
We detail the argument because an entropy inequality with a fixed large
coefficient on the low modes would not reset the likelihood sharply enough.

We divide the chain into $b$ nearly equal consecutive boxes. To keep the
product comparison bounded independently of $b$, we pin collars of fixed
width $s=s(b)$ at their ends, including the seam. Let $C$ record the pins
and the counts of the $b$ interiors. Conditionally, the interiors at prescribed counts
have a density relative to a product of one-box laws between two absolute positive
constants independent of $b$. Indeed hold the other interiors at reference strings
in the single-box factors and telescope the change of log weight one box at a
time. The error for one box is bounded by summing, from each boundary inwards, the
stretched-exponential variation of its single-site log odds caused by the other
interiors beyond the collars, hence at most $C_1 e^{-c s^\nu}$.

It suffices to choose $s$ with $b C_1 e^{-c s^\nu}\le1$. Each one-box law compares to the
free one at constant cost by cutting its two bonds. Therefore when all counts have
interior densities near $p_0$,
\begin{equation}\label{eq:box-entropy}
   \sum_{C\ {\rm good}}\pi(C)\operatorname{Ent}_{\pi(\cdot|C)}(f^2)
                  \le C_2 L^2 b^{-2} D(f)
\end{equation}
with $C_2$ independent of $b$. Here entropy tensorizes for products by the chain
rule and convexity of the entropy functional (or Cauchy--Schwarz on the
conditional square-root means). Comparison uses the infimum over $a>0$ of the
expectation of $g\log(g/a)-g+a\ge0$ for $g=f^2$. Thus constants are incurred for
the entire product comparison once and for a single factor at a time, not to the
power $b$.

Let $S_B=(N_B-p_0|B|)/(A\sqrt{|B|})$ for whole boxes including pins. On every
fixed compact set of these variables,
\begin{equation}\label{eq:box-cost}
           -\log\pi(C)\le A^2\sum_B S_B^2/(2\chi)+o(A^2),
\end{equation}
uniformly. Cut off the fixed pins and the boxes at bounded cost for fixed $b,s$ in
the grand ensemble. Tilt each interior to the required count. Its mean at $a_*$
differs from $p_0$ times its length by $O(1)$, the variance per site tends to
$\chi$ uniformly on the shrinking field interval, and its probability at the new
mean costs $O_b(\log L)$ by \eqref{eq:chain-local}. Integrating the inverse
variance along the segment of means gives the quadratic cost in
\eqref{eq:box-cost}. Conditioning on the overall count can only raise this event
probability. This uses $A\to\infty$, $\log L=o(A^2)$, $A=o(\sqrt L)$.

Pass to a joint limit with the box variables, tight by \eqref{eq:mode-entropy}.
Put $g=W m_t/(\pi\sqrt{y_t})\ge0$. On $S=\{f>0,\ g\ge f/2,\ |(S_B)_B|\le R\}$,
with $M=\pi f^2 1_S$, the identity $\pi g/W=1/\sqrt{y_t}$ and Jensen under $1_S\pi
f^2/M$ give
\[
 M H_t\le A^{-2}\pi 1_S f^2\log f^2+2\pi 1_S f^2u+2M A^{-2}\log(2/M).
\]
By \eqref{eq:observation-limit} only $o(1)$ mass inside the ball is lost. For
large $L$ these count vectors are good. In the entropy integral subtract
$\log\pi(f^2|C)$ inside the logarithm. The resulting integral over $S$ is bounded
by \eqref{eq:box-entropy} plus $O(1)$, since the negative part on each cell is
bounded in integral by $\pi(f^2|C)/\mathrm e$. The subtracted log is at most
$\log(\pi f^2)-\log\pi(C)$. Apply \eqref{eq:box-cost}, pass to the limit through
continuity radii and let $R\to\infty$. This yields \eqref{eq:localized-entropy}
with the box cost and error $C b^{-2}e_\infty$. In particular it does not charge
large-deviation tails with an unjustified quadratic rate.

Finally project the normalized box indicators onto the first $m$ continuum modes
and the constant. The error array has arbitrarily small spatial $L^2$ norm for
fixed $b$ and large $m$, also after sampling by Riemann convergence. By the
homogeneous version of \eqref{eq:mode-entropy}, \eqref{eq:chain-lsi}, and
\eqref{eq:band-bound}, the sum of limiting error squares in expectation is at most
$C e_\infty$ times the sum of those squared norms. The retained sum of squares is
at most $|y_{1:m}|^2$ by Bessel, the constant contributing $o(1)$.

The limiting second moments on any fixed orthonormal list have sum bounded by $C
e_\infty$ independently of the length: apply \eqref{eq:cell-lower} and $B\ge
D_*\mu_1 I$ (alternatively use the grand subgaussian bound on a finite net and the
proof of \eqref{eq:mode-entropy}). Cauchy--Schwarz thus absorbs the cross errors
into $\varepsilon e_\infty$ by choosing first $b$, then $m$ large. This proves
\eqref{eq:localized-entropy}.

\section{\texorpdfstring{T\kern0.04em wo}{Two} differential inequalities}\label{sec:differential}

Put $\lambda=D_*\mu_1$, $I(y)=|y|^2/(2\chi)$. Fix a number $a>0$, later
$16\lambda$, and choose the tracked list $k$ ending in a complete eigenspace so
that $D_*\mu_j\ge 2a$ for $j>k$. All subsequent accuracies are \emph{fixed before
$L$ tends to infinity}. The two bounds below apply to every state at the specified
time, not just to typical trajectories.

\paragraph{Moving linear weight.}
The predicted vector $m(t)=e^{-Bt}m(0)$ in this list is distinct from
the measured law $m_t$. Let $|m(0)|\le2$ and $z(t)=-m(t)/(2\chi)$. For every
$\delta>0$, taking $K$ sufficiently close to the infimum in
\eqref{eq:cell-infimum}, for all sufficiently large $L$,
\begin{equation}\label{eq:moving-weight}
                    \frac d{dt}(H_t+I(m(t)))\le\delta .
\end{equation}
Indeed \eqref{eq:crude-derivative} excludes diverging $e$ on a violating sequence.
With $q_K$ replaced by $q$ the right side in \eqref{eq:weighted-derivative} after
adding the derivative of $I$ and using \eqref{eq:cell-lower} is at most $-\int
(y-m)\cdot B(y-m)/(2\chi)\,d\nu$. The replacement costs at most $C(q_K-q)$ on this
fixed list. Compactness proves the uniform statement.

\paragraph{Stationary negative weight.}
Fix $C_0$ and require $0\le X_t\le e^{C_0 A^2}I$, preserved from the input by the
positive unital evolution. For every $\delta>0$ choose $R_0$ large and a fixed
corrector sufficiently accurate so that for large $L$
\begin{equation}\label{eq:stationary-weight}
                        \dot H_t\le -a H_t+\delta .
\end{equation}
For diverging $e$, \eqref{eq:crude-derivative} suffices since $H_t\le C_0+o(1)$ by
$\|\mathcal U X_t\|^2\le\|X_t\|_r^2\le e^{C_0 A^2}$ and $F\le o(1)I$. In the
bounded-energy case use \eqref{eq:weighted-derivative},
\eqref{eq:localized-entropy}, \eqref{eq:cell-lower}, reserving a fraction
$\theta>0$ of $2e$ to absorb $a\varepsilon e$. Choose $\theta$ small before
$\varepsilon$, then enlarge the list in \eqref{eq:localized-entropy}; the weight
itself is unchanged. The high coordinates $k<j\le m$ have nonpositive net
contribution if $\theta\le1/2$. In the low coordinates put $t_0=|y|^2/R_0^2$. The
remaining integrand for $\dot H_t+aH_t$ is at most
\[
 \frac{1}{2\chi}\left[-(1-\theta)y\cdot B y+
 (q_K/q)e^{-2t_0}y\cdot B y+a\{|y|^2-R_0^2(1-e^{-t_0})\}\right].
\]
For $H_t\ge0$ the limiting low vector is supported on a fixed ball
\emph{independent of $R_0,K$}. Indeed in \eqref{eq:observation-limit}, $W\le1$,
$y_t\ge1$, and $m_t/\pi\le e^{C_0 A^2}$. The grand subgaussian bound and
conditioning make the squared mass of $g$ outside a sufficiently large ball tend
to zero. On this fixed ball take $R_0$ large, then $\theta$ and $q_K-q$ small to
make the displayed bound $<\delta/2$. For $H_t<0$ omit the entropy term altogether
and use \eqref{eq:cell-lower}, \eqref{eq:weighted-derivative}: $e^{-2t_0}\le1$ and
$|y|^2e^{-2t_0}\le C R_0^2$ make the error arbitrarily small by choice of $q_K-q$.
These arguments exclude every violating subsequence.

The choice of $R_0$ can include any further fixed lower bound. The cap is
important; without it cancellation on a compact set would not prove
\eqref{eq:stationary-weight}.

\section{Recovering the full state from occupation data}\label{sec:state-recovery}

An occupation measurement need not preserve a quantum state. We use the
production identity of Section~\ref{sec:persistence} to estimate the error
of a coherent reconstruction. Start from a faithful state on a fixed
macroscopic time interval $[0,T]$. At a given time set $\rho=\rho_t$ and
let $X_s'$ solve $\rho X_s'+s X_s'\sigma=\rho$,
$s>0$. In \emph{microscopic} time the variational function
\[
 F_s=\max_D\{\operatorname{Tr}\rho(D+D^*-DD^*)-s\operatorname{Tr}\sigma D^*D\}
\]
has optimizer $X_s'$. Applying the product rule to the state derivative and using
stationarity of $\sigma$, the terms linear in $G X_s'$ cancel by optimality. The
remaining negative derivative is $\operatorname{Tr}\rho\Gamma((X_s')^*)+s\mathcal
J(X_s')$, where $\Gamma(D)=G(D^*D)-G(D^*)D-D^*G(D)$. In the two eigenbases the
scalar multiplier of the optimizer is $p/(p+s q')$ at eigenvalues $p,q'$ of
$\rho,\sigma$. Integration of $F_s-1/(1+s)$ against $ds/s$ gives
$D(\rho\Vert\sigma)$ by partial fractions. Integrate time differences first, using
nonnegativity. This proves
\[
 L^2\int_0^T\int_0^\infty \mathcal J(X_s')\,ds\,dt\le D(\rho_0\Vert\sigma).
\]
\paragraph{State factorization by the entropy optimizer.}
The inner integral is an average of $\mathcal J(\rho^{1/2+iv}\sigma^{-1/2-iv})$.
Indeed set $s=e^x$, apply Fourier isometry to $e^{x/2}X_{e^x}'$ inside each
commutator. The scalar functions are translates of $e^{x/2}/(1+e^x)$ by
$\log(p/q')$, times $\sqrt{p/q'}$ and the basis overlap. The squared Fourier
transform of that scalar kernel integrates to one, by the change $s=e^x$. The
argument extends to nonfaithful inputs by mixing with $\sigma$ and taking limits,
or using the zero multipliers at $p=0$.

For each $D_v=\rho^{1/2+iv}\sigma^{-1/2-iv}$, $D_v\Omega(D_v\Omega)^*=\rho$ and
$\|D_v\|_r=1$. By \eqref{eq:matrix-pins} replace $D_v\Omega$ by $f_{D_v}\Omega$
and then $\Omega f_{D_v}$ with Hilbert--Schmidt error $C\sqrt{\mathcal J(D_v)}$.
Before the second replacement the row lengths squared are $\pi|f_{D_v}|^2$, hence
within $C\sqrt{\mathcal J(D_v)}$ in $\ell^1$ of $m_t$. Products with adjoints have
the same order trace-norm error by Cauchy--Schwarz, and
$b\mapsto\Omega\operatorname{diag}(b/\pi)\Omega$ contracts $\ell^1$ to trace norm:
each unit point mass maps to a positive matrix of trace one. Here $b$
is a vector of masses, whereas $b/\pi$ is its density. Squaring and averaging gives
\begin{equation}\label{eq:measured-recovery}
  \int_0^T\|\rho_t-\Omega\operatorname{diag}(m_t/\pi)\Omega\|_1^2\,dt
                   \le C L^{-2} D(\rho_0\Vert\sigma).
\end{equation}
In particular the right side is $O(1/L)$ even for arbitrary sector inputs by
$\|H\|=O(L)$ and the sector dimension. This is a genuine full-state estimate; it
neither makes the diagonal chain Markov nor requires inserting any measurement
into the true dynamics.

\section{Iteration and the logarithmic mixing lower bound}\label{sec:chain-lower}

We set $a=16\lambda$, $T=\log 2/\lambda$, and $T_- =\log(20/11)/\lambda$. Thus on
$[T_-,T]$ the first amplitude factor lies in $[1/2,11/20]$, and the others are at
most $(11/20)^4$ in both one-dimensional geometries. For the list $k$ of
Section~\ref{sec:differential}, a branch starts from
$\Omega\operatorname{diag}(g)\Omega$, $\pi g=1$, $g\ge0$, with
\begin{equation}\label{eq:round-input}
 \operatorname{supp}g\subset\{|Y-m|\le\zeta\},\qquad
 |m_{\rm first}|=1,\quad |m_{\rm higher}|\le1,\qquad
 \log g\le A^2(I(Y)+b)\quad(g>0).
\end{equation}
Here $b>0$ will be sufficiently small, $\zeta>0$ smaller still. The fixed cap
$C_0$ can be taken as $1+\sup_{|y|\le3} I(y)$ for $b,\zeta\le1$. Write
$m(t)=e^{-Bt}m$.

At the moving weight, \eqref{eq:weight-transport} gives $H_0+I(m)\le
b+\zeta^2/(2\chi)+o(1)$ by the identity $I(Y)-m\cdot Y/\chi+I(m)=I(Y-m)$. Thus
\eqref{eq:moving-weight} makes $H_t+I(m(t))\le2b$ up to $T$, by taking $\zeta$ and
the derivative tolerance small. The observed law satisfies, uniformly on this
interval,
\begin{equation}\label{eq:round-concentration}
            m_t\{|Y-m(t)|>1/32\}\le e^{-c_b A^2}.
\end{equation}
Indeed \eqref{eq:weight-transport} and Cauchy--Schwarz bound the square of that mass by
\[
 (1+o(1))\exp(A^2(2b-I(m(t))))\,
 \pi\left[1_{\{|Y-m(t)|>1/32\}}\exp(A^2 m(t)\cdot Y/\chi)\right].
\]
By \eqref{eq:moderate-pressure} and exponential Markov in the finitely many signed
coordinate directions the bracket is at most $\exp(A^2(I(m(t))-c+o(1)))$ with
$c>0$ independent of $m(t)$ in this compact set. For instance some signed
coordinate deviates by $1/(32\sqrt k)$; add its deviation divided by $\chi$ as a
fixed extra tilt. Thus $2b<c$ makes the combined exponent negative.

For the stationary weight, increase $R_0$ so $I(Y)+2u(Y)\le b/2$ on $|Y|\le3$. By
\eqref{eq:weight-transport}, $H_0\le2b$. Integrating \eqref{eq:stationary-weight}
gives $H_t\le b/100$ throughout $[T_-,T]$ with sufficiently small derivative
tolerance, since $2(11/20)^{16}<1/100$. This time \eqref{eq:weight-transport}
implies
\begin{equation}\label{eq:round-likelihood}
 m_t\left\{\log(m_t/\pi)>A^2(I(Y)+b/25)\right\}
             \le (1+o(1))\exp[-A^2(b/25-b/100)] .
\end{equation}
In fact $2u(Y)\ge-I(Y)$ everywhere. This is the purpose of the second weight: the
threshold uses the \emph{new observed} quadratic cost, not the old amplitude or
the predicted center.

\paragraph{Splitting and rescaling.}
In every round select a common time in $[T_-,T]$ for all current branches. By
\eqref{eq:measured-recovery} one can do so with total branch-weighted trace-norm
error $O(L^{-1/2})$ in replacing outputs by the sandwiched observed laws. Drop the
exceptional events in \eqref{eq:round-concentration}, \eqref{eq:round-likelihood},
and split the remainder of each observed law into sets of diameter $\le
(2/5)\zeta$ in $Y$ with a fixed finite mesh. Discard sets of conditional mass
$<L^{-1/8}$. For each surviving set choose a point $y'$ in it and put $r=|y'_{\rm
first}|$, $A'=r A$, $m'=y'/r$. The factors above and
\eqref{eq:round-concentration} imply $2/5\le r\le3/5$ and $|m'_{\rm higher}|\le1$.

The new likelihood is the restricted measured law divided by $\pi$ and by its
mass. It satisfies \eqref{eq:round-input} at $A'$: $A^2 I(Y)=(A')^2 I(Z/A')$, and
$b A^2/25+(\log L)/8\le b(A')^2$ for large $L$. The diameter bound gives the
support condition. \emph{It is the diagonal likelihood}, not the outcome of
measuring the newly prepared state, which satisfies \eqref{eq:round-input}. This
is why \eqref{eq:weight-transport} was proved in both directions. Total error per
round is $O(L^{-1/8})$ by convexity and trace-norm contractivity; discarded mass
can be left missing.

\paragraph{Initialization and separation.}
For $A=L^{2\kappa}$ and a unit first coordinate $m$, the starting likelihood
is the normalized classical tilt $e^{A m\cdot Z/\chi}$ restricted to
$|Y-m|\le\zeta$. The omitted
tilted probability is exponentially small by \eqref{eq:moderate-pressure} as in
\eqref{eq:round-concentration}, and its log likelihood divided by $A^2$ is $m\cdot
Y/\chi-I(m)+o(1)\le I(Y)+o(1)$. This proves \eqref{eq:round-input} for an
admissible input. Run $\lfloor \kappa\log L/2\rfloor$ rounds; $2/5>e^{-2}$ keeps
all amplitudes in \eqref{eq:intermediate-scale}, and the summed error tends to
zero.

At the \emph{last observation}, before replacing the state,
\eqref{eq:round-concentration} gives first magnitude at least $L^\kappa/3$ in $Z$
units with probability tending to one. The stationary probability tends to zero by
\eqref{eq:mode-entropy} or \eqref{eq:moderate-pressure}. The same conclusion holds
for the actual state at the common elapsed time, at least $T_-
L^2\lfloor\kappa\log L/2\rfloor$. Trace-distance contraction therefore gives
$d_L(cL^2\log L)\to1$ for $c=\kappa T_-/4$. Together with
\eqref{eq:chain-mixing} this already proves the order assertion in
\eqref{eq:leading-time}.

\paragraph{Dependence on the fixed density.}
We have $q\le C\mu(\eta_0-\eta_1)^2\le C' p_0(1-p_0)$ by the shell/conditional-gap
estimate for the dipole in Section~\ref{sec:cell-pairing}, whose constants there
use only the all-density interval gap and modular bounds. Here
$\mu(\eta_0-\eta_1)^2$ denotes the expectation of the square. Also $\chi\ge c
p_0(1-p_0)$. Indeed at field $a_*$ all conditional Bernoulli variances are
comparable to $p_0(1-p_0)$ by the odds bound. In the proof of
\eqref{eq:chain-count-var} use residuals $\eta_i-\mathbb E(\eta_i\mid\eta_{\ne
i})$. Each off-diagonal covariance is bounded by the expected conditional variance
times the oscillation of the other conditional mean under a flip, a uniformly
summable bound by log-odds variation.

Thus the summed residual has variance $O(Lp_0(1-p_0))$ while its covariance with
total count is at least $c Lp_0(1-p_0)$. In the grand limit, $\lambda$ is therefore
bounded above independently of $p_0$, giving a common positive choice of $c$ in
\eqref{eq:chain-separation}. The length at which the estimates apply need not be
uniform. This argument does \emph{not} allow a density tending to zero with $L$.

The proof uses the full state through \eqref{eq:band-bound}, the two different
conjugations of its Hilbert--Schmidt representative, and
\eqref{eq:measured-recovery}. It proves separation by a measurement event rather
than mean and variance estimates for a prescribed fixed-field start. No
single-mode eigenfunction approximation, quantitative current convergence, or
autonomous hydrodynamic equation has been assumed.

\section{Matching the lower and upper mixing times}\label{sec:leading-time}

We now use the full range \eqref{eq:intermediate-scale}. To see uniformity,
the errors in the tilted pressure divided by $A^2$ use $\log L/A^2\to0$
and $A/\sqrt L\to0$. In \eqref{eq:scalar-replace} the fluctuation error divided by
$A\sqrt L$ is $O(L^{-1/4})$ and the count and collar errors are $O((\log
L)^C/A+A/\sqrt L)$. In \eqref{eq:limit-increment} the extra-factor error is
$O(A/L^{3/2})$. In Section~\ref{sec:weighted-matrix} both $L\alpha=A/\sqrt L$ and
$L\gamma=1/(A\sqrt L)$ vanish, and in Section~\ref{sec:local-entropy} counts on
compact rescaled sets have densities tending to $p_0$.

All these conditions hold along \emph{every} sequence in
\eqref{eq:intermediate-scale}; the two differential estimates use contradiction by
subsequence for precisely this reason. There is no growing list, or growing
corrector, at fixed accuracies.

Fix $0<\eta<1/64$, put
\[
 T=\frac{\log2}{\lambda},\qquad T_\eta=\frac{-\log(1/2+\eta)}{\lambda},
 \qquad r_-=1/2-2\eta,\quad r_+=1/2+2\eta .
\]
We select common times in $[T_\eta,T]$. In this variant of
Section~\ref{sec:chain-lower} the centers may obey
\emph{either} the original restriction in \eqref{eq:round-input} \emph{or} just
$|m|\le1$. For any such branch the analogues of \eqref{eq:round-concentration},
\eqref{eq:round-likelihood} hold with $\eta$ in place of $1/32$, for all
sufficiently small fixed $b$ and then sufficiently small fixed $\zeta$. Indeed the
signed-coordinate exponent becomes at least $\eta^2/(2k\chi)$ before paying $2b$,
and the reset estimate is unchanged since $T_\eta>T_-$.

The threshold, discarded masses and mesh estimates of
Section~\ref{sec:chain-lower} apply whenever $A'/A\ge2/5$ and the new center is
obtained by dividing a retained point by $A'/A$. The total errors are uniform, in
particular still $o(1)$ over $O(\log L)$ rounds. This uses a fixed positive length
$T-T_\eta$ in \eqref{eq:measured-recovery}; no estimate uniform as
$\eta\downarrow0$ is needed.

\paragraph{Lower bound.}
Start as in Section~\ref{sec:chain-lower} at $A=L^{1/2-\xi}$. With the first
normalization of centers, the new ratio $|y'_{\rm first}|$ is at least
$1/2-\eta\ge r_-$, at most $r_+$, and the new higher norm is at most one since
$(1/2+\eta)^4+\eta<r_-$. Thus we can run
\[
 n_- =\left\lfloor\frac{(1/2-2\xi)\log L}{-\log r_-}\right\rfloor
\]
rounds. The final measurement separates as before and $d_L(n_- T_\eta L^2)\to1$.
This gives the lower coefficient $(1/2-2\xi) T_\eta/(-\log r_-)$.

\paragraph{Upper bound.}
We spell out how arbitrary initial entanglement is handled. Let $c_0>0$ be the
fixed rate constant in \eqref{eq:chain-decay}, so in diffusive units
\[
 \log\|X_t\|_r^2\le C+e^{-c_0t}\log\|X_0\|_r^2,\qquad
 \log\|X_0\|_r^2\le CL.
\]
After $t_0=3\xi\log L/c_0$, throughout the next unit of time this is
$O(1+L^{1-3\xi})=o(A^2)$ for $A=L^{1/2-\xi}$. By \eqref{eq:measured-recovery}
there is a time in that unit interval at which the sandwich of $g=m_t/\pi$
approximates the state to trace error $O(L^{-1/2})$. By the contraction of $T^*$ in
\eqref{eq:weight-transport} at zero weight and the right-norm bound, $\pi g^2\le
e^{o(A^2)}$. Consequently under $\pi g$ the mass above $g=e^{b A^2/2}$ tends to
zero, and so does the mass outside $|Y|\le\zeta$, by Cauchy--Schwarz and
\eqref{eq:moderate-pressure}. Trim these two sets and renormalize. The result
obeys \eqref{eq:round-input} \emph{with center zero} under the second restriction;
the trace error tends uniformly to zero.

The time of this preparation may depend on the input, but it is bounded above by
$t_0+1$.

In every subsequent round take the deterministic ratio $A'/A=r_+$. The center
condition propagates: $|y'|\le(1/2+\eta)|m|+\eta\le r_+$ by the Euclidean norm of
the whole heat multiplier. At each step restore the actual likelihood by
\eqref{eq:round-likelihood}, \eqref{eq:measured-recovery}, and the mesh as in
Section~\ref{sec:chain-lower}. Approximating the mixture is legitimate even though
its number of branches grows: all use the same time within a round and their
conditional loss bounds are multiplied by their masses. Run
\[
 n_+=\left\lceil\frac{(1/2-2\xi)\log L}{-\log r_+}\right\rceil
\]
rounds. All \emph{input} scales used in the differential estimates are at least
$L^\xi$; the final output scale is at most $L^\xi$. For each surviving normalized
child, \eqref{eq:round-input} gives $\log\|X\|_\infty\le C_0(A')^2$. Since
$\operatorname{Tr}\sigma=1$, we may use the bound
\[
 \log\|X\|_r^2\le 2\log\|X\|_\infty\le 2 C_0 (A')^2\le 2 C_0 L^{2\xi}.
\]
Another $3\xi\log L/c_0$ units of contraction by \eqref{eq:chain-decay} leave
uniformly bounded squared norm; a further $\sqrt{\log L}$ units make the trace
distance $o(1)$ by \eqref{eq:dissipation} and \eqref{eq:chain-bare}. This applies
also to the comparison mixture by convexity, and the discarded mass and all
preceding trace errors are $o(1)$. By monotonicity the same holds at the
deterministic upper time
\[
  L^2\left(6\xi\log L/c_0+1+n_+T+\sqrt{\log L}\right).
\]
For every fixed $0<\epsilon<1$ the two time bounds give
\[
 \frac{(1/2-2\xi)T_\eta}{-\log r_-}
 \le \liminf_{L\to\infty}\frac{t_{\rm mix}(\epsilon)}{L^2\log L}
 \le \limsup_{L\to\infty}\frac{t_{\rm mix}(\epsilon)}{L^2\log L}
 \le \frac{6\xi}{c_0}+\frac{(1/2-2\xi)T}{-\log r_+}.
\]
After taking $L\to\infty$ with fixed parameters, send $\xi,\eta\downarrow0$. Both
coefficients tend to $1/(2\lambda)$. For any fixed $c$ strictly below or above
this value, choose the two parameters small enough that the corresponding bound
lies on the required side of $c$. Contractivity gives \eqref{eq:chain-separation},
and monotonicity then gives \eqref{eq:leading-time}. This order of limits gives
cutoff at relative precision $o(1)$ only; using $\eta=\eta_L$ in this argument to
claim an $O(L^2)$ window would be invalid.

\subsection{Identification with the high-temperature diffusivity}\label{sec:cell-identification}

In the high-temperature regime \eqref{eq:smallness} in one dimension, the cell
value in \eqref{eq:cell-infimum} agrees with $\chi D_{\rm var}$ in
\eqref{eq:variational}. We give the identification to distinguish this leading
center from a logarithmically accurate spectral rate. All following changes of
potential can first be made on a long periodic grand chain. A potential on the
doubled side is tested only on $\Omega$. In the observable representation a local
doubled $K$ gives $\mathcal U^{-1}K\Omega$; for each term $L_P R_D$ with
$[P,Q]=[D,Q]=0$ the contribution is
$(U^{-1}PU)(UDU^{-1})$. These are exponentially approximable neutral operators by
\eqref{eq:chain-growth}; take the Hermitian combination since $K$ preserves
Hermiticity.

Conversely, for a local Hermitian observable $X$ with $[X,Q]=0$, put
\[
 K=(L_Y+R_Y)/2,\qquad Y_{ij}=\operatorname{sech}(\beta(E_i-E_j)/4)X_{ij}.
\]
Then $K\Omega=\mathcal U X$ entrywise. The multiplier averages real-time
conjugations against an exponentially decaying density (Fourier identity for
$\operatorname{sech}$, also in the modular phase calculation of
Section~\ref{sec:9D}); hence $Y$ has exponential local approximations by splitting
the integral at a small constant times the radius as in
Section~\ref{sec:matrix-comparison}. Since both the full and restricted
Hamiltonians conserve charge, $Y$ and its local approximants are neutral.
The resulting doubled approximants are self-adjoint, preserve Hermiticity
and are neutral on each copy. Both changes preserve the
closed span of translate gradients: for a shell of radius $r$ the sum of
translated seed seminorms costs at most a polynomial in $1+r$ times the shell
norm, by the remote action estimate of Section~\ref{sec:cell-energy} or its
observable analogue $\|[X]_a\|^2\le\|X\|\|G_a X\|$.

Finally $N_i\Omega$ corresponds to $(U^{-1}n_i U+Un_i U^{-1})/2$. Its difference
from $n_i$ is an exact lattice divergence: integrate the imaginary-time
derivative, using that $[H,n_i]$ is the difference of neighboring translates of a
neutral bond operator. The integrated current has factorial localization by
\eqref{eq:chain-growth}; take its Hermitian part. Summing this divergence against
$i$ gives, up to sign, a translate-sum potential in the cell space, since the two
remote endpoint terms times their distances vanish in seed seminorm. Thus dipoles
agree modulo the common closed gradient space.

The bulk susceptibility is the same canonical fluctuation coefficient by the
bounded-tilt argument in Section~\ref{sec:cell-energy}. This gives
$q=\chi D_{\rm var}$ in the one-dimensional overlap \eqref{eq:smallness} and completes
the proof of Theorem~\ref{th:cutoff}. No spectral limit was needed for
general $\beta$.\hfill$\square$

\section{Block charges and equilibrium coherence}\label{sec:block-coherence}

The recovery map in \eqref{eq:measured-recovery} keeps the coherences of
the Gibbs square root. Can we first group the configurations by their
block charges? The answer depends on where we impose the constraint.
Fixing the charges in the state destroys coherence even at equilibrium,
where both relative entropy and KMS chi-square vanish. Averaging the
likelihood at fixed charges before the Gibbs sandwich retains it. Neither
argument assumes autonomous evolution of the occupations.

Time in this section is physical, and $\ell$ denotes block length, not
the density factor $\ell(L,N)$ of \eqref{eq:chain-decay}. Both block
propositions allow $\ell\to\infty$ with $\ell=o(L)$. Only the passage to
continuous profiles will require the smaller scale $\ell=o(\sqrt L)$.

\begin{samepage}
\subsection{Failure of dephasing in the block charges}

\begin{proposition}[Sharp block charges]\label{th:sharp-blocks}
Under the hypotheses of Theorem~\ref{th:cutoff}, take any partition into
consecutive blocks of comparable lengths $\ell\to\infty$, $\ell=o(L)$, and let
$P_z$ be the joint spectral projections of their counts. Let
\[
 \mathcal C=\{\tau:\tau\text{ a sector state},\quad \tau=\mathcal P\tau:=\sum_z P_z\tau P_z\}.
\]
This contains arbitrary mixtures of normalized compressions of the Gibbs state to
the blocks' counts, products of canonical states on the blocks, and arbitrary
entangled states within each count vector, with any mixing law. At \emph{every}
fixed positive finite temperature, including the range \eqref{eq:smallness},
\begin{equation}\label{eq:block-failure}
               \inf_{\tau\in\mathcal C}\tfrac12\|\sigma-\tau\|_1\longrightarrow 1.
\end{equation}
\end{proposition}
\end{samepage}

In particular, if $\rho_0=\sigma$ then no choice of waiting time, even one
depending on the state, makes such a mixture a valid approximation. The error in
half-distance tends to its largest possible value.

\begin{proof}
On the path choose every other block interface away from the ends, omitting the
first and last two blocks if necessary. There are $M\to\infty$ edges $e$ with
pairwise distinct incident blocks. Put
$X_e=\sigma_i^+\sigma_{i+1}^-+\sigma_i^-\sigma_{i+1}^+$ and $S=M^{-1}\sum_e X_e$.
Each $X_e$ has norm one and transfers a particle between blocks in either
direction. For $\tau\in\mathcal C$,
\[
          \operatorname{Tr}\tau S=0,\qquad
          \operatorname{Tr}\tau S^2\le 1/M,
\]
since two distinct chosen transfers cannot restore all charges. This makes no
independence assumption on $\tau$.

In the Gibbs state the bulk mean of $X_e$ is strictly negative. To see the uniform
strictness, use the open grand law at the fixed field $a_*$ of
Section~\ref{sec:moderate} and vary just the coefficient of $X_e$ from $0$ to $2$,
retaining the $ZZ$ interaction. At zero, a phase flip on one side of this cut
reverses $X_e$ but preserves the Gibbs matrix, so the mean vanishes. The
derivative of the mean with respect to the coefficient is $-\beta$ times the
logarithmic-mean variance of $X_e$. Indeed differentiate the exponential by
integrating the insertion along the unit interval. In the eigenbasis of the
current state $\omega$ this variance is
\[
 \sum_{i,j}\left(\int_0^1 p_i^s p_j^{1-s}\,ds\right)|Y_{ij}|^2,
 \qquad Y=X_e-\operatorname{Tr}(\omega X_e)I.
\]
Here $p_i$ are the eigenvalues of $\omega$. The ordinary variance is bounded below
uniformly: cutting the bonds touching the two sites compares the two-site marginal
from below to a fixed positive multiple of the identity by the bounded cut
argument \eqref{eq:chain-growth}--\eqref{eq:chain-cut}, valid uniformly along this
bounded interpolation. The infimum over real $b$ of
$\operatorname{Tr}_{\{i,i+1\}}(X_e-bI)^2$ is positive. In the ordinary variance
sum with weights $p_i$, terms with $|\log(p_i/p_j)|>R$ cost at most
$R^{-2}\|[\log\omega,X_e]\|^2\le C/R^2$ by locality and neutrality. On the
remaining terms the integral weight is at least $e^{-R}p_i$.

Choosing fixed large $R$ gives a positive lower bound, and integration proves the
negative mean uniformly. This proof uses positive $\beta$, not a statement by
continuity from zero.

In the open canonical state the means converge to that bulk value and the
covariance of any two chosen distinct $X_e$ tends uniformly to zero. Here are
details of the transfer. In the string-vector representation
$\sigma=\sum_\eta\pi_\eta |\psi_\eta\rangle\langle\psi_\eta|$,
$\psi_\eta=\Omega|\eta\rangle/\sqrt{\pi_\eta}$, the one-edge expectations have
uniform local approximations by the buffer argument in
Section~\ref{sec:free-sites}. For two edges at distance $r$ their covariance
\emph{in each vector} is $O(e^{-c\sqrt r})$ by pulling back the observables by
$e^{-\beta H/2}$, truncating at distance $r/4$ with the conjugate-back bound of
Section~\ref{sec:chain-pin}, and applying \eqref{eq:chain-pairing}.

The covariance of the two resulting single-edge functions under $\pi$ tends to
zero by first approximating on fixed balls, then using \eqref{eq:chain-local} with
the bits of both balls pinned and \eqref{eq:chain-cov} before conditioning. The
same conditioning calculation proves the one-edge limit. Hence $S$ concentrates at
a negative constant in the Gibbs state. For the circle omit the seam and use the
open calculation, transferring the vanishing failure probability of the spectral
event by the operator order comparison \eqref{eq:chain-cut} for one cut. One can
choose the seam at a block boundary. Thus a fixed negative threshold separates the
laws of $S$ with error tending to zero, uniformly in $\tau$. Testing
this event in the variational formula for half-distance proves
\eqref{eq:block-failure}.
\end{proof}

More generally for any candidate output $\rho$, the disturbance caused by block
dephasing measures the best possible approximation error up to a factor of two. In
half-distance $d$,
\[
 \tfrac12 d(\rho,\mathcal P\rho)\le\inf_{\tau\in\mathcal C}d(\rho,\tau)
                        \le d(\rho,\mathcal P\rho).
\]
The lower bound follows from contractivity of pinching and the triangle
inequality; the pinched state gives the upper bound. Thus vanishing of
this disturbance is necessary and
sufficient for this \emph{entire class}, and already fails maximally in
equilibrium. A fast entropy contraction inside each superselection sector cannot
imply it. Likewise, a volume-independent minimum eigenvalue of every growing block
state is impossible even for a maximally mixed state by dimension, and arbitrary
input states may have kernels even on one site. Fixed finite local equilibrium
marginals are a different matter.

\subsection{Coherent preparation from the same charge data}

\begin{proposition}[Coherent block approximation]\label{th:coherent}

For the partitions of Proposition~\ref{th:sharp-blocks} consider the class
\begin{equation}\label{eq:coherent-cells}
 \mathcal C_{\rm sand}=\left\{\sum_z p_z\,\Omega P_z\Omega/\pi(P_z):\ p_z\ge0,\ \sum_zp_z=1\right\},
\end{equation}
where only nonempty cells are used. The choice $p_z=\pi(P_z)$ gives
$\sigma$ exactly. For every initial sector state and every $T>0$ in physical time,
\begin{equation}\label{eq:coherent-average}
 \frac1T\int_T^{2T}\!\operatorname{dist}_1(\rho_t,\mathcal C_{\rm sand})^2dt
             \le C(1+\ell^2)L/T .
\end{equation}
Here $\operatorname{dist}_1$ is the infimum in raw trace norm.
\end{proposition}

For example, if $\ell\asymp L^\delta$ with $0<\delta<1/2$, then
$T=L^2/(\log L)^A$ works for every fixed $A>0$: the right side is
$O(L^{2\delta-1}(\log L)^A)$. For each start the error thus vanishes
outside a set of times of vanishing relative measure. The estimate is
uniform in the start, but the exceptional set may depend on it. For
general $\ell=o(\sqrt L)$ we choose $T$ directly from the block size in
Section~\ref{sec:cell-profiles}.

\begin{proof}
We first estimate the conditional variance at fixed block counts,
then apply the state factorization from Section~\ref{sec:state-recovery}.

\paragraph{Classical conditional Poincar\'e estimate.}
Writing $z$ for the count vector, we claim
\begin{equation}\label{eq:block-variance}
 \mathbb E_\pi\operatorname{Var}(f\mid z)\le C\ell^2 D(f) .
\end{equation}
We detail the uniformity in the number of blocks, which is important here. Cut the
ring once if needed and work on a path. At fixed counts think of each whole block
as one variable with a finite alphabet of admissible patterns. On any subinterval
of this chain, with exterior blocks fixed, the conditional law of a future suffix
of blocks given an arbitrary past has probability ratios bounded by a constant
compared with that for any other past. Cut the single bond separating the two and
use \eqref{eq:chain-cut}; the count restrictions and the exterior pins factor
across that cut.

When the last $r$ blocks of the past agree, the ratios are $1+O(e^{-c r^{1/4}})$
by \eqref{eq:chain-buffer} applied with that common pinned buffer. This estimate
applies to every suffix event by summing with the count restrictions. No atom
bound depending on the alphabet size is needed.

For two pasts couple the next block maximally. The failure probability after $r$
consecutive agreements is at most $d_r=\min(1-c_0,C e^{-c r^{1/4}})$ with fixed
$c_0>0$. Thus the chance of agreement throughout a proposed run is at least
$\prod_{r\ge0}(1-d_r)>0$. In a gap of $s$ blocks try successive disjoint runs of
length $\lfloor\sqrt s\rfloor$. The chance of no success or of a subsequent
mismatch after the first success is bounded by a stretched exponential in $s$. At
the end of the gap the conditional probability of any specified remaining suffix
event on the successful histories differs relatively by a stretched exponential,
and on the exceptional histories its absolute difference is at most a constant
times the marginal event probability by the uniform ratio bound.

Integrating gives a \emph{relative} product error $\varepsilon_s\le C e^{-c
s^{1/8}}$ for the joint law of the prefix and suffix separated by the gap.

For completeness, split $n$ consecutive blocks into two overlapping intervals
$I,J$ with overlap $s=\lfloor\sqrt n\rfloor$ in the middle third. In the law
conditional on the exterior of their union, the conditional expectations onto the
two exclusive parts $I\setminus J,J\setminus I$ have centered ranges with mutual
inner products bounded by $\varepsilon_s$ times the two norms by the relative
product estimate. The sum of the two orthogonal projections on these centered
ranges has norm $\le1+\varepsilon_s$: the squared norm of the addition map on
their Hilbert direct sum is bounded by this number. Subtract from twice the
variance to get
\[
 (1-\varepsilon_s)\operatorname{Var}(f)\le
 \mathbb E\operatorname{Var}(f\mid I^c)+\mathbb E\operatorname{Var}(f\mid J^c).
\]
Iterate with the start of the overlap averaged uniformly in the middle third. A
particular block is counted twice with probability $O(n^{-1/2})$, and child sizes
are at most $3n/4$ for large $n$. The product of losses
$1+O(n^{-1/2}+\varepsilon_s)$ along the recursion is bounded by summing backwards
over geometric scales. For bounded $n$ compare to independent free blocks by a
bounded number of cuts and tensorize variance. This proves a uniform bound by the
sum of single-block conditional variances. At fixed exterior and block count the
latter are bounded by the inside exchange energy times $C\ell^2$ by
\eqref{eq:chain-complete}--\eqref{eq:chain-path} and two cuts, including empty or
full blocks where variance is zero.

Integrating counts proves \eqref{eq:block-variance}; one cut compares the whole
inequality on the circle by using the variational infimum over functions of counts
on the left.

\paragraph{Quantum passage.}
In Section~\ref{sec:state-recovery} replace $f_{D_v}$ by its conditional mean
$b_v$ given the vector of counts. Equations~\eqref{eq:matrix-pins},
\eqref{eq:block-variance} give
\[
 \|D_v\Omega-\Omega b_v\|_{\rm HS}\le C(1+\ell)\sqrt{\mathcal J(D_v)} .
\]
The factor $\Omega b_v$ has norm at most one. Its product with its adjoint,
normalized, is in \eqref{eq:coherent-cells}; normalization costs at most the
previous trace-norm error and if it vanishes use any member of
\eqref{eq:coherent-cells}. Square the resulting distance estimate and integrate in
$v$ and physical time as in Section~\ref{sec:state-recovery}. The initial relative
entropy is at most $CL$, proving \eqref{eq:coherent-average}.

In fact there is a measurable choice independent of $v$. For each
nonempty count cell $C_z$ with projection $P_z$, set
\[
 p_z=m_t(C_z)=\sum_{\eta\in C_z}m_t(\eta),\qquad
 \mathbb E_\pi[m_t/\pi\mid z]=\frac{p_z}{\pi(P_z)} .
\]
The $p_z$ are the probabilities in \eqref{eq:coherent-cells} and sum to
one. The ratios are the values of the likelihood inside the sandwich;
at equilibrium all these ratios equal one. Indeed, the row-length estimate
in Section~\ref{sec:state-recovery}, \eqref{eq:block-variance} and
Cauchy--Schwarz put $m_t/\pi$ within $C(1+\ell)\sqrt{\mathcal J(D_v)}$
of $|b_v|^2$ in $L^1(\pi)$. Conditioning on the counts contracts this
norm and fixes $|b_v|^2$. The sandwich map of
Section~\ref{sec:state-recovery} contracts the resulting signed mass
difference in trace norm, so the same estimate holds for this choice
without a minimizing selection.
\end{proof}

The distinction between \eqref{eq:block-failure} and \eqref{eq:coherent-average}
is the location of $\Omega$ relative to $P_z$. Discarding inter-block phases in
the state itself and compressing a classical likelihood before a Gibbs sandwich
have different trace-distance consequences. Neither \eqref{eq:coherent-average}
nor the entropy projection in Section~\ref{sec:chain-entropy} is a proof of a
conditional quantum modified logarithmic Sobolev inequality.

\subsection{Reduction of continuous profiles to individual cells}\label{sec:cell-profiles}

Let $d_L^{\rm cell}(t)$ denote the largest half-distance at time $t$ starting from
the \emph{individual} states $\Omega P_z\Omega/\pi(P_z)$, without mixtures. For
$t\ge 2T$,
\begin{equation}\label{eq:cell-reduction}
 d_L^{\rm cell}(t)\le d_L(t)\le d_L^{\rm cell}(t-2T)+C\sqrt{(1+\ell^2)L/T}.
\end{equation}
For each input, \eqref{eq:coherent-average} supplies a good time in
$[T,2T]$. Contractivity propagates the approximation error from that
time to $t$. Convexity bounds the remaining half-distance by the largest
one for an individual cell, and monotonicity allows us to use $t-2T$
for every input. No common good time is needed.

For the continuous-profile consequence impose in addition
$\ell=o(\sqrt L)$ and choose the physical time
\[
 T=L^2\sqrt{(1+\ell^2)/L}.
\]
Indeed we need both $(1+\ell^2)L=o(T)$ to make the error vanish
and $T=o(L^2)$ to make the shift negligible. The stated choice gives
error $O(((1+\ell^2)/L)^{1/4})$ and $2T/L^2=o(1)$.

For any centering $t_L/L^2\to\infty$ the two distances then have the
\emph{same continuous limits} at $t=t_L+sL^2$. For fixed $\varepsilon>0$
and all large $L$, \eqref{eq:cell-reduction} and monotonicity give
\begin{align*}
 d_L^{\rm cell}(t)&\le d_L(t)\le d_L^{\rm cell}(t-\varepsilon L^2)+o(1),\\
 d_L(t+\varepsilon L^2)-o(1)&\le d_L^{\rm cell}(t)\le d_L(t).
\end{align*}
If either sequence converges at each fixed $s$ to a continuous function,
the corresponding bounds give the same limit for the other sequence
by first taking $L\to\infty$ and then $\varepsilon\downarrow0$.

It is not enough to verify the limit on typical count vectors; the maximum in
\eqref{eq:cell-reduction} includes all feasible vectors, including fully
segregated ones.

\section{Why simpler lower-bound tests fail}\label{sec:lower-tests}

We explain why neither equilibrium drift estimates nor a large initial value of an
information functional can replace the iteration in Section~\ref{sec:chain-lower}.
We continue to use physical time.

\paragraph{Charge drift and variance.}
Charge conservation at each seed allows us to subtract the anchor value
of a smooth spatial coefficient. For an unscaled
nonconstant smooth charge $Q_h=\sqrt L Z(h)$ on the chain, with $\int h=0$, a jump
commutator has norm $O(1/L)$ uniformly in frequency by the neutral ball shells.
Hence $\|\Gamma(Q_h)\|\le C/L$, or $C/L^2$ for $Z(h)$. Each seed acts on $Q_h$ by
a sum of gradients times bounded localized currents. Indeed, since
$\sum_i G_a n_i=0$, the coefficient difference for $G_a n_i$ telescopes
along a path from the anchor to $i$. This uses exact differences, not
an equality with an unshifted sampled sine. The sum of the current norms in a
single bond is bounded by the exponential tails.

The KMS energy is $O(1/L)$ by the double-commutator test of
Section~\ref{sec:cell-energy} on the symmetrized field (or the KMS form and seed
locality for the observable). For the latter directly, the seminorm of $n_i$ at
seed $a$ is $\le\|G_a n_i\|^{1/2}$, so subtraction and summation suffice. The
ordinary variance is of order $L$ at fixed interior density by
Section~\ref{sec:cell-energy} and the cut comparison; the KMS variance differs by
$O(1/L)$ by \eqref{eq:matrix-pins}. Canonical correlations are not assumed
exponentially decaying at all distances.

These equilibrium bounds control only part of the variance calculation.
The product rule also contains a covariance with the \emph{drift}, which
equilibrium clustering does not control in an arbitrary evolving state.

\paragraph{Linear tilts and signed correlations.}
A linear standardized tilt has allowable size $O(L^{-1/2})$ for a real first mode:
either extreme of the centered mode is of order $\sqrt L$ by filling the top or
bottom fraction of sites. Its standardized mean is $O(L^{-1/2})$. Spectral Jensen
lower bounds the normalized KMS \emph{autocorrelation} only. A nonnegative scalar
event, or an exponential, need not have a nonnegative cross spectral measure with
the field. The finite noncommuting failure of the threshold at time zero is in
Section~\ref{sec:four-cycle}.

The sign issue already occurs on $2m+2$ equiprobable points. For
$0<a<b$ consider
\[
 (Q_i)_i=(-b,-a,\ldots,-a,a,\ldots,a,b),\qquad
 v=(1,-1,\ldots,-1,1,\ldots,1,-1),
\]
where each inner value occurs $m$ times. With $P_0,P_v$ the projections onto
constants and $v$, the generator $G=-(I-P_0)-7(I-P_0-P_v)$ has off-diagonal
entries $(8+7v_i v_j)/(2m+2)>0$ and row sums zero. From likelihood proportional to
$g$ the mean is $c e^{-t}+(M-c)e^{-8t}$, where $M=\sum g_i Q_i/\sum g_i$ and
$c=(\sum g_i v_i)(\sum v_i Q_i)/((2m+2)\sum g_i)$. For $(a,b,m)=(1,3,5)$ at
$t=\log2$ the uppermost event and $g_i=3^{Q_i}$ give respectively
$-59/384,-611/14160$, despite positive initial means. Reversing the field just
permutes the example.

Thus Jensen's inequality alone cannot give the desired lower bound.
The example concerns the inference, not the CKG generator.

\paragraph{Polynomial event probabilities.}
A $\sqrt{L\log L}$ threshold cannot generally supply a divergent standardized mean
at any positive multiple of $L^2\log L$, even in a chain where the desired mixing
scale holds. On the bare unit-rate swap cycle at half filling, for the first
unscaled Fourier mode $Q_h$ one has $GQ_h=-4\sin^2(\pi/L)Q_h$ by the two adjacent
moves. The conditional initial expectation of $Q_h/\sqrt L$ on the upper event of
stationary probability $\ge L^{-C}$ is $O(\sqrt{\log L})$ by
\eqref{eq:mode-entropy} at $\beta=0$ or the independent-bit subgaussian bound
conditioned on total count. Multiplication by the exact decay then makes the mean
tend to zero.

For the \emph{positive-temperature chain itself} at fixed interior
density, on a sandwiched
projection of mass $p\ge L^{-C}$ one has $\|X_0\|_r^2=1/p$ by
\eqref{eq:event-deficit}. Equation~\eqref{eq:chain-decay}
gives $\log\|X_t\|_r^2\le C_1+C_2 e^{-c t/L^2}\log L$. At every $t=c' L^2\log L$,
$c'>0$, apply this at half the time and then use the right-norm gap estimate
from \eqref{eq:dissipation} and \eqref{eq:chain-bare} for the remaining half. This gives
$\|X_t-I\|_r=o(1)$, so also vanishing trace distance and vanishing mean shift of
every KMS-unit field. The same conclusion holds for every positive likelihood of
polynomial right squared norm.

This is a sharp scale distinction for that inequality: to keep a nonvanishing
shift to such times the initial log squared norm must be at least of positive
power order, not logarithmic. Indeed starting the last gap step a sufficiently
large constant number of diffusive units before $t$ shows $\log\|X_0\|_r^2\gtrsim
e^{ct/L^2}$ for a fixed positive final shift. The inputs of
Section~\ref{sec:chain-lower} instead have log cost of order $A^2$.

\paragraph{\texorpdfstring{T\kern0.04em wo}{Two} distinct quadratic norms.}
For the sandwich likelihood $X_t=\Omega^{-1}\rho_t\Omega^{-1}$ the KMS
chi-square is $\|\mathcal U(X_t-I)\|^2$, whereas the squared right norm
minus one is $\operatorname{Tr}\rho_t^2\sigma^{-1}-1$. The four-site
example in Section~\ref{sec:four-cycle} separates these two quantities.
Large chi-square or relative entropy does not imply large trace distance by
reversing Pinsker. For instance mix an atom of probability $e^{-n^2}$ under
equilibrium into that equilibrium with weight $1/n$: the distance is at most
$1/n$, while the binary entropy cost is at least $n-\log 2$ and the chi-square
diverges. None of these tests settles the behavior of a prescribed nonlinear Gibbs
tilt at fixed field. The lower bound in Section~\ref{sec:chain-lower} uses a
different sequence of states.

\section{The amplitude problem after conditional recovery}\label{sec:amplitude}

For two unit-variance Gaussian laws with means separated by $b$, the optimal event
is a half-line cut at the midpoint. Their half-distance is
\[
 2\Phi(|b|/2)-1=\operatorname{erf}(|b|/(2\sqrt2)),
\]
where $\Phi$ denotes the standard normal distribution function. The raw norm is
twice this function. The factor cannot be absorbed into the amplitude inside the
error function, as is clear when $|b|\to\infty$.

\subsection{A reversible count model}

One might try to avoid \eqref{eq:block-failure} by simply assuming all conditional
information is restored and then inferring a common amplitude from sharp centering
and mode separation. The following is an auxiliary classical model, not a
perturbation of XXZ. It has no slowly relaxing hidden variable, and the entire
state, not just a fixed set of correlations, has a uniform bounded-entropy window.
Nevertheless the extremal amplitude need not converge. This isolates a second
issue independent of the Schur residual.

In this model $V=L^d$, the clock is $u=t/L^2$ and $T_V=(\log V)/2$.
Let the first coordinate be the
count $n$ of plus signs in $V$ uniform signs. Write $x_n=2n/V-1$. At edge $n,n+1$
multiply \emph{both} rates $(V-n)/2,(n+1)/2$ by
\[
 c_n=\begin{cases}a_V,& |(x_n+x_{n+1})/2|>b,\\1,&\text{otherwise},\end{cases}
 \qquad b=1/2,\quad 1\le a_V\le 2 .
\]
All these chains have the same reversible binomial measure. Independently include
higher modes indexed by $2\le j\le\lfloor\log_2 V\rfloor$ with $\lfloor
V/2^j\rfloor$ signs per count and ordinary rates multiplied by $j^2$. Equivalently
keep the actual signs in each group, giving each individual flip rate one half
times its edge multiplier (including the mode speed), and in each group refresh
the signs uniformly given their count at rate $V^2$ in $u$ units. Count rates are
unchanged. This is reversible for a product of fair signs, so there are no
vanishing one-site equilibrium weights.

An arbitrary start is within $O(\log V)e^{-V^2 u}$ in total variation of its
mixture of uniform conditional laws after time $u$: given the count paths, after a
refresh all subsequent flips in the group preserve uniformity on the new slice.
This also follows by commuting the refresh projections with the flip generator.
The conditional relative entropy contracts at least at rate $V^2$ for the
simultaneous fixed-count refresh dynamics: entropy is convex for one refresh and
tensorizes over the groups by the entropy chain rule. In particular there is
complete conditional recovery in $o(1)$ units. The model without the signs has no
conditional variables at all.

The following three facts describe this family.
\begin{enumerate}

\item The standardized first count $W=\sqrt V x_n$ has unit stationary variance.
Its residual for eigenvalue one has exponentially small $L^2$ norm (a polynomial
times an exponential is allowed), uniformly in $a_V$. The orthogonal complement of
constants and $W$ has energy at least two in $u$ units. Hence the Schur residual
at one is exponentially small. In fact every fixed-index eigenvalue has the same
limit as in the unperturbed sequence. To prove this, the unaccelerated count has
eigenvalues $0,1,\ldots,V$ by the symmetric sums of products of distinct signs: a
product of degree $k$ has eigenvalue $k$ by flipping, and these nonzero orthogonal
sums exhaust the count space. The new forms dominate the old.

On each fixed-degree space the change is exponentially small by the binomial tail
outside $|x|\le b-O(1/V)$ and polynomial sup norms, also for the generator applied
to each fixed-degree vector. The binomial tail follows by exponential Markov using
$\cosh h\le e^{h^2/2}$. The spectral conclusion follows by the min-max
principle, independence of the other coordinates and the refresh gap off
the count space. The Schur claim follows
directly by inverse norm at most one on the complement.

\item For bounded standardized equilibrium tilts of the first count, the
ordinary unit-rate Gaussian shift gives the fixed-time asymptotics of
total variation distance \emph{to equilibrium}. For each fixed tilt
parameter $h$ the limiting shift is $e^{-u}h$. The signs initially have
independent laws with
common mean $\tanh(h/\sqrt V)$; coupling with the ordinary evolution fails only on
visiting the accelerated region, of exponentially small probability over bounded
times. For the ordinary chain the final bias is $e^{-u}\tanh(h/\sqrt V)$. The
local normal argument below gives the distance. In contrast with a hidden-state
obstruction, even at $T_V+s$ the worst \emph{full} relative entropy is $O_s(1)$.

\item Along every subsequence where $a_V\to a$, the limiting worst half-distance
at $T_V+s$ is
\begin{equation}\label{eq:count-amplitude}
                  2\Phi\left(b^{1-1/a}e^{-s}/2\right)-1 .
\end{equation}
\end{enumerate}
Thus an amplitude limit exists if and only if $a_V$ converges in this class.
Alternating $a_V=1$ and $a_V=2$ breaks the profile while preserving all the
uniform conclusions in items~1 and~2 and the same leading clock. The missing
invariant here is a finite macroscopic travel time, not a small spectral
correction or failure of conditional equilibration.

\subsection{Entry into the central interval}

We prove the dynamical assertions. For an ordinary sign group of size $m$ at speed
$j^2$, started at a sign vector, the full product chi-square plus one at time $u$
is $(1+e^{-2j^2u})^m$ by independence. At $T_V+s$ the log of the product of these
quantities over $j\ge2$ is $o(1)$ by the bound $2V e^{-8(T_V+s)}$. This controls
both total variation and entropy, also after count projection or refresh.
Convexity reduces worst distances and entropy to point starts. It remains to
analyze one count.

On bounded time intervals the ordinary normalized count at speed $a$ concentrates
around $x_0 e^{-au}$ to any fixed accuracy with exponentially small failure
probability uniformly in $1\le a\le2$ and starts. At a fixed time use independent
signs and the bounded-variable log moment bound. For uniformity use a sufficiently
fine fixed mesh, bounding jumps in each gap by a Poisson variable of mean at most
$V$ times the mesh width (uniformization); its exponential Markov bound follows
from $\mathbb E e^{hN}=\exp(\mathbb E N(e^h-1))$. The same estimates hold on
$O(\log V)$ time intervals with a logarithmic union cost.

In particular from $|x|\le b/2+O(1/V)$ the probability of disagreement with the
ordinary speed-one chain up to $T_V+O(1)$ is exponentially small. This also proves
the coupling assertion in item~2 for the initial product tilt by first restricting
to this central interval.

Along a subsequence with $a_V\to a$, reflect the starts so that the
initial coordinate $x_0=x_{n(0)}$ is nonnegative and pass to a further
subsequence with $x_0\to x$. Define
\[
 \tau=\inf\{u\ge0:x_{n(u)}\le b/2\},\qquad x_\tau=x_{n(\tau)}.
\]
Thus $\tau=0$ for starts already inside, while starts approaching $b/2$
from above still have to enter. For $x\ge b/2$ the following convergence
holds, with exponentially small
probability of any fixed deviation for sufficiently large $V$:
\begin{equation}\label{eq:count-entry}
 \tau\longrightarrow
 \begin{cases}
 \log(2x/b),& b/2\le x\le b,\\
 a^{-1}\log(x/b)+\log 2,& b\le x\le1 .
 \end{cases}
\end{equation}
To justify crossing the discontinuity, fix $0<r<b/8$. Above $b+r$ use the constant
speed $a_V$ until entry, with hitting times given to arbitrary fixed accuracy by
the concentration estimate and strict crossing of the limiting curve. If the
initial point is below this level, skip that part. From entry into $x\le b+r$ down
to $b-r$, when this part is needed, an upward rate may be enhanced at the
interface. The scale coordinate $z$ with increments $z_{n+1}-z_n=2/(V c_n)$
cancels both edge multipliers in the generator.
Its drift is exactly $-x_n$, and the interval from $b+r$ to $b-r$ has $z$-length
at most $2r+O(1/V)$. Until hitting $b-r$ the drift is $\le-b/2$ even on excursions
upwards.

Thus this crossing takes at most $8r/b$ except with exponentially small
probability. Indeed for $h>0$ small, applying the generator to $e^{hVz}$ and
dividing by that function gives $-hV x_n+O(Vh^2)$ uniformly by bounded jumps and
rates. For $h$ small enough the error is at most $hV b/8$. Stopping the
resulting exponential supermartingale at the crossing and applying the
length bound on noncrossing gives the claim. From
$b-r$ or lower down to $b/2$, speed one applies with exponentially small
probability of return to the changed edges over the required bounded time, by the
ordinary concentration estimate.

These comparisons, first at fixed $r$ and then as $r\downarrow0$, prove
\eqref{eq:count-entry}, including starts approaching the interface or target. They
also give a uniform fixed time $C$ with exponentially small failure probability
for entering the central interval, by the same stopped $z$ argument over the full positive
or negative outer interval.

\subsection{The limiting shift and the entropy bound}

Along the same subsequence, conditional on the entry data we may use
ordinary independent signs for the count up to an exponentially small
total variation error. For $x<b/2$ the entry data eventually consist of
the original start and time zero. At $T_V+s$ the
standardized mean converges in probability to $e^{-s}F_a(x)$, where
\[
 F_a(x)=x\ (0\le x\le b),\qquad F_a(x)=b(x/b)^{1/a}\ (b\le x\le1),
\]
with odd extension. Indeed the conditional mean is $x_{\tau} e^{\tau-s}$ and
\eqref{eq:count-entry} gives exactly the formula. On $\tau\le C$ the individual
biases are bounded by $C_s/\sqrt V$. For signs with any such biases the count has
a uniform lattice normal approximation in $\ell^1$ with mesh $2/\sqrt V$, unit
limiting variance and the actual standardized mean. To see this, center the
standardized sum and invert on $|t|\le\pi\sqrt V/2$. The product of the
characteristic factors has modulus bounded by $e^{-ct^2}$ by $|\cos u+i p\sin
u|^2=1-(1-p^2)\sin^2u$. At fixed frequency expansion through degree two has total
remainder $O_t(V^{-1/2})$ and variance $1+O_s(1/V)$.

Dominated inversion gives uniform pointwise error little-oh of the mesh. Sum on a
compact set and use Chebyshev for the tails. This also proves the equilibrium
approximation. Conditional means converge to the indicated constant, so mixing
over them preserves the same approximation by continuity of translations of a
normal density. Maximizing by compactness of possible $x$ gives
\eqref{eq:count-amplitude}, since $F_a$ is increasing and $x=1$ is attainable.

Finally, on $\tau\le C$ the ordinary product relative entropy is bounded by
$\log(1+\chi^2)\le V e^{-2(T_V+s-C)}=O_s(1)$. The exponentially
small coupling or late-entry error changes the needed upper bound by $o(1)$: two
laws at variation distance $p$ share a sublaw of mass $1-p$, and the entropy of a
mixture lies between the weighted entropies and that value minus the binary mixing
entropy for relative entropy (by adjoining the binary label). The maximal relative
entropy is $O(V)$ by the smallest stationary mass on the sign space. Include the
refresh error and the independent higher groups as above. This proves the full
entropy assertion.

This does not contradict Proposition~\ref{th:profile}: its sufficient
criterion matches the entropy and mean bounds at a common amplitude,
whereas bounded entropy alone gives no such match. The mechanism is a change in
travel time, unlike the rare-state delay of Proposition~\ref{th:hidden}.

\subsection{The remaining profile question}\label{sec:profile-open}

For the quantum chain, take $\ell\to\infty$ with $\ell=o(\sqrt L)$ and
$T=L^2\sqrt{(1+\ell^2)/L}$ in physical time. With this choice,
\eqref{eq:cell-reduction} and the leading-time bounds of
Section~\ref{sec:leading-time} leave a specific question. Can one prove a
\emph{uniform, sharply centered} evolution from the coherent starts to a bounded
family in the cutoff window? In particular the independent per-interval errors in
\eqref{eq:moving-weight}, \eqref{eq:stationary-weight} are arbitrarily small
\emph{fixed} errors at submacroscopic amplitudes. They are not $o(1/\log L)$
errors, are not summed to identify an amplitude, and do not apply directly to
general macroscopic starts. The initial and terminal contractions in
Section~\ref{sec:leading-time} cost an arbitrarily small fixed fraction of
$L^2\log L$, not $o(L^2)$.

Nothing here establishes the multi-dimensional analogue or eliminates the Schur
centering issue. The rate of a higher spatial eigenmode must also be distinguished
from the rate of products of first modes; on the circle $k=-1$ is itself first,
and a bare Fourier coordinate need not be an eigenobservable.

In the regime of \eqref{eq:smallness}, Proposition~\ref{th:profile}
gives a sufficient test at the \emph{same} center
$t_L(s)=L^2(\tfrac12\log V+s)/\lambda$. It suffices to verify boundedness
of the worst relative entropy at each fixed $s$, \eqref{eq:entropy-criterion}
for that entropy and \eqref{eq:mean-criterion} for the attainable standardized
first-group mean with the same amplitude. We do not claim these conditions
are necessary. Another approach
would establish tightness of the entropy in the window and identify the
extremal distributions of all mode shifts in the limiting mixture.
Neither the initial charge profile, the gap, nor \eqref{eq:coherent-average}
provides this information. Centering by the bulk coefficient still calls
for a quantitative Schur residual estimate or control of its integrated
effect by another argument. In particular, a sharp worst-case error
function profile in an $O(L^2)$ window and low-temperature mixing in
higher dimensions remain open.

\clearpage
\section{Finite checks for the cutoff argument}\label{sec:cutoff-checks}

The program \texttt{verify.py} uses only the Python standard library.
The command \texttt{python3 -I -B -W error verify.py} tests finite
identities, certifies the nine spectral enclosures of Section~\ref{sec:10}
and records examples and intermediate data. The 14 tables of
Section~\ref{sec:chain-checks} contain 2,300 rows. The additional 25
contain 1,959 rows. These 4,259 exact rows in 39 tables are not a count
of independent assertions. The program checks the row count of each
table and the types of its entries. It keeps the data in memory unless
a new destination is specified with
\texttt{-{}-write-json PATH}. Rational values in that export are strings.
Table~\ref{tab:cutoff-checks} groups the additional tables by the
calculation they test.

\begin{table}[htbp]
\centering
\caption{Finite tests and recorded data for cutoff and profile obstructions.}
\label{tab:cutoff-checks}
\begin{tabular}{@{}lrr@{}}
\toprule
Calculation & Tables & Rows\\
\midrule
Four-site sector, frequencies and Gaussian generator & 6 & 162\\
Observation, coherent boundary and cell conversion & 3 & 42\\
Spectral signs and Jensen tests & 3 & 469\\
Block transfers and conditional variance & 2 & 64\\
Double commutators, low band and summed image & 3 & 198\\
Entropy production and the optimizer & 1 & 96\\
Moving tilt, iteration margins and leading time & 3 & 307\\
Marked free sites & 1 & 327\\
Count dynamics, spectra and extremal amplitudes & 3 & 294\\
\midrule
Total & 25 & 1,959\\
\bottomrule
\end{tabular}
\end{table}

The check of Section~\ref{sec:four-cycle} builds every bond and seed on
the four-site one-particle space. It verifies the energy projections,
all frequency components including reversals, and the exact generator
with its coherent correction. For $\nu=4m$, $\nu'=4n$ and $\beta=\log 2$,
completing the square as in \eqref{eq:gram} gives the gain coefficient
\[
  2^{-m-n}z^{2(m-n)^2+(m+n)^2},\qquad z=\exp[-(\log 2)^2].
\]
The program groups by exponent and tests unitality, preservation of
adjoints, stationarity and KMS symmetry on matrix units coefficient by
coefficient. It neither evaluates $z$ nor drops any frequencies. The
correction uses $\tanh v=(e^{2v}-1)/(e^{2v}+1)$ and therefore has
rational coefficients as well.

The other tests cover translated and reversed event thresholds,
coherences at a block boundary, signed spectral measures, the low-band
integral, double commutators, the summed-image multiplier, cancellation
at marked sites and the observation maps. A reversible reset generator
independently tests the noncommuting product rule and optimizer. The
remaining examples check the iteration inequalities and count-model
spectra and drifts. The conditional variance samples use an auxiliary
classical weight, not XXZ transition rates. These finite checks do not
establish the uniform analytic estimates, the limiting cell energy or
the cutoff theorem.

\pdfbookmark[1]{Author contributions and use of AI}{contributions}
\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\clearpage
\pdfbookmark[1]{References}{references}

\end{document}